\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,mathtools,amssymb,mathrsfs,booktabs,microtype,needspace}
\DeclareMicrotypeSet[expansion]{body}{encoding=T1,family=rm*,size=normalsize}
\UseMicrotypeSet[expansion]{body}
\usepackage[letterpaper,textwidth=6.05in,textheight=9in,centering,headheight=14pt,headsep=16pt]{geometry}
\usepackage[shortlabels]{enumitem}
\usepackage[hidelinks,unicode,bookmarksnumbered]{hyperref}
\usepackage{bookmark}
\hypersetup{pdftitle={Torsion, Boundary Classes and Level Structures on Drinfeld Modular Varieties},pdfauthor={Junrong Luo}}
\numberwithin{equation}{section}
\newtheorem{maintheorem}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{cor}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{example}[theorem]{Example}
\DeclareMathOperator{\Cl}{Cl}
\DeclareMathOperator{\Pic}{Pic}
\DeclareMathOperator{\Div}{Div}
\DeclareMathOperator{\Hom}{Hom}

\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\SL}{SL}
\newcommand{\tor}{\mathrm{tors}}
\newcommand{\Fq}{\mathbb F_q}

\allowdisplaybreaks[2]
\theoremstyle{plain}

\newtheorem{splitcor}{Corollary}

\newtheorem{sharpthm}{Theorem}

\newtheorem{degreecor}{Corollary}

\newtheorem{cohprop}{Proposition}

\newtheorem{mixprop}{Proposition}

\begin{document}
\title[Torsion on Drinfeld modular varieties]{Torsion, Boundary Classes and Level Structures on Drinfeld Modular Varieties}
\author{Junrong Luo}
\address{School of Mathematics and Statistics, Wuhan University, Wuhan, Hubei 430072, China}
\email{junrong\_luo@whu.edu.cn}
\begin{abstract}
We compute Picard torsion on a component of an open Drinfeld modular variety over the Hilbert class field in which infinity splits completely. At parabolic level over an arbitrary coefficient ring, we obtain a cyclic summand generated by a power of the Hodge bundle and one cyclic summand for each prime of the level. Over $\mathbb F_q[T]$ we give a presentation for every marking of a cyclic quotient in every rank $r\ge2$. For fixed $q,r$ and $t\ge2$, all possible isomorphism types occur as the marking varies at a single squarefree level with $t$ prime factors. For $q>2$ we use pairwise resultants to locate the rational classes generated by geometric cusp differences in the open Picard group for an explicit family of marked modular curves of squarefree level. In both settings the Satake compactification has torsion-free Picard group in rank at least three. We determine which Weil divisor classes on the open variety admit torsion lifts in these ranks and the least order of such a lift. At parabolic level all local summands lift. For fixed $q$ and $r$, the degrees of the infinite place and the level primes, together with $\#\operatorname{Jac}(C)(\mathbb F_q)$, determine whether the Hodge~summand~lifts.
\end{abstract}
\maketitle
\tableofcontents

\clearpage
\section{Introduction}\label{intro}

There are two ways in which a rational torsion point on a modular Jacobian can fail to have a rational cuspidal representative. It may lie outside the subgroup generated by geometric cusp differences. It may also lie in this subgroup without admitting a divisor supported at the cusps over the ground field. Both obstructions are visible in the torsion of the Picard group of the open curve.

Consider the projective line over $\mathbb F_2$. Remove the place defined by $T^2+T+1$ and take the parabolic level defined by $T^4+T+1$. On a component over the split Hilbert class field $H_A$ the rational cuspidal subgroup $C_{\rm div}$ has order $765$, whereas the rational torsion subgroup has order $2295$. Their quotient is cyclic of order three. The same local factor occurs in every rank. In rank four the open Picard torsion acquires a further factor of order five. Only the factor of order three comes from torsion in the divisor class group of the compactification. For a different base, $\mathbb P^1/\mathbb F_3$ with a cubic place removed and a sextic level prime, the open Picard torsion and the image of torsion in the divisor class group of the compactification have orders $91$ and $26$ in rank six. Their intersection has order $13$.

Let $C$ be a smooth projective geometrically integral curve of genus $g_C$ over $k=\mathbb F_q$, let $\infty$ be a closed point of degree $d$, and set
\[
 K=k(C),\quad A=\Gamma(C\smallsetminus\{\infty\},\mathcal O_C),\quad
 p=\operatorname{char}k,\quad Q=q^d,\quad w=q-1 .
\]
We work in generic characteristic on one component over the Hilbert class field $H_A$ in which $\infty$ splits completely. Its field of constants is $\mathbb F_Q$. For a proper nonzero ideal $\mathfrak n=\prod_{i=1}^tP_i^{a_i}$ put $R=A/\mathfrak n$, $k_i=A/P_i$, $f_i=[k_i:k]$ and $N_i=q^{f_i}$. We mark a cyclic quotient $\phi[\mathfrak n]\twoheadrightarrow R$ of a Drinfeld module of rank $r\ge2$, up to a subgroup
$\Delta k^\times\subseteq H\subseteq R^\times$.
Write $Y_H$ for the open coarse variety, $X_H$ for its normal Satake compactification, and
\[
 \mathcal P_{r,H}=\Pic(Y_H)_{\tor},\qquad
 \mathcal C_{r,H}=\Cl(Y_H)_{\tor},\qquad
 O_H=\operatorname{im}\bigl(\Cl(X_H)_{\tor}\longrightarrow\mathcal C_{r,H}\bigr).
\]
The subscripts $0$ and $1$ refer respectively to $R^\times$ and $\Delta k^\times$. Here $\Pic$ denotes isomorphism classes of line bundles over the indicated field. Write $C_m=\mathbb Z/m\mathbb Z$, including $C_1=0$, and $[j]_u=(u^j-1)/(u-1)$.

\needspace{4\baselineskip}
\subsection{Parabolic levels}
A character of a residue field with values in $\mathbb F_Q^\times$ need not take values in $k^\times$. Put
\begin{equation}\label{numbers}
\begin{gathered}
 e=\gcd(r,f_1,\ldots,f_t),\quad
 e'=\prod_{\ell\mid e,\ \ell\nmid d}\ell^{v_\ell(e)},\qquad A_*=[e']_q,\\
 b_i=[f_i]_q,\qquad c_i=[\gcd(d,f_i)]_q,\qquad s_i=b_i/c_i,\\
 S=[r]_Q,\qquad \beta_A=([r]_q-S)/w,\qquad G=\gcd(S,\beta_A,b_1,\ldots,b_t).
\end{gathered}
\end{equation}
The integers $c_i$ measure the contribution of the residue characters. In rank at least three the class $L=w\lambda$, where $\lambda$ denotes weight one, has order $G$ in the Weil divisor class group of the open variety, and $A_*L$ generates the Hodge summand of its Picard group.

For a curve write $J_H=\operatorname{Jac}(X_H)$. Let $C_{\rm div,H}$ be the image of the rational degree-zero cusp divisors, and $C_{\rm fix,H}$ the rational part of the group generated by geometric cusp differences. We suppress the last subscript at parabolic level.

\begin{maintheorem}\label{thA}
On any parabolic component over $H_A$,
\[
 \mathcal P_{r,0}\simeq C_{G/A_*}\oplus\mathcal D_\infty,\qquad
 \mathcal D_\infty=\bigoplus_{i=1}^t C_{c_i}.
\]
This group is independent of the exponents $a_i$ and the Steinitz class. It vanishes precisely when $(d,f_i)=1$ for every $i$. In rank two $G=A_*$, and restriction identifies
\[
 J_0(H_A)_{\tor}/C_{\rm div}
 =J_0(H_A)_{\tor}/C_{\rm fix}\simeq\mathcal D_\infty .
\]
\end{maintheorem}

\begin{splitcor}\label{thA1}
In rank two the sequence
\[
 0\longrightarrow C_{\rm fix}\longrightarrow J_0(H_A)_{\tor}
 \longrightarrow\mathcal P_{2,0}\longrightarrow0
\]
splits as a sequence of abelian groups. A splitting commuting with all good Hecke operators exists precisely when $\gcd(w,d,f_i)=1$ for every $i$.
\end{splitcor}

We use the good correspondences on the tuple of conjugate components. The central ideal operators in this convention are described in sections~\ref{ideals} and~\ref{cuspsplit}.

\needspace{4\baselineskip}
\subsection{The effect of a marking}
Take $A=k[T]$ with its usual infinity, so $H_A=K$. Here Theorem~\ref{thA} gives zero in every rank. Let $U$ be the image of $H$ in $\prod_i k_i^\times$. Put
\[
 W_q=q^r-1,\qquad E=q^e-1,\qquad H_i=\operatorname{pr}_i U,\qquad
 t_i=|H_i|/w,\qquad \kappa_i(u)=u_i^{t_i}.
\]
Write characters additively, their values multiplicatively. Define $\mathscr B_e\subset C_E\oplus\Hom(U,k^\times)$ by the following condition on $(x,\chi)$. For every choice of $k$-embeddings $\tau_i:\mathbb F_{q^e}\hookrightarrow k_i$ and every $z\in\mathbb F_{q^e}^\times$,
\begin{equation}\label{alltests}
 u=(\tau_i z)_i\in U\quad\Longrightarrow\quad\chi(u)=z^x.
\end{equation}
Set $\mathscr D_e=\langle(t_i,\kappa_i):1\le i\le t\rangle$.

\begin{maintheorem}\label{thB}
For every intermediate marking and every $r\ge2$,
\[
               \mathcal P_{r,H}\simeq\mathscr B_e/\mathscr D_e .
\]
For fixed support the rank enters only through $e$ and the marking only through $U$. The group is zero at either endpoint and at every prime power level.
\end{maintheorem}

\begin{sharpthm}\label{thB1}
For $t\ge2$ there is an abstract embedding
\[
      \mathcal P_{r,H}\hookrightarrow C_E\oplus C_w^{\,t-2}.
\]
For each fixed $q,r,t$ with $t\ge2$, there is a squarefree level with $t$ prime factors at which every subgroup type of $C_{W_q}\oplus C_w^{\,t-2}$ occurs as $H$ varies, with trivial effective interior stabilizers. For prescribed $e\mid r$ with $(r/e,w)=1$ the same assertion holds with $E$ in place of $W_q$ and this value of $e$. For $e=1$, let $c$ be the largest divisor of $w$ prime to $r$ and $d_0=w/c$. The exact range consists of the subgroup types of $C_c^{\,t-1}\oplus C_{d_0}^{\,t-2}$, again at one level.
\end{sharpthm}

For example, take $q=3$, $P_1=T^2+1$, $P_2=T^2+T+2$, $n=P_1P_2$, and choose $\iota_i^2=-1$ in $k_i$. At the marking generated by $(\iota_1,\iota_2)$ and $(1,-1)$ one obtains
\begin{equation}\label{ranktable}
\begin{array}{c|ccc}
 r&\mathcal P_{r,H}&O_H&\mathcal C_{r,H}\\ \hline
 2&0&0&0\\
 \text{odd},\ r\ge3&C_2&C_2&C_2\\
 \text{even},\ r\ge4&0&C_2^2&C_2^2
\end{array}
\end{equation}
The difference between the two even rows comes from the codimension of the elliptic locus.

For general $A$ we can also follow the parabolic classes under the map $\pi_H$ that forgets the marking. Put $\mathcal P^{\rm par}_{r,H}=\operatorname{im}(\pi_H^*:\mathcal P_{r,0}\to\mathcal P_{r,H})$ and write $s_H=[R^\times:H]$. At level $P^a$ the pure character subgroup of order $c'$, the largest factor of $[\gcd(d,\deg P)]_q$ prime to $w$, has image of order $c'/\gcd(c',s_H)$. We compute this order in \S\ref{mixed} and the intersection with $O_H$ in \S\ref{integerdegree}.
\begin{mixprop}\label{thM}
On the projective line over $\mathbb F_2$ with a quadratic place removed, let $4\mid\deg P$ and $5\nmid\deg P$. At every level $P^a$, put $m_j=j/\gcd(j,s_H)$. Then
\[
 \mathcal P^{\rm par}_{2,H}\simeq C_{m_3},\qquad
 \mathcal P^{\rm par}_{4,H}\simeq C_{m_3}\oplus C_{m_5},\qquad
 \mathcal P^{\rm par}_{4,H}\cap O_H\simeq C_{m_3}.
\]
\end{mixprop}

\needspace{4\baselineskip}
\subsection{Cuspidal representatives}
We now locate $C_{\rm fix,H}/C_{\rm div,H}$ inside the group of Theorem~\ref{thB}. In rank two over $k[T]$, let $q>2$, $t\ge3$, $n$ squarefree, $f_1=1$, and $w\mid f_i$ for $i\in I=\{2,\ldots,t\}$. For a generator $\zeta$ of $k^\times$ choose $z_i\in k_i^\times$ with $z_i^w=\zeta$. Set
\[
 H=(k^\times)^t\langle(1,z_2,\ldots,z_t)\rangle,\qquad
 \zeta^{r_{ij}}=\operatorname{Res}(P_j,P_i)\quad(i\ne j\text{ in }I).
\]
\begin{maintheorem}\label{thC}
For every polynomial level and marking in rank two, restriction to the open curve gives a natural exact sequence
\[
0\longrightarrow C_{\rm fix,H}/C_{\rm div,H}\longrightarrow
\mathcal P_{2,H}\longrightarrow J_H(K)_{\tor}/C_{\rm fix,H}\longrightarrow0 .
\]
In the family above the middle group and its indicated subgroup are the pair
\[
 E_I=\ker\bigl(C_w^I\xrightarrow{\sum} C_w\bigr),\qquad
 L_I=\langle 2r_{ij}(\mathbf e_i-\mathbf e_j): i<j,\ i,j\in I\rangle .
\]
Up to automorphism, all subgroups of $2E_I$ occur, with a common choice of degrees. In diagonal coordinates $L_I=\bigoplus_{j=3}^t b'_j C_w$, where $\gcd(2,w)\mid b'_j\mid w$, the sequence splits if and only if $(b'_j,w/b'_j)=1$ for every $j$.

For every $q$ and $t\ge2$ there are infinitely many squarefree levels with $t$ primes of even degree and markings for which the first term is zero and the last is $C_{q^2-1}\oplus C_w^{\,t-2}$.
\end{maintheorem}
Over $\mathbb F_8$ the same degrees $1,7,7$ give both $L_I=0$ and $L_I=E_I\simeq C_7$. Over $\mathbb F_5$ the middle group can be cyclic of order four with a subgroup of order two.

\needspace{4\baselineskip}
\subsection{Restriction from the compactification}
Suppose $r\ge3$. Write $\lambda$ for weight one, $L=w\lambda$, and
\[
 I_i=[r]_{N_i},\qquad I=\prod_i I_i N_i^{(a_i-1)(r-1)},\qquad s_H=[R^\times:H].
\]
Over $k[T]$, represent a class of $\mathcal C_{r,H}$ as in \eqref{weilpres} by a weight $x\bmod W_q$ and a character $\eta$ of $U$. The coordinates of Theorem~\ref{thB} on the Cartier subgroup are $(x\bmod E,\eta^{-1})$. Set
\[
 \delta_H(x,\eta)=\frac{s_H(I-[r]_q r^{t-1})x}{W_q}\pmod{\mathbb Z},\qquad
 \mathfrak d_H=\frac {W_q}{\gcd(W_q,s_H(I-[r]_q r^{t-1}))}.
\]

\begin{maintheorem}\label{thD}
In both settings $\Pic(X_H)_{\tor}=0$. Over $k[T]$ one has $O_H=\ker\delta_H\supseteq\mathcal P_{r,H}$. Over a general coefficient ring at parabolic level $O_0$ is the kernel of the arithmetic degree character in \eqref{eq:generaldegree:12}, with entries given by \eqref{paradegree}. For each class in the image, \eqref{least} gives the least order of a torsion lift. Over $k[T]$ it is unchanged on raising the exponents of the primes of the level with compatible markings. A class of order seven can have least lift order~forty-nine.
\end{maintheorem}

\begin{degreecor}\label{thD1}
Let $h^+$ denote the order of $\operatorname{Jac}(C)(k)$ and put $b=\gcd(e,d)$,
$D=[e]_q/[b]_q$ and $\Lambda=D/\gcd(D,e r^{t-1}h^+)$. Inside
$\mathcal C_{r,0}=\langle L\rangle\oplus\mathcal D_\infty$, where $L$ has order $G$, one has
\[
 \mathcal P_{r,0}=\langle A_* L\rangle\oplus\mathcal D_\infty,\qquad
 O_0=\langle\Lambda L\rangle\oplus\mathcal D_\infty .
\]
In particular every local summand lifts, and
\[
 \mathcal P_{r,0}\subseteq O_0\quad\Longleftrightarrow\quad D/A_*\mid e r^{t-1}h^+.
\]
If $e\mid d$, both groups equal $\mathcal C_{r,0}$. If $(e,d)=1$, the inclusion always holds.
\end{degreecor}

\Needspace{10\baselineskip}
Return to $A=k[T]$. Give $U$ the trivial Galois action and $\mu_{W_q}$ its natural action. With $B=|n|^{r-1}$, put
\[
 \Delta_H=\bigcap_i\ker\bigl((z,u)\mapsto z^{Bt_i}\kappa_i(u)^{-1}\bigr)
       \ \subseteq\ (\mu_{W_q}\times U)/\{(a,\Delta a):a\in k^\times\} .
\]
\begin{cohprop}\label{thE}
For $r\ge3$, $\ell\ne p$ and every finite $K'/K$, there is a natural injection
\[
 O_H\otimes\mathbb Z_\ell\ \lhook\joinrel\longrightarrow\
 H^1\bigl(G_{K'}, C^1_{\rm norm}(\Delta_H,\mathbb Z_\ell(1))\bigr).
\]
Here $C^1_{\rm norm}$ consists of functions vanishing at the identity.
\end{cohprop}

\needspace{4\baselineskip}
\subsection{Relation to earlier work}
Mazur's theorem for $X_0(p)$ over $\mathbb Q$ \cite[Ch.~III, Thm.~1.2]{Mz} has a function field analogue at prime level due to P\'al \cite{Pal}. For the subsequent development see Papikian and Wei \cite{PW15,PW16,PW17}, Ho \cite{Hc,Ht,Ho}, Ishii and Sakamoto \cite{IS}, and the questions of Armana, Ho and Papikian \cite[\S6]{AHP}. The arithmetic of the ring obtained by deleting a quadratic point of the projective line is studied by Hu and Huang \cite{HH}.

For the parabolic modular curve over $k[T]$, Honglie Zhang \cite[Thms.~1.2, 7.15, Cor.~19.1]{ZhangUnits} proves $C_{\rm div}=C_{\rm fix}=J_0(K)_{\tor}$ at every level. This is the common rank-two specialization of Theorems~\ref{thA} and~\ref{thB}. The analytic and modular root orders in \cite[Thm.~2.2, Cor.~2.4]{ZhangUnits} agree with the two expressions obtained by using the opposite cusp in \S\ref{markedfourier}.

For the standard polynomial compactification Zhang \cite[Thms.~1.1--1.2, Cor.~5.6]{ZhangPic} proves geometric simple connectedness and vanishing of $H^1(\mathcal O)$, torsion-freeness of the Picard group after every field extension, and cyclicity of the geometric Picard group for $r\ge4$ and for $r=3$, $\deg n\le3$. The cyclic submodule and cyclic quotient descriptions at this level correspond by complementary isogeny. Our restriction problem concerns integral Weil classes and includes the choice of marking.

For classical intermediate modular curves over $\mathbb Q$, Najman, Nie, Wei, Zhu and Zou \cite[Thms.~1.4, 11.4, 12.2]{NNWZZ} obtain an exponent dividing twelve for rational torsion modulo classes of rational cuspidal divisors. The example of order seven and the unbounded exponents as $q$ varies exhibit a different dependence on the constants.

\needspace{4\baselineskip}
\subsection{Method of proof}
We construct the classes from weights and characters in \S\S\ref{components}--\ref{weights}. Stabilizers determine which classes descend to the coarse variety, and homogeneous units give their relations. Appendix~\ref{orbit} computes the boundary orders, tests roots at equal volume and applies the elimination in \eqref{eq:parachar:4} to the displayed products. Its integral resolution yields the permutation basis in Theorem~\ref{result:permutation:1}.

Sections~\ref{parabolic} and~\ref{markings} deduce Theorems~\ref{thA} and~\ref{thB} from the character and unit calculations proved later. On curves, \S\S\ref{ideals}--\ref{divchars} use two derivations in characteristic $p$ and compare traces on character covers away from $p$. In higher rank, Appendix~\ref{local} supplies the local tests. For polynomial markings \S\ref{integraldist} uses the boundary count of Proposition~\ref{result:polyboundary:1} through \eqref{eq:polyboundary:5}. For general $A$, the filtration in \S\ref{signed} leads to the support calculation in characteristic $p$ and the transgression in \S\ref{angular}.

Section~\ref{cuspsplit} locates the cuspidal classes and determines the splittings. Section~\ref{degrees} computes the degrees and the least orders of lifts, and \S\ref{cohomology} realizes the restriction image in Galois cohomology. Appendix~\ref{examples} gives explicit examples.

\Needspace{11\baselineskip}
\section{Components, markings and restriction}\label{components}

\subsection{Components and conventions}
We use row lattices $Y$ and period columns $z$. When the first coordinate of a row or column is distinguished, the complementary block consists of the last $r-1$ coordinates. The symbol $Y$ without a marking subscript will always denote the module. Put $F=K_\infty$, $\mathfrak o=\mathcal O_F$, $\mathbb C_\infty=\widehat{\overline F}$ and fix $\bar K\hookrightarrow\mathbb C_\infty$.
Finite ideals have norm $|I|=q^{\deg I}$, extended multiplicatively to fractional ideals. Write $\mathcal C=\operatorname{Pic}(A)$ additively, and $[I]$ for the class of the positive finite divisor of an integral ideal $I$. Thus we use the isomorphism
$\mathcal C=\operatorname{Pic}(C)/\mathbb Z[\infty]$ sending an effective divisor $D$ to the class of its ideal. The line bundle with finite module $I$ has class $-[I]$ in this notation. We use the same letter for an ideal and its finite divisor in twists of vector bundles. Put $\kappa=[\Omega_C^1]$ in $\mathcal C$, using the divisor of a rational differential. Degree is defined on $\mathcal C$ modulo $d$. The exact sequence
\begin{equation}\label{eq:components:1}
0\longrightarrow \operatorname{Jac}(C)(\mathbb F_q)
 \longrightarrow\mathcal C\longrightarrow\mathbb Z/d\longrightarrow0
\end{equation}
gives $h_A=\#\mathcal C=d|\operatorname{Jac}(C)(\mathbb F_q)|$. We use the exact constant field hypothesis here. Equivalently, the gcd of the degrees of the places is one. See \cite[(8.1.8)--(8.1.9)]{G7}.

A lattice $Y\subset K^r$ is a full projective $A$-module of rows. All our lattices are commensurable. The cone $\Psi$ consists of columns $z\in \mathbb C_\infty^r$ with $F$-linearly independent entries, and $\Omega=\Omega_r$ is the section $z_r=1$. Write $j(\gamma,z)=(\gamma z)_r$ and $\gamma\cdot z=\gamma z/j(\gamma,z)$. Weight $k$ means homogeneity $-k$ on the cone. We write
\[
\Gamma_Y=\{\gamma\in\mathrm{GL}_r(K):Y\gamma=Y\},
 \qquad \Gamma_Y(\mathfrak n)=
 \ker(\Gamma_Y\longrightarrow\mathrm{GL}(Y/\mathfrak nY)).
\]
The nonzero proper ideal $\mathfrak n=\prod_{i=1}^t P_i^{a_i}$ has norm $N$. Put $N_i=|P_i|=q^{f_i}$, $\tau=\prod_i(a_i+1)$, $R_{\mathfrak n}=A/\mathfrak n$. When referring to level one we allow the empty product. Trivializations over a finite quotient are always possible, even for a nonfree module.

Fix a splitting $Y=L_1\oplus Y'$, where $L_1$ has rank one. Define
\begin{equation}\label{eq:components:2}
Y_j=jL_1\oplus Y',\quad j\mid\mathfrak n,\qquad
 \Gamma_0=\Gamma_0(Y,\mathfrak n)=\Gamma_Y\cap\Gamma_{Y_{\mathfrak n}} .
\end{equation}
The subscript $j$ in $Y_j$ denotes an ideal. Equivalently these are preimages of the reductions of a fixed hyperplane at level $\mathfrak n$. In local coordinates the group is block upper triangular modulo $\mathfrak n$, stabilizing the first column line. On torsion labels, which are rows, it preserves the rank $r-1$ summand. The group acts on each $Y_j$. All choices of this flag are conjugate by $\Gamma_Y$ by the following observation.

The image of $\Gamma_Y$ modulo any proper nonzero ideal $I$ is
\begin{equation}\label{eq:components:3}
G_I^\#=\{g\in\mathrm{GL}_r(A/I):\det g\in\mathbb F_q^\times\}.
\end{equation}
The constants here are a \emph{single diagonal copy}. Indeed $\det\gamma$ stabilizes $\bigwedge^rY$, so is in $A^\times=\mathbb F_q^\times$. Split $Y$ into invertible ideals and lift all elementary matrices using surjectivity of reduction on the corresponding Hom modules. Over a local ring a primitive column has a unit entry. Signed interchanges, additions and determinant-one diagonal scalings reduce it to the first coordinate, and induction gives elementary generation of the special linear group. The interchanges and scalings are elementary since the product of the three transvections with parameters $a,-a^{-1},a$ in positions $12,21,12$ is the signed interchange with entries $a,-a^{-1}$. Apply the Chinese remainder theorem and scale one summand by a constant. The same argument works for every smaller rank, with $\mathrm{SL}_1=1$.

For a compact open $\mathcal K\subset\mathrm{GL}_r(\widehat A)$, containing the principal level, use the adelic convention of \cite[(8.1)--(8.10)]{BBP}. A representative $g_f$ gives
$Y=\widehat A^r g_f^{-1}\cap K^r$ and
$\Gamma=\mathrm{GL}_r(K)\cap g_f\mathcal K g_f^{-1}$.
The component labels are the determinant double quotient
\begin{equation}\label{eq:components:4}
K^\times\backslash\mathbb A_f^\times/\det\mathcal K .
\end{equation}
Its class at level one is $-[\det Y]$ in the positive ideal convention. The equivalent indexing by $[\det Y]$ just inverts the label. Full level gives $\mathcal C_{\mathfrak n}$, the ray class group of ideals coprime to $\mathfrak n$ modulo principal ideals with a generator $1\bmod\mathfrak n$. Its kernel over $\mathcal C$ is $R_{\mathfrak n}^\times/\mathbb F_q^\times$. At parabolic level all determinants in $\widehat A^\times$ occur and \eqref{eq:components:4} is $\mathcal C$. The component field $F_{\mathcal K}$ is the class field for \eqref{eq:components:4} with $\infty$ split, respectively $K_{\mathfrak n}$ and $H_A$ in these two cases. The components form a Galois torsor. These facts use \cite[Prop.~8.7]{BBP} and \cite[Prop.~2.5, (2.12), proof of Thm.~6.6(8)]{HY}. We use the action on \emph{components} to specify translations, so a reversal of Artin conventions merely inverts the translating element. The constant field of these class fields is $\mathbb F_Q$. Indeed $\infty$ splits, and the extension by $\mathbb F_Q$ already occurs at level one.

The determinant image of every intermediate marking group is the whole of $\widehat A^\times$, by scaling a complementary summand. In particular all the following arrows have compatible components:
\[
 \begin{array}{ccccccc}
 Y(\mathfrak n)&\longrightarrow&Y_1&\longrightarrow&Y_H&\xrightarrow{\pi_H}&Y_0\\
 \text{basis}&&\ell&&[\ell]_H&&\ker\ell .
 \end{array}
\]
The first arrow uses a choice of quotient of the standard module. On one geometric full component the group acting is the intersection with $G^\#_{\mathfrak n}$, and the kernel of the action of the parabolic group on the full component is $\Delta k^\times$. The subgroup fixing $\ell$ has the same projective image as the one preserving its constant multiples. A primitive quotient extends to a basis locally, and scaling a second basis vector corrects its determinant arbitrarily while preserving the quotient. Thus $\SL_r(R)$ is transitive on primitive quotients. The generic Drinfeld module has automorphism group $k^\times$. Since the choices of frames in generic characteristic are finite \'etale on the moduli stack, and $H$ contains $\Delta k^\times$, counting the remaining choices gives
\begin{equation}\label{markdegree}
 [K(Y_H):K(Y_0)]=s_H=[R^\times:H]
\end{equation}
on the chosen components, with no further constant field factor. Here function fields include the component field. The same argument applies to the tower obtained by reduction modulo a divisor of $\mathfrak n$.

Let $F_{\mathcal K}$ be the component field at the given level. The action on components is simply transitive through $\operatorname{Gal}(F_{\mathcal K}/K)$. The opens are geometrically smooth at fine level and geometrically normal at coarse level by finite invariants. For the compactifications we use the normal Satake models, compatible with these finite quotients.

At fine level the flat algebraic field extension to $\bar K$ has zero-dimensional fibers. Local dimensions agree by incomparability and going down, and regular sequences remain regular. Thus $S_2$ persists. In codimension one the interior is smooth and the étale charts of \cite[Prop.~9.3]{BBP} have smooth source and cover the remaining generic points after passage to $\mathbb C_\infty$. Hence $R_1$ holds by faithful flat descent of regularity. Normality over the perfect field $\bar K$ gives geometric normality. Taking finite invariants commutes with field extension by the kernel description, and invariants of a normal ring are normal in this setting. The open remains dense, as its complement has smaller dimension and all components have the expected dimension. Normality makes the compact component closures disjoint. Thus the same component action applies.

For either space let $V$ denote the canonical scheme. Descent of locally constant functions on the geometric components gives the $K$-algebra $F_{\mathcal K}$ inside $\Gamma(V,\mathcal O_V)$ after choosing one embedding of $F_{\mathcal K}$. In particular there is a structure map $V\to\operatorname{Spec}F_{\mathcal K}$. Its geometric fibers over the embeddings are precisely the indicated components, as is seen by the primitive idempotents of $F_{\mathcal K}\otimes_K\bar K$. This proves integrality over $K$ and identifies $V$, as a scheme, with any single selected $F_{\mathcal K}$-component viewed over $K$ by composition. Thus we compute the class group on the chosen component over $F_{\mathcal K}$.
\needspace{4\baselineskip}
\subsection{Descent and restriction}
For the next comparison assume $r\ge3$.
Use a proper fine auxiliary level divisible by the given level, even when $\mathfrak n=A$. A full marking rigidifies the objects, and the maps obtained by choosing markings are finite étale over the moduli stack in generic characteristic. The stack $\mathscr Y$ of one component is a quotient of a smooth fine component by the component-preserving finite group. The generic scalar group $Z$ is the intersection with the constant scalars, equal to $\mathbb F_q^\times$ at parabolic level. The open coarse space will be denoted by $Y_\Gamma$, with $X_\Gamma$ its compactification.

An automorphism of a Drinfeld module acts by a scalar, and those preserving the markings form a subgroup of a finite field's multiplicative group. In analytic coordinates, if a nonconstant scalar $\xi$ acts, the period lattice $Yz$ is stable by $\mathbb F_{q^j}=\mathbb F_q(\xi)$. Its $K$-span has dimension $r$, whence $j\mid r$. The map $Y\otimes_A F\to \mathbb C_\infty$, $y\mapsto yz$, is injective. If $(j,d)>1$, the algebra $F\otimes_{\mathbb F_q}\mathbb F_{q^j}$ is a product with several factors. The module on the left is free of positive rank over that product and its image in $\mathbb C_\infty$ sees just one factor. This is impossible. Conversely an eigenvalue of degree $j$ of such an action has eigenspace of dimension $r/j$ over $\mathbb C_\infty$, by separability. The projective fixed locus has dimension at most $r/j-1$. One can take this dimension locally on $\Omega$, since the arithmetic group acts discontinuously with finite stabilizers. Equivalently on a small neighborhood of a lift only the finite stabilizer enters the quotient. The exceptional locus thus has codimension at least $r-r/j\ge2$. The dimension bound descends by analytification and field extension.

On the complement the effective finite group acts freely. Étale descent there and extension across codimension two on the regular fine cover give
\begin{equation}\label{eq:components:5}
\operatorname{Cl}(Y_\Gamma)=
 \{\mathcal L\in\operatorname{Pic}(\mathscr Y):Z\text{ acts trivially}\}.
\end{equation}
In detail, extension of lines follows by closure of divisors and regularity. Equivariant isomorphisms extend by normality applied to them and their inverses. The cocycle then extends by uniqueness. Normality of the coarse space identifies its class group with that of the large smooth open. This argument is valid over the component field by using the whole finite atlas there.

Under \eqref{eq:components:5} the Picard group is cut out by all geometric stabilizers. Necessity follows by pullback. For sufficiency check after algebraically closed extension, using flat base change for finite group invariants and faithful flat descent of invertibility. At a finite orbit choose a nonvanishing equivariant vector in the fibers. Lift a vector supported at one point on an invariant affine neighborhood by the Chinese remainder theorem, sum its translates, and divide by the order of that point's stabilizer, a unit. This gives a nonvanishing invariant frame near the orbit after shrinking on the finite quotient. It descends the line there.
In this comparison $r\ge3$. For $r=2$ the condition on all stabilizers is used from the outset. The local averaging argument also proves descent of the equivariant isomorphisms used below.

Set $\mathcal A_H=\Cl(X_H)_{\tor}$, let $\mathcal B_H$ be the torsion subgroup of the image of $\Div_{X_H-Y_H}(X_H)$ in $\Cl(X_H)$, and let $\mathcal A_H^{\rm Cart}$ be the subgroup whose restrictions to $Y_H$ are Cartier. Closure of prime divisors and equality of function fields give localization. Since on a normal scheme $\Pic$ injects into $\Cl$, we obtain
\begin{equation}\label{localization}
 0\longrightarrow\mathcal B_H\longrightarrow\mathcal A_H^{\rm Cart}
 \longrightarrow O_H\cap\mathcal P_{r,H}\longrightarrow0,\qquad
 O_H=\mathcal A_H/\mathcal B_H .
\end{equation}
The compactifications are the normalizations of the level-one model in the indicated extensions \cite[(4.7), Props.~4.8, 4.11, Thm.~5.3]{Pink}. Consequently the maps are finite with the indicated opens as inverse images. For a finite dominant map $f$ of these normal varieties, pullback of Weil divisors uses ramification indices and pushforward uses total residue degrees. Both respect principal divisors, the latter by the norm. Over a height-one discrete valuation ring the integral closure is a finite free module of rank $\deg f$. Reduction modulo a uniformizer and the lengths at its maximal ideals give $\sum e'f'=\deg f$, hence $f_*f^*=\deg f$. This calculation will also be applied to boundary cycles.

\begin{lemma}\label{degprinciple}
Suppose a normal compactification has a rational degree on its Weil class group taking the boundary lattice onto $\mathbb Z$, with finite degree-zero boundary image. Then the image of torsion in the divisor class group of the compactification is the kernel of the degree modulo $\mathbb Z$ of any extension of the open torsion class.
\end{lemma}
\begin{proof}
The residue of the degree is well defined by localization. If it vanishes, subtract the degree times a fixed degree-one boundary cycle. A positive multiple of the resulting extension is a boundary class of degree zero and hence torsion. Conversely a torsion lift has degree zero. Intersecting with the open Cartier classes gives \eqref{localization}.
\end{proof}

\needspace{4\baselineskip}
\subsection{Cusps and rational classes}
On the parabolic curve $X_0(Y,\mathfrak n)$ write $U=Y_0$ and $J=J_0$. Put $\mathcal Q(Y,\mathfrak n;F_0)=J(F_0)_{\tor}/C_{\rm fix}(F_0)$.
\begin{prop}\label{result:components:1}
The stabilizer field of this embedded component is the class field $H_A$ in which $\infty$ splits completely. Its exact constants are $\mathbb F_Q$. For each $F\supset H_A$ and each divisor $l\mid\mathfrak n$, write $I_l=(l,\mathfrak n/l)$ and $U_I=(A/I)^\times/\mathbb F_q^\times$ for $I\ne A$, with $U_A=1$. At each of the $h_A$ ideal classes and height $l$ the set of cusps is a torsor for $U_{I_l}$. A cusp there is $F$-rational precisely if the residual subgroup over $F$ projects trivially to $U_{I_l}$. In particular every component has an $F$-rational cusp, including at level one. There are at least $h_A 2^t$ such cusps for $t$ distinct prime factors.

\end{prop}
\begin{proof}
The determinant double quotient for the parabolic compact open is $K^\times\backslash\mathbb A_f^\times/\widehat A^\times$. In the row convention the label is $-[\det Y]$. Class field reciprocity acts simply transitively through $\mathcal C$. The constant extension of degree $d$ splits $\infty$, and any constant extension splitting it has degree dividing $d$. This proves the field assertions. The boundary description and separability are those of \S\ref{appendboundary} and \eqref{eq:fullrank:7}. In particular the residual action is the image of the absolute Galois group of $F$ in $U_{\mathfrak n_*}$, $\mathfrak n_*=\prod P_i^{\lfloor a_i/2\rfloor}$, acting by multiplication through the simultaneous projections. At $H_A$ the image is full. A translation fixes a point if and only if it is the identity. Taking all local heights to be endpoints gives $I_l=A$. For $I\ne A$ we divide $(A/I)^\times$ by a single diagonal copy of $k^\times$, of order $w$.
\end{proof}

\begin{cor}\label{result:components:2}
For every such $F\supset H_A$, the quotient $\mathcal Q(Y,\mathfrak n;F)$ is canonically
\[
\mathcal Q(Y,\mathfrak n;F)\simeq\operatorname{Pic}(U_F)_{\rm tors}.
\]
\end{cor}
\begin{proof}
Let $D^0$ be the geometric degree-zero cusp lattice and $\mathcal P$ its principal sublattice. Finiteness of $D^0/\mathcal P$ by \S\ref{fullrank} and the permutation basis of Theorem~\ref{result:permutation:1} give
\[
C_{\rm fix}(F)=C_{\rm div}(F)=(D^0)^{B'}/\mathcal P^{B'}
\]
for the residual image $B'$. Indeed the restricted permutation lattice has first cohomology zero by Shapiro's lemma, including for groups with order divisible by $p$. Geometric cusps are separable by Proposition~\ref{result:components:1}. A rational cusp splits the degree map and kills the Brauer obstruction to line bundle descent. Localization for the regular curve quotients its Picard group by divisors supported at the cusps. Subtracting the degree times this cusp identifies that quotient with $J(F)/C_{\rm div}(F)$ via restriction. An element becoming torsion modulo a finite group is torsion. This proves the assertion.
\end{proof}

Write $C_{\rm geom,H}$ for the subgroup generated by cusp differences over $\bar K$. For polynomial intermediate curves the rational cusp used in the same degree argument is constructed in section~\ref{charts}. The geometric divisor sequence gives, on restriction, the commutative diagram
\[
\begin{array}{ccccc}
 C_{\rm div,H}&\longrightarrow&J_H(K)_{\tor}&\longrightarrow&\mathcal P_{2,H}\\
 \downarrow&&\downarrow&&\downarrow\\
 C_{\rm geom,H}&\longrightarrow&J_H(\bar K)_{\tor}&\longrightarrow&\Pic(Y_{H,\bar K})_{\tor}.
\end{array}
\]
The rows are exact, with injective first arrows and surjective last arrows. Taking the kernel on the right proves the exact sequence of Theorem~\ref{thC}. It also explains why a calculation over one component must keep the Galois action on its cusps.

\Needspace{7\baselineskip}
\section{Weights, frames and integral units}\label{weights}

\subsection{Discriminants and the determinant}
For calculations with arbitrary infinity write $W_Q=Q^r-1$, $s=S=[r]_Q$, $m=q-1=w$, $u=(Q-1)/w$ and $M=wW_Q$. These specialize to the notation of the introduction for $d=1$. For each $P\mid\mathfrak n$ write $a_P=v_P(\mathfrak n)$, so $a_{P_i}=a_i$. We retain the ray component on a common fine level until descent.
Write $e_{Yz}$ for the exponential with derivative one and
$d_{Y,v}=e_{Yz}(vz)$ for $v\notin Y$. The constant term in the linearization is fixed by this normalization. For $L\subset Z$ put
\[
D_{Z|L}=\prod_{0\ne v\in Z/L}d_{L,v}^{-1},\qquad
 I_{Z|L}(X)=X\prod_{0\ne v\in Z/L}(1-X/d_{L,v}).
\]
The exponential has derivative one. Comparison of its simple zeros, or the finite additive polynomial identity followed by exhaustion, gives $e_{Zz}=I_{Z|L}\circ e_{Lz}$. In particular the leading coefficient of the $a$-action is $\Delta_a^Y=aD_{a^{-1}Y|Y}$. For a sign-one element of pole order $j$ denote this coefficient by $d_j$. It is independent of the element, since the difference has smaller pole order. Riemann--Roch provides every sufficiently large $j$. Composition gives $d_{i+j}=d_i d_j^{Q^{ri}}$. Comparing $(i+1)+j$ with $i+(j+1)$ shows that $d_{j+1}/d_j^{Q^r}$ is independent of $j$ (raise to a common $Q^{ri}$ power). Call it $\Delta_Y$. Iterating the recursion and comparing with $d_{i+j}$ gives $d_i=\Delta_Y^{[i]_{Q^r}}$ for all positive pole orders occurring with sign one. For arbitrary sign the ratio is a constant, since raising the element to the $(Q-1)$st power reduces to sign one. The isogeny identity and the two consecutive orders give
\begin{equation}\label{isog}
 D_{Z|L}^{W_Q}=\Delta_L^{[Z:L]}/\Delta_Z,\qquad
 \Delta_{aY}=a^{-W_Q}\Delta_Y .
\end{equation}
Indeed comparing leading terms first gives the first identity to powers $[j]_{Q^r}$ of gcd one.

For a ball $T$ let $\mathcal E(Z,T)$ denote the bundle with finite lattice $Z$ and lattice $T$ at infinity. Set
\begin{equation}\label{count}
b_l(Z,T)=q^{h^0(C,\mathcal E(Z,T)(l\infty))},\qquad
 \ell_Z(T)=b_a(Z,T)-W_Q\left(a+\sum_{l<a}(b_l(Z,T)-1)\right).
\end{equation}
Here $a$ is sufficiently large. Then $\log_Q|\Delta_Z|_T=\ell_Z(T)$ on the cone with unit ball $T$. For a direct verification, truncate the product for the exponential at radius $Q^b$. The sum of the log norms of the nonzero vectors in this ball is
$S_b=b(b_b-1)-\sum_{l<b}(b_l-1)$, where $b_b=b_b(Z,T)$. For an element of pole order $j$, sum the log norms of $e_{Zz}(vz)$ over the nonzero cosets of $a_j^{-1}Z/Z$. The product for each coset gives the sum over its vectors minus $S_b$ once. Thus
\[
 \log_Q|d_j|=j-S_{b+j}+j(b_{b+j}-1)+Q^{rj}S_b.
\]
Subtract $Q^r$ times this formula from the next one and use $b_{b+j}=Q^{rj}b_b$ to obtain the asserted value.

Every difference of these log norms is divisible by $Q-1$ by the count formula. After division by an appropriate power of the last coordinate, the integral van der Put theorem \cite[Thm.~3.11]{Gv} gives a homogeneous analytic root $\mathfrak h_Y$ of weight $s$ and exponent $Q-1$. More explicitly the divided increments satisfy the integral harmonic relations, and the remaining constant has a root. Its multiplier is $\det^{-1}$.
For arbitrary $Y$ the gcd of the increments of $\Delta_Y$ divides $W_Q$: for $\gamma=1+aE_{r1}\in\Gamma_Y$, $a\ne0$ obtained by clearing denominators, the increments on an edge and on its translate differ by $W_Q$ times the increment of $1+az_1$. The latter equals one on adjacent diagonal norms with first weights $Q^k,Q^{k+1}$ and all other weights one, for $|a|Q^k>1$. On two adjacent balls of index $Q$ the large counts differ by a factor $Q$, so the formula for $\ell_Y$ modulo $W_Q$ gives gcd with $W_Q$ exactly $Q-1$. This proves primitivity, extending the polynomial calculation of \cite[Cor.~2.10]{G97} and \cite[Cors.~5.11, 5.13]{PW}.

Choose the roots compatibly, so that
\begin{equation}\label{transfer}
 \mathfrak h_Y^{Q-1}=\Delta_Y,\qquad
 \mathfrak h_L^{[Z:L]}=\mathfrak h_Z D_{Z|L}^{s}.
\end{equation}
Fix the root for $A^r$. On a sublattice the ratio in the second identity can be made one uniquely by a root of unity, since the index is a power of $p$. Composition of the isogenies gives compatibility in towers by injectivity of Frobenius. Passing through a common sublattice therefore defines the family. For $\gamma\in\GL_r(K)$ the ratio $\mathfrak h_{Y\gamma^{-1}}(\gamma z)/\mathfrak h_Y(z)$ lies in $\mu_{Q-1}$ and is the corresponding ratio for $A^r$ raised to the relative index $\nu(Y)=[Y:P]/[A^r:P]$ for a common sublattice $P$. The product formula gives $\nu(Y\gamma^{-1})/\nu(Y)$ a power of $Q$. Thus the ratio for $A^r$ is a character, trivial on $\SL_r(K)$ by elementary generation.

It remains to test $\operatorname{diag}(a,1,\ldots,1)$ for $a\in k^\times$ at the standard vertex. In the reduction of the product for $d_j$ the exponent of a given projective linear factor is $Q^{rj}c_b-c_{b+j}$, where $c_b$ counts the nonzero vectors in the truncated lattice reducing after scaling to that direction. This follows by partition into cosets as in the log norm computation. Hence for $\Delta_Y$ it is $Q^r c_{b+j}-c_{b+j+1}$. The last layer contributes $(Q-1)b_{b+j}$ to each direction by surjectivity onto $T/\pi T$. After division by $Q-1$ the exponent is $s c_{b+j}-b_{b+j}\equiv-1\bmod w$, since each count $c_l$ includes all constant associates. Normalize the factors with a nonzero coordinate other than the first by their last such coordinate. They are permuted, leaving only the first coordinate factor, which contributes $a^{-1}$. Reduction is injective on $\mu_{Q-1}$ and $\nu(Y)\equiv1\bmod w$, proving the assertion.
The last two columns give the multiplier and the action of $a\in k^\times$ on the fiber. In the fourth column characters are written multiplicatively.
\[
\begin{array}{lcccc}
 \text{object}&\text{weight}&\text{frame}&\text{multiplier}&\text{scalar}\\ \hline
 \lambda&1&\text{coordinate}&1&a\\
 \alpha_i&0&\ell\bmod P_i&\alpha_i&a\\
 \varepsilon&0&\det&\det&a^r\\
 \mathfrak h_Y&s&Y&\det^{-1}&1\\
 T_{\alpha j}&(n_{\alpha j}-1)/w&Z_{\alpha j}/Y_{\mathfrak n}
     &\det^{-b'_\alpha}\prod_i\alpha_i^{-\ell_i b_i}&1\\
 L&w&\text{coordinate}&1&1
\end{array}
\]
A reciprocal division value has weight one and its label is permuted. The line products $T_{\alpha j}$ in the table are defined below. In this convention weight $x$ and multiplier $\eta$ give scalar action $a^x\eta(a)$.

\needspace{4\baselineskip}
\subsection{Parabolic characters in higher rank}\label{parachar}
Assume $r\ge3$ until the end of this subsection.
Take the normal core of a finite-index subgroup of $\SL_r(A)$. For each root subgroup the set of elementary parameters in this core has finite additive index. Intersect these sets. The result is an ideal, by the elementary commutator identity $[1+xE_{ij},1+yE_{jk}]=1+xyE_{ik}$ with three distinct indices and normality. Thus the core contains the normal elementary subgroup of a nonzero ideal. The congruence theorem \cite[\S3.2, Cor.~4.3(b)]{BMS} identifies it with the principal congruence subgroup, since $A$ is of function field type. For a projective lattice, if $cA^r\subseteq Y\subseteq c^{-1}A^r$, the free principal subgroup of modulus $c^2I$ is contained in $\Gamma_Y(I)$, by applying its difference from the identity to $c^{-1}A^r$ and doing the same for its inverse. Intersect a finite-index subgroup with this free subgroup and apply the free theorem. If the resulting free principal subgroup has modulus $J$, it contains $\Gamma_Y(c^2J)$ by the reverse comparison on $A^r$. This gives cofinality in both directions.
We need only the prime-to-$p$ characters. The following consequence of the congruence subgroup theorem will be used throughout. If $I$ is proper, $\Gamma_Y(I)$ has no nontrivial homomorphism into a finite abelian group of order prime to $p$. Indeed its determinant is one. By the preceding comparison its finite quotients factor through deeper principal levels. At any deeper level the image is a product of special linear groups at the new primes and kernels of reduction at the old ones by \eqref{eq:components:3}. The latter are $p$-groups, and the former are generated by elementary $p$-elements. This proves the assertion. It also suffices for characters of finite exponent in $\mathbb C_\infty^\times$.

Write $\varepsilon=\det$, and let $\alpha_i$ be the action on the first quotient modulo $P_i$, followed by an embedding of the residue field in $\mathbb C_\infty$. By \eqref{eq:components:3} and this assertion the entire finite character group of $\Gamma_0$ over $\mathbb C_\infty$ is
\begin{equation}\label{eq:parachar:1}
C_m\varepsilon\ \oplus\ \bigoplus_i C_{m b_i}\alpha_i.
\end{equation}
Indeed the unipotent radical, the local principal units and the special linear groups of the lower blocks are generated by $p$-elements. At fixed first factors and determinant they exhaust the kernel. The lower block has rank at least two and can absorb any required determinant. For another intermediate group use the prime-to-$p$ part of the abelianization of its finite image.

Put
\begin{equation}\label{eq:parachar:2}
\beta_A=([r]_q-s)/m,\qquad
 G=\gcd(s,\beta_A,b_1,\ldots,b_t),\qquad
 e=\gcd(r,f_1,\ldots,f_t).
\end{equation}
Both $s$ and $[r]_q$ reduce to $r\bmod m$. Let $e'$ be the largest divisor of $e$ prime to $d$, and put $A_*=[e']_q$. The gcd with an empty list of finite degrees in $e$ is $r$. Let
\[
L_Y=m\lambda,\qquad B_i=\alpha_i-\lambda .
\]
The scalar subgroup acts trivially. Algebraically $\alpha_i$ is the line from the dual of the marked quotient of $P_i$-torsion by the specified embedding. Indeed the coordinate isomorphism under $\gamma$ acts on labels by right multiplication by $\gamma^{-1}$ and scales the Lie coordinate by $j^{-1}$.

\begin{prop}\label{result:parachar:1}
On each geometric parabolic component the subgroup of the open class group generated by the weights and characters with trivial scalar action is
\begin{equation}\label{geoanswer}
C_G L_Y\ \oplus\ \bigoplus_i C_{b_i}B_i .
\end{equation}
Its Cartier subgroup consists exactly of the multiples of $A_*$ in each coordinate. In particular $A_*\mid G$ and $A_*\mid b_i$ for every $i$.
\end{prop}

\begin{proof}
Choose integral representatives $m_\alpha$ of the classes, prime to the level, $m_0=A$, and write $b_\alpha'=\deg m_\alpha$. For $j\mid\mathfrak n$ put
\[
\begin{gathered}
 L=Y_{\mathfrak n},\qquad Y_j=j L_1\oplus Y',\qquad Z_{\alpha j}=m_\alpha^{-1}Y_j,\\
 \ell_i=a_i-v_{P_i}(j),\qquad n_{\alpha j}=[Z_{\alpha j}:L]=q^{r b_\alpha'+\sum_i\ell_i f_i}.
\end{gathered}
\]
Use the canonical discriminant $\Delta_Z$ of \S\ref{weights} of weight $W_Q$, its root $\mathfrak h_Z$ of weight $s$ with multiplier $\varepsilon^{-1}$ on the stabilizer, and the reciprocal product $T_{\alpha j}$ over one representative per $\mathbb F_q$-line of $Z_{\alpha j}/L$, using the derivative-one exponential of $Lz$. These products are defined up to a constant. At the distinguished coordinate $(0,\mathfrak n)$ the product is one. The transfer and determinant identities give, up to constants,
\begin{equation}\label{eq:parachar:3}
\begin{aligned}
 \Delta_{Z_{\alpha j}}&=\mathfrak h_L^{(Q-1) n_{\alpha j}}T_{\alpha j}^{-mW_Q},\\
 \operatorname{wt}T_{\alpha j}&=(n_{\alpha j}-1)/m,\\
 \chi(T_{\alpha j})&=-b_\alpha'\varepsilon-\sum_i\ell_i b_i\alpha_i .
 \end{aligned}
\end{equation}
For the last identity, the product of the rescaling factors of line representatives is the determinant over $\mathbb F_q$, as follows by testing elementary matrices and a single diagonal scaling. The reciprocal gives the negative. The quotient by $Y_j$ contributes the determinant on $b_\alpha'$ residue dimensions counted over $\mathbb F_q$, and $Y_j/L$ contributes the indicated successive one-dimensional quotients over $A/P_i$. All forms with their specified characters are algebraic up to constants on fine level. In particular reciprocals use finite isogenies there, and Lemma~\ref{result:transport:2} applies to the homogeneous root $\mathfrak h_L$ of $\Delta_L$ on a proper principal refinement.
The nonsingular order matrix in \S\ref{ordermatrix} gives rational spanning. For a homogeneous analytic $k$th root of $\prod\Delta_{Z_{\alpha j}}^{c_{\alpha j}}$ in rank $r\ge3$, the equal-volume calculation in \S\ref{separate} gives $k\mid mW_Q c_{\alpha j}$ for every pair. Indeed restricting to the section and restoring the integral weight gives integral increments. Remove the resulting integral powers of $T_{\alpha j}$ by \eqref{eq:parachar:3}. Primitivity of the increments of $\mathfrak h_L$ in \S\ref{weights} then gives $k\mid (Q-1)\sum n_{\alpha j}c_{\alpha j}$.
Thus any homogeneous algebraic unit with finite character is a monomial in $\mathfrak h_L,T_{\alpha j}$ modulo constants. Indeed raise it first to kill the character and use the rational span, then apply the bounds to its resulting power equation. Conversely every such monomial is available. This step imposes no trivial-character condition on the root.

For the subgroup generated by the displayed products, the relations on weights and characters are generated by \eqref{eq:parachar:1}, $s\lambda-\varepsilon$ and the weight-character pairs of \eqref{eq:parachar:3}. Eliminate $\varepsilon$. The neighboring indices $(0,\mathfrak n/P_i)$ impose $b_i B_i=0$. The original orders of $\alpha_i$ then impose $b_i L_Y=0$, and $m\varepsilon=0$ gives $s L_Y=0$. The remaining relations, modulo these, have coefficients on $L_Y$ equal to
\begin{equation}\label{eq:parachar:4}
\frac{[r b_\alpha'+\sum_i\ell_i f_i]_q-s b_\alpha'-\sum_i\ell_i b_i}{m}.
\end{equation}
These integers reduce modulo the $b_i$-relations to $([rb]_q-sb)/m$ with $b=b_\alpha'$, by adding one $f_i$ at a time. Modulo $s$ this last expression equals $[b]_{q^r}\beta_A$, since $[b]_{q^r}\equiv b\bmod m$. At $b=d$ it is $s([d]_q-d)/m$, hence the residue depends only on $b\bmod d$. If $d>1$, \eqref{eq:components:1} supplies a class of degree one modulo $d$. If $d=1$, $\beta_A=0$. By the unit calculation above these are all the relations in rank at least three. This gives \eqref{geoanswer}, since after $\varepsilon$ is eliminated in the basis $\lambda,B_i$ the weights on which scalars act trivially are precisely the multiples of $m$. All relations tested here are equivalent to trivializations by units on the fine atlas. This also proves independence, even at primes dividing $m$.

By \S\ref{components} any extra automorphism has degree $j\mid r$ with $(j,d)=1$. The algebra of constants $\mathbb F_{q^j}$ acts on each marked one-dimensional quotient, so $j\mid f_i$ as well. Thus $j\mid e'$.

Every component realizes the full degree $e'$ with arbitrary, independently chosen embeddings on the marked quotients. To see this put $A_{e'}=A\otimes\mathbb F_{q^{e'}}$. It is a Dedekind ring with one deleted place since $(e',d)=1$. The norm $\operatorname{Pic}(A_{e'})\to\mathcal C$ is onto. Indeed $H_A$ and the constant extension of degree $e'$ are disjoint by their constants. Chebotarev in the compositum gives a prime with any prescribed class in the first factor and split in the second. A prime over it has the required norm. Equivalently one may use the prime theorem in compatible degrees. Take a rank $r/e'$ module over $A_{e'}$ with determinant of that norm. As an $A$-module its determinant class is $[\det Y]$, since $A_{e'}$ is free over $A$ and the determinant of an ideal differs by its norm, checked locally. Steinitz classification identifies it with $Y$. An $F$-linear injection respecting the chosen constant action into $\mathbb C_\infty$ exists by choosing $r/e'$ elements independent over $F\mathbb F_{q^{e'}}$. It gives an eigenperiod on the cone. At $P_i^{a_i}$ the constant algebra splits into $e'$ copies by lifting distinct roots. Each eigensummand has rank $r/e'$, and a free line quotient can be chosen in any one. Formula \eqref{eq:components:3} moves the resulting flag to the prescribed one.

For a generator $\xi$ of $\mathbb F_{q^{e'}}^\times$ the fiber of $xL_Y+\sum y_i B_i$ thus has exponent
\begin{equation}\label{eq:parachar:5}
mx+\sum_i(q^{j_i}-1)y_i\pmod{q^{e'}-1},
             \qquad 0\le j_i<e' .
\end{equation}
Take all $j_i=0$ and then change one to $1$ if $e'>1$. Triviality is equivalent to $A_*\mid x,y_i$. These conditions suffice at every smaller stabilizer by restriction of the exponents, and are void when $e'=1$. In particular the order of the action on $L_Y$ is $A_*$, proving $A_*\mid G$.
\end{proof}

\needspace{4\baselineskip}
\subsection{The character subgroup on a curve}\label{curveinject}
Set $s=Q+1$, $W_Q=Q^2-1$, $M=mW_Q$, and $[a]_q=(q^a-1)/m$. Put $f_i=\deg P_i$, $k_i=A/P_i$ and
\[
\mathscr D(\mathfrak n)=
 \prod_{i=1}^t
 \frac{\operatorname{Hom}(k_i^\times,\mathbb F_Q^\times)}
      {\operatorname{Hom}(k_i^\times,\mathbb F_q^\times)} .
\]
\begin{theorem}[character subgroup]\label{result:curveinject:1}
There is a natural injection
\[
\mathscr D(\mathfrak n)\hookrightarrow \mathcal Q(Y,\mathfrak n;H_A).
\]
It stays injective after passage to the geometric open curve. Its $i$-th factor is cyclic of order $[\gcd(d,f_i)]_q$. The construction commutes with pullback on adjoining a new level prime. Surjectivity over $H_A$ is proved in Theorem~\ref{result:auxprime:2}.
\end{theorem}

To construct the injection, use a nontrivial full auxiliary marking so that the analytic group is the principal subgroup of $\Gamma_Y=\{\gamma:Y\gamma=Y\}$. Write $j(\gamma,z)=cz+d'$ for the lower row $(c,d')$ and $\Omega=\mathbb C_\infty-F$. A meromorphic section of weight $k$ and multiplier $\chi$ has law
\[
v(\gamma z)=j(\gamma,z)^k\chi(\gamma)v(z).
\]
Equivalently this is a homogeneous function of degree $-k$ on the period cone with multiplier $\chi$. We use the geometric parabolic group $\Gamma_0=\Gamma_0(Y,\mathfrak n)$ stabilizing $\mathfrak n I\oplus J$ inside $Y=I\oplus J$. At a prime of the level write $\gamma_{i,1}$ for the first diagonal entry on reduction, in this flag. The finite image at the full level is the triangular group with a single common determinant in $\mathbb F_q^\times$. These assertions for nonfree $Y$ follow from the reduction formula \eqref{eq:components:3}. At a larger full marking impose only the original triangular conditions.

We call the pair $(k,\chi)$ admissible when
\[
j(\gamma,z)^k\chi(\gamma)=1
           \quad\text{if }\gamma z=z,\ z\in\Omega .
\]
There is no condition at a cusp in this definition. The constant center gives $\lambda^k\chi(\lambda\,1)=1$ for $\lambda\in\mathbb F_q^\times$. A point with larger stabilizer gives a copy of $\mathbb F_{q^2}^\times$. Indeed its stabilizer is finite, and evaluation on the eigenline embeds it in the field of scalars preserving a two-dimensional $K$-space. Any root of unity in this field outside $\mathbb F_q$ generates the quadratic constant extension. Such an eigenline can be in $\Omega$ only for odd $d$. An invariant level line then requires even $f_i$ at every level prime. Conversely if $d$ is odd and every $f_i$ even, the regular representation of $\mathbb F_{q^2}$ on $A\otimes\mathbb F_{q^2}$ gives such a stabilizer on a free component. The two eigenlines modulo each prime lift through its powers by separability and are compatible with the level after a change of basis by \eqref{eq:components:3}.

One may also see this stabilizer on each component. The norm from the ideal class group after the quadratic constant extension onto $\mathcal C$ is surjective. On degree zero use the isogeny $1+\operatorname{Frob}_q$ of the Jacobian of $C$. A preimage of a rational point is fixed by $\operatorname{Frob}_q^2$, as follows on applying $\operatorname{Frob}_q-1$. On degree modulo $d$ the map multiplies by two and $d$ is odd. Here the exact degree sequences use a single place over infinity, of degree $d$ over the extended constants. The determinant class of an invertible module over the constant extension, viewed over $A$, is its norm (the extension ring itself is free over $A$). Steinitz classification and the same level argument finish the assertion.

For $\xi_i:k_i^\times\to\mathbb F_Q^\times$ put $\chi=\prod_i\xi_i(\gamma_{i,1})$. Choose $k$ to satisfy the central condition. If there are elliptic stabilizers, the restriction of each $\xi_i$ to a copy of $\mathbb F_{q^2}^\times$ takes values in $\mathbb F_q^\times$, since $d$ is odd. It is a norm power and gives the same answer for either eigenvalue. Hence one can choose $k$ to cancel the product on $\mathbb F_{q^2}^\times$ itself. All choices differ by a multiple of
\begin{equation}\label{curveweight}
m g_0,\qquad
       g_0=\begin{cases}
              q+1& d\ \text{odd and all }f_i\ \text{even},\\
              1&\text{otherwise}.
            \end{cases}
\end{equation}
At level one the degree condition on the $f_i$ is vacuous.

These pairs define line bundles on $U$ over $H_A$. On the full marking above $U$ use the automorphic line of weight $k$ from the universal Drinfeld module, with the indicated character in its section law. The bundle of weight one is the dual of the Lie line, in the convention of homogeneous functions on periods. The finite arithmetic triangular group, with unrestricted determinant, acts on this whole covering of $U$, including its different principal components. The first diagonal characters extend by the same formula over $\mathbb F_Q\subset H_A$.

At the geometric points all isotropy groups on the interior have order prime to $p$ and act trivially on the fibers by admissibility. Thus the invariant sheaf is invertible and its pullback is the given line. For example, pass to the completed strictly local ring downstairs. The finite cover splits there into local factors permuted transitively. On one factor average a generator over its stabilizer, obtaining an invariant generator by the trivial fiber action. The invariant functions on the factors give the completed base ring, which proves the assertion by faithful flatness. This also handles group order divisible by $p$. One may refine a marking to a fine one in making this construction. A parabolic level with a line marked on rows and a first-column quotient gives exactly the same $\gamma_{i,1}$ under refinement. The construction is therefore compatible with pullback of the flag.

\begin{lemma}\label{curveunits}

In rank two the invariant weights form $w g_0\mathbb Z$ with $g_0$ as in \eqref{curveweight}. The multipliers of homogeneous principal-level units fixed modulo constants by the geometric triangular group are precisely the characters $(\det)^b\prod_i\operatorname{Nm}_{k_i/\mathbb F_q}(\gamma_{i,1})^{l_i}$. In particular they take values in $\mathbb F_q^\times$.

\end{lemma}

\begin{proof}
Theorem~\ref{result:orbitbasis:1} gives the integral orbit products and their constant multipliers. The first-coordinate endpoint at each prime supplies the inverse residue norm, and the canonical root of weight $s$ supplies the inverse determinant. The weight image on the character kernel is computed in the proof of Theorem~\ref{result:permutation:1}. At level one the base calculation in \S\ref{separate} suffices, with $\beta_A=-q[d-1]_q$.
\end{proof}

\begin{proof}[Conclusion of the proof of Theorem~\ref{result:curveinject:1}]
By Lemma~\ref{curveunits}, an admissible pair with character in $\mathbb F_q^\times$ of the displayed norm form is realized by a unit of its \emph{prescribed} weight. After matching its character by an orbit product and a determinant power, the weight discrepancy satisfies the scalar and elliptic tests and hence is a multiple of $mg_0$. An invariant unit supplies this weight. Conversely if the associated bundle is geometrically trivial on $U$, a trivializing section pulls back to a nowhere vanishing homogeneous modular form with the prescribed character, meromorphic at the boundary. The constant multiplier calculation forces the character to have values in $\mathbb F_q^\times$. The $\gamma_{i,1}$ vary independently even at fixed determinant, so this tests each $\xi_i$.

Restriction $\operatorname{Pic}(U_{H_A})\to\operatorname{Pic}(U_{\mathbb C_\infty})$ is injective. Indeed a line bundle extends to $X_0$ and can be made degree zero by the rational cusp. If trivial on the geometric open, its class on $X_0$ is a fixed geometric cusp class, hence represented by a rational divisor by Corollary~\ref{result:components:2}. Thus all the weight choices and changes by $\mathbb F_q^\times$-valued characters above are immaterial arithmetically. Tensor product gives the indicated injection and its image is torsion. The order formula follows from cyclicity and $\gcd(q^a-1,q^b-1)=q^{\gcd(a,b)}-1$.
\end{proof}

We will also use the following converse description. If an $H_A$-divisor on the open becomes the interior divisor of a meromorphic form of weight $k$ with a congruence character in $\mathbb F_Q^\times$ on $\Gamma_0$, with multiplicities pulled back from the coarse curve, its class belongs to the indicated image. Indeed the character has the form
\[
(\det)^b\prod_i \xi_i(\gamma_{i,1}).
\]
Reduce modulo a sufficiently divisible ideal. Outside the level the special linear factors are generated by elementary $p$-elements. At the level primes the higher kernels and the unipotents are $p$-groups. The remaining diagonal factors are independent by \eqref{eq:components:3}. The order of the divisor at an interior fixed point is divisible by the effective ramification index, so comparison of its local leading term gives admissibility, including at a zero or pole. Remove the determinant by the canonical root and use the preceding descent and injectivity. A section with the opposite divisor convention gives the inverse class.
\needspace{4\baselineskip}
\subsection{Units with a marked quotient}\label{markedproducts}
In a chosen additive coordinate write
\[
\phi_T(X)=TX+\sum_{j=1}^r g_jX^{q^j},\qquad \Delta_\phi=g_r\ne0 .
\]
A change of coordinate by $\alpha$ multiplies $g_j$ by $\alpha^{1-q^j}$. Thus weight $x$ means the coefficient transforms by $\alpha^{-x}$. Write $\lambda$ for weight one. On the marked scheme let $a\in H$ act by $l\mapsto a^{-1}l$. Its natural transport on $\lambda$ before identifying isomorphic objects preserves the additive coordinate. Twisting this transport by $\eta(a)$ gives the line of type $(x,\eta)$.

The division polynomial $\phi_b$ has degree $|b|^r$ and derivative $b\ne0$. Its roots form a free $A/b$-module of rank $r$. Indeed at a prime the cardinality gives the dimension and at a prime power one can lift a basis successively under the prime action, using surjectivity on the roots at successive levels and comparing cardinalities. The Chinese remainder theorem then applies. In particular the frame and marking choices form finite étale covers of the smooth coefficient scheme. For each nonzero $c'\in R$ put
\begin{equation}\label{eq:markedproducts:1}
V_{c'}(l)=\prod_{l(v)=c'}v^{-1},\qquad
 V_{b c'}=b^{-B}V_{c'}\quad(b\in k^\times),\qquad
 \mathcal S=(R\setminus\{0\})/k^\times.
\end{equation}
These are algebraic nowhere zero sections of weight $B$ by symmetry on a splitting cover. Nonzero zero divisors are included. Since $\Delta_\phi$ has weight $W_q$ and $(B,W_q)=1$, a product with integral exponents has weight one. Its value one gives a global slice for the scaling action. Thus $Y_1$ is smooth affine and has no remaining automorphisms of the marked object.

Over $\mathbb C_\infty$, uniformization uses lattices $\Lambda=A^r z$ with periods independent over $F_\infty=k((1/T))$. We first compare the universal family, division labels and weights at principal level $n$, then descend this comparison to $Y_1$ through the change-of-frame quotient (\S\ref{components}). The lattice exponential gives row labels modulo $n$. Basis changes act on primitive columns. The reduction $\mathrm{SL}_d(A)\to\mathrm{SL}_d(R)$ is onto for $d\ge2$. Over each local factor a unit pivot, row additions and a determinant-one diagonal pair suffice for elimination. The pair $\operatorname{diag}(u,u^{-1})$ is elementary by multiplying the blocks with rows $(0,u),(-u^{-1},0)$ and the corresponding block for $-1$, each a product of three shears. Lift the elementary entries simultaneously. Thus the group acts transitively on primitive columns. Connectedness of the period space gives geometric integrality, also for the lower rank at least two used below. A fixed marked column $e_1$ has group
\[
\Gamma_1^{\rm ex}(n)=\{\gamma\in\mathrm{GL}_r(A):\gamma e_1\equiv e_1\pmod n\}.
\]
\begin{prop}\label{markedlattice}
Over $k[T]$ use $B=|n|^{r-1}$, $W_q=q^r-1$ and $s=W_q/w$. For $F_0=K$ in every rank and for $F_0=\bar K$ in rank at least three, one has
\begin{equation}\label{markedinput}
\begin{aligned}
 \operatorname{Pic}(Y_{1,F_0})_{\rm tors}&=0,\\
 \mathcal O(Y_{1,F_0})^\times/F_0^\times
   &\simeq \{t\in\mathbb Z^{\mathcal S}: W_q\mid\textstyle\sum t_{c'}\},\\
 t&\longmapsto\Delta_\phi^{-B\sum t_{c'}/W_q}\prod V_{c'}^{t_{c'}} .
 \end{aligned}
\end{equation}
\end{prop}
For $r=2$ the assertion over $K$ follows in \S\ref{curvend}, and for $r\ge3$ in \S\S\ref{polychardist}--\ref{higherend}. On a curve one can replace $V_{c'}$ by the inverse division value for the complementary isogeny, with a common leading coefficient. In weight zero this is the change of basis recorded at the end of \S\ref{curvend}.

\needspace{7\baselineskip}
\section{Torsion at parabolic levels}\label{parabolic}

On curves \S\ref{auxprime} proves surjectivity of the character injection using the tuple calculation and the integral resolution of Appendix~\ref{orbit}. For $r\ge3$ the support and transgression arguments in \S\S\ref{signed}--\ref{central}, with the local tests of Appendix~\ref{local}, exhaust the geometric torsion in \eqref{geoanswer}. We use these results here for arithmetic descent.
All statements over $\bar K$ about \eqref{geoanswer} follow from the computation over $\mathbb C_\infty$. The character lines are defined over $\bar K$, and an isomorphism of two lines defined there that exists after extension to $\mathbb C_\infty$ already exists over $\bar K$. Spread out the isomorphism, inverse and finite descent diagram over a finitely generated $\bar K$-algebra and specialize at a closed point after localization. The same applies to the finite set of boundary relations. For principal level below we also use invariance of prime-to-characteristic étale cohomology under extension of algebraically closed fields.

Work over $H_A$. On a geometrically integral normal proper component the class map to the geometric class group is injective. Remove a closed subset of codimension at least two to make a representing divisor Cartier. If its geometric line is trivial, global sections there are one dimensional after extension by properness and normality. Formation of sections commutes with flat extension by a finite affine cover and equalizers. A generator thus descends and trivializes by faithful flatness. The geometric class map can be defined by pullback on this large open. This reasoning includes purely inseparable extensions.

We use the boundary field result \S\ref{fullrank}. At full level the primes are geometrically integral over $K_{\mathfrak n}$ and indexed by the image class and primitive quotient column modulo common constants. On passage to an intermediate level take the finite component-preserving orbits, with the remaining determinant action for arithmetic descent. In rank at least three and parabolic level the labels are precisely the image class and the height, so all are geometrically integral over $H_A$. At full level the order table separates the columns and provides a ratio of order one at each prime, so the geometric multiplicities are one. A dominant image of a geometrically integral prime is geometrically integral over the splitting field, and descent between the level fields is separable.

Whenever every boundary prime descends with multiplicity one, the open class map is injective as well. Close the divisor on the compactification. If it is geometrically trivial on the open, subtract a boundary cycle representing its geometric class on the compactification, using the same integral cycle downstairs. Now use injectivity of base change on the class group of the proper model. This applies to full and parabolic components over every indicated base.
Over $H_A$ the answer in higher rank, inside \eqref{geoanswer}, is
\begin{equation}\label{arithmetic}
 \mathcal C_{r,0}=\langle L\rangle\oplus\bigoplus_i\langle s_i B_i\rangle .
\end{equation}
\begin{proof}[Proof of \eqref{arithmetic}]
Let $\mathcal L$ be a descended stack line as in \eqref{eq:components:5} and identify it over $\bar K$ by an isomorphism $\psi$ with $\lambda^{k_0}\prod\alpha_i^{y_i}$, where $k_0=mx-\sum y_i$. For $\sigma\in\operatorname{Gal}(\bar K/H_A)$ the comparison $(\sigma\psi)\psi^{-1}$ is a nowhere zero section of the quotient character. Raise it to a power $N$, a common multiple of $N_i-1$, using the canonical trivializations of character powers from their frame torsors. The resulting ordinary unit is $(\sigma\psi^N)(\psi^N)^{-1}$. Some positive power of $\sigma$ fixes all the data, even over an imperfect field, since each coefficient is algebraic. The telescoping product of the conjugate units is one. Every boundary prime is fixed, so each order of the unit is zero. On the normal projective model this forces the unit to be constant. On a connected full-level component the comparison itself is therefore constant in the label frames. Its transformation character must be trivial. Independence in \eqref{eq:parachar:1} forces each residue character raised to $y_i$ to take values in $H_A$, which is exactly $s_i\mid y_i$. Here restriction to the finite constant field has the Galois image with fixed field $H_A\cap\mathbb F_{q^{f_i}}$, since constant extensions are separable.

Conversely these character powers are realized over $H_A$ by the marked quotient frame torsors with their $H_A$-valued characters. Combine with the indicated Hodge power and apply \eqref{eq:components:5} and injectivity. The fiber test \eqref{eq:parachar:5} and descent of invertibility give the result.
\end{proof}

The congruence on $y_i$ is $(Q-1)y_i\equiv0\bmod N_i-1$, or $s_i\mid y_i$. Since $e'$ divides $f_i$ and is prime to $\gcd(d,f_i)$, the integers $A_*$ and $c_i$ are relatively prime divisors of $b_i$. Thus $A_*\mid s_i$. The fiber test therefore leaves the local factors intact and requires the Hodge coefficient to be divisible by $A_*$.

Put $b=(e,d)$, $v=r/e$. We have
\begin{equation}\label{gother}
 G=\gcd([e]_q,S,\beta_A)
 =[e/b]_{q^b}\gcd\left([b]_q,\frac{bv}{\gcd(2,b)}\right).
\end{equation}
Indeed $S+w\beta_A=[r]_q$ gives the first equality. The residues of $di$ modulo $e$ for $0\le i<r$ are the multiples of $b$, each $bv$ times. Modulo $q^e-1$ this gives $S\equiv bvD$ and $[r]_q\equiv v[b]_qD$ with $D=[e/b]_{q^b}$. Subtraction before division by $w$ gives
$G=D\gcd([b]_q,bv,v([b]_q-b)/w)$. Away from $w$ the last entry is redundant. At an odd $\ell\mid w$ the terms $\binom bj w^{j-2}$, $j\ge2$, have valuations at least $v_\ell(b)$ since $j-2\ge v_\ell(j)$. At two, if $q$ is odd and $b$ even, the first has valuation $v_2(b)-1$ and all others have larger valuation. In the other cases $[b]_q$ is odd. This proves \eqref{gother}.

\begin{lemma}\label{ranktwoorder}
For $r=2$ one has $G=A_*$.
\end{lemma}
\begin{proof}
If $e=1$ both numbers are one. If $e=2$ and $d$ is odd both equal $q+1$, and if $d$ is even the gcd in \eqref{gother} is one.
\end{proof}

The character description on curves now has exactly the form of Theorem~\ref{thA}. In every rank a nontrivial $c_i$ prevents vanishing, and if all $c_i=1$ then $b=1$ and $G=[e]_q=A_*$. This proves Theorem~\ref{thA}. For $q=2,d=2,f_1=4$, the local group has order three. Formula~\eqref{gother} gives $G=1,5$ in ranks two and four respectively, with $A_*=1$ in both. The cusp computation giving $765$ is in Appendix~\ref{examples}.

\needspace{7\baselineskip}
\section{Intermediate markings and sharp bounds}\label{markings}
\needspace{4\baselineskip}
\subsection{The permutation lattice and descent}
We now work over $k[T]$. In this section assume the marked assertions of \eqref{markedinput}. In rank two they will follow from the curve arguments of sections~\ref{charp}--\ref{divchars}, independently of descent through intermediate markings. Write $F_0=K$, $D_{F_0}=\Hom(H,k^\times)$. The action on $Y_1$ is $\ell\mapsto a^{-1}\ell$ for $a\in H$.
\begin{lemma}\label{result:markings:1}
The torsion of the group of $H$-linearized lines on $Y_{1,F_0}$ has presentation
\begin{equation}\label{eq:markings:1}
\frac{\mathbb Z\lambda\oplus D_{F_0}}
 {\langle W_q\lambda,\ B|\mathscr O|\lambda+\eta_{\mathscr O}\ (\mathscr O\in\mathcal S/H)\rangle},
 \qquad
 \eta_{\mathscr O}(a)=\prod_{c'\in \mathscr O}\epsilon(a,c')^{-B},
\end{equation}
where $ac'=\epsilon(a,c')\widetilde{ac'}$ with $\epsilon(a,c')\in k^\times$. The tilde denotes the chosen representative. Uniqueness follows because a difference of distinct constant scalars is invertible in $R$. These are characters independent of the choices by cancellation around the permutation.
\end{lemma}

\begin{proof}
Pull a torsion line back to $Y_1$ and forget the action. It is trivial by \eqref{markedinput}, so choose a nowhere zero frame $v$. Write $\rho_a$ for evaluation at $ay$ followed by inverse transport to $y$. The exponents $z_a$ of $\rho_a v/v$ give a cocycle in $\mathbb Z^{\mathcal S}$ with $z_{ab}=z_a+a z_b$. Every such cocycle has the form $a t-t$. Indeed, on the stabilizer of a fixed coordinate $c_0$ its $c_0$ coordinate is a homomorphism to $\mathbb Z$, hence zero. Put $t_{a^{-1}c_0}=(z_a)_{c_0}$ on this orbit. The stabilizer observation makes this well-defined and the cocycle identity gives the formula. Repeat for every orbit.

There is no condition on $\sum t_{c'}$ at this step. Divide the frame by $\prod V_{c'}^{t_{c'}}$ as a section of the corresponding weight. The new frame, now of the original line tensored with $\lambda^{-B\sum t_{c'}}$, has constant multipliers, since its unit exponents vanish. If $\rho_a$ multiplies this frame by $\chi(a)$, its forward transport character is $\chi^{-1}$ with values in $F_0^\times$. Thus every torsion line has a weight and a character. Conversely the weights are killed by $W_q$ and the characters have finite order.

To determine the relations, take a trivialization of a type, that is, a nowhere zero section of its weight with the specified character. Divide it first by $\Delta_\phi^j V_1^k$ of the same weight, possible by coprimality. By \eqref{markedinput} the section itself is a monomial in $\Delta_\phi,V_{c'}$ times a constant, with unique exponent vector for the specified weight. Semi-invariance forces the exponents to be constant on each orbit. The orbit products have multipliers $\eta_{\mathscr O}$, giving \eqref{eq:markings:1}.
\end{proof}

If $c'$ has annihilator $\delta\mid n$, $\delta\ne1$, write $c'=(n/\delta)b$ with $b$ a unit modulo $\delta$. Write $H_\delta$ for the image of $H$ in $(A/\delta)^\times$, with $H_1=1$. The orbit has size $|H_\delta|/w$. Multiplying the rescaling equations after cancelling $n/\delta$ shows that $\prod\epsilon(a,c')=(a\bmod \delta)^{|H_\delta|/w}$ in the constant scalars. Reduce at any $P_i\mid \delta$. Since $B\equiv1\pmod w$, this orbit relation is $|H_\delta|/(w t_i)$ times $(Bt_i,-\kappa_i)$. Conversely take $\delta=P_i$. These are precisely the relations in \eqref{weilpres} prior to the central condition.
Thus in rank at least three the torsion subgroup of the Weil divisor class group of $Y_H$ has the presentation
\begin{equation}\label{weilpres}
 \mathcal C_{r,H}=
 \frac{\{(x,\eta)\in C_{W_q}\oplus\Hom(U,k^\times):a^x\eta(\Delta a)=1\ (a\in k^\times)\}}
 {\langle (Bt_i,-\kappa_i):1\le i\le t\rangle}.
\end{equation}
Over $\bar K$ in rank $r\ge3$ the same presentation holds with $\Hom(U,\bar k^\times)$ in the numerator. Indeed \eqref{markedinput} holds over both fields, so the same permutation cocycle gives a frame whose constant character now has values in $\bar k^\times$. The orbit products and their multipliers are unchanged. Only the central condition is imposed for Weil classes.
The Cartier subgroup, also in rank two where we impose the test before descent, is determined as follows.
An automorphism of the additive group in a geometric fiber is linear, since a polynomial with a polynomial inverse has degree one. For $\phi$ as above its automorphism group is $k_\rho^\times$ where $k_\rho=\mathbb F_{q^\rho}$ and $\rho=\gcd\{j:g_j\ne0\}$. Even scheme-theoretically the group is reduced, as the exponents $q^j-1$ are prime to $p$. If one allows additive polynomial isomorphisms over a nonreduced algebra, any highest nonlinear coefficient $b$ is nilpotent by the field case. Commutation with $\phi_T$ gives $b\Delta_\phi^{q^i}=\Delta_\phi b^{q^r}$ for a top term $bX^{q^i}$, which forces $b=0$. Complex multiplication can enlarge the endomorphism ring, but it cannot produce extra automorphisms outside this list.

The group element $a$ fixes the marked isomorphism class exactly when there is $\xi\in k_\rho^\times$ with
\begin{equation}\label{eq:markings:2}
l(\xi v)=a l(v)\quad\text{for every }v.
\end{equation}
Then the fiber character of the type $(x,\eta)$ is $\xi^x\eta(a)$. Indeed $\xi$ identifies $l$ with $a^{-1}l$, with weight transport $\xi^{-x}$, and we use its inverse to compare with the marking action. In particular $\Delta k^\times$ acts trivially on the base $Y_1$.

The elements of $k_\rho$ for which \eqref{eq:markings:2} holds for some $a\in R$ form a subfield. Uniqueness of $a$ follows from surjectivity. Addition and multiplication give a unital ring map and the domain is a finite subring of a field containing $k$. The resulting field embeds in every local factor, and hence in every residue field. It is $k_b$ for some $b\mid e$. Every such embedding is a Frobenius embedding followed by the unique lift of the simple roots of $X^{q^b}-X$. Thus the complete stabilizers before dividing out the center are exactly of the form
\begin{equation}\label{stablocus}
\{(\xi,a):\xi\in k_b^\times,\quad
            a=(\xi^{q^{j_i}})_i\in U\},\qquad b\mid e.
\end{equation}
In \eqref{stablocus} each tuple stands for its root-of-unity lift. In particular a nonscalar matrix on a chosen frame must still give \eqref{eq:markings:2}. There is no wild stabilizer on the open even if the deck group has a large $p$-part.

To see that every group in \eqref{stablocus} occurs, choose $\phi_T=TX+X^{q^b}+X^{q^r}$ if $b<r$, and $TX+X^{q^r}$ if $b=r$. Its automorphism field is exactly $k_b$. It is also a Drinfeld module for $k_b[T]$ of rank $r/b$. The same division-polynomial argument as in \S\ref{markedproducts} gives a free module of rank $r/b$ over $k_b[T]/n$. Over $A/P_i^{a_i}$ the scalar extension by $k_b$ splits as a product of $b$ copies of that local ring, by the distinct simple roots and $b\mid f_i$. Project onto the desired summand and choose one free quotient coordinate there. Combining the maps gives the required surjection at every prime power simultaneously. This realizes the stabilizers over $\bar K$ itself.
Every embedding for a subfield extends in each coordinate to the field of degree $e$. Consequently \eqref{alltests} with $\chi=\eta^{-1}$ is the full test, including simultaneous Frobenius shifts. The reduction $H\to U$ has $p$-group kernel, and the prime-to-$p$ part of $U$ lifts uniquely by simple roots. For the weight reduction, multiplying each relation by $w$ leaves pure weights generating the subgroup of $C_{W_q}$ of multiples of
$\gcd(W_q,wt_1,\ldots,wt_t)$, since $(B,W_q)=1$. This integer divides $E$, and $B\equiv1\bmod E$. Hence reduction modulo $E$ introduces no kernel, and every allowable pair lifts. If $u_i=\tau_i z$, then $u_i^{t_i}\in k^\times$ implies $z^{t_i}\in k^\times$ and these values agree. All the relations therefore pass the test. This proves the presentation of Theorem~\ref{thB}.

For $U=\Delta k^\times$ the single relation accounts for every pair. For the whole product the projection characters generate the character group and the diagonal $\mu_E$ kills the remaining weight. When $t=1$ subtract a multiple of the one relation to kill the character. The residual weight is a multiple of $|\mu_E\cap U|=\gcd(E,wt_1)$ and is removed by a multiple of $w$ times the relation.

\needspace{4\baselineskip}
\subsection{Bounds and realization at one level}
\begin{proof}[Proof of Theorem~\ref{thB1}]
Let $t\ge2$ and write $P=\mathscr B_e/\mathscr D_e$. Then $EP=0$ and $wP$ is cyclic. Thus all but the largest invariant factor divide $w$. For $\ell\mid w$ the ambient group has $\ell$-rank at most $t+1$. Equality for $\mathscr B_e$ would give $U[\ell]=\mu_\ell^t$ and make every pair killed by $\ell$ pass the tests. Choose $z\in\mu_E$ of maximal $\ell$-power order with $\Delta z\in U$, fixing the embeddings. If its order is the full $\ell$-part of $E$, the pure weight $E/\ell$ fails. Otherwise take an $\ell$th root $z'$ in $\mu_E$ of larger order. All characters to $\mu_\ell$ vanish on $\Delta z$, so $\Delta z\in U^\ell$. A root in $U$ differs from $\Delta z'$ by a member of $\mu_\ell^t$, contradicting maximality. Thus the rank is at most $t$. Since $\kappa_i$ surjects onto $k^\times$, its relation is nonzero modulo $\ell\mathscr B_e$. This gives rank at most $t-1$. At primes away from $w$ cyclicity suffices, proving the bound in Theorem~\ref{thB1}.

Fix $e\mid r$ with $(r/e,w)=1$, including $e=r$. Choose distinct primes of degrees
$f_1=ew$, $f_i=i\,ewE$ for $i\ge2$. Their common gcd with $r$ is $e$. Expansion of $(1+E)^w$ and then its $E$th power gives the requisite divisibilities $wE\mid q^{f_1}-1$ and $wE^2\mid q^{f_i}-1$ for $i>1$. Every desired type can be written $C_D\oplus\bigoplus_{i=3}^t C_{d_i'}$, $D\mid E$, $d_i'\mid(w,D)$. Put $l=wD$ and choose $\zeta_2$ of order $lE$, all other $\zeta_i$ of order $l$. Take
\[
 H=\{(c\zeta_1^x,c\zeta_2^x,(c\zeta_i^x\epsilon_i)_{i\ge3}):
       c\in k^\times,\ x\in C_{lE},\ \epsilon_i\in\mu_{d_i'}\}.
\]
A constant second coordinate implies $DE\mid x$ and hence $l\mid x$. The first coordinate then recovers $c$, the second recovers $x$, and the others recover the $\epsilon_i$. In a stabilizer tuple the second coordinate has order dividing $E$, again giving $l\mid x$. The first coordinate is now constant, hence so is the common scalar. The effective stabilizers are trivial. Here $t_2=DE$, $t_i=D$ otherwise. The weight determines the character on $c$. The second relation has zero weight and kills the character on $x$, since $\zeta_2^{DE}$ generates $k^\times$. The other relations have weight $D$ and vanish on the $\epsilon_i$. This gives exactly the desired group.

When $e=1$ restriction gives
\[
 \mathcal P_{r,H}\simeq
 \Hom\bigl((U\cap\prod_i H_i^w)/U^w,k^\times\bigr).
\]
Indeed the weight is determined by the constants. The projection characters are dual to $U/U^w\to\prod_i H_i/H_i^w$, and characters of subgroups of a group of exponent $w$ extend, by the elementary divisor theorem. For $\ell\mid w$ put $y_\ell=\#\{i:\ell\mid t_i\}$. On the $\ell$-part eliminate one nonzero projection in the numerator by the surjection from $U^w$ onto $H_i^w$. This leaves rank at most $\max(0,y_\ell-1)$. If $\ell\mid r$, some $f_i$ is prime to $\ell$ since $e=1$. As $t_i\mid[f_i]_q$ and $[f_i]_q\equiv f_i\bmod\ell$, this index is excluded. This proves the refined bound.

At degrees $c,2w,3w,\ldots,tw$ take the product of the two groups
\[
 \Delta\mu_{c^2}\bigl(1\times\prod_{i\ge2}\mu_{u_i}\bigr),\qquad
 (\mu_{d_0}\times\Delta_{\{2,\ldots,t\}}\mu_{d_0^2})
 \bigl(1\times1\times\prod_{i\ge3}\mu_{v_i}\bigr),
\]
where $u_i\mid c$, $v_i\mid d_0$. The two parts have coprime orders and contain the corresponding diagonal constants. The $w$th powers are the full diagonal $\mu_c$ and the diagonal $\mu_{d_0}$ on the last $t-1$ coordinates. Eliminating the first and second coordinates respectively gives the factors $C_{u_i}$ and $C_{v_i}$.
\end{proof}

For \eqref{ranktable} write $u=(\iota_1,\iota_2)$, $v=(1,-1)$. Then $t_i=2$ and both $\kappa_i$ have values $-1,1$ on $u,v$. For odd rank the simultaneous square calculation gives $C_2$. For even rank $E=8$ and $\Delta(-1)=u^2$ forces $x$ even. The central quotient in coordinates $x/2,\chi(u),\chi(v)$ is $(C_4\oplus C_2^2)/\langle(1,1,0)\rangle$. The two tests at $u,uv$ give $\chi(u)=\iota_1^x$ and $\chi(v)=1$, leaving only relations. For $r\ge3$ one has $s_H=8$ and $\mathfrak d_H=1$ by section~\ref{degrees}. On the curve the full test gives $\mathcal C_{2,H}$ as well.

\needspace{4\baselineskip}
\subsection{The image of parabolic characters under a change of marking}\label{mixed}
Return to general $A$ and $\mathfrak n=P^a$. Write $f=\deg P$, $c_P=[(d,f)]_q$, $b_P=[f]_q$ and let $c'$ be the prime-to-$w$ part of $c_P$. The group of characters of $k_P^\times$ to $\mathbb F_Q^\times$ has order $wc_P$. Choose one of order $c'$ and inflate it to $R^\times$. This weight-zero character kills all stabilizers: their scalar fields have degree $j$ prime to $d$, and $(q^j-1,Q-1)=w$. The associated line is defined over $H_A$ by the quotient frame torsor. On curves its order is $c'$ by section~\ref{curveinject}. In higher rank its coordinates, up to inversion, are
\[
    (b_P/c')L+(wb_P/c')B_P=(wb_P/c')\alpha_P .
\]
Here $A_*\mid b_P/c'$ since $(A_*,c')=1$. The second coordinate has order $c'$ and $G\mid b_P$ kills the remaining multiple. Thus the subgroup $\Xi$ generated by the line has order $c'$.

Exactly $\gcd(c',s_H)$ of these characters restrict trivially to $H$, by cyclicity of the prime-to-$p$ part of $R^\times$. They are trivialized by the quotient marking. Conversely \eqref{markdegree} and the norm put the kernel in $\Xi[s_H]$. This proves the image formula. On the curve the same order holds modulo fixed geometric cusp classes: pullback and norm preserve those classes, and a line trivial on the open has a cusp representative. In higher rank \eqref{paradegree} gives degree $(b_P/c')(\theta_0+w\theta_P)=(b_P/c')h_A I/I_P\in\mathbb Z$ for the character, whose coefficient on the geometric $B_P$ is $wb_P/c^{\prime}$. Its torsion lifts therefore pull back to torsion lifts on the marked compactification.

In Proposition~\ref{thM} the only remaining summand is generated by $L=\lambda$ of order five. Since $v_5(2^f-1)=1+v_5(f/4)=1$ and the principal units form a $2$-group, $5\mid s_H$ precisely when $5\nmid |H|$. On the common fine cover form
\[
             U_H(\ell)=\prod_{c\in H}\prod_{\ell(v)=c}v^{-1}.
\]
The generic-characteristic division scheme is finite \'etale over the moduli scheme with a fine level. Locally in the \'etale topology the fibers in the product consist of $|R|^3$ disjoint nonzero sections. A different splitting permutes the inner factors, a different representative of the marking permutes the outer ones, and scaling the additive coordinate by $a$ multiplies the product by $a^{-|H||R|^3}$. These equalities on double overlaps satisfy the cocycle identity. The resulting invertible section descends to the coarse space, since $j\mid4$ and $(j,2)=1$ force $j=1$ and $k^\times=1$. When $5\mid s_H$ its weight is prime to five, so it kills the pulled-back Hodge class. In the other case the norm preserves its order. Section~\ref{degrees} completes the lifting assertion. Already for $f=4$, $a=1$ we obtain
\[
 \begin{array}{c|rccc}
 H&s_H&\mathcal P^{\rm par}_{2,H}&\mathcal P^{\rm par}_{4,H}
   &\mathcal P^{\rm par}_{4,H}\cap O_H\\\hline
 C_{15}&1&C_3&C_3\oplus C_5&C_3\\
 C_5&3&0&C_5&0\\
 C_3&5&C_3&C_3&C_3\\
 1&15&0&0&0
 \end{array}
\]
Monic irreducibles exist in every positive degree on the line, giving infinitely many such levels.

\needspace{7\baselineskip}
\section{Ideal correspondences and finite shifts}\label{ideals}
The next four sections concern curves. We give the correspondences and analytic coordinates in both settings before applying the moment argument. On polynomial curves the removed point has degree one. We write $\delta$ for a monic divisor index and $\nu$ for a character order. Over a general ring $d$ remains the degree of the place at infinity.
Let $k=\mathbb F_q$, $p=\operatorname{char} k$, $A=k[T]$, $K=k(T)$ and $F=k((1/T))$ with $|T|=q$. Write $w=q-1$, $W_q=q^2-1$, $M=wW_q$. Fix a nonconstant monic $n=\prod_i P_i^{a_i}$, with distinct monic primes $P_i$, and put $R=A/n$, $k_i=A/P_i$, $f_i=\deg P_i$ and $B=|n|$. Let $k^\times\subseteq H\subseteq R^\times$, with constants embedded diagonally. Our analytic groups are
\begin{equation}\label{curvegroups}
\Gamma_H=\left\{\gamma=\begin{pmatrix}a&b\\c_\gamma&d_\gamma\end{pmatrix}\in
 \mathrm{GL}_2(A): c_\gamma\equiv0\pmod n,\ a\bmod n\in H\right\},
 \qquad \Gamma_1^{\rm pr}(n)=\Gamma_{k^\times}.
\end{equation}
The exact stabilizer $\Gamma_1^{\rm ex}(n)$ imposes $a\equiv1\bmod n$. Its product with the scalar center is $\Gamma_1^{\rm pr}(n)$, so the two groups have the same projective image. Write $\Gamma(D)$ for the kernel of reduction modulo $D$ in $\mathrm{SL}_2(A)$. We use $Y_H$ for the open coarse curve, $X_H$ for the smooth compactification, $J_H$ for its Jacobian and $G_H=H/k^\times$ for the group of $\pi:X_1\to X_H$. The group of diamonds still acting on $X_H$ is $R^\times/H$.

Use the lattice $\widetilde\pi(Az+A)$ at $z\in\Omega=\mathbb C_\infty\setminus F$, with $\widetilde\pi$ a Carlitz period. Label the $n$-torsion by rows $(x,y)$ using $\widetilde\pi(xz+y)/n$. The marking is the quotient $(x,y)\mapsto x$, up to $H$. Under the lattice identification at $\gamma z$ a row becomes $(x,y)\gamma$ at $z$. Thus a matrix in $\Gamma_0(n)$ with upper left entry $s\bmod n$ induces the diamond operator $D_s$ on points, multiplying the quotient by $s^{-1}$. Write $\rho_s=D_s^*$ for pullback. All such lifts exist by elementary generation of $\mathrm{SL}_2$ over finite local rings and the Chinese remainder theorem. This convention fixes every inverse below.
\needspace{4\baselineskip}
\subsection{The marked curve and its cusps}\label{charts}
We use the rank-two Drinfeld uniformization, the description of level by torsion labels and the translation chart \cite[(8.1)--(8.10), Ex.~4.15, Thm.~4.16]{BBP}. For the finite level group preserving the marking modulo $H$ the reduction is upper triangular with upper left in $H$ and arbitrary invertible lower right. Its determinant is unrestricted. Since $A$ is principal, \cite[Prop.~8.7]{BBP} gives one geometric component, analytically $\Gamma_H\backslash\Omega$. The map to the $j$-line is separable. On $j\ne0$ in the interior the labels form a finite étale set after choosing a representative module, and the remaining scalar automorphisms act trivially on primitive quotient labels modulo $H$. The cusps are precisely the points over $j=\infty$.

There is a convenient description of the function field for the smallest marking group. For a surjection $\lambda:\phi[n]\to R$ let $J=\ker\lambda$, let $u_J:\phi\to\psi$ be quotient by $J$ and let $\mathsf v=u_J(t)$ for any $t$ with $\lambda(t)=1$. This gives a primitive point of $\psi[n]$. Conversely quotient $\psi$ by the submodule generated by $\mathsf v$ and use the complementary isogeny back to $\psi$ on $n$-torsion. Its image is $R\mathsf v$, which the generator identifies with $R$. The two operations are inverse up to isomorphism, by the factorization of the $n$-action. They work over the ground field, since the normalized quotient polynomials and their complements are obtained by products and polynomial division. Multiplying $\mathsf v$ by any element of $k^\times$ gives an isomorphic pair. In a coordinate with $\mathsf v=1$, the two coefficients of the $T$-action generate the function field. Indeed they recover the module and the point over that field, hence the quotient marking, giving a rational inverse.

Let $\mathrm{Car}_a$ denote the Carlitz polynomials, $\mathrm{Car}_T(X)=TX+X^q$. Use
\begin{equation}\label{eq:charts:1}
X=e_{\rm Car}(\widetilde\pi z),\quad u=1/X,\quad
 E_X(Y)=Y\prod_{a\ {\rm monic}}
             \left(1-(Y/\mathrm{Car}_a(X))^w\right).
\end{equation}
The normalized lattice exponential for $\widetilde\pi(Az+A)$ is $E_X\circ e_{\rm Car}$, by grouping its product first modulo $\widetilde\pi A$. Denote the coefficients of its $T$-action by $g,\Delta$, so $j=g^{q+1}/\Delta$. If $E_X(Y)=Y+\alpha Y^q+\beta Y^{q^2}+\cdots$, comparison in $E_X \mathrm{Car}_T=\phi_T E_X$ gives
\[
g=1+(T^q-T)\alpha,\qquad
 \Delta=\alpha+(T^{q^2}-T)\beta-g\alpha^q .
\]
Since $1/\mathrm{Car}_a(X)\in u^{|a|}(1+uA[[u]])$ for monic $a$, one has $\alpha=-u^w+\cdots$, $\beta\in u^{q^2-1}A[[u]]$, and $j\in -u^{-w}(1+u A[[u]])$. In particular $d_X j\ne0$.

Write $g_n=g(nz)$, $\Delta_n=\Delta(nz)$ and let
\begin{equation}\label{eq:charts:2}
L_c(z)=e_{\widetilde\pi(nAz+A)}(\widetilde\pi c z)
       =E_{\mathrm{Car}_n(X)}(\mathrm{Car}_c(X)),\qquad
 U_c=L_c^{W_q}\Delta_n \quad(0\ne c\in R).
\end{equation}
Use representatives of degree below $\deg n$. The letters $L_c$ denote division values, with $L_{ac}=aL_c$ for $a\in k^\times$. Quotient by the lattice subgroup generated by $1/n$ and rescale by $n$. The target lattice is then $\widetilde\pi(nAz+A)$ and $\mathsf v=L_1$. Consequently
\begin{equation}\label{eq:charts:3}
K(X_1)=K(g_n L_1^w,\Delta_n L_1^{W_q}).
\end{equation}
To check that $U_c$ is a $K$-unit on $Y_1$, observe that in this normalized coordinate $L_c/L_1$ is the $c$-action on $1$ and is nonzero for $c\ne0$. The $U_c$ depend only on $[c]\in\mathcal S=(R\setminus\{0\})/k^\times$, whereas the ratios retain scalar changes of the representatives. In particular zero divisors are included. For $\gamma\in\Gamma_0(n)$ with entries as in \eqref{curvegroups} and $j_\gamma(z)=c_\gamma z+d_\gamma$, scaling the lattice gives, with $x$ a label,
\begin{equation}\label{eq:charts:4}
L_x(\gamma z)=j_\gamma(z)^{-1}L_{a x}(z),\qquad
 \Delta_n(\gamma z)=j_\gamma(z)^{W_q}\Delta_n(z),\qquad
 \rho_s U_x=U_{sx}.
\end{equation}
These formulas explain why the chosen coordinate has no cyclotomic coefficient extension at the standard cusp. In \eqref{eq:charts:2} all series belong to $A[[u]][1/u]$, with leading coefficient in $k^\times$ for nonzero $c$ (the argument has pole order $|c|<B$). Hence $K(X_H)\subset K(X_1)$ expands in $\operatorname{Frac}(A[[u]])$. The expansions of the generators are invariant under $X\mapsto aX$, $a\in k^\times$.

We compute the wild and tame parts of the cusp parameter. Write $K_n^{\mathrm{Car}}=K(\mathrm{Car}[n])$, where $\mathrm{Car}[n]$ is the Carlitz $n$-torsion. Set $Z=e_{\rm Car}(\widetilde\pi z/n)$, $t=1/Z$, so $X=\mathrm{Car}_n(Z)$. A full set of labeled $n$-torsion points on the source is
\begin{equation}\label{eq:charts:5}
t_{x,y}=E_X\big(\mathrm{Car}_x(Z)+e_{\rm Car}(\widetilde\pi y/n)\big)
 \qquad ((x,y)\in R^2).
\end{equation}
They have Laurent expansions over $K_n^{\mathrm{Car}}$. For a nonzero row their $t$-orders are $-|x|$ when $x\ne0$ and zero otherwise. In fact the argument has pole order strictly smaller than $B$, so the factors following it in \eqref{eq:charts:1} tend to 1 and are units at $t=0$.

At a good prime $P\nmid n$ work over a completed unramified extension $\mathcal O$ of $A_{(P)}$ containing the Carlitz torsion, possible because $\mathrm{Car}_n$ is monic of unit derivative there. The same expansions are integral Laurent series. Nonzero Carlitz torsion has unit leading value upon reduction, by étaleness. With $s=1/j$, $s$ is $t^{wB}$ times a unit of $\mathcal O[[t]]$. The extension $\mathcal O[[s]]\subset\mathcal O[[t]]$ is finite free of rank $wB$ by power series division. Its fraction fields have the full group
\begin{equation}\label{eq:charts:6}
\mathcal I=\{Z\longmapsto\alpha Z+e_{\rm Car}(\widetilde\pi b/n):
                 \alpha\in k^\times,\ b\in R\}.
\end{equation}
Indeed $X$ goes to $\alpha X$, so the source $g,\Delta$ are unchanged, and the $wB$ substitutions are distinct. They act on rows by $(x,y)\mapsto(\alpha x,bx+y)$. On primitive columns modulo $H$ take the corresponding inverse action, which gives the same orbits as the forward action. This describes the branches over $s=0$. To see that none is missing, over the fraction field with all labels adjoined the finite marking scheme at generic $j$ is just the primitive columns modulo $H$ on the displayed module. The generic automorphisms are $k^\times$, already accounted for. Each orbit therefore gives the fixed field of its stabilizer $I$ in \eqref{eq:charts:6}.

The integral closure in this factor is
\begin{equation}\label{eq:charts:7}
\mathcal O[[t]]^I=\mathcal O[[t_I]],\qquad
        t_I=\prod_{\sigma\in I}\sigma(t).
\end{equation}
Indeed the last power series is $t^{|I|}$ times a unit. The degree argument just used and normality give the equality and the integral closure assertion. The same proof works with coefficient field $K_n^{\mathrm{Car}}$. In particular the order upstairs is divided by $|I|$ to give the order on that branch, even when $p\mid |I|$.

For later reduction arguments we give the rest of the good model check. Normalize the projective $j$-line over $A_{(P)}$ in the marked function field. Normalization is finite, and may be checked after strict local étale base change and completion since these rings are excellent. On the finite $j$-line use the chart $\Delta=1$, with variable $g$ and $j=g^{q+1}$. Its level labels are finite étale by $P\nmid n$. The coordinate change group is $\mu_{W_q}$ acting by scaling, with the central constants already factored out on the labels. For smoothness of the completed local rings of the quotient, first split the étale labels over a strict completion. A stabilizer acts on the parameter $g$ at $g=0$ by roots of unity, and at $g\ne0$ the effective stabilizer is trivial. Invariants at zero are series in the power of $g$ of the effective stabilizer order. This finite normal chart has the correct generic function field.

At infinity \eqref{eq:charts:7} gives formally smooth branches. Hence the normalization is smooth proper at every $P\nmid n$. This argument uses no tame assumption on the cusp stabilizer or on $G_H$.

The action on $\mathrm{Car}[n]$ is the full $R^\times$. The elementary congruence $\mathrm{Car}_P(Y)\equiv Y^{|P|}\bmod P$ follows because commutation of its reduction with $\mathrm{Car}_T$ constrains the lowest power. Its lowest nonzero exponent $q^j$ has $j>0$ and $T^{q^j}\equiv T\bmod P$, so $j=\deg P$. The polynomial $\mathrm{Car}_{P^a}/\mathrm{Car}_{P^{a-1}}$ is then Eisenstein at $P$, with constant term $P$. A root of this quotient is killed by $P^a$ and not by $P^{a-1}$. Its annihilator is therefore $(P^a)$, so its cyclic module has $|P|^a$ elements and exhausts the roots of the separable $P^a$-division polynomial. The resulting extension is totally ramified at $P$ and the other prime-power fields are unramified there. This proves disjointness and the assertion by the Chinese remainder theorem.

A conjugation acting by $u_0\in R^\times$ on this torsion replaces $y$ by $u_0y$ in \eqref{eq:charts:5}. Thus closed cusps are orbits on primitive columns $(x,y)^t$ modulo $H$ under
\begin{equation}\label{eq:charts:8}
\begin{pmatrix}\alpha&b\\0&s_0\end{pmatrix},
       \qquad \alpha\in k^\times,\quad b\in R,\quad s_0\in R^\times .
\end{equation}
Their degrees are the numbers of geometric orbits \eqref{eq:charts:6} in them. In particular every cusp field is separable. The cusp of $(1,0)^t$ is $K$-rational, with parameter $s$ and $|I|=wB$. For $X_1$ the ideal of $y$ has a monic generator $\delta\mid n$ in the divisor notation $(y,n)=\delta$. With $y$ normalized, $x$ is a unit modulo $\delta$ up to $k^\times$, because a shear changes it by an arbitrary multiple of $\delta$. There is one choice at $\delta=1$. This gives
\begin{equation}\label{eq:charts:9}
\#\{\text{closed cusps of }X_1\}
             =1+\sum_{1\ne \delta\mid n}|(A/\delta)^\times|/w
             =1+|\mathcal S| .
\end{equation}
Multiplication by $n/\delta$ identifies the summands with the nonzero residue classes of the corresponding content. On $X_H$ take $G_H$-orbits on this list.

At a primitive marking column $l$ in \eqref{eq:charts:5}, define $|0|=0$ and use the reduced representative in $|x|$. Then on the splitting disc
\begin{equation}\label{eq:charts:10}
\operatorname{ord}_t U_c
       =wB^2-W_q\sum_{(x,y)l=c}|x| .
\end{equation}
To prove this, use the isogeny $u_J(Y)=Y\prod_{0\ne j\in J}(1-Y/j)$ of derivative one, with $J$ the points of labels pairing to zero. Its leading coefficient $a_J$ has order $-\sum_{0\ne j\in J}\operatorname{ord}_t(j)$. The target discriminant is $\Delta^B a_J^{-W_q}$ by the leading terms of the isogeny identity. The $t$-order of $u_J(t_{x,y})$ for $(x,y)l=c$ is the sum of the orders of the points pairing to $c$ minus the sum for nonzero points of $J$, by additivity of the labels. The two sums over $J$ cancel in the normalized product of the $W_q$-th power of this value and the target discriminant. Now $\operatorname{ord}_t\Delta=wB$. This proves \eqref{eq:charts:10}. Divide by \eqref{eq:charts:7} for orders downstairs when the function is invariant. At the standard cusp $\operatorname{ord}_\infty U_c=B-(q+1)|c|$.

For direct computation there is a shorter formula that includes both the ramification and the degree. Represent a closed cusp by $l=(x,\delta)^t$ with $\delta\mid n$, $m=n/\delta$, $D=|\delta|$. For $\delta\ne1$ take $x$ among unit classes modulo $\delta$ up to the image of $H$, and let $u_c$ be the reduced representative of $cx^{-1}\bmod \delta$. At $\delta=1$ take $x=u_c=0$. Define
\[
\begin{aligned}
 J_\delta&=\{h\in H:h\equiv\alpha\bmod \delta
                       \text{ for some }\alpha\in k^\times\},\\
 I_{\delta,H}&=D\,\epsilon_\delta\,|\{h\in J_\delta:h\equiv1\bmod m\}|,\qquad
 \epsilon_1=w,\quad \epsilon_\delta=1\ (\delta\ne1).
 \end{aligned}
\]
The stabilizer order is $I_{\delta,H}$ and the closed degree is $[(A/m)^\times:\operatorname{im}(J_\delta)]$, where the group at modulus 1 has order one. Indeed a stabilizing element of \eqref{eq:charts:6} requires $\delta=h\delta$ and $\alpha x+b\delta=h x$. Each eligible $h$ has $\epsilon_\delta$ choices of $\alpha$ and then $D$ choices of $b$. The primitive column makes the scalar $h$ unique for any stabilizer element. In \eqref{eq:charts:8} replacing the lower diagonal entry by $s_0$ changes the condition on $h$ to $s_0\equiv h\bmod m$, giving the degree by surjectivity of reduction.

The first row coordinate in the sum of \eqref{eq:charts:10} ranges through $u_c\bmod \delta$ with $D$ choices for the second. In addition to $u_c$ there are $w q^{j-\deg \delta}$ such polynomials of degree $j$ for $\deg \delta\le j<\deg n$. Therefore
\[
\sum_{(a,b)l=c}|a|=D|u_c|+\frac{B^2-D^2}{q+1},
 \qquad
 \operatorname{ord}_t U_c=wD^2-W_q D|u_c|.
\]
For a product invariant under $H$ sum these last numerators with their exponents before dividing by $I_{\delta,H}$. An individual label need not descend.

The cuspidal finiteness theorem \cite[Thm.~4.1]{Gc} applies to every congruence subgroup here. In fact the full rank of the rational unit lattice proved below also suffices for the finiteness of $C_{\rm div,H}$. The rational cusp rigidifies line bundles, so $J_H(K)$ is the group of degree-zero divisor classes over $K$. Removing the cusp set and using that cusp for the degree gives
\begin{equation}\label{eq:charts:11}
\operatorname{Pic}(Y_{H,K})=J_H(K)/C_{\rm div,H}.
\end{equation}
Since the kernel is finite, a torsion class in the quotient lifts to a torsion class. We will also use this elementary descent fact. A $K$-divisor principal over $\mathbb C_\infty$ is principal over $K$ by scalar extension of its degree-zero space of sections. For a divisor supported on cusps, integral geometric coefficients constant on the Galois orbits give a $K$-divisor by separability. At arbitrary closed points the possible purely inseparable multiplicity is a power of $p$, hence harmless when dividing a divisor by an integer prime to $p$.
\needspace{4\baselineskip}
\subsection{The two branches at a good prime}
Write $Q_P=|P|$, $B_P=\operatorname{diag}(P,1)$ and $g_b=\left(\begin{smallmatrix}1&b\\0&P\end{smallmatrix}\right)$. For functions, differentials and tree cochains a right stroke means pullback, including the derivative on differentials. Define
\begin{equation}\label{eq:charts:12}
S_P h=\sum_{b\bmod P} h|g_b,\qquad V_P h=h|B_P .
\end{equation}
Use a product in place of the sum for a multiplicative norm. These expressions are independent of the representatives for $A$-translation invariant input. Below, $V_P$ on distributions will mean the sum over inverse images under $\mathrm{Car}_P$. The two meanings agree on their Cauchy transforms.

For $P\nmid n$ let $Z_{H,P}$ parametrize the original pair and a line in $\phi[P]$. Write $\alpha:Z_{H,P}\to X_H$ for forgetting the line and $\beta:Z_{H,P}\to X_H$ for quotienting and transporting the marking by the inverse of the induced isomorphism on $n$-torsion. Use the normal proper curves. The source uniformization group is $\Gamma_H\cap\Gamma_0(P)$ for the distinguished line of $1/P$, and on its chart the maps are $z$ and $Pz$. Both maps exist over $K$. The diamond operator $D_P$ on points and its lift to this correspondence preserve the line. On the other branches the inclusion of lattices for $z\mapsto(z+b)/P$ sends the old label to $(Px,y-bx)$, whereas rescaling for $Pz$ sends it to $(x,Py)$. Thus only the former needs $D_P$. It follows that
\begin{equation}\label{eq:charts:13}
\mathsf T_P^*=\alpha_*\beta^*=S_P\rho_P+V_P,
 \qquad
 \mathsf T_{P,*}=\beta_*\alpha^*,\qquad
 \mathsf T_P^*=\rho_P\,\mathsf T_{P,*}\quad\text{on the Jacobian}.
\end{equation}
Composition in equations of operators acts first on the rightmost input. The last identity follows by passage to the complementary isogeny. It takes a pair of endpoints $(x,y)$ to $(y,D_Px)$ since the composite is multiplication by $P$. On divisors, pushforward by $D_P$ equals $\rho_P^{-1}$. These maps commute with all diamonds. On functions the left side of \eqref{eq:charts:13} is the pullback followed by norm, with divisor $\alpha_*\beta^*\operatorname{div}f$ including ramification. The generic branch product suffices to identify that norm.

The sum in \eqref{eq:charts:13} has level $\Gamma_H$. Separately $V_P$ and $S_P$ take invariant input to level $\Gamma_H\cap\Gamma_0(P)$ when $P\nmid n$. For the first this follows by conjugation, and for the second by subtraction in \eqref{eq:charts:13} with the inverse diamond. The raw sum $S_P^2$ again takes values on $\Gamma_H\cap\Gamma_0(P)$. Directly,
\begin{equation}\label{eq:charts:14}
S_P^2 h=\sum_{b\bmod P^2}h\Big|
                \begin{pmatrix}1&b\\0&P^2\end{pmatrix}.
\end{equation}
Right multiplication by the stated source subgroup permutes the branches with changes on the left in $\Gamma_H$ by invertibility of the new upper left entry modulo $P^2$. In particular \eqref{eq:charts:14} is a trace over the indicated triangular branches. It is not the square of the full correspondence \eqref{eq:charts:13}. For a form with a multiplier we use \eqref{eq:charts:12}--\eqref{eq:charts:14} on $\Omega$, where each summand transforms by its conjugated character on the conjugate group. No descent of the summands to $X_H$ is implicit.

For $P\mid n$, $S_P$ preserves $\Gamma_H$. Indeed for $\gamma=\left(\begin{smallmatrix}a&b_0\\c&d\end{smallmatrix}\right)$ choose $b'$ making $b_0+bd-(a+bc)b'$ divisible by $P$. The change on the left has upper left $a+bc$, lower left $Pc$, and determinant $\det\gamma$. The $b'$ permute the residues. This computation also shows commutation of the bad trace with every diamond. At any $P$, the map $V_P$ on input of modulus $m$ has target modulus $mP$ with marking subgroup the inverse image of the old one under reduction to $m$. If $P\nmid m$, one may also use the more precise target above. These are pullbacks of meromorphic objects, or analytic pullbacks of forms. Statements of level for cochains mean invariance. The good trace with its diamond and the bad trace can therefore be used without any projector on a character space of $G_H$.

In fact the second trace in \eqref{eq:charts:14} only requires one extra reference line at a good prime. Write $X=X_H(n)$ for this paragraph. Put $B=X$ when $P\mid n$, and $B=Z_{H,P}$ otherwise. On $B$ take the reference line $L_0$ in $\phi[P]$ to be $\ker(\lambda)[P]$ if $P\mid n$ and the chosen extra line otherwise, with $\lambda$ the quotient marking. For $j=1,2$ let $W_j$ over $B$ choose a cyclic $A/P^j$-submodule $L$ with $L[P]\ne L_0$. Let $a_j:W_j\to B$ forget $L$. Write $u:\phi\to\psi=\phi/L$ and $u^\vee:\psi\to\phi$ for the complementary isogeny with composite the $P^j$-action. The map $b_j:W_j\to X$ sends the pair to $\psi$ marked by $\lambda\circ u^\vee$ on $n$-torsion. This is primitive. Away from $P$ the complement is invertible on the relevant torsion. At $P\mid n$ its restriction to $\psi[P]$ has image $L[P]$ by the cyclic elementary divisors, and the marking is nonzero on that line. Surjectivity on the $P$-primary quotient follows by reduction and lifting over the local ring.

Use the normal compactifications of these moduli correspondences. On their charts $L$ is generated by the row $(1,b)$ at level $P^j$ relative to the line of $(0,1)$. There are $Q_P^j$ choices. The inclusion for $z\mapsto(z+b)/P^j$ sends rows to $(P^j x,y-bx)$, while the complement sends them to $(x,bx+P^j y)$. Its first coordinate is unchanged. Thus, for invariant inputs,
\[
S_P^j=(a_j)_* b_j^*\quad\text{from }X\text{ to }B .
\]
For the second trace the square refers to the raw sums on the chart. At a good prime the source and target of the map between spaces of forms differ. The same source group suffices directly because $P\mid c$ already makes $a+bc$ invertible modulo $P^j$ in the branch calculation. The maps on cochains use these same branch sums. For rational functions the trace is replaced by the norm. At a good prime, on the $Q_P$ transverse lines the transported marking of \eqref{eq:charts:13} is $P^{-1}$ times the raw marking, explaining the position of precisely one $\rho_P$.

At any $P$ write $H_j$ for the inverse image of $H$ at $nP^j$. The pullback $V_{P^j}$ is from $X_H(n)$ to $X_{H_j}(nP^j)$. Given a marking $\lambda'$ at the latter level, quotient by $\ker(\lambda')[P^j]$. To mark a target $n$-torsion point lift it to $t$ in the source $nP^j$-torsion and take $\lambda'(t)/P^j$ in $A/n$. Indeed $nt$ belongs to the kernel, so $\lambda'(t)\in P^j A/(nP^j)$, and the quotient is independent of the lift. Conversely a source point with marking in that ideal maps to $n$-torsion, proving surjectivity. The lattice rescaling gives $z\mapsto P^jz$ and a row of first entry $P^j x$ at the larger modulus gives first entry $x$ at the smaller one. This construction is over $K$ and works without coprimality. For $P\nmid n$ and $j=1$ the larger curve is precisely $Z_{H,P}$ by the Chinese remainder theorem. In this paragraph trace on differentials and norms of functions refer to maps of the indicated curves. The character comparison in \S\ref{polytraces} takes place upstairs and uses no normalization by any of these degrees.

For each prime-to-$p$ rational torsion class $x$ one has
\begin{equation}\label{eq:charts:15}
\mathsf T_P^*x=(\rho_P+Q_P)x,\qquad
       (\mathsf T_P^*\rho_P^{-1})x=(1+Q_P\rho_P^{-1})x .
\end{equation}
Here $1$ denotes the identity endomorphism. We verify the reduction argument to fix the direction of \eqref{eq:charts:15}. Use the smooth proper model of \S\ref{charts} and the relative Jacobian. Its endomorphisms extend by the Néron mapping property. In the residue field let $\Phi$ be $Q_P$-power Frobenius acting on geometric points. On the ordinary affine open with $j\ne0$ the lowest term of the reduced $P$-action has degree $Q_P$. Commutation with the $T$-action forces its index to be a multiple of $\deg P$, and the coefficient of degree $Q_P$ is generically nonzero by setting the leading rank-two coefficient to zero and the other coefficient to one in the polynomial identity for the $P$-action. This reduces to the Carlitz congruence of \S\ref{charts}.

Lift ordinary points and their level labels over a complete unramified ring, enlarging the field for the $P$-torsion. The roots of the $P$-action are integral, and reduce to $Q_P$ distinct roots each of multiplicity $Q_P$. Thus precisely one line specializes to zero. Its monic quotient reduces to the $Q_P$-power map and the target is $\Phi x$ on points. Each of the other $Q_P$ lines reduces bijectively onto the distinct roots, so the quotient is separable in reduction and its complementary isogeny is a scalar times the $Q_P$-power map. Indeed the monic product over a line is additive, and division in the two isogeny identities gives integral quotient coefficients and unit leading terms. The multiplicity at zero in the composite now gives the claim. Transport of the quotient marking in the composite gives $D_Px$. Each of these $Q_P$ targets therefore specializes to $\Phi^{-1}D_Px$. Differences of points of this open generate the geometric Jacobian by moving divisors. Specializing their lifted sums proves
\[
\mathsf T_{P,*}=\Phi+Q_P\Phi^{-1}(D_P)_*
\]
on the special Jacobian on geometric points. Rational points reduce to Frobenius-fixed points. Specialization on prime-to-$p$ torsion is injective by finite étaleness. This proves \eqref{eq:charts:15} by \eqref{eq:charts:13}, including at primes dividing the diamond group order.

For the notation in this paragraph allow modulus $1$, giving $\mathrm{GL}_2(A)$. Let $mP=n$ and let $\bar H$ be the image of $H$ at $m$. If $V_P h$ has level $\Gamma_H(n)$ and $h$ is invariant under integral translations, then $h$ has level $\Gamma_{\bar H}(m)$. To prove this, conjugate by $B_P$. The resulting group has lower left in $mA$, upper right in $PA$, and upper left in $H\bmod n$. It contains $\Gamma(n)$, all lower translations $u_{21}(mA)$ and every $\operatorname{diag}(1,d)$ for $d\in k^\times$. Here $u_{ij}(x)=1+xe_{ij}$. We adjoin $u_{12}(A)$.

If $P\nmid m$, use the Chinese remainder theorem modulo $n$ to obtain the full extra $\mathrm{SL}_2(A/P)$ from the upper and lower translations supported at $P$. At $m$ the diagonal image contains every allowed upper left entry and every constant determinant by lifting the appropriate diagonal modulo $n$ with upper right zero. Together with the upper translations this gives the required group. If $P\mid m$, any lift of a required diagonal differs from an available one by $\operatorname{diag}(1+x,(1+x)^{-1})$ with $x\in mA/nA$. Produce this diagonal by eliminating the off-diagonal entries of $u_{12}(1)u_{21}(x)$, using a lower translation in $mA/nA$ and an upper one. Elimination works because $1+x$ is a unit. The lower left of a general required matrix is in $mA/nA$ and its upper left is invertible, so the same elimination finishes the proof. This handles arbitrary subgroups of the principal units. Compatibility with diamonds under lowering follows because a lift with lower left in $nA$ conjugates to one with lower left in $mA$ and the same upper left.

For $P\nmid n$ the group generated by $\Gamma(n)$ and the translations $u_{12}(P^{-1}A)$ is dense in $\mathrm{SL}_2(F)$. For precision one can use just $u_{12}(n/P)$. The closure of $\Gamma(n)$ at the finite completion $K_P$ contains $K_0=\mathrm{SL}_2(\mathcal O_P)$ by elementary generation and density of $nA$ there. To see what the extra translation adds, take its elementary divisors. An integral change on both sides reduces it to $\operatorname{diag}(P^{-1},P)$ up to unit factors. The changes may be taken in $K_0$ by moving determinant units across the diagonal. Conjugation then gives all elementary matrices over $K_P$.

In using the global coset step with $\Gamma(n)$ take the generator $u_{12}(n/P)$. The group so generated is contained in the principal group of level $n$ over $A[1/P]$. Any member of that principal group can be matched at $P$ in its open $K_0$-coset by a word in the generators, leaving an element of $\Gamma(n)$. The group therefore contains the upper and lower elementary matrices with entries in $nA[1/P]$, dense in $F$ by polynomial approximation. The same proof applies to any multiple of $n$ prime to $P$.

Two consequences will be used. A differential spanning a line stable under such a dense subgroup with scalars in a fixed finite group of order prime to $p$ must vanish. The line and the scalar set persist in the closure by continuity at a nonzero value. The elementary matrices have order dividing $p$ and generate, so all scalars are one. Invariance under small translations forces the coefficient to be locally constant by the analytic identity principle. Small diagonal changes then multiply its value by $a^2$ for $a$ near 1, forcing zero. For alternating tree cochains the conclusion of invariance by $\mathrm{SL}_2(F)$ is constancy on each origin parity with opposite values on the two parities. Indeed this group is transitive on directed edges of each parity, by the lattice description and adjustment by unit determinants in the edge stabilizer. A further Fourier deletion at any other prime kills this parity cochain. We will keep that deletion when needed.
\needspace{4\baselineskip}
\subsection{Ideal changes of the period lattice}\label{idealchanges}
For fractional ideals $I,J$ set $L=JI^{-1}$ and use the period lattice $Iz+J$ with sublattice $\mathfrak n Iz+J$. Here the letter $J$ in $(I,J)$ is an ideal. Families of functions, cochains or relative differentials at level $\mathfrak n$ are indexed by all these charts. They obey pullback under every rational change of basis identifying the two lattices with their flags. In particular they are invariant by translations in $L$ and by constant homotheties of the variable. The geometric data are one object per determinant class. Indeed flags of a given type are conjugate by \eqref{eq:components:3}, and two lattices are isomorphic exactly for equal determinant classes.
We normalize each rank-one ideal isogeny to be monic. If the source is rescaled by $c$, its kernel $V$ becomes $cV$, and the monic polynomials satisfy $f_{cV}(cX)=c^{|V|}f_V(X)$. Thus for the $P$-isogeny the target scales by $c^{|P|}$, also for nonprincipal $P$.

For an ideal $D$ write $I/D=D^{-1}I$, and abbreviate $u(b)z=z+b$. For a prime $P$ define
\[
\begin{aligned}
 (Z_P f)_{I,J}&=f_{I/P,J/P},\\
 (U_P f)_{I,J}&=\sum_{b\in L/PL}u(b)^* f_{I,PJ},\\
 (V_D f)_{I,J}&= f_{DI,J}.
\end{aligned}
\]
For functions under multiplication use products for sums. The geometric correspondence taking quotients by $P$-lines, acting by pullback from the targets and norm to the source, is
\[
T_P=Z_P(U_P+V_P)\qquad (P\nmid\mathfrak n).
\]
In fact the line giving the second branch enlarges $J$ to $J/P$. Each other enlargement is $(I/P,J)u(b)$ on rows, $b\in L/PL$. This also explains the action on a function defining a principal divisor, by taking the product at the generic point. There is no generator of $P$ in these formulas. The central operation $Z_P$ is induced by the quotient by the entire $P$-torsion, with inverse a similar ideal-class isomorphism. Its square-class effect on the determinant cannot in general be suppressed.

The operator $V_D$ takes level $\mathfrak a$ to level $\mathfrak aD$. For $P\mid\mathfrak a$, $U_P$ preserves level, and lowers it to $\mathfrak a/P$ when $P^2\mid\mathfrak a$. Indeed the lattices $(I,PJ)u(b)$ are the index-$P$ sublattices transverse modulo $P$ to the distinguished line. Their marked sublattices are all $\mathfrak a I\oplus PJ=P Y_{\mathfrak a/P}$. This description proves the assertions under arbitrary flag changes. On translation-invariant families $U_P V_P=|P|Z_P^{-1}$. The two types commute at distinct primes, using the bijection $DL/PDL\to L/PL$ for integral $D$ prime to $P$, and the $U$'s commute by the Chinese remainder theorem. Central operations commute with both.

Two group facts will be used repeatedly.

If a family of level $\mathfrak a$ is invariant by $D^{-1}L$-translations in each chart, $D\mid\mathfrak a$, it is $V_D$ of a family of level $\mathfrak a/D$. For a single $P$ change the chart to $(PI,J)$. In the new lattice the lower group has the lower entry at level $\mathfrak a/P$ and the upper entry divisible by $P$ in local coordinates. The additional upper translations generate the desired group together with this subgroup. Modulo $P$ this is upper elimination when $P\mid\mathfrak a/P$, and otherwise follows by upper and lower elementary matrices and the allowed determinants. The reduction kernel is already present. For a change between two charts one first matches the original pair of flags by a lattice isomorphism, available by Steinitz classification and flag transitivity. The remaining change is an automorphism just treated. Iterate over $D$.

If $P\nmid\mathfrak a$, adjoining $P^{-1}L$-translations to the determinant-one group of level $\mathfrak a$ generates a subgroup dense in $\mathrm{SL}_2(F)$. At $P$ the initial closure is the integral vertex group, in a basis of the completed lattice. Together with an upper entry of valuation $-1$ it generates the full local group, by elementary matrices and diagonal conjugation. Globally the generated group is the determinant-one group integral in the prescribed lattice and flag away from $P,\infty$. Indeed a member can be matched at $P$ in its open vertex-group coset, leaving an old member. Upper and lower elementary entries with the original constraints away from $P$ are dense at infinity by Riemann--Roch, allowing arbitrarily large poles at $P$. This proves the claim. An invariant alternating cochain is then constant by origin parity, with opposite signs on the two parities, since the special linear group is transitive on oriented edges of either origin parity. An invariant analytic differential vanishes. Small translations force its coefficient to be constant locally by the identity principle, and diagonal elements near one force that constant to be zero.

\begin{lemma}\label{result:idealchanges:1}
Choose a prime-to-$p$ torsion point over $H_A$ and take all its $K$-conjugates, one on each component. For this tuple $x$, at every $P\nmid\mathfrak n$ one has
\[
T_P x=|P|x+Z_P x,\qquad
                (U_P+V_P)x=x+|P|Z_P^{-1}x .
\]
The second equality denotes the corresponding normalized sum. The two summands individually need not act on the same level.
\end{lemma}

\begin{proof}
Use smooth good reduction outside the level \cite[\S4]{BBN}. This input can also be obtained from the smooth full marking in \cite[Cor.~9.2]{vdH}. Choose a principal refinement prime to $P$ and pass to a strictly henselian completed unramified base so that the components split. In the interior the coarse stabilizers are tame. At a chosen cusp of the split full cover work in its completed local factor, a power series ring over the base. The decomposition stabilizer acts on this factor, and we divide out the common scalar kernel. For this effective stabilizer of order $b$, the product of the translates of the parameter reduces to a series of order $b$. The upstairs ring is finite free of rank $b$ over the power series ring in this product by Weierstrass division. The latter ring is normal and has fraction field the invariant field by the degree, so it is the invariant ring. This verifies smoothness also at the wild quotient. The same argument after residue field extension gives the expected quotient on the special fiber when the special action is faithful, as it is here modulo the common scalar kernel by the marking on a generic interior point. Component labels specialize compatibly via the rank-one determinant.

Write $N=|P|$, $\Phi$ for arithmetic $N$-power Frobenius on the points of the special fiber, and $Z$ for the geometric isomorphism by the full $P$-kernel. For the correspondence \emph{pushing points from the source to the targets}, specialization on degree-zero classes is
\[
\Phi+N Z\Phi^{-1}.
\]
Indeed at an ordinary interior point with no extra automorphisms, lift to a Drinfeld module of generic $A$-characteristic with good reduction, lifting the prime-to-$P$ marking as well. The finite flat $P$-kernel has rank $N^2$ and in the ordinary fiber has $N$ geometric points, each of multiplicity $N$ \cite[\S2B, \S5]{Drinfeld}. There are only finitely many supersingular points \cite[\S4, (4.1)--(4.2)]{BBN}. The kernel of reduction on the lifted division points is a line over $k_P$. Its monic isogeny reduces to $X^N$. Each other line reduces bijectively onto the distinct points and has separable quotient isogeny. The complementary isogeny to the full ideal quotient then reduces to a scalar times $X^N$. These assertions follow as well by factoring the monic polynomial of the full kernel, using monic division and unit leading coefficients. The markings transport by the same isogenies. This gives the displayed multiplicities. Such differences generate the geometric Jacobian by moving divisors. The correspondence extends on Jacobians by good reduction and the Néron mapping property, so this calculation suffices.

On reversing the correspondence, a line quotient is completed by its complementary line to $Z$. Thus the transpose on points is $Z^{-1}\Phi+N\Phi^{-1}$, with $Z$ and $\Phi$ commuting on the whole moduli scheme. The tuple of reductions is Frobenius-equivariant, even when the chosen component alone is moved. Consequently the result on this tuple is $Z^{-1}x+Nx$ on points, which is $Z_P x+Nx$ with $Z_P$ the pullback. Injectivity of reduction on prime-to-$p$ torsion proves the lemma.
\end{proof}

\needspace{4\baselineskip}
\subsection{Carlitz and Hayes coordinates}\label{coordinates}
We prove the moment estimate needed later, including its nilpotent part. This also gives a single proof for the case of integral moments over $A$.

Put
\[
v(x)=e_{\rm Car}(\widetilde\pi x),\qquad
 \mathcal V=v(F/A),\qquad
 L=F(\lambda_0),\quad \lambda_0=v(1/T),\quad\lambda_0^w=-T .
\]
Here $v(x)$ denotes a boundary value, separate from the meromorphic root of Theorem~\ref{result:characters:1}. The exponential is onto, is additive with derivative one in its argument and has kernel $\widetilde\pi A$. To choose $\widetilde\pi\in L$ of norm $q^{q/w}$, apply the local Carlitz logarithm at a nonzero $T$-torsion root and multiply by $T$, or use the Carlitz product \cite[(8.1.7)]{Gd}. The product for the exponential gives the isometry on arguments of norm below $|\widetilde\pi|$. In particular for $x=\sum_{i\ge1}x_iT^{-i}$ we have
\begin{equation}\label{eq:coordinates:1}
\mathcal V\subset L,\quad |v(x)|\le q^{1/w},\qquad
 \mathrm{Car}_{T^j}(v(x))/\lambda_0\equiv x_{j+1}\pmod{\mathfrak m_L}.
\end{equation}
The map $X$ identifies the quotient by $A$-translations with the affine line and takes $\Omega$ onto the complement of $\mathcal V$. For analytic descent one may exhaust the $z$-line by discs of radii strictly between successive powers of $q$. On each the exponential product has a unique dominant term on the boundary of degree the number of translations preserving the disc. Weierstrass division and the derivative give a finite étale map onto a disc. The fibers are the translation orbits there, so descent of functions, meromorphic functions and differentials on subdomains follows by the finite flat equalizer. This uses no averaging. The image radii tend to infinity. Products \eqref{eq:charts:1} converge locally uniformly on the complement of $\mathcal V$ for bounded $Y$. Indeed on a set separated from $\mathcal V$ the distance of $z$ to $F$ is bounded below by the exponential isometry at small differences. The product, after translating $az$ to minimize its norm modulo $A$, gives $|X(az)|\ge|\widetilde\pi|\inf_{b\in A}|az-b|$, which tends uniformly to infinity with $|a|$.

The continuous derivation $\partial=d/dT$ on $L$ is bounded, as is seen in the parameter $1/\lambda_0$ by $\lambda_0^w=-T$. Write $\dot v=\partial v$ and $v_a=\mathrm{Car}_a(v)$. For a finitely additive $\mathbb F_p$-valued distribution on clopen sets of $\mathcal V$ put
\begin{equation}\label{eq:coordinates:2}
m_i=\int v^i\,d\mu,\qquad b_i=\int\dot v\,v^i\,d\mu,\qquad
 \omega_\mu=\int\frac{dX}{X-v}\,d\mu .
\end{equation}
Use uniform step approximation for every continuous integrand, with the supremum norm bound. The high $q$-powers of the normalized polynomials in \eqref{eq:coordinates:1} converge uniformly to digit functions. Polynomial interpolation in finitely many digits thus proves moment uniqueness. In particular $\omega_\mu$ determines $\mu$ by expansion at infinity. The construction gives analytic functions off $\mathcal V$ by uniform approximation on separated domains.

For monic $a$ let $S_a$ be pushforward by $\mathrm{Car}_a$ and let $V_a$ be the inverse-image sum, so
\begin{equation}\label{eq:coordinates:3}
\int h\,dS_a\mu=\int h(\mathrm{Car}_a(v))\,d\mu,\qquad
  \int h\,dV_a\nu=\int\sum_{\mathrm{Car}_a(v)=y}h(v)\,d\nu(y).
\end{equation}
Consider multiplication by $a$ on $F/A$. Over each member of a clopen cover the map has $|a|$ disjoint sections. Thus $V_a$ is injective and $S_P V_P=|P|=0$ in characteristic $p$. Operators of the same type commute, and $S_P V_D=V_D S_P$ for $P\nmid D$ by bijection on fibers. Differentiating the product of $\mathrm{Car}_P(X)-y$ over its roots gives
\begin{equation}\label{eq:coordinates:4}
\begin{aligned}
  \sum_{\mathrm{Car}_P(v)=y}\frac{1}{X-v}
       &=\frac{P}{\mathrm{Car}_P(X)-y},\\
  \sum_{\mathrm{Car}_P(v)=y}\frac{\dot v}{X-v}
       &=\frac{\dot y-(\partial \mathrm{Car}_P)(X)}{\mathrm{Car}_P(X)-y}.
 \end{aligned}
\end{equation}
The partial derivative on the right differentiates only the coefficients. In particular $V_P$ in \eqref{eq:coordinates:3} gives $B_P^*$ on forms. For $g_b$ of \eqref{eq:charts:12}, $X(g_bz)$ runs through the roots of $\mathrm{Car}_P(Y)=X$, each with derivative $1/P$ in $X$. The first product identity with the variables interchanged gives precisely $S_P$ of \eqref{eq:charts:12}. Equalities hold on $\Omega$, without level conditions. Call the distribution integral if both sequences in \eqref{eq:coordinates:2} belong to $A$. Equations \eqref{eq:coordinates:4} and the chain rule show that both operations preserve integrality.
Fix a sign at infinity. For each fractional ideal $L$ choose a period scalar $\rho_L$ such that the rank-one module $\phi^L$ of the lattice $\rho_LL$ is sign-normalized. Write
\[
X_L(z)=\rho_L e_L(z),\quad u=X_L^{-1},\qquad
 V_L=X_L(F)\simeq F/L.
\]
The rank-one facts used here are Hayes reciprocity \cite{Hayes,BL}. The coefficients are in the normalizing field $\mathcal F^+$, finite abelian over $K$ and unramified at every finite prime, with good reduction everywhere finite. For an integral ideal $B$ the monic isogeny $\phi^L_B$ has roots $X_L(B^{-1}L/L)$. Its linear coefficient $\lambda_B^L$ has finite divisor $B\mathcal O_{\mathcal F^+}$. The target is $(\phi^L)^{\sigma_B}$, with $\sigma_P$ arithmetic Frobenius at $P$, and a possible period scalar for $B^{-1}L$ is $\lambda_B^L\rho_L$. The isogeny at $P$ reduces to $X^{|P|}$ at every place above $P$. Indeed monic ideal isogenies compose with the indicated change of the source, the $P$-division points reduce to zero by height one, and away from $P$ the kernel is étale. The valuation one of the linear coefficient follows also by composing up to a positive principal power of $P$ and using the Frobenius action on the coefficients at each place over $P$. All scalars giving a sign-normalized module for the same ideal differ by $\mathbb F_Q^\times$, by comparing leading coefficients of positive elements of consecutive large pole orders.

Each $\rho_L$ lies in a finite separable local extension of $F$. Compare one nonzero leading coefficient with that of the module attached to the unscaled $L$, whose exponential product is over $F$. The exponent is $q^{\deg a}-1$. Thus $V_L$ is a compact subset of a local field. The exponential gives the analytic quotient of $\Omega$ by $L$ as the affine $X_L$-line minus $V_L$. To see the descent of functions, on a large closed disc with radius between consecutive lattice lengths the product has one dominant term on the circle of degree the number of lattice points in the disc. Weierstrass division gives a finite flat map to the image disc, étale by the nonzero derivative. Its fibers are the orbits of those translations. Passing to increasing discs proves both surjectivity and the quotient assertion by flat descent, including for meromorphic functions. Pullback of a relative differential uses $dX_L=\rho_L\,dz$.

At $(I,J)$ let $L=JI^{-1}$ as before. For $x\in I-\{0\}$ put $D_x=(x)I^{-1}$. Then
\begin{equation}\label{eq:coordinates:5}
X_J(xz)=f_x(X_L(z)),\qquad
       f_x=c_x\phi^L_{D_x},\qquad c_x\in\mathbb F_Q^\times.
\end{equation}
The kernels agree by $x^{-1}J=D_x^{-1}L$, and the ratio of the linear coefficients is $\rho_J x/(\rho_L\lambda_{D_x}^L)$. Both descriptions of the target are sign-normalized, proving the assertion about $c_x$. This finite scalar is retained. Changing $J$ to $J/P$ and $L$ to $L/P$ by the monic choices and homothety rule of \S\ref{idealchanges} changes the polynomials to $f_x^{\sigma_P}$. Indeed
\[
f'_x\phi_P^L=\phi_P^J f_x
\]
by the lattice exponentials, so the leading scalar becomes $c_x^{|P|}$, and the monic parts transform by reciprocity. This is a formula for the whole diagram, including nonprincipal $P$.

In the normalization $\rho_J(Iz+J)$ the second exponential, after the rank-one exponential, is
\begin{equation}\label{eq:coordinates:6}
E_X(Y)=Y\prod_{x\in I-\{0\}}\big(1-Y/f_x(X)\big),
                  \qquad X=X_L(z).
\end{equation}
The product is additive by grouping finite $\mathbb F_q$-spaces and passing to the limit. Its analytic convergence on compact subsets off $V_L$ follows from the lattice product. In fact $|e_J(xz)|\ge\operatorname{dist}(xz,J)\ge |x|\operatorname{dist}(z,F)$ by translating a closest lattice point to zero. On a compact set separated from $V_L$, the last distance is bounded below, by the local isometry of $e_L$ near zero. Formally $1/f_x(X)$ starts at $u^{|D_x|}$ with unit leading coefficient and is integral at every finite place. Only finitely many terms affect any fixed coefficient.

The two pieces of the moduli problem are given by the rank-two coefficients $\Phi_a$ and the polynomial of the distinguished subgroup. They are obtained by
\begin{equation}\label{eq:coordinates:7}
\Phi_a E_X=E_X\phi^J_a,\qquad
        \prod_{v\in\phi^J[\mathfrak n]}(Y-E_X(v)).
\end{equation}
For the second formula the enlarged lattice is $I\oplus\mathfrak n^{-1}J$. For the first, comparison of additive coefficients works recursively because $E_X$ has derivative one. The subgroup coefficients are symmetric in the roots of an integral monic polynomial. Thus all coefficients in \eqref{eq:coordinates:7} lie in $\mathcal O_{\mathcal F^+}[[u]]$, including at primes of the level. The analytic identities imply the formal ones by convergence near $u=0$. Conversely all functions on the coarse moduli curve are rational expressions in these data in a chosen frame. One justification is to present the framed functor by the coefficients for finitely many generators of $A$ and the monic polynomial of the cyclic subgroup. In generic characteristic the latter is a finite étale subgroup, determined scheme-theoretically by this polynomial. Requiring the algebra relations, the rank, containment in the division kernel, stability and cyclicity gives a locally closed presentation (cyclicity can be tested after étale labeling). The frame changes are scalar, and pulling a rational function back from the quotient gives a rational expression on this presentation. On the open the quotient by the grading of the coefficients can also be formed on the chart with a leading coefficient inverted. Its coordinate ring consists of homogeneous degree-zero expressions. This description avoids any two-generator assumption for the function field.

Two consequences will be important. First an $H_A$-rational function in its conjugate tuple has expansion in the fraction field of $\mathcal O_{\mathcal F^+}[[u]]$ and coefficients in $\mathcal F^+$. The full tuple is a rational function on the canonical $K$-scheme by descent. Its $\sigma_P$-conjugate expansion is the chart $(I,J/P)$ with the monic choices of \S\ref{coordinates}, by \eqref{eq:coordinates:5}--\eqref{eq:coordinates:7}. In particular every embedding over $K$ is accounted for by composing these changes, since finite-prime Frobenius elements generate $\operatorname{Gal}(\mathcal F^+/K)$. Arbitrary sign-normalized frames are handled by rescaling $X$ by a constant in $\mathbb F_Q^\times$. Without period normalizations the exponential and the subgroup polynomial use lattices defined over $F$ directly. This gives the local equivariance used in Proposition~\ref{result:commonroot:2}.

Second, for any finite coefficient extension and any finite place, write $\mathcal O_v$ for its completed valuation ring, $\varpi$ for a uniformizer and $\mathcal R_v=\mathcal O_v[[u]]$. In this ring the top coefficient of $\Phi_a$, $a\notin\mathbb F_q$, has no height-one factor other than $u$ and possibly $\varpi$. To verify it, a different such factor is distinguished by Weierstrass preparation, with a root $u_0$ of strictly positive valuation and $u_0\ne0$. At $X=u_0^{-1}$ all $|f_x(X)|_v=|X|_v^{|D_x|}$. These values form a discrete rank-one $A$-lattice for $\phi^J$ by \eqref{eq:coordinates:5}, with no nonzero label mapped to zero. The product \eqref{eq:coordinates:6} specializes and the top coefficient cannot vanish. Indeed the inverse image of this lattice under $\phi^J_a$ modulo the lattice has $q^{2\deg a}$ elements, by its index under $a$ and the rank-one kernel. Their distinct images under \eqref{eq:coordinates:6} are roots of the specialization of $\Phi_a$ by \eqref{eq:coordinates:7}, and the linear coefficient is $a\ne0$. This proves the assertion without inverting a level prime. In particular for $e=\deg a$ the modular function
\[
j_a=\Phi_{a,e}^{\,q^e+1}/\Phi_{a,2e}
\]
has no horizontal pole there. Its poles on the curve are exactly the cusps, since at each rank-one degeneration the coefficient of index $e$ is nonzero and the top one vanishes. Here the indices are powers of $\tau(X)=X^q$. The cusp assertion follows on a full marking from the generalized Drinfeld module, or by \eqref{eq:coordinates:6} in a chart at the underlying level-one cusp.

A distribution below is a finitely additive $\mathbb F_p$-valued function on the clopen subsets of $V_L$. Integration of continuous functions is by uniform approximation by step functions. The integral is bounded by the supremum norm. Polynomial moments determine the distribution. Indeed on a compact subset of a local field, after rescaling into its valuation ring, large powers of the residue cardinality recover the first digit uniformly. Subtract this digit and divide by a uniformizer to recover the next, iterating in the closure of the polynomial algebra. Interpolation on finitely many digits gives all locally constant functions.

Fix a separating $t\in A$ and put $\partial t=1$, extending the derivation over finite separable fields and their completions. It is bounded on every fixed finite separable local extension of $F$ by the Laurent rule. Write $\dot v=\partial v$ and
\[
m_i(\mu)=\int v^i\,d\mu,\qquad b_i(\mu)=\int v^i\dot v\,d\mu,\qquad
 \omega_\mu=\int \frac{dX}{X-v}\,d\mu .
\]
\begin{lemma}\label{result:coordinates:1}
Let $f$ be an $H_A$-rational function on a component with orders divisible by $p$ at all interior closed points. In each chart of its conjugate tuple there is a unique distribution satisfying
\begin{equation}\label{eq:coordinates:8}
d_X\log f=\omega_\mu,\qquad
  \partial|_X\log f=\text{constant}-\sum_{i\ge0}b_i(\mu)X^{-i-1}.
\end{equation}
Here $d_X$ is relative, and $\partial|_X$ differentiates coefficients. The $m_i$ and $b_i$ belong to $\mathcal F^+$. At every finite $P$ all $m_i$ are integral and so are all $b_i$ if $t$ is chosen to have valuation one at $P$. For every fixed list $j_1,\ldots,j_a\ge0$ the values
\begin{equation}\label{eq:coordinates:9}
\int\prod_{i=1}^a\phi^L_{c_i}(v)^{q^{j_i}}\,d\mu,
                       \qquad c_i\in A ,
\end{equation}
belong to a finite-dimensional $\mathbb F_q$-subspace of $\mathcal F^+$ depending on the list.
\end{lemma}

\begin{proof}
We work with closed-point valuations over a fixed finite separable local field so that both derivatives remain defined. In the $X$-line delete finitely many disjoint open discs of radius $\delta$ centered on $V_L$ covering it, and let $\delta$ tend to zero. Choose the field to contain the period scalars and the expansion data, enlarging it if necessary for the lattice presentation. The meromorphic function on the remaining rational domain is over that field by \eqref{eq:coordinates:5}--\eqref{eq:coordinates:7}. At each finite closed point its order is divisible by $p$. Restriction of the valuation to the global function field is trivial or a positive multiple of a closed-point valuation by properness. The latter is in the interior because $j_a$ has no pole off $V_L$ at a finite $X$. Remove these orders with a rational $p$-th power by taking the signed product of the defining monic polynomials, which are local generators also for inseparable closed points. Correct the order at infinity by a power of a factor $X-v_0$ with $v_0\in V_L$.

Approximate the remaining unit on this rational domain by a rational unit with arbitrarily small relative error. This uses the dense algebra generated by the scaled reciprocals of $X-v_i$ at the disc centers. Move every zero and pole in the deleted discs to the corresponding center. After normalization by the leading power and scalar at infinity, the change on $|X|\ge R>\max(1,\sup|V_L|)$ is bounded in relative norm by $\delta/R$, by comparing $(1-a/X)/(1-v_i/X)$. The error series and its inverse tend coefficientwise to one in the fixed local field. Its coefficientwise derivative tends to zero by boundedness there. The removed $p$-th powers have both logarithmic derivatives zero. The signed multiplicities at the centers, including the restored factor at infinity, give finite distributions modulo $p$. A subsequence converges on every cylinder by the diagonal argument. Relative and coefficientwise logarithmic differentiation give \eqref{eq:coordinates:8}, first on the outer annulus and then for the relative form by analytic continuation. Moment uniqueness makes the distribution independent of choices. This proves the asserted field of coefficients by \S\ref{coordinates}.

At a finite place over $P$, the ring $\mathcal R_v$ is factorial. At a height-one prime other than $(\varpi),(u)$ the valuation argument applies by \S\ref{coordinates}, so
\[
f=\varpi^\alpha u^\beta \mathcal J_0^p U_0,\qquad
           \mathcal J_0\in\operatorname{Frac}(\mathcal R_v)^\times,\quad
           U_0\in\mathcal R_v^\times .
\]
Since $\mathcal F^+/K$ is unramified here and $t$ is a local parameter, $\partial$ preserves $\mathcal O_v$. The derivatives of $\mathcal J_0^p$ are zero, and the vertical factor has only a constant coefficientwise logarithmic derivative. This proves both integrality assertions.

The moments \eqref{eq:coordinates:9} are integral at the finite places by good reduction. At every infinite embedding, their conjugates are integrals of the corresponding products in a conjugate chart by \S\ref{coordinates} and uniqueness in \eqref{eq:coordinates:8}. The values of all the $\phi_{c_i}$ on the rank-one boundary stay in that compact boundary, since the action is multiplication on the argument in $F/L$. Each fixed product therefore has a bound independent of the $c_i$, at every infinite place. Riemann--Roch proves the finite-dimensional assertion.
\end{proof}

\needspace{4\baselineskip}
\subsection{Finite shifts and reduction at a prime}\label{shifts}
The two conditions on a distribution will be denoted by (F) and (I). The first bounds the spaces generated by the shifted moments, the second makes the reductions of the ordinary and mixed moments simultaneous. We begin with the Carlitz coordinate.
Let $E_{\rm mom}/K$ be finite separable in $\mathbb C_\infty$. We require the following bounds.

(F) All $m_i$ are in $E_{\rm mom}$. For every fixed $h\ge0$ the products $\int\prod_{i=1}^h v_{a_i}\,d\mu$, as the $a_i$ range independently over $A$, lie in a single finite-dimensional $k$-subspace of $E_{\rm mom}$ depending on $h$.

(I) All $m_i,b_i$ lie in $E_{\rm mom}$. Outside a single finite set of primes $P$, for every $i\ge0$ and every place of $E_{\rm mom}$ over $P$, both are integral there.

Under (F) and (I), for every prime outside a fixed finite set splitting completely in a fixed finite Galois extension containing $E_{\rm mom}$,
\begin{equation}\label{eq:shifts:1}
(1-S_P)\mu\in\operatorname{im}V_P,\qquad S_P^2\mu=S_P\mu .
\end{equation}
If $\mu$ is integral over $A$ these assertions hold at every $P$, with integral preimage. In either case $\omega_\mu-S_P\omega_\mu$ is invariant under $P^{-1}A$-translations.

For the integral case (F) follows because products have integral coefficients and norm at most $q^{h/w}$, hence are polynomials of bounded degree. For general $E_{\rm mom}$ a fixed pole divisor for each length suffices by the finite-dimensionality of sections on a proper curve over a finite field. This requires control of every place above infinity.

Choose a $K$-basis of $E_{\rm mom}$. Let $\mathsf M_F(Y)$ be the matrix of columns of its $q$-th powers in that basis, replacing $T$ by $Y$. It is invertible over $k(Y)$ by linear disjointness from $K^{1/q}$. For a product of fixed length $h$ write its coordinate column $\mathbf F(Y)$ with coefficients in $k$-multilinear forms on $A^h$, after choosing a common scalar denominator. This is possible by (F). The same construction works with fixed multiples in individual arguments. The commuting operators $t_i$ replace argument $i$ by $T$ times itself. The relation $v_{Ta}=Tv_a+v_a^q$ and the prime-field weights give
\begin{equation}\label{eq:shifts:2}
\prod_{i=1}^h(t_i-Y)\mathbf F(Y)=\mathsf M_F(Y)\mathbf F(Y^q).
\end{equation}
On the right substitution acts on $Y$ alone, since the coordinate functions of each tuple have coefficients in $k$.

The $k[t_1,\ldots,t_h]$-module $W_h$ generated by the numerator coefficients is finite-dimensional over $k$. It is finitely generated over this polynomial ring. At a prime of its support the fiber is nonzero by Nakayama. Apply a linear functional on that fiber giving a nonzero rational column $\mathbf f(Y)$, possible by the choice of generators. Write $x_i$ for the shift images in the residue field. If some $x_i$ is transcendental over $k$, no fixed scalar denominator and no pole of $\mathsf M_F$ or $\mathsf M_F^{-1}$ interferes at any of $x_i,x_i^q,\ldots$. Equation \eqref{eq:shifts:2} first forces $\mathbf f(x_i^q)=0$ and then gives infinitely many distinct zeros. This is impossible. Thus all $x_i$ are algebraic. The support is zero-dimensional, so the finite type algebra modulo the annihilator is Artinian and finite-dimensional over $k$.

The total derivative in one argument satisfies
\[
\partial v_{Ta}=v_a+T\partial v_a,\qquad
  \partial v_a=-\sum_{l\ge0}T^{-l-1}v_{T^l a}.
\]
The last identity follows by iteration and uniform boundedness on $\mathcal V$. After integration the resulting differentiated column is
\begin{equation}\label{eq:shifts:3}
\mathbf G_i(Y)=(t_i-Y)^{-1}\mathbf F(Y).
\end{equation}
Indeed the series is the expansion at infinity of this resolvent on the finite space just proved. Recombining the coordinates at $Y=T$ gives the integral in $\mathbb C_\infty$. In particular all mixed moments belong to the same $E_{\rm mom}$. A finite exceptional set for each individual resolvent would not imply (I).

At a prime $P$ suppose the chosen basis is an $A_{(P)}$-basis of $\mathcal O_{E_{\rm mom},(P)}$, $\mathsf M_F,\mathsf M_F^{-1}$ are regular, the two sequences are integral at every place over $P$, and all $m_i$ belong to $P\mathcal O_{E_{\rm mom},(P)}$, with $\mathcal O_{E_{\rm mom},(P)}$ the integral closure of $A_{(P)}$. We claim
\begin{equation}\label{eq:shifts:4}
\int \prod_{i=1}^{r_0} v_{a_i}
       \prod_{j=1}^s v_{P b_j}\,d\mu=0
          \quad\text{if } r_0<w\deg P .
\end{equation}
Take a counterexample minimizing the number $r_0$ of unrestricted multiplicities, then $s$. Write $h=r_0+s$. The mass case is excluded by $\mathbb F_p\cap P\mathcal O_{E_{\rm mom},(P)}=0$. For this product the column $\mathbf F$ is divisible by $P(Y)$ locally. So is every differentiated column for a last argument, since
\begin{equation}\label{eq:shifts:5}
\partial(\mathrm{Car}_P(v_b))=(\partial \mathrm{Car}_P)(v_b)+P\partial v_b,\qquad
 \partial v_b=(\partial \mathrm{Car}_b)(v)+b\dot v .
\end{equation}
Ordinary divisibility applies to the first term, and mixed integrality applies to $P\partial v_b$, including $Pb\dot v$. Because the evaluation functionals separate the forms, we can select a dual basis from them. The divisibilities for tuples therefore hold for coefficients in the finite space. Thus
\begin{equation}\label{eq:shifts:6}
\mathbf F/P=(t_i-Y)(\mathbf G_i/P)
\end{equation}
is regular on both sides at every root of $P$ for each last argument $i$. Division precedes evaluation at an operator.

Extend scalars of the shift space to $\kappa=\overline{\mathbb F}_q$. First project to a nonzero primary part for the symmetric ring $\kappa[t_1,\ldots,t_h]^{\mathfrak S_h}$ acting on the coefficient generators. More precisely, project the whole finite space by a symmetric idempotent with some coefficient surviving and write $R_0$ for the resulting local image of the symmetric ring, $\mathfrak m$ for its nilpotent maximal ideal, and $N$ for the $R_0$-span of the projected coefficients. The elementary symmetric polynomials modulo $\mathfrak m$ specify an unordered multiset of eigenvalues $x_1,\ldots,x_h$. Each element of $N$ is symmetric in the last $s$ multiplicities and vanishes when any $q$ of them coincide. For the original product the vanishing follows by replacing $v_{Pb}^q$ with $v_{TPb}-Tv_{Pb}$ and using minimality of $s$. The coefficients of $\prod_i(1+Zt_i)$ preserve this property by applying the same substitution $1+ZT$ in all arguments. In $q$ equal multiplicities all mixed terms cancel by the multinomial coefficients of a $q$-th power. This also proves preservation on extending the arguments by scalars. These operators generate the symmetric ring, so the primary projection preserves the property too.

For each root $\rho$ of $P$, let $m_\rho$ be its multiplicity among the shift eigenvalues. Apply any nonzero functional on $N/\mathfrak mN$ to the projected column. The resulting column is nonzero by generation and satisfies \eqref{eq:shifts:2} with scalar shifts in the symmetric product. Let $d_\rho$ be the minimum of its entry orders at $\rho$. Regular invertibility of $\mathsf M_F$ yields
\begin{equation}\label{eq:shifts:7}
d_\rho\ge1,\qquad m_\rho+d_\rho=q\,d_{\rho^q}.
\end{equation}
The Frobenius cycle of roots gives a unique rational solution for the $d_\rho$, since the homogeneous system has only zero as a solution. Thus the orders are the same for every nonzero functional. In the Taylor series of $\mathbf F/P$ at $\rho$ all entries below degree $j=d_\rho-1$ belong to $\mathfrak mN$ and the entries at degree $j$ generate $N$ over $R_0$. Otherwise a functional would detect an earlier term or kill every proposed leading generator. For the latter implication use Nakayama after reducing modulo $\mathfrak m$.

Now project to an ordered simultaneous generalized eigenspace with $eN\ne0$. Choose polynomials for the single-variable projectors by Chinese remaindering with one common nilpotence bound. Use the same polynomial in every argument assigned the same eigenvalue. For any group of last multiplicities with a common assigned eigenvalue this preserves symmetry and vanishing at $q$ equal arguments because we apply the same substitution in each argument. The projections in the other multiplicities commute with these tests.

Fix a last argument $i$ assigned $\rho$ and put $U=t_i-\rho$, $L_i=R_0[U]eN$. On this projection $U$ is nilpotent. Substitute $Y=\rho+U$ in \eqref{eq:shifts:6}, meaning application of the finitely many surviving Taylor terms to the coefficient vectors. It gives zero on the right. The low Taylor terms belong to $\mathfrak mL_i$, the degree-$j$ entries generate $eN$ before multiplying by $U^j$, and the higher terms belong to $U^{j+1}L_i$. Therefore
\begin{equation}\label{eq:shifts:8}
\begin{aligned}
 U^j eN&\subseteq U^{j+1}L_i+\mathfrak m L_i,\\
 U^j L_i&\subseteq U^{j+1}L_i+\mathfrak m L_i
                   \ \Longrightarrow\ U^j L_i\subseteq\mathfrak m L_i,\\
 L_i&=\sum_{a=0}^{j-1}U^a eN .
 \end{aligned}
\end{equation}
The second line follows by multiplying the first by successive powers of $U$, then iterating to nilpotence. For the third take the quotient by the displayed sum and use Nakayama. If $j=0$ the entire space $L_i$ would be zero, excluding this argument. Otherwise powers of $t_i$ reduce to exponents $<j$ applied to elements of $eN$. In this reduction the coefficient vectors again belong to $eN$. After operators in other multiplicities are applied the same identities hold by commutation, so one may successively reduce every argument of the group, with no further symmetry assumption on the intermediate shifted forms.

Let $s_\rho$ count its last multiplicities. Evaluate on monomials by starting with $1$ in these multiplicities and applying powers of the shifts. If $s_\rho>wj$, after reduction at least $q$ arguments among $1,T,\ldots,T^{j-1}$ coincide. All such evaluations vanish, contradicting $eN\ne0$. Thus $s_\rho\le w(d_\rho-1)$. Summing \eqref{eq:shifts:7} over the roots of $P$ now gives
\[
r_0\ \ge\ \sum_{\rho\ {\rm root}}(m_\rho-s_\rho)
 \ \ge\ w\sum_\rho d_\rho-w\sum_\rho(d_\rho-1)=w\deg P.
\]
This contradiction proves \eqref{eq:shifts:4}.

For $0\le i<Q_P-1$ the sum of the base-$q$ digits of $i$ is less than $w\deg P$. Each $v^{q^j}$ is an $A$-linear combination of $v_a$ by the Carlitz identity. Consequently \eqref{eq:shifts:4} gives
\begin{equation}\label{eq:shifts:9}
\int v^i \mathsf J(\mathrm{Car}_P(v))\,d\mu=0 \quad (0\le i<Q_P-1)
\end{equation}
first for polynomials $\mathsf J$, then for continuous $\mathsf J$ by \eqref{eq:coordinates:1}. Locally over a clopen set of $y$ use sections $v_1(y),\ldots,v_{Q_P}(y)$. Their power matrix with exponents $0,\ldots,Q_P-2$ has kernel the constant vector by Vandermonde and \eqref{eq:coordinates:4}. The inverse on the first $Q_P-1$ columns is continuous. Testing \eqref{eq:shifts:9} with the entries of that inverse times arbitrary clopen indicators proves equality of the branch distributions. The common branch distribution is the unique $\mathbb F_p$-valued $\nu$ with $\mu=V_P\nu$.

For integral input over $A$ satisfying the ordinary divisibility, the coefficient at exponent $Q_P-1$ in \eqref{eq:coordinates:4} gives $\sum v^{Q_P-1}=P$. Hence
\[
\begin{aligned}
 P\int y^j\,d\nu&=\int v^{Q_P-1} \mathrm{Car}_P(v)^j\,d\mu,\\
 P\int \dot y\,y^j\,d\nu&=\int v^{Q_P-1}\partial(\mathrm{Car}_P(v)) \mathrm{Car}_P(v)^j\,d\mu .
 \end{aligned}
\]
Both right sides are in $PA$ by \eqref{eq:shifts:5}, proving integral descent. Finally apply the divisibility argument to $\mu-S_P\mu$. It satisfies (F) by replacing the arguments by $Pa_i$ and is locally integral in both sequences by the chain rule. At a completely split unramified prime the ordinary moments vanish modulo $P$ at every place above it because $\mathrm{Car}_P(v)\equiv v^{Q_P}$ as a polynomial modulo $P$, $\int v^{iQ_P}\,d\mu=m_i^{Q_P}$ and the residue field has size $Q_P$. The exceptions for the basis, its Frobenius matrix and (I) form one fixed finite set. For $E_{\rm mom}=K$ with basis $1$ and integral input there are no exceptions. Apply $S_P V_P=0$ for the second identity of \eqref{eq:shifts:1}. The first gives the extra translations by \eqref{eq:charts:12} and \eqref{eq:coordinates:4}. This proves the moment lemma.
\needspace{4\baselineskip}
\subsection{The criterion for an ideal isogeny}\label{idealcriterion}
This section proves the divisibility step for an arbitrary coefficient ring. It also gives the finite-extension version required for the character argument. We reuse the finite generation over the shift algebra, primary decomposition and cancellation of repeated inputs from \S\ref{shifts}. The affine line bundle of additive polynomials with its right $A$-action supplies the substitutions for the final separation of branches.

Let $\phi$ be any of the sign-normalized rank-one modules, with compact boundary $V$. Let $E_{\rm mom}/K$ be a finite separable coefficient field containing $\mathcal F^+$ in the chosen local embedding. Suppose $\mu$ is an $\mathbb F_p$-valued distribution on $V$ whose ordinary moments lie in $E_{\rm mom}$ and which satisfies \eqref{eq:coordinates:9} with $E_{\rm mom}$ in place of $\mathcal F^+$. For a prime $P$ put
\[
\psi=P*\phi,\qquad f_P=\phi_P,\qquad
       y=f_P(v),\qquad V'=f_P(V).
\]
Here $P*\phi$ is the target, $f_P$ is monic of degree $N=|P|$, and $V\to V'$ is a local homeomorphism with $N$ branches, via the quotient of $F$ by the corresponding ideals. Write $S_P$ for pushforward of distributions and $V_P$ for the unnormalized sum over all inverse images, with the source and target understood.

\begin{theorem}[local moment criterion]\label{result:idealcriterion:1}
All mixed moments $b_i$ are in $E_{\rm mom}$. Suppose $E_{\rm mom}/K$ is unramified over $P$, $t\in A$ has valuation one there, and at every place of $E_{\rm mom}$ over $P$ all $b_i$ are integral and all $m_i$ belong to the maximal ideal. Then $\mu=V_P\nu$ for a unique $\mathbb F_p$-valued distribution on $V'$.
\end{theorem}

Write $\tau c=c^q\tau$. For either rank-one module $\theta$ consider
\[
\mathcal M_\theta=E_{\rm mom}\{\tau\},\qquad u\cdot a=u\theta_a,\quad a\in A.
\]
This is locally free of rank one over $E_{\rm mom}\otimes_{\mathbb F_q}A$. It is so also with $E_{\rm mom}$ replaced by the semilocal ring at the finite places over $P$. Put $D=\deg(t)$, the degree of the pole divisor of the separating element $t$, which is nonconstant. The leading coefficient of $\theta_t$ is a unit. Triangular reduction in $\tau$ gives a free basis $1,\tau,\ldots,\tau^{D-1}$ over the polynomial ring in the right action of $t$. The coordinate ring $A$ is finite free of rank $D$ over $\mathbb F_q[t]$. Over a field of coefficients, the tensor product with $A$ is the coordinate ring of a smooth integral affine curve by geometric integrality. Localization over the rational function field in the right variable gives its field of fractions. The module is torsion free of rank one, hence invertible. This field argument applies also on every residue fiber. Over a coefficient DVR lift a fiber generator at a local point and apply Nakayama. The surjection from the local ring is an isomorphism since it is so generically and the ring is a domain.

Let $\sigma$ raise coefficients to their $q$-th powers, leaving the right $A$ unchanged. The linearization
\begin{equation}\label{eq:idealcriterion:1}
\sigma^*\mathcal M_\theta\longrightarrow\mathcal M_\theta,
                     \qquad 1\otimes u\longmapsto\tau u
\end{equation}
is injective with cokernel the coefficient ring on the graph of the structure map $A\to E_{\rm mom}$. Indeed its image consists of all polynomials with zero linear coefficient, by using individually the powers of $\tau$, and on the linear coefficient the right action is ordinary multiplication. Locally in frames this map has a simple zero at the graph. At a finite unramified point over $P$ the graph ideal near the corresponding geometric point is generated by $t_{\rm right}-t_{\rm left}$ since $t$ is a uniformizer.

Consider $h$ multiplicities, the first $k_0$ of type $(\phi,v)$ and the last $s'=h-k_0$ of type $(\psi,y)$. Write these types as $(\theta_i,v_i)$. For $u_i\in\mathcal M_{\theta_i}$ take the multilinear form in $a_i\in A$
\begin{equation}\label{eq:idealcriterion:2}
\mathbf F_{\bf u}(\mathbf a)
           =\int\prod_i u_i\big(\theta_{i,a_i}(v_i)\big)\,d\mu .
\end{equation}
Here an additive polynomial acts on its argument. For each fixed list of $u_i$ the values span a finite-dimensional space over $\mathbb F_q$ by \eqref{eq:coordinates:9} and $\psi_a f_P=f_P\phi_a$. Thus the form is an element of $E_{\rm mom}$ tensored over $\mathbb F_q$ with the space of $\mathbb F_q$-valued multilinear forms. Let $B=A^{\otimes h}$ act on the latter by multiplying the individual arguments. Let $W_h$ be the $B$-module generated by the coefficient forms of \eqref{eq:idealcriterion:2} for the displayed polynomial bases of \S\ref{idealcriterion}. The coefficient forms mean those obtained by applying $\mathbb F_q$-linear functionals to the finite spaces of values. This is a finitely generated $B$-module. All \eqref{eq:idealcriterion:2} belong to $E_{\rm mom}\otimes W_h$ by right linearity. They constitute an $E_{\rm mom}\otimes B$-linear map from the exterior tensor product of the $h$ invertible modules to $E_{\rm mom}\otimes W_h$, and satisfy
\begin{equation}\label{eq:idealcriterion:3}
(\sigma\otimes1)\mathbf F_{\bf u}
                     =\mathbf F_{(\tau u_1,\ldots,\tau u_h)} .
\end{equation}
This follows by taking the $q$-th power through the integral.

\begin{lemma}\label{result:idealcriterion:2}
$W_h$ is finite-dimensional over $\mathbb F_q$.
\end{lemma}

\begin{proof}
At any prime of its support pass to an algebraic closure $k'$ of the residue field of $B$. Let $x_i$ be the corresponding $k'$-points of the affine base. By Nakayama the fiber is nonzero. Choose a nonzero linear functional on the fiber. By generation it gives a nonzero rational section from \eqref{eq:idealcriterion:2} on the coefficient curve over $k'$, with the variables of the tensor factors specialized to $x_i$. More explicitly one applies that functional to the $W_h$ factor, leaving the rational functions of $E_{\rm mom}$ untouched. The coefficient curve means the smooth proper model of $E_{\rm mom}$ over $\mathbb F_q$ after this scalar extension. Its components, indexed by embeddings of the exact constants, are cyclically permuted by the $q$-Frobenius on the first factor. Equation \eqref{eq:idealcriterion:3} pulls back this section by that Frobenius and multiplies in the frames by the product of the maps \eqref{eq:idealcriterion:1}. The latter is generically invertible, so the section is nonzero on every component.

If some $x_i$ is transcendental over $\mathbb F_q$, take a point of the coefficient curve above $x_i$. There and at all its forward Frobenius images the finitely many coefficient functions involved have no poles, since these points lie over nonconstant points. At the initial point the $i$-th map in \eqref{eq:idealcriterion:1} is zero. Equation \eqref{eq:idealcriterion:3} forces the section to vanish at the next point and then at every subsequent point. They are distinct since $x_i$ is transcendental. This contradicts nonvanishing on every component. All coordinates are therefore algebraic over $\mathbb F_q$. Every prime in the support is maximal. The finitely generated algebra modulo the annihilator is zero-dimensional and finite over $\mathbb F_q$, proving the lemma.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{result:idealcriterion:1}]
For one argument let $\mathbf G_i$ replace the full evaluated factor in \eqref{eq:idealcriterion:2} by its total $\partial$ derivative. Write $t_i$ for multiplication by $t$ in the $i$-th argument. Then
\begin{equation}\label{eq:idealcriterion:4}
(t_i-t)\mathbf G_i=
  \mathbf F_{\bf u}\ \text{with }u_i\text{ replaced by }\
         u_i^\dagger=\partial_{\rm coeff}(u_i\theta_{i,t})
                                -t\partial_{\rm coeff}u_i .
\end{equation}
The derivative of the innermost variable cancels because the linear coefficient of $u_i\theta_{i,t}$ is $t(u_i)_0$. In particular $(u_i^\dagger)_0=(u_i)_0$. The right side lies in $E_{\rm mom}\otimes W_h$, and $t_i-t$ is invertible there since $t_i$ is a finite constant-field matrix and $t$ is transcendental. Its inverse gives the mixed form. Indeed the series $-\sum_{j\ge0} t^{-j-1}t_i^j$ converges on every tuple and the remainder after iteration on $\mathbf G_i$ tends to zero by boundedness of the derivative on a fixed local field and compactness of the boundaries. Taking all remaining multiplicities to be copies of $v$ proves the field assertion for $b_i$. This argument works as well with a fixed separating element in place of the local parameter.

We prove that \eqref{eq:idealcriterion:2} vanishes for arbitrary additive polynomials if
\begin{equation}\label{eq:idealcriterion:5}
k_0<w\deg P .
\end{equation}
Assume a counterexample with $k_0$ least and then $s'$ least. The case of no multiplicities is impossible since the mass lies in $\mathbb F_p$ and is divisible by $P$. In the last $s'$ multiplicities, equal factors repeated $q$ times collapse to one additive factor by taking the $q$-th power, so the corresponding values vanish.

At a nonreduced spectral point, extend constant scalars on the finite shift module to $\bar k=\overline{\mathbb F}_q$. Choose one frame $u$ for each of the two types, the same for all multiplicities of that type, generating the line locally at every pair of a spectral point of any argument and a geometric coefficient point over $P$. Such frames exist by the Chinese remainder theorem on the semilocal coefficient model of \S\ref{idealcriterion}, taking the finitely many underlying closed points. They can be taken integral at all the places over $P$. Write $\mathbf F$ for \eqref{eq:idealcriterion:2} in these frames. Over the finite algebra of the shifts and the local rings at the places in question these frames generate by Nakayama, also in the presence of nilpotents. Thus every other basis evaluation is obtained from $\mathbf F$ by individual shifts with scalar coefficients regular there. In particular its coefficient forms generate $W_h$ under all shifts. To see the last assertion directly, one can first work over the generic coefficient field, express every basis vector in the frame on the finite shift support, and apply constant-field functionals to the resulting finite sums. All scalar extensions used here are faithful.

On the coefficient curve over $\bar k$ at each point $z$ over $P$, use $t$ as parameter. Both $\mathbf F$ and, for each of the last multiplicities, $\mathbf G_i$ are divisible by $t$ in the completed local ring tensored with the shift space. For $\mathbf F$ this follows by expanding integral polynomials and using the ordinary moment hypothesis. For $\mathbf G_i$ the coefficient derivatives are integral, and the term with $\dot v$ contains the linear coefficient of $f_P$, divisible by $t$. The mixed moment hypothesis applies. These divisibilities on tuples imply the divisibilities of the vectors since evaluation functionals span the dual on any finite-dimensional space of forms.

Use the subalgebra of shifts symmetric in the last $s'$ multiplicities, allowing individual shifts in the first $k_0$. Take one primary summand on which $\mathbf F$ is nonzero. In its finite local image algebra $R_0$ write $\mathfrak m_0$ for the nilpotent maximal ideal. Let $\mathcal N$ be the $R_0$-span of the projected coefficient forms of $\mathbf F$. Each element of $\mathcal N$ is symmetric in the last multiplicities and vanishes on $q$ equal arguments in those multiplicities. Indeed orbit sums of tensors of shifts on the last multiplicities are coefficients of applying the same linear substitution $\sum Z_a a$ in each argument. For $q$ equal inputs mixed terms cancel by the multinomial coefficients of a $q$-th power and the unmixed terms vanish. This reasoning also permits scalar extension of the arguments and applies to the primary projector. The characters of the symmetric shift algebra specify an unordered multiset of spectral points for the last multiplicities, together with the first $k_0$ ordered ones. This follows by separation of finite permutation orbits by invariant functions, valid also in modular characteristic (interpolate a function on two orbits and take its product over the permutations).

Near $z$, in our frames equation \eqref{eq:idealcriterion:3} is multiplication by a product of local functions of the individual shift variables, symmetric in the last multiplicities. The factors are the ratios of $\tau u$ to the frame, regular there since the frames also generate at the Frobenius images. They belong, after restriction to the finite shift algebra, to power series with coefficients in that symmetric image. For instance, expand each factor on the finite support to the required jet orders and use identical representatives for equal types by interpolation. Reducing the product modulo $\mathfrak m_0$ gives order $n_x$ at $z$, where $x$ is its geometric image on the base and $n_x$ is the multiplicity of $x$ in the full multiset. This follows from the simple zero along the graph in \eqref{eq:idealcriterion:1}.

Apply any nonzero linear functional on $\mathcal N/\mathfrak m_0\mathcal N$ to $\mathbf F$. The resulting rational function is nonzero by generation, and nonzero on every component by \eqref{eq:idealcriterion:3}. Here and below the functional acts on the shift factor only. The order $d_z$ of this function satisfies
\begin{equation}\label{eq:idealcriterion:6}
d_z\ge1,\qquad d_z+n_x=q\,d_{\sigma z}.
\end{equation}
The order at $\sigma z$ is multiplied by $q$ on pulling back in \eqref{eq:idealcriterion:3}, also when the exact constant field is larger than $\mathbb F_q$. Frobenius permutes the finite set above $P$. Iteration around a cycle determines the orders uniquely, and they depend only on $x$, since the $n_x$ repeat with the base cycle. Write them $d_x$. In particular they are the same for every nonzero functional. Consequently the coefficients of $\mathbf F/t$ at $z$ of degrees below $r_x=d_x-1$ lie in $\mathfrak m_0\mathcal N$, and the coefficient of degree $r_x$ generates $\mathcal N$ over $R_0$. Otherwise a nonzero functional would contradict \eqref{eq:idealcriterion:6}. This last statement is Nakayama's lemma.

Choose a nonzero ordered spectral projection $e\mathcal N$ by individual shifts. The projector can be chosen as a product of projectors on individual tensor factors, identical for equal spectral points among the last multiplicities. Thus symmetry and vanishing on $q$ equal inputs persist within each group of equal spectral points among the last arguments. For such an argument $i$ assigned to $x$ over $P$, the shift $T_i=t_i$ is nilpotent on this projection. All the shifts in this argument are polynomials in $T_i$ there since $t$ is a uniformizer at $x$. The ratio of $u_i^\dagger$ to $u_i$ is a unit at $(z,x)$ by equality of the linear coefficients in \eqref{eq:idealcriterion:4} and the cokernel description in \eqref{eq:idealcriterion:1}. Hence on the ordered projection \eqref{eq:idealcriterion:4}, divided by $t$, permits substitution $t=T_i$ and gives
\[
(e\mathbf F/t)|_{t=T_i}=0 .
\]
The substitution is finite by nilpotence. Put $L_i=R_0[T_i]e\mathcal N$. The leading-coefficient assertion gives
\begin{equation}\label{eq:idealcriterion:7}
T_i^{r_x}e\mathcal N\subseteq T_i^{r_x+1}L_i+\mathfrak m_0 L_i,\qquad
                     L_i=\sum_{a=0}^{r_x-1}T_i^a e\mathcal N .
\end{equation}
For the equality first multiply the inclusion by arbitrary powers of $T_i$ and use nilpotence modulo $\mathfrak m_0$. Then use Nakayama. If $r_x=0$ such an argument is impossible. Formula \eqref{eq:idealcriterion:7} is an identity on the space of forms and remains usable after applying all other individual shifts, which commute with these operators.

Let $s_x$ be the number of last multiplicities assigned to $x$. To evaluate an element of $e\mathcal N$ start with the input $1$ in those multiplicities and apply the desired shifts. Use \eqref{eq:idealcriterion:7} successively to reduce each input to one of $1,t,\ldots,t^{r_x-1}$, with coefficients acting on $e\mathcal N$ by the symmetric algebra. If $s_x>w r_x$, every resulting evaluation has $q$ equal arguments, hence vanishes. This would contradict $e\mathcal N\ne0$. Thus $s_x\le w(d_x-1)$. Summing \eqref{eq:idealcriterion:6} over the geometric base points of $P$ gives
\[
k_0\ \ge\ \sum_{x\mid P}(n_x-s_x)
                  \ \ge\ w\sum_{x\mid P}d_x
                         -w\sum_{x\mid P}(d_x-1)=w\deg P .
\]
This contradicts \eqref{eq:idealcriterion:5}, proving the asserted vanishing.

For $0\le i<N-1$ the sum of the base-$q$ digits is less than $w\deg P$. Thus \eqref{eq:idealcriterion:5} gives
\[
\int v^i \mathsf J(f_P(v))\,d\mu=0
                          \qquad(0\le i<N-1)
\]
for polynomials $\mathsf J$, and then for continuous $\mathsf J$ by approximation. On a small clopen set of $V'$ the $N$ branches have distinct continuous coordinates $v_j(y)$. The Vandermonde matrix of powers $0,\ldots,N-2$ has kernel the constant vector, by
\begin{equation}\label{eq:idealcriterion:8}
\sum_{f_P(v)=y}\frac1{X-v}
                       =\frac{\lambda_P}{f_P(X)-y}.
\end{equation}
Inverting any $N-1$ columns with continuous entries shows that the branch distributions agree, since arbitrary continuous tests may be inserted. The common branch distribution is the unique $\mathbb F_p$-valued $\nu$ with $\mu=V_P\nu$.
\end{proof}

\needspace{7\baselineskip}
\section{\texorpdfstring{$p$}{p}-primary torsion on curves}\label{charp}
For an equation $\operatorname{div}f=pD-B$ with $B$ supported on cusps, the relative logarithmic derivative detects the divisor in the curve direction. The coefficient derivative controls descent over the imperfect arithmetic field. We first record two local facts common to the curve calculations.
For a local coordinate $X$ the Cartier operator on a differential in characteristic $p$ has rule
\[
\mathscr C\left(\sum_i a_i X^i\,dX\right)
                     =\sum_j a_{pj+p-1}^{1/p} X^j\,dX .
\]
Over $\mathbb C_\infty$ this holds on annuli and is natural under separable substitutions. Indeed it kills exact forms, takes $f^p\eta$ to $f\mathscr C\eta$, and fixes logarithmic differentials, as seen first on linear factors and then by rational approximation. The first $p-1$ monomial differentials are exact and the last is $X^p d\log X$, which gives the substitution rule.

\begin{lemma}\label{residueunique}
A Cartier-fixed analytic differential on $\Omega$ is determined by its edge residues. On the affine line minus a compact subset of a local field, such a differential with at most a simple pole at infinity is the Cauchy transform of an $\mathbb F_p$-valued distribution on that subset.
\end{lemma}
\begin{proof}
Let $V$ be a compact subset of a local field in $\mathbb C_\infty$. At radius $\delta$ between boundary distances use the partial fractions on the complement of the finitely many deleted open discs centered at $v_i$. The differential coefficient is
\[
\sum_i\sum_{j\ge1}a_{ij}(X-v_i)^{-j}
\]
since it vanishes at infinity. The bound $|a_{ij}|\le\|G_V\|_\delta\delta^j$ for the coefficient function $G_V$ follows by Laurent expansion on the boundary circles, or by rational approximation there. These negative parts are unique, and approximation with the bound proves existence. The Cartier rule gives $a_{i,1+p^b(j-1)}=a_{ij}^{p^b}$. Hence $a_{i1}\in\mathbb F_p$ and $|a_{ij}|\le\delta^{j-1}$. At distance $d_0>\delta$ the terms with $j\ge2$ have total norm at most $\delta/d_0^2$. Simple residues add under subdivision by the Laurent rule. Letting $\delta$ go to zero proves the representation. For $\Omega$ use $1/(z-z_0)$, where $z_0$ is a unit in an unramified extension with residue outside $\mathbb F_Q$. The omitted boundary becomes compact, with distances the chordal distances on $\mathbb P^1(F)$. The successive annuli are the edge annuli. In particular the edge residues determine the differential on $\Omega$.
\end{proof}

For the common ball calculation take $Z=m_\alpha^{-1}(jI\oplus J)$, $L=JI^{-1}$ and the edge from the ball of center $y$ and radius $Q^h$ to its parent. In the section norm a row $(x,y')$ has size $\max(|x|Q^h,|xy+y'|)$. Passing to the parent loses at height $l$ exactly the rows with $|x|Q^h=Q^l$ and $|xy+y'|\le Q^l$. For $0\ne x\in m_\alpha^{-1}jI$ set $E_x=(x)m_\alpha/(jI)$. The centers $-y'/x$ run once through $(jE_x)^{-1}L$. Hence by \eqref{count} the increment of $\log_Q|\Delta_Z|$ is
\begin{equation}\label{curveball}
 b_a^+-b_a^-+
 W_Q\!\!\sum_{\substack{0\ne x\in m_\alpha^{-1}jI\\|x|Q^h<Q^a}}
 \#\{u'\in(jE_x)^{-1}L: |y-u'|\le Q^h\},
\end{equation}
where $W_Q=Q^2-1$ here and $b_a^\pm$ are the terminal counts at the parent and original ball, respectively. For large cutoff $a$ these counts are positive powers of $q$ independent of the center by Riemann--Roch, uniformly on the compact quotient of centers. They vanish modulo $p$ and have zero nonconstant Fourier coefficients.

\needspace{4\baselineskip}
\subsection{Two derivations on the marked curve}\label{polyp}
Suppose $f\in K(X_H)^\times$ has orders divisible by $p$ at every closed point of $Y_H$. We claim that one integral distribution gives both
\begin{equation}\label{eq:polyp:1}
d_X\log f=\omega_\mu,\qquad
 \partial_T|_X\log f=\text{constant}-\sum_{i\ge0} b_i X^{-i-1}.
\end{equation}
Logarithmic differentiation means division of the derivative by the function. The second formula is a Laurent identity. We give details because a relative differential alone need not detect an absolute $p$-th power over $K$.

At a monic prime $P$, set $D_P=\widehat{A_{(P)}}[[u]]$ for this paragraph. By \eqref{eq:charts:3} the function belongs to its fraction field. A height-one valuation other than $(P)$ and $(u)$ restricts trivially to $K$ and is either trivial on $K(X_H)$ or a positive multiple of a closed-point valuation by properness. The latter center is in the interior since $j$ has no pole in that localization. Unique factorization in the regular local ring yields
\begin{equation}\label{eq:polyp:2}
f=P^a u^b \mathsf u_0^p U,\qquad U\in D_P^\times
\end{equation}
with $\mathsf u_0$ in the fraction field. Differentiation on $K$ preserves $A_{(P)}$ and lowers the valuation by at most one, so extends to the completion. At fixed $X$ it acts coefficientwise on $D_P$. Both derivatives kill $\mathsf u_0^p$. The vertical power contributes only a constant in the second formula, the $u$-power only the term of order $X^{-1}$ in the first. Thus the coefficients of strictly negative $X$-powers of both logarithmic derivatives are integral at this $P$. This works also for $P\mid n$.

We next identify the two sets of coefficients analytically. The function, meromorphic over $L$ on the projective $X$-line off $\mathcal V$, is given by \eqref{eq:charts:3} and \eqref{eq:charts:1}. Remove disjoint open discs of common radius $\delta\in |L^\times|$ about a finite set of representatives $v_i$ of $\mathcal V$ modulo distance $<\delta$. The closed complements exhaust this domain as $\delta\to0$. On each, at every finite closed point the same valuation argument using $j$ gives divisibility by $p$ over the field $L$ itself. Remove the divisor there by a $p$-th power of a rational function over $L$ using monic defining polynomials of the finitely many closed points with signed exponents. These polynomials generate the local ideals also at inseparable points by restriction from the affine line. Remove the order at infinity by a power of $X-v_1$.

The remaining analytic unit and its inverse admit arbitrarily close rational unit approximation over $L$ on the closed rational domain, by density of polynomials in the scaled reciprocal coordinates at the holes. All zeros and poles of the approximation lie in the deleted discs. Move each to its center with multiplicity, and restore the factor at infinity. After removing the leading coefficient and power of $X$, the resulting products have the form
\[
\prod_i(1-v_i/X)^{e_{\delta,i}} .
\]
The omitted $p$-th power does not affect either logarithmic derivative. For any fixed radius $R_0>\max(1,\sup|v_i|)$ in the value group, replacing $a$ by its center changes a normalized factor by a quotient differing from 1 by at most $\delta/R_0$ on $|X|\ge R_0$. The same bound holds for arbitrary products and signed powers. Choose the unit approximation with at most that normalized error there. The total error and its inverse tend coefficientwise to 1 over the fixed field $L$, hence their coefficient derivatives tend to zero by boundedness of $\partial$. There is no differentiation of roots in varying fields. The sum of the restored exponents equals the leading $X$-exponent of $f$ modulo $p$. The discrete masses $e_{\delta,i}\bmod p$ have a simultaneous subsequential limit on the countably many digit cylinders by a diagonal argument. Differentiating the centered factors gives \eqref{eq:polyp:1}, first near infinity and then for the relative form throughout by continuation. The finite-place calculation proves integrality. The same approximation gives the relative assertion over $\mathbb C_\infty$ without any base derivative, and gives both formulas for a unit over $L$ at the boundary even without arithmetic integrality.

Put $N_a=V_a\delta_0$ for monic $a$, and define
\begin{equation}\label{eq:polyp:3}
\mathscr E=\sum_{a\ {\rm monic}}N_a,\qquad
 \mathscr E_{n,c}=\sum_{\substack{a\ {\rm monic}\\a\bmod n\in[c]}}N_a
 \quad(c\in\mathcal S),\qquad
 \mathscr E_{n,0}=V_n\mathscr E .
\end{equation}
At precision $j$ each cylinder receives $q^{\deg a-j}$ points for $\deg a\ge j$, by polynomial division of the fractions $b/a$. Thus only finitely many summands contribute modulo $p$ on each cylinder. One has $S_P N_a=N_a$ for $P\nmid a$ and zero otherwise, by the action on $a$-torsion.

With $X=X(z)$ the two products are
\begin{equation}\label{eq:polyp:4}
\begin{aligned}
 L_c&=\mathrm{Car}_c(X)\prod_{0\ne a\in A}\frac{\mathrm{Car}_{na-c}(X)}{\mathrm{Car}_{na}(X)},\\
 \Delta&=-X^{-w}\prod_{0\ne a\in A}
       \left(\frac{\prod_{b\in k}\mathrm{Car}_{Ta-b}(X)}
                        {\mathrm{Car}_a(X)^{q^2}}\right)^{-1}.
 \end{aligned}
\end{equation}
The first follows from \eqref{eq:charts:1}, grouping constant multiples. For the second use the $q^2$ roots $\eta$ of $\mathrm{Car}_T(Y)^q-X^w \mathrm{Car}_T(Y)$. They are representatives of $T$-division before applying $E_X$, since $\mathrm{Car}_T(\eta)=bX$. Their images are distinct modulo the kernel, as a difference $\mathrm{Car}_a(X)$ would force $Ta$ constant or $X\in\mathcal V$. The product of the nonzero roots is $-TX^w$. The leading coefficient of the $T$-action is $T$ times the product of the negatives of the reciprocals of the nonzero division values. Multiplying \eqref{eq:charts:1} over these roots gives the second identity. Both grouped products converge locally uniformly by \S\ref{coordinates}.

The log derivative of $\mathrm{Car}_a(X)$ is $\omega_{N_a}$ for monic $a$. Each nonconstant monic index occurs $w$ times from $Ta-b$ after taking associates in \eqref{eq:polyp:4}, and $-w=1$ in characteristic $p$. Thus
\begin{equation}\label{eq:polyp:5}
d_X\log\Delta=\omega_{\mathscr E},\qquad
 d_X\log L_c=\omega_{\mathscr E_{n,c}+\mathscr E_{n,0}},\qquad
 d_X\log U_c=-\omega_{\mathscr E_{n,c}} .
\end{equation}
For the middle equality the numerator indices run once through the monic associates in $[c]$, including the initial term. The terms in the denominator give $-w$ copies of the zero class. For the last use $W_q=-1$ in characteristic $p$. By \eqref{eq:polyp:1} and uniqueness all the nonzero-class distributions are integral. Their forms transform by permutation under diamonds by \eqref{eq:charts:4}.

Call a distribution at level $n$ admissible here if its form is invariant under $\Gamma_1^{\rm pr}(n)$ and every diamond translate of the form is given by an integral distribution $\mu_s$. We set $\mu=\mu_1$ and index the family by $s\in R^\times/k^\times$. A function in \eqref{eq:polyp:1} gives such a family after pullback to $X_1$, since diamonds are defined over $K$ and preserve the interior. For modulus 1 use the full group and a single component.

For $P\nmid n$ the first part of \eqref{eq:shifts:1} and \eqref{eq:charts:13} give
\begin{equation}\label{eq:polyp:6}
S_P\mu_s=\mu_s-V_P\mu_{s/P}.
\end{equation}
Indeed $S_P\omega_{\mu_s}+V_P\omega_{\mu_{s/P}}-\omega_{\mu_s}$ has level $\Gamma_1^{\rm pr}(n)$ by \eqref{eq:charts:13} and is invariant by $P^{-1}A$-translations by \eqref{eq:shifts:1}. It vanishes by \S\ref{ideals}. For $P\mid n$ the family $S_P\mu_s$ is admissible by \S\ref{ideals}. Moreover
\begin{equation}\label{eq:polyp:7}
(1-S_P)\mu_s=V_P\nu_{\bar s}
\end{equation}
where $\nu$ is admissible at $n/P$. In fact \eqref{eq:shifts:1} gives integral preimages. The invariance and compatibility in \S\ref{ideals} make the preimages the diamond translates of a single lower one, independent of the lift of $\bar s$. Every lower unit has a lift. This justifies induction with all translates retained.

Suppose additionally that $S_P\mu_s=\mu_s$ for $P\mid n$. Such a family is determined by its masses. To prove this take a difference of mass zero in each component. Choose the least $h\ge1$ giving a nonzero vector of moments
\[
\mathsf u_s(a_1,\ldots,a_h)=\int\prod v_{a_i}\,d\mu_s .
\]
Existence follows by moment uniqueness. The corresponding length-$h$ moments of $V_P\mu_s$ vanish for every $P$. Indeed each initial monomial has base-$q$ digit sum at most $h$. In division by $\mathrm{Car}_P(v)-y$ use $v^{Q_P}=y$ minus the lower additive terms, and its $q$-powers to replace higher $q$-powers of $v$. This lowers $v$-degree and never increases the combined digit sum in $v,y$. In the remainder only the $v^{Q_P-1}$ term contributes to the fiber sum by \eqref{eq:coordinates:4}. Its $y$-powers have digit sum at most $h-w\deg P<h$, so integrate to zero. By \eqref{eq:polyp:6} and the bad-prime equalities the forms $\mathsf u_s$ are killed by every polynomial $\prod_i P(t_i)-1$. To see that these generate the unit ideal, suppose they have a common zero over $\overline k$ and choose the minimal polynomial over $k$ of the first coordinate. This contradiction and the weak Nullstellensatz prove uniqueness. In particular no diagonalization of the permutation action is involved.

For $n\ne1$ the distributions $\mathscr E_{n,c}$ with $c$ invertible satisfy these equations by \eqref{eq:polyp:3}, \eqref{eq:polyp:5}, with the family of diamond translates $\mathscr E_{n,sc}$. Their mass vectors have a single 1, at $[sc]=[1]$, because $\deg a>0$ gives mass zero. They therefore span the families fixed by the bad traces. For modulus 1 the same proof with $\mathscr E$ gives only multiples of $d_X\log\Delta$. This differential changes by $W_q\,d\log(cz+d)$ under a matrix with bottom row $(c,d)$, so no nonzero multiple has full level.

Apply successively all distinct bad traces. They commute and are idempotent by \eqref{eq:shifts:1}. The last family is fixed by all of them. At each preceding step the difference is as in \eqref{eq:polyp:7}. Inducting on $\sum_i a_i$ and using $V_P\mathscr E_{m,c}=\mathscr E_{mP,Pc}$ expresses every admissible distribution as a linear combination of the $\mathscr E_{n,c}$ for $c\in\mathcal S$.

These distributions are linearly independent. First the operators $S_P$ for $P\mid n$ act by 1 or 0 according as $P\nmid c$ or $P\mid c$. Products of $S_P$ and $1-S_P$ isolate each divisibility pattern. For the all-unit pattern use the mass vectors of the diamond translates of a zero relation. In each other pattern choose a common $P\mid c$, divide the labels by $P$, and use the injectivity of $V_P$ to pass to modulus $n/P$. The new classes are distinct and nonzero. Induction finishes the proof. Thus if the original form is of level $\Gamma_H$, its unique coefficients are constant on the $G_H$-orbits. This holds even if those orbit lengths vanish in $\mathbb F_p$.

Start with a $K$-divisor $D$ of degree zero and a $K$-cuspidal divisor $B_0$ on $X_H$ such that
\[
\operatorname{div} f=pD-B_0,\qquad f\in K(X_H)^\times .
\]
By \eqref{eq:polyp:1}, \eqref{eq:polyp:5} and \S\ref{polyp} choose integer lifts of the coefficients giving $d_X\log f=d_X\log U$, with $U$ a product of orbit products of the $U_c$ and their inverses. It belongs to $\mathcal O(Y_{H,K})^\times$ by \eqref{eq:charts:4}. The distribution of $f/U$ is zero. Its relative derivative vanishes, and \eqref{eq:polyp:1} says its base logarithmic derivative is constant in $X$. Divide $f/U$ by its leading Laurent coefficient $a\in K^\times$. The leading $X$-power is a multiple of $p$, and both derivatives of the normalized series now vanish.

On $K(X_H)$ the absolute differentials $dT,dj$ form a basis by separability over $K(j)$. The two expansion derivatives detect them independently since $d_X j\ne0$. Equivalently $T^i j^b$, $0\le i,b<p$, form a basis over the subfield of $p$-th powers. Their derivative criterion gives
\begin{equation}\label{eq:polyp:8}
f=a U g^p,\quad g\in K(X_H)^\times,\qquad
        D-\operatorname{div}g=(B_0+\operatorname{div}U)/p .
\end{equation}
The last expression is integral over $K$ by the equality, and is supported on cusps. More generally start with $\operatorname{div}f_j=p^jD-B_j$ for $j\ge1$. Use the same construction with $p^{j-1}D$ in place of $D$, take $f_{j-1}=g$ and $B_{j-1}=(B_j+\operatorname{div}U)/p$. This is an equation at exactly the same marked level and over the same field. For $j>1$ its interior orders again have the required divisibility. No root of the leading constant has been imposed on $K$. Thus the repeated division is over $K$ at the original marking. With $B_j=0$ it also gives the characteristic saturation test for units.
\needspace{4\baselineskip}
\subsection{Projection along an ideal isogeny}\label{generalp}
Here the rank is two, $m=w$ and $W_Q=Q^2-1$.
\begin{theorem}\label{result:generalp:1}
Suppose an $H_A$-divisor $D$ of degree zero on $X_0(Y,\mathfrak n)$ satisfies $pD\sim B$ for a rational cusp divisor $B$. Then $D$ is linearly equivalent over $H_A$ to a rational cusp divisor. In particular the $p$-primary part of $\mathcal Q(Y,\mathfrak n;H_A)$ vanishes for all levels and all class numbers.
\end{theorem}
\begin{proof}
Call a family of distributions arithmetic here if its forms $\omega_\mu$ obey the chart changes at the given level, its ordinary moments are integral in $\mathcal F^+$ at all finite places and obey the chart conjugacy of \S\ref{coordinates}, and its mixed moments are in $\mathcal F^+$ and integral locally when using a separating local parameter at each finite prime. The coordinate is always allowed to rescale by a member of $\mathbb F_Q^\times$. Conjugacy means that changing $(I,J)$ to $(I,J/P)$ with the two monic period choices sends the moment sequence to its $\sigma_P$-transform, for every $P$. The proof of \eqref{eq:coordinates:9} applies verbatim to such families. Relative logarithmic differentials from Lemma~\ref{result:coordinates:1} give arithmetic families.

In these coordinates the normalized $U_P$ of \S\ref{idealchanges} is the pushforward $S_P$ from $(I,PJ)$ to $(I,J)$ through the isogeny from $PL$ to $L$. Indeed the $|P|$ arguments of its summands are the branches of $f_P(Y)=X$ and each derivative is $1/\lambda_P$. Summing the Cauchy kernels gives $dX/(X-f_P(v))$ by \eqref{eq:idealcriterion:8}. The normalized $V_P$ is the unnormalized inverse-image sum from chart $(PI,J)$ back to $(I,J)$ through the map from $L$ to $L/P$, by \eqref{eq:idealcriterion:8} again. These are the two arrows
\begin{equation}\label{eq:generalp:1}
(I,PJ;\,PL)\ \xrightarrow{\ U_P\ }\ (I,J;\,L)\
                         \xleftarrow{\ V_P\ }\ (PI,J;\,L/P).
\end{equation}
A source and target in an arrow can always be given compatible monic frames. The formulas are independent of that choice after coordinate change.

The pushforward preserves arithmetic moment conditions by substitution and the chain rule, with target homotheties as in \S\ref{idealchanges}. For the inverse-image sum use \eqref{eq:idealcriterion:8} and its coefficientwise derivative counterpart
\[
\sum_{f_P(v)=y}\frac{\dot v}{X-v}
                  =\frac{\dot y-(\partial_{\rm coeff} f_P)(X)}
                             {f_P(X)-y}.
\]
These identities, expanded at infinity, give integrality and the asserted fields. They also show that ordinary moments of an inverse-image sum are divisible by $P$. The conjugacy of ordinary moments is preserved in both operations. In \eqref{eq:generalp:1} simultaneous change of the second ideals by $J\mapsto J/R$ changes all rank-one maps by $\sigma_R$. The two orders of the monic ideal isogenies agree because their composites are monic with the same kernel, including when $R=P$. Thus in particular
\begin{equation}\label{eq:generalp:2}
m_i((U_P\mu)_{I,J})\equiv
       m_i(\mu_{I,PJ})^{|P|}\equiv
       \sigma_P m_i(\mu_{I,PJ})=m_i(\mu_{I,J})\pmod P
\end{equation}
in compatible frames, at every place above $P$. The first congruence uses that the distribution takes values in $\mathbb F_p$. Although an individual $U_P$ need not preserve level at a good prime, the moment and conjugacy statements only use the translation charts.

Apply Theorem~\ref{result:idealcriterion:1} to the difference in \eqref{eq:generalp:2}, at every chart. We obtain
\begin{equation}\label{eq:generalp:3}
(1-U_P)\mu=V_P\nu .
\end{equation}
The distribution $\nu$ again has arithmetic moment properties. For precision write $\delta=(1-U_P)\mu$ in the central chart of \eqref{eq:generalp:1} and $y=f_P(v)$ for the second map on coordinates. Comparing the first nonzero coefficient of \eqref{eq:idealcriterion:8} gives
\[
\begin{aligned}
 \lambda_P\int y^j\,d\nu&=\int v^{N-1} f_P(v)^j\,d\delta,\\
 \lambda_P\int \dot y y^j\,d\nu&=
       \int v^{N-1}\partial(f_P(v)) f_P(v)^j\,d\delta .
 \end{aligned}
\]
At $P$ both right sides are divisible by $P$ by \eqref{eq:generalp:2}, the integrality of mixed moments, and the linear factor $\lambda_P$ multiplying $\dot v$. Elsewhere $\lambda_P$ is a unit. The first formula also gives the conjugacy on division. This proves the assertions for all charts. Since $U_P V_P=0$ in characteristic $p$, \eqref{eq:generalp:3} gives $U_P^2\mu=U_P\mu$.

For $P\mid\mathfrak n$, \eqref{eq:generalp:3} and \S\ref{idealchanges} give $\nu$ level $\mathfrak n/P$. For $P\nmid\mathfrak n$ the form of $\mu-U_P\mu-V_P\mu$ has the original level and the extra translations by $P^{-1}L$. Hence it vanishes by \S\ref{idealchanges}. By moment uniqueness,
\begin{equation}\label{eq:generalp:4}
(U_P+V_P)\mu=\mu\qquad(P\nmid\mathfrak n).
\end{equation}
This identity uses no injectivity of specialization on characteristic torsion.

Consider a family obeying the chart changes under separate scalings of the two ideals, and satisfying $U_P\mu=\mu$ for $P\mid\mathfrak n$ and \eqref{eq:generalp:4} for the other primes. It is determined by its masses. Indeed subtract two with the same masses. If the difference is nonzero, take the smallest $h\ge1$ for which some product of $h$ additive polynomials has nonzero integral, in any chart. This is possible by moment uniqueness. The contribution from $V_P$ to every such moment is zero. To see this, divide the polynomial product by $f_P(X)-y$ in the variable $X$. Replacing $X^{q^{\deg P}}$ by $y$ minus lower additive terms, or taking any $q$-power of this replacement, does not increase the sum of the base-$q$ digit sums in $X$ and $y$. By \eqref{eq:idealcriterion:8} only the coefficient of $X^{N-1}$ in the remainder contributes. Its $y$-terms have digit sum at most $h-m\deg P<h$. Thus the moments are unchanged by every pushforward. They are unchanged by compositions as well, since a product of additive polynomials pulls back to another such product.

For a nonzero $a\in A$ compose the pushes for $(a)$. The source is $(I,aJ)$ and the target is $(I,J)$. Identify the source with the original chart by $z\mapsto az$, using $\rho_{aL}=\rho_L/a$. The composite on the boundary in these frames is exactly $\phi^L_a$, regardless of its leading scalar. It follows that each multilinear moment \eqref{eq:idealcriterion:2} in $h$ multiplicities of the original type is annihilated by
\[
a\otimes\cdots\otimes a-1,\qquad a\in A-\{0\}.
\]
These elements generate the unit ideal of $A^{\otimes h}$. Otherwise at a common closed geometric point take a nonzero $a$ vanishing at its first coordinate. The contradiction proves uniqueness. This argument permits arbitrary additive polynomials in the individual multiplicities, including all powers of $\tau$.

The mass of a solution in the preceding paragraph depends only on $[I]$. The inverse-image term has zero mass, so multiplication of $J$ by any ideal leaves the mass unchanged. Principal scaling of $I$ changes no mass. Let $N_B(L)$ be the counting distribution of $B^{-1}L/L$ in $V_L$, under $X_L$. Define
\begin{equation}\label{eq:generalp:5}
\mathscr E_\alpha(I,J)=\sum_{[IB]=\alpha} N_B(L),\qquad
 \mathscr E_\alpha^{(\mathfrak n)}
       =\sum_{\substack{[IB]=\alpha\\ (B,\mathfrak n)=1}} N_B(L)
       =\prod_{P\mid\mathfrak n}(1-V_P)\mathscr E_\alpha .
\end{equation}
All sums are over nonzero integral ideals. They converge as distributions. At any fixed ball precision the number of members of $B^{-1}L$ in a nonempty ball is divisible by $p$ for $\deg B$ large by Riemann--Roch, and one uses balls small enough to inject modulo $L$. The mass is $\mathbf1_{[I]=\alpha}$. A push from $PL$ maps the counting set bijectively onto the corresponding set for $L$ when $P\nmid B$. Otherwise every nonempty fiber has cardinality $|P|$ and contributes zero. The inverse-image sum inserts a factor $P$ in $B$ and changes $I$ to $PI$ on the input. These observations prove \eqref{eq:generalp:5} and the required equations for $\mathscr E_\alpha^{(\mathfrak n)}$.

Apply all projections $U_P$ for $P\mid\mathfrak n$ successively to an arithmetic family. The resulting family satisfies the equations just considered by commutation, \eqref{eq:generalp:3} and \eqref{eq:generalp:4}. It is a linear combination of the second distributions in \eqref{eq:generalp:5} by mass uniqueness. Each intervening difference is $V_P$ of an arithmetic family of lower level. Induction on the sum of the level exponents, starting with the same uniqueness argument at level one, proves that every arithmetic family is an $\mathbb F_p$-linear combination of $V_j\mathscr E_\alpha$ with $j\mid\mathfrak n$.

We verify the normalization
\begin{equation}\label{eq:generalp:6}
\omega_{V_j\mathscr E_\alpha}
                         =d_z\log\Delta_{Z_{\alpha j}} .
\end{equation}
It suffices to do so for $j=A$. We compare annular residues on the tree, with signs fixed by the function $z-a$. On a positive edge its log increment is the indicator that $a$ belongs to the origin ball. The same is true for the residue of its logarithmic differential, reduced in characteristic $p$. For any analytic unit the residue is the increment modulo $p$, by the dominant monomial on the open annulus and rational approximation on smaller annuli. The Cauchy kernel for a point $X_L(a)$ pulls back to $d\log e_L(z-a)$ and counts the translates $a+L$ in that ball by the exponential product.

In \eqref{curveball}, now reduced modulo $p$, the terminal counts vanish at sufficiently high cutoff because they are positive powers of $q$. For $x\ne0$ in $m_\alpha^{-1}I$ the remaining losses count the members of $B^{-1}L$ in the ball with $B=(x)m_\alpha/I$, and conversely each such $B$ with $[IB]=\alpha$ occurs $m$ times. The coefficient is $W_Q m=1$ in characteristic $p$. Large-degree terms vanish by the same argument as in \eqref{eq:generalp:5}. Thus the residues agree. Both differentials are Cartier-fixed, so Lemma~\ref{residueunique} identifies them. This proves \eqref{eq:generalp:6}, with general $j$ obtained by replacing $I$ by $jI$.

Now take $f$ with $\operatorname{div}f=pD-B$ from Theorem~\ref{result:generalp:1}. Lemma~\ref{result:coordinates:1} and \eqref{eq:generalp:6} express its relative logarithmic derivative as a sum with coefficients $c_{\alpha j}\in\mathbb F_p$ of the logarithmic derivatives in \eqref{eq:generalp:6}. The coefficient sum is zero. Under a lower unipotent with nonzero allowed lower entry $c$ the change is $W_Q(\sum c_{\alpha j})\,d\log(cz+1)$, while the original differential is invariant. Lift the coefficients to integers with sum zero. The product of the corresponding discriminants is a modular unit $U$ and $d\log(f/U)=0$ on the geometric curve, since the analytic quotient is generically étale. Over the perfect algebraically closed coefficient field the kernel of relative differentiation is the field of $p$-th powers. Consequently $D$ is linearly equivalent geometrically to a cusp divisor. Its class is rational, so Corollary~\ref{result:components:2} and descent of principal divisors give the asserted rational representative. Iterating proves Theorem~\ref{result:generalp:1}.
\end{proof}

This last conclusion concerns torsion modulo rational cusp divisors. The integral description of the marked unit lattice is completed separately in \S\ref{curvend}.

\needspace{7\baselineskip}
\section{Arithmetic characters on the upper half-plane}\label{characters}
The two forms of the character theorem differ in their hypotheses at infinity. In the second, the field of definition permutes the charts and the root condition is made on each conjugate.
\begin{theorem}[arithmetic congruence]\label{result:characters:1}
Suppose a nonzero meromorphic function on $\Omega$ satisfies $v(\gamma z)=\chi(\gamma)v(z)$ for $\gamma\in\Gamma_H$, where $\chi$ has finite order $\nu$ prime to $p$. If, after scaling, $v^\nu\in K(X_H)^\times$, then $\chi$ takes values in $k^\times$ and is trivial on $\Gamma(n)$. The condition
\begin{equation}\label{eq:characters:1}
\nu\mid\operatorname{ord}_x(v^\nu)\quad(x\in Y_H)
\end{equation}
is equivalent to triviality on the interior stabilizers. It enters the classification of coarse line bundles and of unit multipliers.
\end{theorem}
\begin{theorem}\label{result:characters:2}
Suppose $v$ is meromorphic and nonzero on $\Omega$, transforming by a finite character $\chi:\Gamma_0(Y,\mathfrak n)\to\mathbb F_Q^\times$. Suppose that $v^b$ is rational over $H_A$ up to a constant, $p\nmid b$, all its interior orders on the curve are divisible by $b$, and each $K$-conjugate of that rational function on its component admits a meromorphic $b$-th root on $\Omega$. Then $\chi$ is congruence.
\end{theorem}
\begin{lemma}[conjugate roots]\label{conjroots}
Let $f=v^\nu$ in the first theorem be defined over a finite extension $L_0/K$, with the other hypotheses unchanged. The character is congruence if and only if, for every embedding $\sigma:L_0\hookrightarrow \mathbb C_\infty$ over $K$, the pullback of $f^\sigma$ by the standard marked uniformization has a meromorphic $\nu$-th root on $\Omega$.
\end{lemma}
\needspace{4\baselineskip}
\subsection{Auxiliary covers and differentials}\label{polydiff}
We prove the sufficiency assertion of Lemma~\ref{conjroots} first. For $L_0=K$ its hypothesis is automatic. By taking a common $p$-power of the equation and of the root we may first assume the coefficient field $L_0/K$ separable. This does not change the kernel of the character. On any conjugate branch having a root of $f^{p^a}$ is equivalent to having a root of $f$, by Bézout for $p^a,\nu$. Work with a fixed embedding in $\mathbb C_\infty$.

Choose an auxiliary prime $R_0\nmid n$ of large degree, $N=nR_0$, and restrict to $\Lambda=\Gamma_1^{\rm pr}(N)$. The map to $X_H(n)$ is defined over $K$, by restricting the marking to $n$-torsion and using its induced quotient (in the label chart divide by $N/n$ in identifying the submodule). It is analytically the identity on $z$. To see that this group has no interior isotropy modulo scalars, recall that a noncentral stabilizer is elliptic, with nonsplit constant quadratic eigenvalues, whereas its upper left residue at level $N$ would be a constant eigenvalue in $k^\times$. For the elliptic assertion a point stabilizer is finite by its action on the tree. A noncentral element fixing $z\notin F$ has a nonsplit quadratic eigenline, and its finite-order eigenvalues lie in the constant quadratic field by its characteristic polynomial over $K$. A repeated eigenvalue with a single eigenline would give a rational fixed point. The central group already acts trivially on $v$.

Let $\nu'$ be the order after restriction. Since a positive power of the invariant function $v^{\nu'}$ is meromorphic at every cusp, multiplication by a sufficiently high parameter power makes $v^{\nu'}$ bounded on the punctured disc. This gives meromorphic extension. It is algebraic on the proper curve by rigid GAGA. Its divisor is the pullback of $\operatorname{div}f$ divided by $\nu/\nu'$. This divisor is defined over $L_0$. Indeed the orders are integral geometrically and the possible inseparable multiplicities at closed points are powers of $p$. By base change for sections, $v^{\nu'}$ can be rescaled into $L_0(X_1(N))^\times$, and in particular into $K(X_1(N))^\times$ in Theorem~\ref{result:characters:1}. This changes $v$ only by a constant. To see that conjugate splitting persists, note that a $\nu$-th root of the old equation on a conjugate chart, raised to the $\nu'$-th power, differs from the new normalized right hand side by a constant, since their $(\nu/\nu')$-th powers are proportional. Adjust the root by a constant. If $\nu'=1$ the original character is already congruence. Otherwise relabel $\nu',v^{\nu'}$ as $\nu,f_0$.

All interior orders of $f_0$ are divisible by $\nu$ on this auxiliary curve. The uniformizing map has no effective interior stabilizers and $v$ is meromorphic. The passage back to closed points uses $(p,\nu)=1$. On the original curve, in an interior uniformizer the map is a tame cyclic quotient of index $e$. If the stabilizer acts trivially on $v$, the root descends locally and the order below is divisible by $\nu$. Conversely under divisibility there is a local root of the remaining unit on the base disc after extracting its parameter power, and $v$ differs from it by a constant. This proves the assertion about \eqref{eq:characters:1}.

Normalize the curve in $y^\nu=f_0$. Denote the smooth proper resulting curve by $Z_0$ and put $\Lambda'=\ker(\chi|_\Lambda)$. Over $\mathbb C_\infty$ the orbit of $v$ under $\Lambda$ has size $\nu$, so the polynomial is irreducible over $\mathbb C_\infty(X_1(N))$. The local equations just discussed show that the interior is étale and its analytification is $\Lambda'\backslash\Omega$, with the $\nu$ local branches obtained from the $\nu$ distinct translates at a generic point and after removing the local parameter power at any zero or pole. At cusps the normalization is tame, given over a splitting field by extracting a root of a unit and a coprime power of the parameter. Cusp fields are separable by \S\ref{charts}. The same local descriptions give smoothness and geometric connectedness of the model used over $L_0$. Every conjugate equation has the same properties with its own chosen root. A meromorphic root transforms by a constant character on the connected $\Omega$ and is fixed by all integral translations, which have order dividing $p$. Its character has full order since a smaller orbit would produce an invariant lower power meromorphic at the cusps, contradicting geometric irreducibility. Thus a conjugate may use a different subgroup, but it always gives a chart on $\Omega$ with the same translation coordinate.

We recall the elementary tree facts used in the construction. Vertices of the tree of $\mathrm{PGL}_2(F)$ are homothety classes of lattices over $\mathcal O_\infty=k[[1/T]]$. Use the ball with center $y$ and radius $q^r$ for the lattice with columns $(T^r,0)^t,(y,1)^t$. A positive edge goes from this ball to its parent of radius $q^{r+1}$. Centers are taken modulo the ball. The norm of $cz+d$ there is $\max(|c|q^r,|cy+d|)$. The boundary is $\mathbb P^1(F)$. An alternating cochain is harmonic if its outgoing sum at each vertex is zero.

The full group has fundamental ray of vertices $v_j$ with center zero, $j\ge0$. Indeed represent a vertex by a rational matrix by openness, clear denominators, and order the two polynomial rows by degree. If leading rows are dependent subtract a monomial multiple of the smaller row to decrease degree and repeat. Independent leading rows leave an integral invertible matrix on the right after removing the row scales. The degree difference is intrinsic by the ratio of successive minima of the row norm on $A^2$. At $v_0$ the stabilizer is $\mathrm{GL}_2(k)$, and at $v_j$ for $j\ge1$ it is upper triangular with constant diagonals and upper entry of degree $\le j$, by conjugation. These groups give transitivity on the neighbors at zero and on the children higher up. For a finite-index subgroup the right actions of these increasing upper groups on the finite set of frames eventually have stable orbits. Edge stabilizers above the first edge are the smaller upper groups. Thus the quotient is a finite graph with finitely many cusp rays, since the union of the upper groups stabilizes infinity. Elements of determinant of norm one preserve vertex parity.

Use the lattice of integral harmonic cochains for $\Lambda'$ supported above the first edge of the full ray. We show its reduction contains a nonzero character vector after finite extension of $\mathbb F_p$. Above that edge, the two vertex stabilizers and the edge stabilizer modulo the center have orders
\[
q(q^2-1),\qquad q^2w,\qquad qw .
\]
The frames for $\Lambda$ are primitive columns modulo $N$ up to $k^\times$, by taking the inverse of a matrix on the first column. This follows from transitivity by elementary lifting and the stabilizer definition. If $Q_0=|R_0|$, the number $L_N$ of frames is a positive constant depending on $n,q$ times $Q_0^2-1$. For each of these three fixed groups any noncentral element is nonscalar modulo $R_0$ for large degree. It fixes at most two projective lines there and consequently $O_{n,q}(Q_0)$ frames. Thus the number of free edge orbits minus the total number of vertex orbits is
\[
L_N\left(\frac1{qw}-\frac1{q(q^2-1)}-\frac1{q^2w}\right)
                   +O_{n,q}(Q_0)>0
\]
for large degree. Lift the character by Teichmüller representatives in an unramified extension of $\mathbb Q_p$ with residue field containing its values. Each free edge orbit gives one variable with the prescribed transformation law, the other values may be set to zero, and there is at most one outgoing-sum equation per vertex orbit. Hence a nonzero solution exists. Scale it to be integral with some unit value. The lattice for $\Lambda'$ is the kernel of a finite integer matrix, and flatness preserves this kernel on tensoring with the valuation ring. Reduction injects on cochains because an integral solution divisible at every edge by $p$ is divisible as a solution. The result is therefore a finite linear combination of reductions of integral cochains, with the desired nonzero values.

For an analytic unit on $\Omega$ write $\mathfrak r$ for increments of $\log_q$ of its norm, terminal minus initial. We use the van der Put isomorphism \cite[Thm.~3.11]{Gv}
\begin{equation}\label{eq:polydiff:1}
\mathcal O(\Omega)^\times/\mathbb C_\infty^\times
       \ \simeq\ \mathcal H(\mathcal T,\mathbb Z).
\end{equation}
There is no finite support requirement on the right. In the direction needed here an integral cochain can be lifted over $F$. Its values, with the sign giving zero minus pole for a ratio of linear forms, define a total-zero integer distribution on the clopen ends cut off by edges, by harmonicity. Partition the ends successively into smaller balls with centers in $\mathbb P^1(F)$. Take products of the linear factors $z-a$ at bounded centers, $1-z/a$ at large ones and 1 at infinity with those integer exponents. On compact rational domains separated from the boundary, ratios of factors for centers in one small ball tend uniformly to 1 even after arbitrary signed integer powers are taken. Products and inverses converge locally, and on a fixed edge the increments agree by the linear norm formula. This proves the field-of-definition assertion.

Vanishing increments give constant norm on every edge and vertex, so the unit is bounded on $\Omega$. Send an interior point to infinity by a change over $\mathbb C_\infty$. The omitted set is compact in the affine line. Cover it by disjoint open discs of radius $\delta$ centered at $a_i$ in the omitted set. On their complement a regular analytic function is a constant plus a convergent sum of powers $(t_\delta/(z-a_i))^j$, $j\ge1$, $|t_\delta|=\delta$, by partial fractions and rational approximation. Each coefficient is bounded by the supremum norm. For a finite sum this follows by normalizing the largest coefficient and reducing on the Gauss circle of one such hole. The nonzero polar terms at that center cannot cancel poles at other residue centers, and farther centers contribute zero on reduction. The bound passes to limits. At a fixed point of distance $d_0>\delta$ from the omitted set the difference from the value at infinity is thus at most the global bound times $\delta/d_0$. Letting $\delta$ decrease proves constancy. The local norm and harmonicity calculation for an arbitrary unit follows by rational approximation on a larger finite tree, as detailed in \S\ref{curvend}.

For each integral cochain $h$ just used, choose this unit $\theta$. By \eqref{eq:polydiff:1}, on $\Lambda'$ it has constant multipliers $c_\gamma\in F^\times$. For the field assertion one may evaluate the ratio over two unramified extensions of coprime degrees greater than one. Unipotent multipliers are trivial. At any cusp change use the parameter $1/X(z/N)$ after moving the cusp to infinity. The translations by $NA$ in that coordinate are unipotents of $\Lambda'$. To check boundedness of the unit and its inverse towards the cusp, observe that its log norm is constant on the far ray by the support condition and affine on edges, and centers can be bounded by these translations. Both therefore extend with nonzero constant term. Any remaining cusp stabilizer has multiplier one, by that value at zero. The unit descends locally even through a wild translation quotient, so its relative logarithmic differential is regular at the cusp.

Thus $\omega_h=d\log\theta$ gives a holomorphic differential on $Z_{0,\mathbb C_\infty}$, algebraic by proper GAGA. The annular residue along an edge equals $h$ modulo $p$ up to the orientation convention. On a smaller annulus this follows by factoring off the dominant Laurent power and using a rational unit approximation of the remaining degree-zero unit, whose logarithmic derivative has zero residue. The map from integral cochains is additive and equivariant by \eqref{eq:polydiff:1} and vanishes on multiples of $p$. Consequently the linear combination constructed above gives a nonzero differential $\omega$ with character $\chi$. We use the moment lemma separately on the finitely many $\omega_h$ before taking this linear combination. Their distributions have prime-field weights, even if the desired eigenvector requires a larger field.
\needspace{4\baselineskip}
\subsection{Uniformity in the moment index}\label{uniform}
Recall the finite separable local field $L=F(\lambda_0)$ with $\lambda_0^w=-T$ from \S\ref{coordinates}. The unit $\theta$ is invariant by $A$-translations. In the $X$-line it is a unit off $\mathcal V$, also at infinity. Since the Carlitz period and the exponential quotient are defined over $L$, the translation descent in \S\ref{coordinates} is over that field, and the extended value is over $L$ by Laurent expansion. The same applies to the translated function in the principal parameter at any cusp. The centered product proof of \eqref{eq:polyp:1} gives a prime-field distribution with
\begin{equation}\label{eq:uniform:1}
d_X\log\theta=\sum_{i\ge0}m_i X^{-i-1}\,dX,\qquad
 \partial_T|_X\log\theta=c_0-\sum_{i\ge0}b_i X^{-i-1}.
\end{equation}
Its arithmetic bounds require further proof since $\theta$ need not be a rational function on the cover.

At the standard cusp the expansion of $v$ in $u$ is Laurent because translations fix it and a positive power is meromorphic. The leading exponent of $f_0$ is therefore divisible by $\nu$. After adjoining a $\nu$-th root of the leading coefficient, the remaining unit series has its root by recursion dividing by $\nu$. Thus in this branch the generators in \eqref{eq:charts:3} and $y=v$ have expansions over one finite separable extension. A basis of holomorphic forms on $Z_0$ over $L_0$ does as well, since $dj$ is separating. Injectivity of expansion permits a finite choice of coefficient indices giving coordinates on the space of holomorphic forms. All other coefficients are fixed linear combinations over that extension. For $\omega_h$ the moments satisfy $m_{pi}=m_i^p$ by \eqref{eq:coordinates:2}. The selected coordinates $z_i$ therefore satisfy equations $z_i^p=\sum_j a_{ij}z_j$. These define a finite algebra by reduction of monomials to exponents below $p$, decreasing total degree. This proves algebraicity and finiteness of $E_{\rm mom}=K(m_0,m_1,\ldots)$. Since $E_{\rm mom}\subset L$ and $T$ has no $p$-th root in $L$ by valuation, it is linearly disjoint from $K^{1/p}$ and is separable over $K$. The form itself is defined over a finite separable extension by the same coordinate calculation.

Take a finite coefficient field containing these data. At a finite place let $\mathcal O$ be its completed valuation ring, $\varpi$ a uniformizer and $D=\mathcal O[[u]]$. The expansion of $v$ belongs to $\operatorname{Frac}D$. Indeed \eqref{eq:charts:3} and the interior divisibility on the auxiliary curve give $f_0=\varpi^a u^b \mathsf u_0^\nu U$ as in \eqref{eq:polyp:2}, $U$ a unit. Here $\nu\mid b$ and the leading coefficients of $v,\mathsf u_0$ give a $\nu$-th root of $\varpi^a U(0)$ in the completed field. The recursion gives a root of $U/U(0)$ in $D^\times$. This proves the claim at every finite place, including the level primes.

Write $\omega_h=g_0(u)\,du$. The coefficient belongs to $\operatorname{Frac}D$ by the generators. At a height-one prime other than $(u),(\varpi)$ the restricted valuation on the coefficient-field curve is trivial or centered on the interior because $j$ is finite there. A regular differential is locally a sum of $b\,dc$ with both functions regular. Differentiation in $u$ preserves the localization, so $g_0$ is integral there. Factoriality gives $g_0\in D[1/\varpi,1/u]$. This bounds all its coefficients at the given place. At all but finitely many places the coefficients are integral simultaneously. Indeed use a fixed rational expression times $dj$ in the generators \eqref{eq:charts:3}, $y$, and the root recursion for $y$. Exclude only the denominators of the finitely many coefficients in these expressions and primes where the finitely many nonzero leading coefficients that are inverted fail to be units. This bounds the finite pole divisor of all $m_i$ uniformly and hence that of every product moment, since $\mathrm{Car}_a$ has polynomial coefficients.

We first make a rational logarithmic primitive on the geometric curve. Write $\omega_h=r\,dj$ over $\overline K$ and $D_j=d/dj$. On the function field $D_j^p=0$ since it is a derivation killing the separating $j$. The operator $(D_j-r)^p$ is multiplication by a scalar in that field, since its commutator with every multiplication operator is the $p$-fold iterated commutator and equals multiplication by $D_j^p$ of the multiplier. The same holds in Laurent series in $u$ using $D_j=(dj/du)^{-1}d/du$ because its $p$-th power is a continuous derivation killing $j$ and hence $u$. Now $(D_j-r)\theta=0$ in this expansion, so the scalar is zero. The nilpotent operator on the function field has a nonzero kernel. Take $g$ in that kernel. Then $d\log g=\omega_h$ and all its geometric orders are multiples of $p$ by regularity of the form.

Every place of $E_{\rm mom}$ over infinity is seen by a $K$-embedding into $\mathbb C_\infty$. Extend each such embedding to the algebraic expansion data, including $g$. The conjugated series of the root is a branch of the conjugate equation on $\Omega$ by the hypothesis of Lemma~\ref{conjroots} and its persistence under restriction proved in \S\ref{polydiff}, since any two choices differ by a $\nu$-th root of unity in the Laurent field. In the ground-field case only the deck change occurs. The conjugate expansion is consequently the expansion of the pullback of $d\log g^\sigma$ on a conjugate analytic chart. Before taking $d\log$ the function is invariant by translations and has orders divisible by $p$ at finite points off $\mathcal V$. Apply the relative part of \S\ref{polyp} over $\mathbb C_\infty$ to obtain a prime-field distribution for the conjugate series. Its moments of products of length $h$ have norm at most $q^{h/w}$ by \eqref{eq:coordinates:1}, uniformly in the arguments. This proves the needed bound at each infinite place. Together with the finite bounds it proves (F). In particular \eqref{eq:shifts:3} now applies.

The mixed moments lie in $E_{\rm mom}$ by \eqref{eq:shifts:3}. To control their denominators together, use
\begin{equation}\label{eq:uniform:2}
\mathcal A_\theta=
 \partial_T|_z\log\theta-\frac{\omega_h}{dj}\,\partial_T|_z j
 =\partial_T|_X\log\theta-\frac{\omega_h}{dj}\,\partial_T|_X j .
\end{equation}
The chain rule cancels the derivative of the changed parameter. On a closed disc with finitely many open subdiscs deleted, with rational centers and scales in $F$, its coordinate algebra is generated by the scaled coordinate and scaled reciprocals at the holes. The bounded coefficient derivation and differentiation of these generators at fixed $z$ extend to the Tate algebra by continuity and respect its defining relations. Equivalently replace coefficients by $a+\epsilon\partial a$ with $\epsilon^2=0$. Restriction and the substitution rule follow by rational approximation. Such domains exhaust $\Omega$. Use $L$ for the same assertion at the exponential coordinate. Thus \eqref{eq:uniform:2} is meromorphic and the equality also holds after a fractional linear change of chart defined over $K$.

For $\gamma\in\Lambda'$ the multiplier law gives
\begin{equation}\label{eq:uniform:3}
\mathcal A_\theta(\gamma z)=
          \mathcal A_\theta(z)+\partial c_\gamma/c_\gamma .
\end{equation}
Indeed the derivative of $\gamma z$ cancels by $d\log\theta=(\omega_h/dj)\,dj$. The additive character has finite image. It kills the finite vertex stabilizers since their multipliers are roots of unity in $F^\times$. After killing these stabilizers, lift a spanning tree of the quotient graph and then lift paths to its translates. Inserting stabilizers at successive vertices shows that the crossings outside the spanning tree generate the quotient. Only finitely many such crossings remain by \S\ref{polydiff}. An additive group generated by finitely many elements in characteristic $p$ is finite.

At each cusp use \eqref{eq:uniform:2} with the translated functions at fixed principal parameter. The logarithmic term is regular there and the remaining term meromorphic by the Laurent expansions. Thus $\mathcal A_\theta$ is meromorphic in the cusp parameters on the kernel of \eqref{eq:uniform:3}. Take the polynomial with roots its finitely many translates under $\mathrm{GL}_2(A)$. Its coefficients descend to meromorphic functions of $j$ on the compactified full quotient, so $\mathcal A_\theta$ is algebraic over $\mathbb C_\infty(j)$. The same is true after subtracting $c_0$ of \eqref{eq:uniform:1}. The resulting series has coefficients in $E_{\rm mom}$ by \eqref{eq:uniform:1}, \eqref{eq:shifts:3} and the expansion of $j$. To descend the polynomial relation to $E_{\rm mom}(j)$, put degree bounds from one relation on numerator polynomials in $j$, and equate Laurent coefficients in the resulting finite set of columns. The rank is unchanged by scalar extension, giving a nonzero relation over $E_{\rm mom}$.

For precision, an element $Z(u)\in E_{\rm mom}((u))$ algebraic over $E_{\rm mom}(j)$ has integral coefficients away from a common finite set when $j\in A[[u]][1/u]$. Raise to a $p$-power if needed to obtain a separable equation. Shift the unknown by a power of $u$, clear denominators and multiply the equation by a power of $u$ so that its coefficients are power series integral outside a fixed finite set. Its derivative in the unknown has nonzero leading term $a u^b$ at the solution. For $i>b$ extract the coefficient of $u^{i+b}$ in the equation evaluated on the truncation below $i$. The missing linear contribution is $aZ_i$, with terms quadratic or higher in the omitted tail starting in degree $\ge2i>i+b$. Only $a^{-1}$ and the initial finite list need be added to the exceptions. Integrality of the raised coefficients gives the original integrality. Apply this to $\mathcal A_\theta-c_0$. The term $(\omega_h/dj)\partial_T|_X j$ has integral coefficients outside a single finite set by the finite-place argument and the unit leading coefficient of $d_X j$. Equation \eqref{eq:uniform:1} now proves (I) for the whole mixed sequence. No union over the infinitely many separate shift spaces has been taken.
\needspace{4\baselineskip}
\subsection{Trace comparison and the principal kernel}\label{polytraces}
We compare the traces for both coefficient rings. Write $Y=I\oplus J$, $L=JI^{-1}$, and let $\Gamma_Y(D)$ denote the determinant-one principal subgroup acting trivially on $Y/DY$. For $P=(\pi)$ prime to $\mathfrak a$ put
\[
 G_0=\Gamma_Y(\mathfrak a),\quad B=\operatorname{diag}(\pi,1),\quad
 G_1=B^{-1}G_0B,\quad A'=A[1/\pi].
\]
Let $G'$ be the determinant-one principal group of level $\mathfrak a A'$ on $YA'$. Write $u(x)=u_{12}(x)$ and $g_{j,b}=\left(\begin{smallmatrix}1&b\\0&\pi^j\end{smallmatrix}\right)$.

\begin{lemma}[trace comparison]\label{tracecomparison}
Let $\omega\ne0$ be an analytic differential transforming on $G_0$ by a finite character $\chi$ of order prime to $p$ and fixed by $u(L)$. Put $S\omega=\sum_{b\in L/PL}\omega|g_{1,b}$. Assume
\begin{equation}\label{eq:polytraces:1}
 \sum_{c\in L/P^2L}\omega|g_{2,c}=S^2\omega=S\omega,\qquad
 (\omega-S\omega)|u(x)=\omega-S\omega\quad (x\in P^{-1}L).
\end{equation}
Then $S\omega\ne0$, and $\chi$ on $G_0$ and $\chi^B(\delta)=\chi(B\delta B^{-1})$ on $G_1$ extend to a single character of $G'$.
\end{lemma}
\begin{proof}
If $S\omega=0$, the line of $\omega$ is stable under $G_0$ and all the new translations, with scalars in a finite group of order prime to $p$. This persists on passage to the closure by evaluation at a point where the form is nonzero. By the density argument of \S\ref{idealchanges} the closure is $\mathrm{SL}_2(F)$. Its elementary generators are $p$-elements and must act trivially. An invariant differential vanishes, a contradiction.

Two characters defined on groups containing principal subgroups are called equivalent here if they agree on some common principal subgroup. For $g\in\mathrm{GL}_2(K)$ put $\chi^g(\delta)=\chi(g\delta g^{-1})$ on its domain. Clearing denominators shows that the conjugate of a principal group contains another principal group, so equivalence is respected and the stabilizer of the class is a group. Choose representatives in $\mathfrak a L$ for both sums, possible since $P\nmid\mathfrak a$. On one common principal subgroup all the terms of \eqref{eq:polytraces:1} are eigenvectors with these conjugate characters. To prove directness of the sum of distinct character spaces, take a shortest relation, apply an element distinguishing two characters and subtract an appropriate scalar multiple of the relation. This contradicts minimality. Since the sum is nonzero, some exponent-two and exponent-one terms have the same character there. The class is therefore fixed by
\begin{equation}\label{eq:polytraces:2}
g=g_{2,c}g_{1,b}^{-1}
                    =\begin{pmatrix}1&(c-b)/\pi\\0&\pi\end{pmatrix}.
\end{equation}
The class is also fixed by $G_0$ and $g^{-1}G_0g$. Both lie in $G'$ by the choice of representatives. In a basis of $Y_P$ their closures at $P$ are the integral vertex group $K_0=\mathrm{SL}_2(\mathcal O_P)$ and its conjugate by $g$, by elementary reduction. The elementary divisors of $g$ have different valuations since the determinant has valuation one. Integral basis changes reduce the two vertex groups to those related by $\operatorname{diag}(1,\pi^a)$ for some $a\ge1$. They supply an elementary entry of valuation $-1$ and hence generate $\mathrm{SL}_2(K_P)$ as in \S\ref{idealchanges}. Matching in one open $K_0$-coset leaves an element of $G'\cap K_0=G_0$. Thus $G_0$ and $g^{-1}G_0g$ generate $G'$. Removing the translation in \eqref{eq:polytraces:2} by an element of $G'$ shows that the class is fixed by $\operatorname{diag}(1,\pi)$, and hence by $B$ since scalars act trivially by conjugation.

We now check equality on the edge group
\[
 \mathcal J_1=G_0\cap G_1=\{\delta\in G_0:\delta_{21}\in P L^{-1}\}.
\]
The quotient $\chi^B/\chi$ on $\mathcal J_1$ is trivial on a common principal subgroup by the preceding comparison. It is $\eta(\delta_{11}\bmod P)$ for some character of $k_P^\times$. Indeed in reduction by a sufficiently deep modulus the images at primes of $\mathfrak a$ are $p$-groups. Outside $\mathfrak a P$ the local special linear groups are generated by elementary $p$-elements. At $P$ the higher kernels and the upper unipotents are $p$-groups, leaving only the diagonal of the triangular group. These reductions are independent by \eqref{eq:components:3}.

For $\delta\in \mathcal J_1$ write $a=\delta_{11}\bmod P$. We claim
\begin{equation}\label{eq:polytraces:3}
\omega|\delta=\chi(\delta)\omega,\qquad
         (S\omega)|\delta=\chi(\delta)\eta(a)^{-1}S\omega .
\end{equation}
Choose the representatives $b$ for $L/PL$ in $\mathfrak a L$. Write
\[
g_{1,b}\delta=\delta_b g_{1,b'},\qquad
        \delta_b=B^{-1}u(b)\delta u(-b')B .
\]
There is a unique representative $b'$ making the intermediate upper entry zero modulo $PL$, since $a\ne0$, and the $b'$ are permuted. Then $\delta_b\in \mathcal J_1$ has the same upper left residue $a$ and $\chi^B(\delta_b)=\chi(\delta)$ since the two translations are killed. This proves \eqref{eq:polytraces:3}.

Twist the action of $G_1$ by $(\chi^B)^{-1}$. In reduction $G_1\to\mathrm{SL}_2(k_P)$ using $B\delta B^{-1}$ in a lattice basis, the kernel lies in $\mathcal J_1$ with $a=1$. It therefore fixes both vectors and by normality fixes their $G_1$-span. Reduction is onto, with $\mathcal J_1$ mapping onto a lower triangular subgroup. In this finite action the upper unipotents fix $\omega-S\omega$, using the lifts $u(b/\pi)$, $b\in\mathfrak a L$, in \eqref{eq:polytraces:1}. Their twists are trivial. Diagonal elements normalize these unipotents and act on the two terms by $\eta(a)^{-1}$ and $\eta(a)^{-2}$. If $\eta(a)\ne1$, the two scalar equations for the difference and its translate imply that the unipotents fix $\omega$. Together with $L$-translations this gives all $P^{-1}L$-translations, impossible by the density argument above. Thus $\eta=1$, also when its only possible nontrivial order is two.

Consequently $\chi$ on $G_0$ and $\chi^B$ on $G_1$ extend to one character on the determinant-one group $G'$ of principal level $\mathfrak a$ in the lattice over $A[1/\pi]$. Indeed the tree at $P$ has quotient a single edge under $G'$, since the elementary entries subject only to the other local conditions give density at $P$. There are two vertex parities, and the two vertex groups of this edge are $G_0,G_1$ with intersection $\mathcal J_1$. They generate by transitivity on the edges at their vertices. A reduced alternating word outside the intersection moves the edge along a nonbacktracking path, proving the amalgam presentation.
\end{proof}

Return to the polynomial case with $Y=A^2$, $\mathfrak a=(N)$ and $L=A$. Choose a finite Galois extension $E_{\rm spl}/K$ containing the moment fields of \S\ref{uniform} for the finite list of cochains in \S\ref{polydiff} and $K(\mathrm{Car}[N])$. We use every completely split prime outside one finite set, enlarged to include divisors of $N$. At such a prime \eqref{eq:shifts:1} holds separately for each integral cochain and hence for the linear combination. This gives \eqref{eq:polytraces:1} with $\pi=P$ and $S=S_P$. The differential transforms by $\chi$ on $\Gamma(N)$ and is fixed by all $A$-translations, which are $p$-elements in $\Lambda$. Lemma~\ref{tracecomparison} extends the character to the principal group of level $N$ over $A'=A[1/P]$.

The two-place congruence theorem of \cite[p.~499, Cor.~3]{Serre} provides one approach to the extended character. For the assertion at the specified modulus we give a direct argument using the splitting primes. The intersection of $E_{\rm spl}$ with the directed union of the Carlitz division fields is finite. Choose $D$ divisible by $N^2$ such that this intersection lies in $K(\mathrm{Car}[D])$. We claim that $\chi$ kills $\Gamma(D)$. Take a matrix there with first column $(a,c)^t$. If $c=0$ it is upper unipotent. Otherwise let $b$ be the monic associate of $Nc$, so $D\mid b$, $(a,b)=1$ and $a\equiv1\bmod D$. There is an automorphism of $E_{\rm spl}K(\mathrm{Car}[b])$ trivial on $E_{\rm spl}$ and acting by $a$ on $\mathrm{Car}[b]$. The prescriptions agree on the intersection, and the full Carlitz action was proved in \S\ref{charts}.

There are arbitrarily large primes with this Frobenius class. We give the argument for any base curve $C$ with $K=k(C)$. Let $L'/K$ be a finite Galois extension with constants $\mathbb F_{q^c}$, and let $\sigma$ act on them by the $q^r$-power. Take arbitrarily large $j\equiv r\bmod c$. On the geometric function field with one chosen constant embedding descend by $\sigma$ on $L'$ and the $q^j$-power on $\bar k$. They agree on the constants. After a multiple of the order of $\sigma$ this is the usual descent on the corresponding finite constant extension. Finite Galois descent thus gives a curve over $\mathbb F_{q^j}$ of the same geometric genus $g$, with a map to $C$. By the Hasse--Weil bound it has at least $q^j+1-2gq^{j/2}$ rational points. Discard the fibers over the branch points and $\infty$. At most $[L':K]\sum_{1\le i\le j/2}\#C(\mathbb F_{q^i})=O(q^{j/2})$ points lie above points of smaller degree. For large $j$ there remains a point above a degree-$j$ prime. The descent rule evaluates the $\sigma$-translate of a regular function as the $q^j$-power of its value, giving the prescribed arithmetic Frobenius.

Choose such a $P$ beyond the common exceptions in \S\ref{polytraces}. It splits in $E_{\rm spl}$ and satisfies $P\equiv a\bmod b$ by the Carlitz congruence and injective reduction on $\mathrm{Car}[b]$. Left multiply the matrix by $u_{12}((P-a)/c)$ with parameter in $NA$ to make its upper left entry $P$. Over $A'$ the resulting determinant-one matrix factors as a lower translation, $\operatorname{diag}(P,P^{-1})$, and an upper translation, with parameters the lower left and upper right divided by $P$. They belong to $NA'$. To eliminate the diagonal, apply the same factorization to $u_{12}(N)u_{21}((P-1)/N)$ with upper left $P$. Both parameters are in $NA'$ since $P\equiv1\bmod N^2$. All translations are killed by the extended character. It follows that $\chi$ is one on our original matrix. This proves the claim and establishes congruence on the original group.

\begin{lemma}\label{detfactor}
Any prime-to-$p$ congruence character on $\Gamma_H$ kills $\Gamma(n)$. It factors through $(\det,a\bmod n)$.
\end{lemma}
\begin{proof}
Reduce at a multiple of $n$ on which the character factors. On $\Gamma(n)$ the images at primes dividing $n$ are $p$-groups, and at every other prime they are full special linear groups generated by elementary matrices. Lifting as in \S\ref{polytraces} proves the assertion. The quotient on $\Gamma_H$ after killing the upper unipotents is exactly $k^\times\times H$ via $(\det,a\bmod n)$, since any such pair lifts. Thus the character is $\det^b\xi(a\bmod n)$ for a character $\xi$ of $H$.
\end{proof}

\begin{proof}[Completion of the proof of Lemma~\ref{conjroots}]
If the character is congruence, $v$ descends meromorphically on a full level component of modulus divisible by $n$. At a cusp it is meromorphic by the power equation. It is rational on that proper component over $\mathbb C_\infty$ and belongs to its function field over $\overline K$, since it is algebraic over that field and extension of algebraically closed constants is regular. Conjugate this function and the component. The map back to the standard marked curve can always be read on $\Omega$ with the standard first-coordinate marking. Indeed full components differ by a determinant class by \cite[Prop.~8.7]{BBP}, and a diagonal change $\operatorname{diag}(1,u)$ realizes every such change and preserves the quotient marking. In the expansion chart this is the change of second label of \eqref{eq:charts:5}. Thus every conjugate has the asserted analytic root.
\end{proof}

For a separately specified component one must transport both the power equation and its map to the marked curve by the returning level change. In a disjoint collection of components this test is componentwise. Descent of the function itself further requires its scalar choices to be equivariant. For polynomial quotient levels all determinant classes have the same image.

\Needspace{8\baselineskip}
\begin{proof}[Completion of the proof of Theorem~\ref{result:characters:1}]
For $f$ over $K$, pullback to $\Omega$ is fixed by $\operatorname{Gal}(\overline F/F)$. Indeed \eqref{eq:charts:3} is fixed, since the period may be changed only by a scalar of $k^\times$ and the normalized generators are unchanged. The same holds for a base embedding fixed by a subgroup of this local Galois group. A conjugate root differs from $v$ by a constant $\nu$-th root of unity. Conjugation commutes with the group action on $z$, so it fixes the multiplier. The prime-to-$p$ roots of unity fixed over $F$ are precisely $k^\times$. This proves Theorem~\ref{result:characters:1}, including its value-field assertion.
\end{proof}

If $L_0/K$ is finite separable with one place over infinity, all its embeddings are related by local conjugation. One analytic root therefore gives all the roots required by Lemma~\ref{conjroots}, and the character is congruence. A constant extension of degree $a$ allows values in $\mathbb F_{q^a}^\times$ by this argument. Over a general finite extension the local value bound uses the residue field of the chosen infinite place. Local conjugations alone need not cover the other places. Multiplying an equation by a scalar can alter an arithmetic Kummer twist but over $\mathbb C_\infty$ the scalar always has a root and the test is unchanged.

The same criterion applies if one starts with $v^m=f$ for an exponent $m$ prime to $p$ larger than the image order $\nu$. Write $j=m/\nu$. Then $v^\nu$ is invariant and after scaling equals a function $g$ over the coefficient field by the divisor argument of \S\ref{polydiff}. Thus $f=c g^j$ for a constant $c$ in that field. The geometric components of the normalized equation are $y^\nu=\alpha g$ with $\alpha^j=c$. Each has degree $\nu$ by the orbit argument. They can be permuted by Galois even when the multiplier is congruence. A particular component descends as a component of this equation exactly when its $\alpha$ is fixed. A constant adjustment is free for the analytic splitting test over $\mathbb C_\infty$, but specifying an arithmetic branch requires its constant field as well. On a conjugate chart existence of an $m$-th root of $f^\sigma$ is equivalent to existence of a $\nu$-th root of $g^\sigma$ by this factorization. This separates the component question from the character criterion.
\needspace{4\baselineskip}
\subsection{A differential on each conjugate cover}\label{generaldiff}

\begin{proof}[Proof of Theorem~\ref{result:characters:2}]
If the character is noncongruence it stays so on restricting to any deeper congruence subgroup. Adjoin a large auxiliary prime $R$ to the parabolic level, now denoted $\mathfrak a$, and denote the new group by $\Gamma$. Put $c=\#\operatorname{im}(\chi|_\Gamma)$. Then $c\mid b$, and $v^c$ is invariant and meromorphic at the cusps since a power is. Its divisor is the pulled-back divisor of $v^b$ divided by $b/c$. It descends to $H_A$ by the given interior multiplicities and separability of cusp fields. After scaling, write $v^c=f_0\in H_A(X_{\mathfrak a})^\times$. To see that the conjugates of $f_0$ admit meromorphic $c$-th roots, take a $b$-th root of the conjugate of the original function on $\Omega$ and compare its $c$-th power with the conjugate of $f_0$.

Let $\Gamma'=\ker(\chi|_\Gamma)$. The normalization $Z$ of $y^c=f_0$ is geometrically connected, since $v$ has an orbit of size $c$ and hence degree at least $c$ over the geometric base function field. It is étale on the interior by the orders and tame at the separable cusps. The local Kummer equation gives a smooth compactification. Its interior is analytically $\Gamma'\backslash\Omega$. Over a generic orbit this follows from the distinct values of $v$ and at an interior fixed point from the local root on the coarse curve. All translations in $\Gamma$ are in $\Gamma'$ since they are $p$-elements. Each conjugate cover has the same description with a possibly different character of the same order, by geometric connectedness and the root hypothesis.

We produce a nonzero analytic differential $\omega$ of character $\chi|_\Gamma$ using a finite linear combination over $\mathbb F_Q$ of logarithmic differentials of analytic units.

On the graph for the original group modulo the center, the total vertex mass $v_0$, weighted by reciprocal stabilizer orders, is finite. Indeed on each far cusp the translation stabilizers grow by a factor $Q$ per step by Riemann--Roch. The mass of unoriented edges is $(Q+1)v_0/2$ by counting neighbors in the tree and there are no inversions (determinants have valuation zero). Select finitely many edge orbits of total mass greater than $v_0$, together with their endpoints. For the new group the frames over each such orbit are the projective line over $k_R$, by \eqref{eq:components:3}. Every fixed noncentral element of one of these finitely many stabilizers remains nonscalar for all sufficiently large $R$, and fixes at most two frames. Thus the number of free edge orbits is the old selected edge mass times $|R|+1$, up to a bounded error. The total number of endpoint orbits is at most $v_0(|R|+1)$ up to bounded error.

Lift the finite character to Teichmüller values in an unramified $p$-adic coefficient ring with residue field $\mathbb F_Q$. In the characteristic-zero character space allow a variable on each free edge orbit and zero elsewhere. There is at most one harmonicity equation per endpoint orbit. The strict mass inequality gives a nonzero solution. Scale to integral coefficients with a unit value and reduce. On $\Gamma'$ the finitely supported solutions on this selection are the kernel of a finite integer matrix. Its integral kernel base changes to the chosen ring by flatness and reduces injectively as cochains after tensoring with the residue field because the kernel is saturated. Hence the resulting nonzero character vector is a finite $\mathbb F_Q$-linear combination of reductions of integral cochains invariant under $\Gamma'$.

For each of those integral cochains choose an analytic unit $\theta$ over $F$ with the given increments. One may use the construction of the inverse van der Put map by partitioning $\mathbb P^1(F)$ into boundary cylinders, taking products of linear factors with exponents the integral cylinder masses of total zero. Use $z-a$ for $|a|\le1$ and $1-z/a$ otherwise, and one for infinity. Refinements change the product on a compact domain by factors tending uniformly to one, regardless of integer exponents. This gives the unit over $F$. For $\gamma\in\Gamma'$ its multiplier $c_\gamma$ is constant by the unit theorem, and in $F^\times$ by the construction (evaluate in unramified extensions of two coprime degrees greater than one). In particular translations have trivial multiplier. At each cusp the unit and its inverse are bounded sufficiently far along the ray by finite support. The log norm is affine between vertices, and centers can be taken in a bounded set modulo the translation lattice. Thus in the translation parameter the unit extends with nonzero value. Any remaining diagonal cusp stabilizer has trivial multiplier there.

It follows that $d\log\theta$ is holomorphic on $Z$. Invariance gives descent on the interior, including tame stabilizers by the local parameter rule, and the same argument after translation descent works at cusps. By proper rigid GAGA it is an algebraic holomorphic differential over $\mathbb C_\infty$. Its annular residues are the chosen cochain reduced modulo $p$, as in \S\ref{generalp}. The assignment is additive, equivariant and zero on $p$-multiples. Thus the indicated linear combination produces a nonzero differential $\omega$ with the prescribed character.

Work first with each individual $\theta$. For the translation lattice $L=JI^{-1}$ fix the finite separable local field $F_L=F(\rho_L)$ of \S\ref{coordinates}. In chart $(I,J)$ its logarithmic derivative is the Cauchy transform of a distribution $\mu$ by Lemma~\ref{residueunique}. The second identity of \eqref{eq:coordinates:8} holds with $\theta$ in place of $f$ by the unit approximation in Lemma~\ref{result:coordinates:1}. The unit is defined over $F_L$ in the $X_L$-chart by translation descent and \S\ref{coordinates}. We verify the hypotheses of Theorem~\ref{result:idealcriterion:1}, including bounds independent of moment index.

The branch of $v$ at the standard cusp is invariant by $L$-translations. Its Laurent expansion in $u$ has integral exponent and is obtained from $v^c=f_0$ by adjoining a root of the leading coefficient and a recursion dividing by $c$. Thus a basis over $H_A$ of the algebraic holomorphic forms on $Z$ has expansions in one finite separable extension. Use a separating function $j$ on the base curve over $H_A$, so $dj$ pulls back nontrivially, and express functions on $Z$ in $y$ over the base. The map from the $u$-chart is separable since the remaining ramification is tame.

Select expansion coefficients giving linear coordinates on the holomorphic forms, possible by injectivity. For $d\log\theta$ we have $m_{pi}=m_i^p$. Thus these finitely many coordinates satisfy equations $z_b^p=\sum a_{bc}z_c$ over a finite extension of $K$, since every other coefficient is linear in the coordinates. Their algebra is finite by reduction of exponents, decreasing total degree. Hence all $m_i$ are algebraic in one finite extension. The field they generate over $\mathcal F^+$ is separable over $K$ because all lie in $F_L$ and a uniformizer of $K$ at infinity is a $p$-basis of $K$ with no $p$-th root in that local extension. Enlarge to a finite separable field $E_{\rm mom}$ including the expansion data and coefficients of the form.

At any finite place of $E_{\rm mom}$, $v$ in this branch belongs to $\operatorname{Frac}(\mathcal R_v)$. Indeed $f_0$ belongs there by \S\ref{coordinates}. Horizontal orders except at $u$ are divisible by $c$ by the noncuspidal order hypothesis and $j_a$. Factor
\[
f_0=\varpi^\alpha u^\beta \mathcal J_0^c U_0
\]
in this factorial ring, with $U_0$ a unit and $\mathcal J_0$ in the fraction field. The leading coefficient of the chosen root shows that $\varpi^\alpha U_0(0)$ has a $c$-th root in the completed field and $\beta$ is divisible by $c$. The series $U_0/U_0(0)$ has a $c$-th root by recursion. This proves the assertion. The pullback of the algebraic differential has the form $g(u)\,du$ with $g\in\operatorname{Frac}(\mathcal R_v)$. At every height-one prime other than $(u),(\varpi)$ it is regular because the restricted valuation is trivial or centered on the interior, a regular differential is locally a sum of terms $b\,dc$ with $b,c$ regular, and differentiation in $u$ preserves that localized ring. Hence $g\in\mathcal R_v[1/u,1/\varpi]$, a bound on all its coefficient poles at this place. Outside a single finite set all the coefficients are integral by writing the form using finitely many rational expressions in \eqref{eq:coordinates:7}, the Kummer branch and $dj$. Exclude denominators and the leading coefficients of nonzero series being inverted and use the root recursion.

Conjugating algebraic expansion data preserves $m_{pi}=m_i^p$, so by the Laurent rule the Cartier operator fixes the differential. By \S\ref{coordinates} and the conjugate-root hypothesis of Theorem~\ref{result:characters:2}, the conjugate expansion is the expansion of a holomorphic form pulled back on the conjugate analytic cover, with at most a deck change in the chosen branch. The character on that cover kills translations. The conjugate differential therefore descends to the complement of the corresponding rank-one boundary and is regular at the translation cusp. Lemma~\ref{residueunique} gives an $\mathbb F_p$-valued distribution there. The conjugate of each fixed-length product in \eqref{eq:coordinates:9} is bounded by compactness as in Lemma~\ref{result:coordinates:1}. Together with the finite-place bounds, this proves \eqref{eq:coordinates:9} over $E_{\rm mom}$ by Riemann--Roch. Proposition~\ref{result:commonroot:2} verifies the conjugate-root hypothesis in the application.

Choose once a separating $t\in A$ and $\partial t=1$. By \eqref{eq:idealcriterion:4} all $b_i$ lie in the same $E_{\rm mom}$. To obtain one exceptional set independent of $i$, form
\begin{equation}\label{eq:generaldiff:1}
B(z)=\partial|_z\log\theta-\frac{d\log\theta}{dj}\,\partial|_z j
     =\partial|_X\log\theta-\frac{d\log\theta}{dj}\,\partial|_X j .
\end{equation}
The chain rule cancels the derivative of the coordinate. On a rational affinoid use the presentation by the coordinate and scaled reciprocal linear factors. The bounded coefficient derivation with $z$ fixed acts on these generators by the usual rational rule and extends continuously, proving the chain rule by rational approximation. This works along the exhaustion over a fixed local field. Thus $B(\gamma z)=B(z)+\partial c_\gamma/c_\gamma$ for $\gamma\in\Gamma'$. The additive character on the right has finite image. It kills the finite vertex stabilizers, and modulo their normal closure the group is the fundamental group of the quotient graph, of finite first Betti number. This description follows by lifting a spanning tree and using one generator per remaining edge. A finitely generated additive group in characteristic $p$ is finite.

At every cusp \eqref{eq:generaldiff:1} can be computed after the cusp change with its translation parameter held fixed. The first term is regular there and the second is meromorphic. Hence the polynomial of the finitely many translates of $B$ under $\Gamma'$ has meromorphic coefficients on the compactified cover. It follows that $B$ is algebraic over $\mathbb C_\infty(j)$. Removing the constant term from the first term on the right of \eqref{eq:generaldiff:1} gives a function $B_0$ whose Laurent expansion lies in $E_{\rm mom}((u))$ by \eqref{eq:coordinates:8} and \eqref{eq:idealcriterion:4}. It is algebraic over $E_{\rm mom}(j)$ by descending a polynomial dependence through the linear system on Laurent coefficients with finitely many unknowns.

An algebraic Laurent series of this kind is integral outside a single finite set whenever the same is true of $j$. Indeed raise to a $p$-power to achieve separability if necessary, clear denominators and shift by a power of $u$. For a power-series solution $Z(u)$ of the resulting polynomial suppose its derivative in the unknown starts with $a u^b$, $a\ne0$. For $i>b$ compare the coefficient at $i+b$ using the truncation below $i$. The missing linear term is $aZ_i$ and quadratic terms start at $2i$. Excluding the finitely many initial denominators and the zeros of $a$ suffices. Integrality descends from a $p$-power. Apply this to $B_0$. In the other term of \eqref{eq:generaldiff:1}, $j$ and its derivatives have integral Laurent coefficients outside a finite set by \S\ref{coordinates}, excluding also the ramification of the chosen separating coordinate and the leading coefficient of $d_Xj$. The ordinary moments have already been treated. Equation \eqref{eq:coordinates:8} now gives the common exceptional set for the mixed moments. At any other prime a different separating parameter with parameter derivative a unit changes the mixed moments by a local unit. In particular this applies to a local uniformizer when the fixed $dt$ is a unit.

\needspace{4\baselineskip}
\subsection{The trace prime and the projective lattice}\label{generaltrace}
Take a single finite Galois extension $E_*/K$ containing the fields in \S\ref{generaldiff} for the finitely many forms in \S\ref{generaldiff}, including $\mathcal F^+$. Let $P$ be any prime outside the level and the finitely many exceptional places, splitting completely in $E_*$. It has a positive generator $\pi$ by the description of $\mathcal F^+$ as the narrow class field. Thus $\phi_P^L=\phi_\pi^L$ is monic and acts on the same boundary $V_L$. We can work at just the standard cusp of $Y=I\oplus J$.

For each individual distribution $\mu$ take $\delta=\mu-S_P\mu$. The boundedness \eqref{eq:coordinates:9} for the second term follows by replacing the inputs $a$ by $a\pi$. Its mixed moments are integral above $P$ by substitution and the chain rule. Its ordinary moments are congruent to $m_i(\mu)^{|P|}$ by the reduction of $\phi_\pi^L$, hence to $m_i(\mu)$ by complete splitting. Apply Theorem~\ref{result:idealcriterion:1} to $\delta$. Its Cauchy transform is a pullback by $\phi_\pi^L$ by \eqref{eq:idealcriterion:8}, and its pushforward is zero. Thus for the linear combination $\omega$ of \S\ref{generaldiff}, writing $\eta|g=g^*\eta$ for pullback of forms and
\[
g_{a,b}=\begin{pmatrix}1&b\\0&\pi^a\end{pmatrix},
       \qquad S\omega=\sum_{b\in L/PL}\omega|g_{1,b},
\]
we obtain
\begin{equation}\label{eq:generaltrace:1}
\sum_{b\in L/P^2 L}\omega|g_{2,b}=S^2\omega=S\omega,\qquad
      (\omega-S\omega)|u(x)=\omega-S\omega
                              \quad(x\in P^{-1}L).
\end{equation}
Indeed the branches of $\phi_\pi^L$ in $X_L$ are given by $(z+b)/\pi$ modulo $L$, and the representatives in the composite are $b+\pi b'$ modulo $P^2 L$. This application uses the characteristic-$p$ branch sum on each $\mathbb F_p$-distribution before taking the linear combination.

The $L$-translations are $p$-elements of $\Gamma$, so they fix $\omega$. On $G_0=\Gamma_Y(\mathfrak a)$ the differential transforms by $\chi$. Thus \eqref{eq:generaltrace:1} gives the hypotheses of Lemma~\ref{tracecomparison}. For every such split prime, $S\omega\ne0$ and $\chi|_{G_0}$ extends to the determinant-one group $G'$ of principal level $\mathfrak a$ on $YA[1/\pi]$.

Write $K_D^+$ for the ray field with positive sign at infinity and finite modulus $D$, with arithmetic Artin reciprocity. Inside the directed union of these fields the intersection with $E_*$ is contained in some $K_D^+$ by finiteness. Fix $0\ne x\in\mathfrak a L$. Enlarge the modulus $D$ so it is proper and divisible by $\mathfrak a$ and the integral ideal $x\mathfrak a L^{-1}$. We show that $\chi$ kills $\Gamma_Y(D)$.

Take $\gamma$ in the latter group and write $(a,c)^t$ for its first column. If $c=0$ then $a$ is a constant unit congruent to one and the conclusion holds. Otherwise
\[
\mathfrak b=\mathfrak a c L\subseteq D,\qquad
                    (a,\mathfrak b)=1,\qquad a\equiv1\bmod D .
\]
The middle assertion follows from the determinant and the level condition. Choose a positive $a_0\in A$ congruent to $a$ modulo $\mathfrak b$ by Riemann--Roch. The ray class of $(a_0)$ acts trivially on $K_D^+$. Thus in $E_*K_{\mathfrak b}^+$ we can prescribe a Frobenius class acting trivially on $E_*$ and by this ray class on $K_{\mathfrak b}^+$. Applying the prime-selection argument of \S\ref{polytraces} to $E_*K_{\mathfrak b}^+/K$ gives infinitely many primes in this class, of degrees compatible with its action on the constants. Choose one outside the exceptional set of \S\ref{generaltrace}. Equality in the narrow ray group gives a positive generator $\pi$ of $P$ with
\[
\pi\equiv a\bmod\mathfrak b .
\]

Left multiply $\gamma$ by $u((\pi-a)/c)$, an elementary matrix with parameter in $\mathfrak a L$. The upper left entry becomes $\pi$. In $G'$ the resulting matrix factors into a lower elementary matrix, $\operatorname{diag}(\pi,\pi^{-1})$, and an upper elementary matrix. The elementary entries are respectively the lower left and upper right divided by $\pi$, and have the required levels in $\mathfrak a L^{-1}[1/\pi]$ and $\mathfrak a L[1/\pi]$. The diagonal itself is a product of such elementary matrices. Apply the same factorization to
\[
u(x)\begin{pmatrix}1&0\\(\pi-1)/x&1\end{pmatrix},
\]
using $\pi-1\in D\subseteq x\mathfrak a L^{-1}$. All elementary factors have order dividing $p$ and are killed by the extended character. Thus $\chi(\gamma)=1$. This contradicts the assumption of noncongruence, proving Theorem~\ref{result:characters:2}.
\end{proof}

\needspace{7\baselineskip}
\section{From torsion divisors to characters}\label{divchars}
\needspace{4\baselineskip}
\subsection{Fourier coefficients with a marking}\label{markedfourier}
We now prove the upper bound needed on $Y_1$ for $\ell\ne p$. The argument works in the full diamond module. It uses auxiliary translations to deal with incomplete marking conductors at repeated primes and the parity cochain at divisors of $q+1$.

Let $\mathcal O=\mathbb Z_\ell$, $\mathscr D=\mathbb Q_\ell/\mathcal O$. For a harmonic cochain invariant by $A$-translations and constant scalings write $f_r(y)$ for its value on the positive edge of center $y$ and scale $T^r$. Let $\psi$ be a nontrivial additive character of $k$ applied to the coefficient of $T^{-1}$ in $F$. With Haar mass one on $F/A$ put
\[
f^0=\int f_0(y)\,dy,\qquad
 f^*(b)=\int f_{-\deg b-2}(y)\psi(-by)\,dy\quad(b\ {\rm monic}).
\]
In this notation $f_0(y)$ is the scale-zero value. The characters at scale $r$ are indexed by zero and polynomials of degree $\le-r-2$, by pairing digits. Harmonicity gives $f_r(y)=\sum_{\alpha\in k}f_{r-1}(y+\alpha T^r)$, so at surviving frequencies averages scale by $q$. Finite Fourier inversion yields
\begin{equation}\label{eq:markedfourier:1}
f_r(y)=q^r f^0+
 \sum_{\substack{\deg b\le-r-2\\ b\ {\rm monic}}}
     q^{r+\deg b+2} f^*(b)\sum_{\alpha\in k^\times}\psi(\alpha by).
\end{equation}
The grouped sums are $w$ or $-1$. One may adjoin $p$-th roots of unity to the coefficient ring for the computation. A coefficient is in the original module because summing over each constant orbit in the defining average gives a grouped sum, with the zero orbit treated separately. Only powers of $p$ occur in the averaging denominators. All equalities therefore apply to $\mathcal O$ and $\mathscr D$ without dividing by $w$.

Directly in \eqref{eq:markedfourier:1},
\begin{equation}\label{eq:markedfourier:2}
(V_a f)^*(b)={\bf1}_{a\mid b} f^*(b/a),\qquad
 (S_P f)^*(b)=Q_P f^*(Pb) .
\end{equation}
Here $V_a f=f|\operatorname{diag}(a,1)$ for any monic $a$. The constant terms are multiplied by $|a|$ and 1 respectively. The first change sends $(y,r)$ to $(ay,r+\deg a)$. The second uses $((y+c)/P,r-\deg P)$ and summation over $c\bmod P$, which kills all characters not divisible by $P$. Define
\begin{equation}\label{eq:markedfourier:3}
K_P f=f-Q_P^{-1}\sum_{c\bmod P} f|u_{12}(c/P).
\end{equation}
This deletes the constant and exactly the indices divisible by $P$. It is idempotent. The $K_P$ commute for distinct primes and commute with $V_a$ when $(a,P)=1$. When a cochain has all its nonconstant coefficients supported on multiples of $P^r$, it is invariant under $P^{-r}A$-translations by \eqref{eq:markedfourier:1}. If its level contains $P^r$ in the marking modulus, writing it as $V_{P^r}h$ lowers that modulus by $P^r$ by \S\ref{ideals}, iterated. The same works for $r=0$ with no change.

Here and below a level $m$ in an assertion about a family of cochains means level $\Gamma_1^{\rm pr}(m)$. The deletion $K_P$ takes level $m$ to level $mP^2$, with diamonds inflated from $m$. To see this take $\gamma\in\Gamma_0(mP^2)$, write $c=\gamma_{21}$ and use
\[
u_{12}(b/P)\gamma=\gamma_b u_{12}(b'/P),\qquad
        \gamma_b=u_{12}(b/P)\gamma u_{12}(-b'/P).
\]
The choice $b'\equiv b\gamma_{22}/\gamma_{11}\bmod P$ makes $\gamma_b$ integral and permutes the representatives. Its upper left is unchanged modulo $m$, its lower left is $c$ and its determinant is unchanged. This proves the assertion even when $P\mid m$. The same cancellation applies to a weight term whose defect on applying $\gamma_b$ is a fixed multiple of $\mathfrak r(cz+(\gamma_b)_{22})$, since after the last translation the defect becomes the corresponding multiple of $\mathfrak r(cz+\gamma_{22})$, independent of $b$.

A useful injectivity assertion is the following. Suppose $P$ is absent from the level, $L\ne P$ is a prime, $K_L h=h$, and $K_P h=0$. Then $h=0$. Indeed the last equality gives fractional translations, so \S\ref{ideals} gives the parity cochain, which the average in \eqref{eq:markedfourier:3} leaves unchanged before subtraction. Hence $K_L h=0$. For several distinct absent primes their product of deletions is injective on such $h$ by applying the assertion one prime at a time, since the other deletions raise the level only at their own primes. This is valid even for $\ell\mid q+1$.

Index the model cochains by the classes of $R$ modulo $k^\times$, including zero. Define
\begin{equation}\label{eq:markedfourier:4}
\Phi_{n,c}=\frac{\mathfrak r(U_c)}{W_q}
       =\mathfrak r(L_c)+\frac{\mathfrak r(\Delta_n)}{W_q}\ (c\ne0),
       \qquad \Phi_{n,0}=\frac{\mathfrak r(\Delta_n)}{M}.
\end{equation}
At level 1 use just $\Phi_{1,0}$. The nonzero labels transform by $\rho_s\Phi_{n,c}=\Phi_{n,sc}$. The zero label has weight defect $\mathfrak r(c_\gamma z+d_\gamma)/w$ on $\Gamma_0(n)$ since $\Delta_n$ has weight $W_q$. For any monic $b$ one has
\begin{equation}\label{eq:markedfourier:5}
\begin{aligned}
 \Phi_{n,c}^*(b)&=\frac1{q|b|}
         \sum_{\substack{\delta\mid b\\\delta\bmod n\in[c]}}|\delta|,\\
 \Phi_{n,c}^0&=
   \begin{cases}
      q(|c|-B/(q+1)),&c\ne0,\\
      -q B/W_q,&c=0 .
   \end{cases}
 \end{aligned}
\end{equation}
Here divisors in sums are monic. In particular all nonconstant coefficients are integral away from $p$. The initial coefficient at $1$ is $1/q$ for $[c]=[1]$ and zero otherwise, with the unique class at modulus 1 giving $1/q$.

For a verification, the increment of $X(az)$ on a positive edge is the count of $d\in A$ with $|ay-d|\le |a|q^r$, by the exponential product and the linear norm. Its average is $q^{r+1}|a|$ and its Fourier coefficient at the allowed frequency $b$ is this number times $\mathbf1_{a\mid b}$ by periodization on $F/(a^{-1}A)$. Use \eqref{eq:polyp:4} over the integers. The corrections for $L_c$ have zero constant average since $|na-c|=|na|$ for $a\ne0$. The nonconstant numerator terms give the class $[c]$ once, the denominator terms $-w$ copies of the zero class. For $\Delta$ the constant is $-wq$ and the nonconstant numerator and denominator counts at frequency $b$ combine as
\[
-w+wq^2\sum_{\delta\mid b}|\delta|-w\Big(\sum_{\delta\mid b}|\delta|-1\Big)
                 =M\sum_{\delta\mid b}|\delta|.
\]
Multiply by $1/(q|b|)$ and substitute $nz$ via \eqref{eq:markedfourier:2}. This proves \eqref{eq:markedfourier:5}. The grouped products have zero increment eventually on each fixed edge by local uniform convergence, also on the finite sets of edges used for each average. The $q^2$ term here must be retained even though it disappeared in \eqref{eq:polyp:5}.

For an auxiliary $L\nmid n$ each $K_L\Phi_{n,c}$ is $\mathcal O$-valued by \eqref{eq:markedfourier:1}, since its constant is zero. It has level $nL^2$ with the indicated diamond permutation and fixed zero label by \eqref{eq:markedfourier:3} and the weight cancellation there. Thus these deleted cochains can be multiplied by elements of $\mathscr D$ unambiguously. For $P\nmid nL$ the normalized marked eigenvalue relation is
\begin{equation}\label{eq:markedfourier:6}
S_P f_s+V_P f_{s/P}=f_s+Q_P f_{s/P}.
\end{equation}
Here $f_s$ denotes the translate by $\rho_s$ and the second subscript uses multiplication by $P^{-1}$ in the original marking group. Indeed \eqref{eq:markedfourier:5} gives this identity by separating the divisors of $Pb$ according to divisibility by $P$, using \eqref{eq:markedfourier:2}, and the constants after deletion are zero.

To compare the two cusp conventions for the root orders in \cite[Thm.~2.2, Cor.~2.4]{ZhangUnits}, let $(c_a)_{a\mid n}$ be a nonzero integral exponent vector of sum zero. Put $h=\gcd_a c_a$, $m=\deg n$, $S_\pm=\sum_a c_a q^{i_\pm(a)}$ with $i_+(a)=\deg a$, $i_-(a)=m-\deg a$, and $E_j=\sum_a c_av_{P_j}(a)$. For $D_2=q^2-1$,
\[
 q^mS_+-S_-=\sum_a c_a q^{m-\deg a}(q^{2\deg a}-1)
 \equiv D_2\sum_j f_jE_j\pmod{wD_2h}.
\]
Here $[i]_{q^2}\equiv i\bmod w$. After removing the content $h$, $q$ is a unit modulo $wD_2$. Thus $\gcd(wD_2h,wS_+)=\gcd(wD_2h,wS_-)$, and adjoining $S_+$ to the entries $wD_2h,S_-,D_2E_j$ leaves their gcd unchanged. Writing $\Delta_a(z)=\Delta(az)$, we obtain for $\prod_a\Delta_a^{c_a}$ the analytic and modular root orders, respectively,
\[
  \gcd(wD_2h,wS_-),\qquad
  \gcd(wD_2h,S_-,D_2E_1,\ldots,D_2E_t).
\]
\needspace{4\baselineskip}
\subsection{Elimination at the primes of the level}\label{elimination}
Suppose a $\mathscr D$-valued harmonic cochain $f$ of level $n$ and all its diamond translates $f_s$ satisfy \eqref{eq:markedfourier:6} for every $P\nmid n$. We determine the nonconstant Fourier coefficients of all the diamond translates. There are unique $x_c\in\mathscr D$ such that for all monic $b$
\begin{equation}\label{eq:elimination:1}
f_s^*(b)=\sum_{c\in\mathcal S\cup\{0\}}
                              x_c\,\Phi_{n,sc}^*(b) .
\end{equation}

Fix $L\nmid n$ and start with $K_L f_s$. In this proof one can index $s$ by tuples of local units at all primes, using their reductions at the level in force. This is just the inverse limit of the finite unit groups. The family currently depends only on $s\bmod n$, up to constants, even though the level is $nL^2$. Process the vectors
\[
(r_1,\ldots,r_t),\quad 0\le r_i\le a_i,
       \qquad a=\prod_i P_i^{r_i},\quad m=n/a
\]
in increasing lexicographic order, using the truncated valuations $r_i(b)=\min(\operatorname{ord}_{P_i}b,a_i)$. The block to subtract at this step is
\begin{equation}\label{eq:elimination:2}
K_L\Phi_{n,ac}=V_a K_L\Phi_{m,c}
 \quad\big(c\in(A/m)^\times/k^\times\big)
\end{equation}
with the unique zero label when $m=1$. This equality follows directly from \eqref{eq:markedfourier:4}. These cochains have no nonconstant coefficient at an earlier vector, since their contributing divisor is a multiple of $a$. We maintain that earlier vectors have vanished for every $s$. All current families remain fixed by $K_L$ and satisfy \eqref{eq:markedfourier:6} outside $nL$.

Let $D_s$ denote the current remainder. At $P_1$ every nonconstant surviving index is divisible by $P_1^{r_1}$. Lower by this power using \S\ref{markedfourier} and \S\ref{ideals}, thus replacing a coefficient at $P_1^{r_1}b$ by the coefficient at $b$ of the new family. If $r_1<a_1$, now apply $K_{P_1}$ to keep exactly the requested truncated exponent. If $r_1=a_1$, apply no deletion there. Repeat in the chosen order. At step $i$ only indices with exactly the previous truncated exponents are being considered, so lexicographic vanishing gives the required divisibility by $P_i^{r_i}$. The previous deletions did not raise the level at $P_i$. Thus the lowering applies also for $0<r_i<a_i$.

The resulting family $h_s$ satisfies
\begin{equation}\label{eq:elimination:3}
\begin{gathered}
     h_s^*(b)=D_s^*(ab)\ \text{if }(b,mL)=1,\qquad
     h_s^*(b)=0\ \text{otherwise},\\
     K_L h_s=h_s,\qquad
     \text{its level divides }\ mL^2\prod_{P\mid m}P^2 .
 \end{gathered}
\end{equation}
To check the dependence of $h_s$ on $s\bmod m$ up to constants, track the diamond translates before each inflation. Before any step we have the family of diamond translates at the current level by \eqref{eq:markedfourier:3}. After a lowering, conjugation as in \S\ref{ideals} gives the family of diamond translates at the lower level. After a deletion the lifting computation in \S\ref{markedfourier} makes it the family inflated from the level just before deletion. At a given $P_i$ compare two unit tuples differing only there and agreeing modulo $P_i^{a_i-r_i}$. Just after lowering at $i$ and before any deletion there, their diamonds agree at the current level, so their values agree through every subsequent operation. The $L$ component was immaterial from the start. Changing the tuple by a simultaneous constant does nothing, so these comparisons prove the assertion. For $m=1$ there is just one value.

Apply the same operations to \eqref{eq:elimination:2} and its translates. They give
\[
\Big(\prod_{P\mid m}K_P\Big)K_L\Phi_{m,sc}.
\]
At $b=1$ their coefficients constitute a permuted identity matrix times $1/q$ over the unit classes modulo $m$. In particular one can choose unique coefficients in $\mathscr D$ matching $h_s^*(1)$ for all $s$, including when $\ell$ divides the number of labels. Subtract the corresponding block from the original family and perform the operations on the difference. The new $h_s$ has zero first coefficient.

For $P\nmid nL$, \eqref{eq:markedfourier:2}, \eqref{eq:markedfourier:6} give for the coefficients of the original remainder
\begin{equation}\label{eq:elimination:4}
Q_P D_s^*(Pb)= D_s^*(b)+Q_P D_{s/P}^*(b)
                         -{\bf1}_{P\mid b}D_{s/P}^*(b/P).
\end{equation}
In this formula take starting indices $ab$ with $(b,nL)=1$. Since $(a,P)=1$, induction on the degree of $b$ shows the new $h_s^*(b)$ vanish for all such $b$. The other coefficients vanish already if $(b,mL)\ne1$. Thus the only possible nonzero indices involve a prime $P\mid n$ absent from $m$. Applying the product of $K_P$ over those absent primes gives zero by \eqref{eq:markedfourier:1} and $K_Lh_s=h_s$. They are absent from the level in \eqref{eq:elimination:3}, so injectivity from \S\ref{markedfourier} gives $h_s=0$ before those deletions. This proves the induction step, including the case of no absent primes. At the end all coefficients of $K_L f_s$ are accounted for.

For independence of $L$, the coefficient choices can be read just at $b=a\mid n$ on the translated families, in the same order. The diagonal is again the permuted $1/q$ and earlier subtractions are independent of $L$, since $L\nmid n$. Vary $L$ to recover any desired frequency in the original family. This proves \eqref{eq:elimination:1} and uniqueness. The argument neither decomposes into diamond eigencharacters nor divides by the index of an intermediate level.

Suppose $f^0=0$ in \eqref{eq:elimination:1}. Lift the coefficients arbitrarily to $\mathbb Q_\ell$, writing the lifts as $x_c$ again. Let $\mathfrak h_\infty$ on positive edges have value $q^{r+1}$ and extend by antisymmetry. It is harmonic. By \eqref{eq:markedfourier:1} and \eqref{eq:markedfourier:5} a lift of $f$ modulo integral cochains is
\begin{equation}\label{eq:elimination:5}
\begin{aligned}
 \widetilde f&=\sum_{c\ne0}x_c\Phi_{n,c}+x_0\Phi_{n,0}
                                      +\lambda\mathfrak h_\infty,\\
 \lambda&=\frac{B x_0}{W_q}
          +\sum_{c\ne0} x_c\left(\frac B{q+1}-|c|\right).
 \end{aligned}
\end{equation}
We show that the last two terms can be removed after changing lifts. Use $\gamma=u_{21}(n)\in\Gamma_1^{\rm pr}(n)$. For an edge of origin scale $T^r$ write $q^v$ for the norm of $nz+1$ at its origin. If this norm has log increment $\delta=0$ or 1, the image origin scale has exponent $r-2v$ and the image is positive or negative respectively. This follows from the lattice norm formula, or the transformation of imaginary distance by $|nz+1|^{-2}$. The weight defect is $\delta x_0/w$. With center $(T-1)/n$ and radius $q^{-2}/B$ one has $v=1$, $\delta=0$. Thus invariance of $f$ forces $W_q\lambda\in\mathcal O$, since $q^{-2}-1$ is $W_q$ times a unit. With center zero and radius one, $v=\deg n$, $\delta=1$, giving
\[
x_0/w-\lambda(q^{-2v}+q)\in\mathcal O .
\]
Since $q^{-2v}-1$ is divisible by $W_q$ in $\mathcal O$, this implies $x_0-W_q\lambda\in w\mathcal O$ and in particular $x_0\in\mathcal O$.

We may therefore choose $x_0=0$ in \eqref{eq:elimination:5}. The same two tests give $(q+1)\lambda\in\mathcal O$. Changing one nonzero-class lift by $u_0\in\mathcal O$ changes $\lambda$ modulo $\mathcal O$ by $B u_0/(q+1)$, which covers every such class because $B$ is an $\ell$-unit. This kills the last term. We have proved
\begin{equation}\label{eq:elimination:6}
f\equiv\frac1{W_q}\sum_{c\in\mathcal S}x_c
                                 \mathfrak r(U_c)\pmod{\mathcal O}.
\end{equation}
The ability to change a single nonzero label here is a reason to work first on $Y_1$. At an intermediate level such a change need not preserve orbit symmetry. Using an average over $G_H$ would lose precisely the primes of interest.
\needspace{4\baselineskip}
\subsection{The finest quotient on a curve}\label{curvend}
The following argument works for every local residue cardinality $Q$ with log norms to base $Q$, in particular for $Q=q$ in the marked calculation. If $m$ is prime to $p$ and a meromorphic $f$ on $\Omega$ has all orders divisible by $m$, define $\overline{\mathfrak r}_m(f)$ by removing its divisor by an $m$-th power in a rational neighborhood of any finite subtree and reducing the remaining unit increments modulo $m$. On the projective line with finitely many open discs removed one can remove the finitely many orders using linear factors and a compensating point in the omitted set. Two choices differ by a unit power on the smaller neighborhood. Rational approximation on a larger domain gives the integral harmonicity and affine norm rule for the remaining unit on all specified edges, since the zeros and poles of an approximating unit are outside the larger domain. For ratios of linear forms these statements follow from the ball norm. This proves that the local calculations agree and are multiplicative-to-additive and equivariant for pullback.

The root criterion needed here is
\begin{equation}\label{eq:curvend:1}
\overline{\mathfrak r}_m(f)=0
                 \quad\Longrightarrow\quad f=v^m
                   \text{ meromorphically on }\Omega .
\end{equation}
Exhaust by the connected rational domains obtained from finite balls of vertices. For a fixed domain work first on a larger one containing an extra edge in each outgoing direction. Remove the divisor as above and approximate the remaining unit there by a rational unit with quotient of distance less than 1 from 1 in supremum norm. This quotient has an analytic $m$-th root by Hensel. In each deleted disc of the smaller domain the total signed order of the rational approximation is a multiple of $m$ by the outgoing increment on the extra edge. Move all points in that disc to a common center. Each change contributes, up to a scalar, a factor within distance less than 1 from 1 on the smaller domain, by the ratio of linear factors in the disc or its reciprocal chart. The centered divisor is divisible by $m$ on the projective line. This proves existence on the smaller domain. Successive roots on nested domains differ on connected overlaps by constants in $\mu_m$, and can be matched. This proves \eqref{eq:curvend:1}.

Let $x\in J_1(K)[\ell^\infty]$. Choose $m=\ell^j$ annihilating $x$ with $w_\ell\mid m$, where $a_\ell$ denotes the full $\ell$-part of an integer $a$. Move a $K$-divisor $D$ representing $x$ off the finite cusp set by weak approximation and take $\operatorname{div}f=mD$ over $K$. The cochain
\[
h=\overline{\mathfrak r}_m(f)/m
                         \quad\text{in }\mathscr D
\]
uses the natural injection $\mathbb Z/m\to\mathscr D$. It vanishes far on every cusp ray, since $f$ has a nonzero finite value at each cusp. Thus $h^0=0$ by \eqref{eq:markedfourier:1}. By \eqref{eq:charts:15} the divisor obtained by the difference of the two operators on $D$ is principal. The corresponding quotient of the norm products of $f$ is an $m$-th power up to scalar by \eqref{eq:charts:13}. Equivariance of the residue cochain gives \eqref{eq:markedfourier:6} for all diamond translates. We can now apply \eqref{eq:elimination:6}. The coefficients $mx_c$ are integral at $\ell$ by the triangular calculation at the indices $a\mid n$ on all translates in \S\ref{elimination}, since $mh_s=0$. The changes of lifts in \S\ref{elimination} do not affect this.

Choose integers $A_c\equiv mx_c\bmod mW_q\mathcal O$ and put $F_A=\prod U_c^{A_c}$. Thus $\mathfrak r(F_A)/W_q$ is integral at $\ell$ and agrees with $\overline{\mathfrak r}_m(f)$ modulo $m\mathcal O$. Let $k_0=(W_q)_\ell$, $W_q'=W_q/k_0$. Then $k_0$ divides the integer increment at every edge. By \eqref{eq:polydiff:1} there is an analytic unit with $k_0$-th power $F_A$, after taking a root of a constant. Choose $sW_q'\equiv1\bmod m$ and let $U$ be the $s$-th power of that root. We obtain
\begin{equation}\label{eq:curvend:2}
U^{k_0}=F_A^s,\qquad
 \overline{\mathfrak r}_m(f/U)=0,\qquad
 v^m=f/U,\qquad v^{mk_0}=f^{k_0}/F_A^s .
\end{equation}
The third equality uses \eqref{eq:curvend:1}. No division by $W_q$ in a finite coefficient group is being used here.

The last power in \eqref{eq:curvend:2} lies in $K(X_1)^\times$. Thus $v$ has a constant multiplier of $\ell$-power order. By the local Galois argument of \S\ref{polytraces} its values lie in $k^\times$. It is already trivial if $\ell\nmid w$, and in all cases its order $\nu$ divides $m$. The function $v^\nu$ is invariant and meromorphic at the cusps. Its divisor is
\begin{equation}\label{eq:curvend:3}
\nu D-\frac{\nu s}{mk_0}\operatorname{div} F_A .
\end{equation}
To see that this is a $K$-divisor, note that the second term has integral coefficients because the left side and $\nu D$ do, and the coefficients are constant on the separable cusp orbits. Normalize $v$ by a scalar to make $v^\nu$ rational over $K$ using \S\ref{charts}. This step is essential since \eqref{eq:curvend:2} concerns a power possibly larger than $\nu$. By Theorem~\ref{result:characters:1} the character is congruence. On $\Gamma_1^{\rm pr}(n)$ the determinant and first-entry factorization of Lemma~\ref{detfactor} and the scalar condition give $\chi=(\det/a^2)^b$ for some $b\bmod w$.

We give an explicit analytic representative. Let $\mathfrak h_n$ be a constant times the inverse product of the representatives of the $k$-lines of the $T$-division points of the lattice $\widetilde\pi(nAz+A)$, so $\mathfrak h_n^w=\Delta_n$ by the $T$-action. It has weight $q+1$ and character $(\det)^{-1}$ on $\Gamma_0(n)$. Put $\mathfrak b_n=\operatorname{diag}(n,1)$. Then $\mathfrak b_n\gamma \mathfrak b_n^{-1}$ acts on the labels modulo $T$ with this same determinant before inversion. The product of the scalar changes of representatives of the lines of a finite $k$-space under an invertible linear map is its determinant. It is multiplicative, trivial on elementary transvections by their order, and equals $a^{q^{h-1}}=a$ for $\operatorname{diag}(a,1,\ldots,1)$ in dimension $h$ by choosing the first nonzero entry to be one. These matrices generate. This verifies the assertion also when $T\mid n$.

The unit $R_0=\mathfrak h_n L_1^{q+1}$ has weight zero, character $a^2/\det$ on $\Gamma_1^{\rm pr}(n)$, and $R_0^w=U_1$ with label $1$. Take $R=R_0^{-b}$. Then $v/R$ is invariant and meromorphic at the cusps by its power equation. It has exactly the divisor of $D$ on the interior by \eqref{eq:curvend:3}. Its $w$-th power is rational over $K$, since $\nu\mid w$ after normalization. The remaining boundary difference is therefore integral and rational by the separable cusp calculation. The principal relation descends by \S\ref{charts}. This proves $x\in C_{\rm div,1}$.

Together with \eqref{eq:polyp:8} and \eqref{eq:charts:11} this gives $\operatorname{Pic}(Y_{1,K})_{\rm tors}=0$. Thus the full group of rational torsion on the compact Jacobian at this endpoint is represented by rational cusp divisors.
Choose one representative per class of $\mathcal S$. For $x\in\mathbb Z[\mathcal S]$ put $\operatorname{aug}(x)=\sum_c x_c$ (the signed sum) and write $L^x=\prod_c L_c^{x_c}$. We claim
\begin{equation}\label{eq:curvend:4}
\begin{aligned}
 \mathscr L&=\{x\in\mathbb Z[\mathcal S]: \operatorname{aug}(x)\equiv0\bmod W_q\},\\
 \mathscr L&\xrightarrow{\ \sim\ }
       \mathcal O(Y_{1,K})^\times/K^\times,\qquad
 x\longmapsto F_x=L^x\Delta_n^{\operatorname{aug}(x)/W_q}.
 \end{aligned}
\end{equation}
Indeed $F_x$ is a unit over $K$ by writing it with the ratios $L_c/L_1$ and $U_1$. Its $W_q$-th power is $\prod U_c^{x_c}$. To prove independence of the cochains $\Phi_{n,c}$ for $c\ne0$ over $\mathbb Q$, write $f=\sum x_c\Phi_{n,c}$ and put $e(b)=q|b|f^*(b)$. Divisor inversion in \eqref{eq:markedfourier:5} gives
\begin{equation}\label{eq:curvend:5}
\sum_{a\mid b}\mu_A(b/a)e(a)
                     =|b|x_{[b\bmod n]}\quad (b\not\equiv0\bmod n),
\end{equation}
where $\mu_A$ denotes the polynomial Möbius function and the zero label has coefficient zero. Each class occurs. This gives rank $|\mathcal S|$, the upper bound from \eqref{eq:charts:9} and degree zero.

It follows that a positive power of every arithmetic unit agrees modulo constants with a product of the known units. This defines its rational exponent vector $x$. Its cochain is $\sum x_c\Phi_{n,c}$. Formula \eqref{eq:curvend:5} gives $x_c\in\mathbb Z[1/p]$, since the cochain is integral. If a denominator at $p$ remains, take minimal $j>0$ with $y=p^j x$ integral. Then $f^{W_q p^j}$ for our unit $f$ equals $\prod U_c^{y_c}$ up to a constant. Differentiating and using the independence of \eqref{eq:polyp:5} in \S\ref{polyp} forces every $y_c\equiv0\bmod p$, impossible. Thus $x$ is integral.

The equality $f^{W_q}=\text{constant}\cdot\prod U_c^{x_c}$ now follows by taking roots of constants. By \eqref{eq:charts:10} at infinity,
\[
W_q\,\operatorname{ord}_\infty f
                 =B \operatorname{aug}(x)-(q+1)\sum |c|x_c .
\]
Thus $q+1\mid \operatorname{aug}(x)$. Compare $f$ with $L^x \mathfrak h_n^{\operatorname{aug}(x)/(q+1)}$, whose $W_q$-th power is the same up to a scalar. On $\operatorname{diag}(1,d)$ with $d\in k^\times$, invariance of $f$ forces $w\mid \operatorname{aug}(x)/(q+1)$ by the transformation law of $\mathfrak h_n$. This proves \eqref{eq:curvend:4} integrally, including the shared factor 2. Under $G_H$ this is the usual permutation lattice with the one augmentation condition. To compare with \eqref{markedinput}, factor the derivative-one quotient isogeny as $u_J(Y)=a_J\prod_{j\in J}(Y-j)$. For a lift $t_c$ of $c$, the product of the points of that fiber is $u_J(t_c)/a_J$, since $J=-J$. Before rescaling the target, its discriminant is $\Delta_\phi^B a_J^{-W_q}$. Rescaling cancels in the product of weight zero. Thus
\[
 \Delta_\phi^{-B\operatorname{aug}(x)/W_q}\prod_c V_c^{x_c}
   =\left(\Delta_n^{\operatorname{aug}(x)/W_q}\prod_c L_c^{x_c}\right)^{-1}
\]
for compatible choices of representatives. In particular inversion identifies the two integral lattices, including the scalar action on their lifts.
\needspace{4\baselineskip}
\subsection{Fourier coefficients on the tuple of components}\label{tuplefourier}
In rank two we use $m=w$, $W_Q=Q^2-1$ and $M=wW_Q$.
Let $\ell\ne p$, $\mathcal O=\mathbb Z_\ell$, $D_\ell=\mathbb Q_\ell/\mathcal O$. Use the tree of $\mathrm{PGL}_2(F)$ and log norms to base $Q$. A positive edge goes from the ball of center $y$ and radius $Q^r$ to its parent. Every other orientation is its reverse. Write $f_r(y)$ for the value of a cochain there. Alternating harmonic cochains satisfy the sum over the $Q$ children relation. For an analytic unit $u$ write $\mathfrak r(u)$ for the terminal minus initial log norm increment on the section. We use the integral van der Put isomorphism of units modulo constants with integral harmonic cochains \cite[Thm.~3.11]{Gv}. The quotient graph of any of our groups has a finite core and finitely many cuspidal rays \cite[II.2]{Trees}. This also follows by classifying bundles with a given restriction off infinity. Up to twisting by infinity, bounded instability gives finitely many bundles, and for a large slope gap the two lines split by vanishing of the extension group. In that range the upper shears are transitive on the forward choices away from the distinguished neighbor by Riemann--Roch. A finite level separates each of these ends into finitely many ends.

Use a rational differential $\omega$ on $C$ to pair $b,y\in F$ by the additive character obtained from $\operatorname{Tr}\operatorname{res}_\infty(by\omega)$ and a fixed nontrivial character of $\mathbb F_q$. Let $\kappa$ be the finite class of its divisor. The annihilator of $L$ is the set of $b\in K$ for which
\[
D=(b)L(\omega)_{\rm fin}
\]
is integral, together with zero. This is residue duality. More explicitly the residue theorem gives the inclusion. The characters of $F/(L+\pi_\infty^{-r}\mathcal O_\infty)$ are represented by $H^0(C,\Omega_C^1(L_{\rm div}-r\infty))$, where $L_{\rm div}$ is the positive-convention divisor of $L$. Indeed the quotient is $H^1(C,\mathcal O_C(-L_{\rm div}+r\infty))$ by the adelic description, and the pairing is Serre duality. Thus for $b\ne0$ the largest allowed $r$ is
\[
r_b=v_\infty(b\omega),\qquad
 \deg D=\deg L+2g_C-2-dr_b .
\]
The coefficient at this radius is the average against the negative character using Haar probability on $F/L$. At smaller $r$ it is multiplied by $Q^{r-r_b}$ by harmonicity. Normalize additive volume by $\operatorname{vol}(\mathcal O_\infty)=1$. Then
\[
\operatorname{vol}(F/L)=q^{g_C-1+\deg L},\qquad
 \mathfrak b_L(r)=Q^r/\operatorname{vol}(F/L),\qquad \mathfrak b_L(r_b)=q^{g_C-1}/|D|.
\]
The covolume follows by Riemann--Roch. A constant Fourier term is a multiple of $\mathfrak b_L(r)$. It vanishes for a family of finite support on the quotient since for large $r$ every center is equivalent by translation and the end has value zero.

By separate diagonal changes and constant scaling, the nonconstant coefficients for a level family have labels $(a,D)$ with $a=[I]$ and $[J]=a+[D]-\kappa$. Every such pair occurs. A change of representatives multiplies the frequency by a rational scalar and shifts the radii by its valuation, giving the same coefficient. For Fourier inversion one may adjoin $p$-th roots of unity. Denominators of averages are $p$-powers. The sums over constant multiples of a character are $m$ or $-1$ and the coefficients themselves lie in the original module by the same grouping. This works also with $D_\ell$ coefficients.

For a class $\alpha$ choose an integral representative $m_\alpha$ prime to the level. Put
\[
Z_{\alpha j}=m_\alpha^{-1}(jI\oplus J),\qquad
 B_c=-W_Q\sum_{[D]=-c}|D|,\qquad j\mid\mathfrak n ,
\]
where the last sum defining $B_c$ means evaluation of the partial zeta series at $q$ by rational continuation \S\ref{ordermatrix}. Here $\Delta_Z$ is the nonvanishing weight-$W_Q$ discriminant of \S\ref{weights} for the lattice $Z$ evaluated on $(z,1)^t$. Up to constants the leading coefficient of the action of $a\notin\mathbb F_q$ is $\Delta_Z^{(q^{2\deg a}-1)/W_Q}$. Put $G_{\alpha j}=\mathfrak r(\Delta_{Z_{\alpha j}})/M$ on the section. Individual summands have a weight defect under a change of basis. Their positive-edge expansions have
\begin{equation}\label{eq:tuplefourier:1}
\begin{aligned}
 G_{\alpha j}^{\,0}(r)&=-\mathfrak b_L(r)|j|B_{a+[j]-\alpha}/W_Q,\\
 G_{\alpha j}^{\,*}(a,D)&=
 q^{g_C-1}{\bf1}_{j\mid D}
  \sum_{\substack{b\mid D/j\\ a+[D]-[b]=\alpha}} |b|^{-1}.
\end{aligned}
\end{equation}
\begin{proof}[Proof of \eqref{eq:tuplefourier:1}]
For the constant term take a large radius. The translation lattice for the displayed discriminant is $j^{-1}L$. In its fine translation parameter the order is $mB_{a+[j]-\alpha}$ \S\ref{ordermatrix}. The increment of the log norm of its exponential is the number of lattice points in the ball, by the exponential product, hence $|j|\mathfrak b_L(r)$ there. Harmonicity gives the stated constant at all radii.

At a nonzero frequency use the ball count \eqref{curveball} with $h=r$. Integrating the translated ball count gives $|jE_x|\mathfrak b_L(r)$ if $jE_x\mid D$, and zero otherwise, by character orthogonality. Each such ideal $E_x$ of class $\alpha-[j]-a$ has $m$ choices of $x$. Thus the cutoff may be taken past every contributing $x$. Substitute $b=D/(jE_x)$ at $r_b$ (the radius of the original frequency). This gives \eqref{eq:tuplefourier:1}.
\end{proof}

\begin{lemma}\label{result:tuplefourier:1}
Let $h$ be a family of finitely supported harmonic cochains with values in $D_\ell$, satisfying the normalized equations of Lemma~\ref{result:idealchanges:1} away from $\mathfrak n$. There are unique coefficients $c_{\alpha j}\in D_\ell$ giving the nonconstant coefficients of $h$ as those of $\sum c_{\alpha j}G_{\alpha j}$ via \eqref{eq:tuplefourier:1}. If $b h=0$, all $b c_{\alpha j}=0$.
\end{lemma}

\begin{proof}
On the nonconstant coefficients $U_P$ gives $|P|h^*(a,PD)$, $V_P$ gives $\mathbf1_{P\mid D}h^*(a+[P],D/P)$ and $Z_P^{-1}$ adds $[P]$ to $a$. These follow by changing the translation lattice and summing the translates. Consequently, with $N=|P|$, at a good prime
\begin{equation}\label{eq:tuplefourier:2}
N h^*(a,PD)=h^*(a,D)+N h^*(a+[P],D)
                    -\mathbf1_{P\mid D}h^*(a+[P],D/P).
\end{equation}
Formula \eqref{eq:tuplefourier:1} satisfies \eqref{eq:tuplefourier:2} by separating the powers of $P$ in $b$. At $D=j\mid\mathfrak n$ the new coefficients enter as the permutation $a\mapsto a+[j]$ times $q^{g_C-1}$, a unit. Triangular inversion proves uniqueness, the assertion on annihilators and equality at every $D$ with level valuations at most the level exponents, by \eqref{eq:tuplefourier:2}.

For an integral ideal $B$ write $K_B$ for one minus the average of translations by $B^{-1}L/L$. It deletes the constant and precisely the frequencies divisible by $B$. It sends level $\mathfrak a$ at worst to $\mathfrak a B^2$. Indeed an old flag change with lower entry additionally divisible by $B^2$ permutes these translates modulo integral translations by triangular conjugation. In local coordinates, for a matrix with entries $a,b_0,c,d'$ the new translate of $t$ is congruent to $(b_0+td')/(a+tc)$ modulo integral entries at $B$. The denominator there is a unit and the map on allowed fractional residues is a bijection, with inverse given by the inverse matrix. Away from $B$ one uses the unchanged integral flag, then the Chinese remainder theorem. For a single discriminant increment the same operation cancels its weight defect, since the lower row of a translation times the change of basis is unchanged. Thus $K_B G_{\alpha j}$ is a genuine family at the raised level. It has integral coefficients at $\ell$ by \eqref{eq:tuplefourier:1} and Fourier inversion.

Apply $K_R$ for an auxiliary good prime $R$ to $h$ and subtract $\sum c_{\alpha j}K_RG_{\alpha j}$. Call the resulting family $f$. Its constant term is zero, $U_R f=0$, and it satisfies \eqref{eq:tuplefourier:2} at primes outside $\mathfrak n R$. Its coefficients vanish at the bounded indices just obtained. We show it vanishes identically.

Induct on the profile $v_i=\min(v_{P_i}(D),a_i)$ in any order refining the componentwise order. Put $j=\prod P_i^{v_i}$, and let $S$ consist of the saturated positions $v_i=a_i$. Apply the product of $K_{P_i^{v_i+1}}$ for $i\notin S$. The surviving indices are all divisible by $j$, by the induction hypothesis. Thus the resulting family is $V_j f'$ by \S\ref{idealchanges} and Fourier inversion. The raised level of $f'$ is prime to the primes in $S$, because the projections raised only the other exponents. Moreover $U_R f'=0$, by the coefficient rule including the zero constant. If we now apply $\prod_{i\in S}K_{P_i}$, the result is zero. Indeed its surviving coefficients could only come from indices of the original family with level valuations exactly $v_i$ and they have already been shown to vanish using \eqref{eq:tuplefourier:2}.

For a prime $P$ outside the current level, $K_P$ is injective on the kernel of $U_R$ when $P\ne R$. A family killed by $K_P$ has the extra $P^{-1}L$-translations. By \S\ref{idealchanges} it is constant by parity in each chart. Every translation fixes this cochain and $U_R$ is $|R|$ times the corresponding value in the chart $(I,RJ)$, so it cannot vanish on a nonzero such family. This injectivity applies successively, since all other projections preserve the $U_R$ kernel and do not raise the level at the prime still to be removed. It proves $f'=0$ and hence vanishing at the given profile. This finishes the induction. Finally vary $R$ away from a prescribed frequency. The triangular coefficients were obtained before choosing $R$, so the assertion follows for every $D$.
\end{proof}

\needspace{4\baselineskip}
\subsection{The constant term and the common root}\label{commonroot}
\begin{lemma}\label{result:commonroot:1}
Suppose some $R\mid\mathfrak n$ has degree coprime to $2d$. Choose lifts $c_{\alpha j}\in\mathbb Q_\ell$ in Lemma~\ref{result:tuplefourier:1}. They can be adjusted by elements of $\mathcal O$ so that $\sum c_{\alpha j}=0$ and
\[
h=\sum_{\alpha,j} c_{\alpha j}G_{\alpha j}
                         \pmod{\mathcal O}
\]
on every component, at every edge.
\end{lemma}

\begin{proof}
Let $S=\sum c_{\alpha j}$ and $L_a=\sum c_{\alpha j}|j|B_{a+[j]-\alpha}$. By \eqref{eq:tuplefourier:1} the expression before adjustment is
\begin{equation}\label{eq:commonroot:1}
h=\sum c_{\alpha j}G_{\alpha j}
                       +\mathfrak b_L L_a/W_Q\pmod{\mathcal O},
\end{equation}
with alternating extension of $\mathfrak b_L$. Take $\gamma=\left(\begin{smallmatrix}1&0\\c&1\end{smallmatrix}\right)$ with $0\ne c\in\mathfrak n L^{-1}$. On a positive edge suppose the initial log norm of $cz+1$ is $v$ and its increment is $\epsilon\in\{0,1\}$. The image has initial radius exponent $r-2v$, and is positive for $\epsilon=0$, negative for $\epsilon=1$. This follows by the lattice norm formula, or by the change of imaginary distance under a fractional linear transformation. The discriminant part changes by $\epsilon S/m$. Take an edge with $v=1,\epsilon=0$, using a center $(\pi_\infty^{-1}-1)/c$ and a sufficiently small radius. Invariance forces $L_a\in\mathcal O$ because $(Q^{-2}-1)/W_Q$ is a unit. At center zero and radius one take $|c|\ge1$, so $\epsilon=1$. We obtain
\[
S/m-q^{1-g_C-\deg L}L_a/(Q-1)\in\mathcal O,
\]
since $1+Q^{-2v-1}\equiv1+Q\bmod W_Q\mathcal O$. With $I$ fixed, vary $J$ by a fractional ideal of degree one (the finite degrees have gcd one). Subtraction gives $mL_a/(Q-1)\in\mathcal O$ and hence $S\in\mathcal O$. Varying $J$ supplies the second congruence.

Adjust the lifts to make $S=0$. The argument then gives $L_a\in (Q-1)\mathcal O$ for every $a$. We need to remove $L_0/(Q-1)$ modulo $s=Q+1$. The Riemann--Roch tail at a large degree $e\equiv0\bmod d$ gives
\[
B_0\equiv q^{1-g_C-d}\,((Q-1)/m)\pmod{W_Q\mathbb Z[1/p]} .
\]
In fact the number in the compatible degree $e$ is $q^{e+1-g_C-d}(Q-1)/m$ after excluding infinity, and the tail evaluated at $q$ has ratio $Q^2$. Add an integral multiple of the difference of the coordinates $([R],R)$ and $(0,A)$. The change of $L_0/(Q-1)$ per unit is
\[
(|R|-1)B_0/(Q-1)\equiv q^{1-g_C-d}[\deg R]_q\pmod{s\mathcal O}.
\]
This is invertible modulo $s$ since $\gcd(\deg R,2d)=1$. Indeed any common prime divisor must divide $q-1$ and $q^d+1$, hence be two, and then the degree is odd. Thus $L_0\in W_Q\mathcal O$ can be arranged. The discriminant sum now has true weight zero. Each component admits a flag presentation with $I=A$, by Steinitz classification and flag transitivity. In these charts the error term in \eqref{eq:commonroot:1} is integral. Transport gives equality on every component.
\end{proof}

For meromorphic functions with orders divisible by $b$ prime to $p$ use the equivariant harmonic cochain $\overline{\mathfrak r}_b$ of \S\ref{curvend} with residue cardinality $Q$. By \eqref{eq:curvend:1} its vanishing gives a meromorphic $b$-th root on $\Omega$.

\begin{prop}\label{result:commonroot:2}
For a level as in Lemma~\ref{result:commonroot:1}, let $x\in J(H_A)[\ell^\infty]$ with $\ell\ne p$. Choose its conjugate tuple, represented by a tuple $D$ of degree-zero divisors supported off the cusps. There is, on each component, a meromorphic $v$ on $\Omega$ whose interior divisor is the pullback of $D$, with a finite character of $\Gamma_0$ in $\mathbb F_Q^\times$. A common power of these $v$ is, up to constants, the tuple of conjugates of one rational function over $H_A$. In particular all conjugates of this power admit roots on $\Omega$ of that same order.
\end{prop}

\begin{proof}
Choose $b$ a power of $\ell$ killing $x$ and divisible by the $\ell$-part of $(Q-1)$. Move a representative away from the finite boundary by weak approximation and choose the conjugate functions $f$ with $\operatorname{div} f=bD$. The family
\[
h=\overline{\mathfrak r}_b(f)/b
\]
has finite support because $f$ has order zero at all cusps. It satisfies the equations of Lemma~\ref{result:idealchanges:1}. Indeed the corresponding norm product divided by $f^{|P|}Z_P f$ is a $b$-th power up to a constant, since the relation holds on divisor classes. Apply Lemmas~\ref{result:tuplefourier:1} and~\ref{result:commonroot:1}. The lifts satisfy $b c_{\alpha j}\in\mathcal O$. Choose ordinary integers $A_{\alpha j}$ of sum zero congruent to $bc_{\alpha j}$ modulo $bM\mathcal O$, correcting one coordinate by the sum. Put
\[
F_A=\prod\Delta_{Z_{\alpha j}}^{A_{\alpha j}} .
\]
These are, up to scalars, simultaneous conjugate functions by the ideal-isogeny construction \S\ref{transport}. In particular the same exponents work at all embeddings. The increments $\mathfrak r(F_A)/M$ are $\ell$-integral and agree modulo $b\mathcal O$ with the cochain of $f$. Put $k=M_\ell$, the $\ell$-part of $M$, and choose an integer $u$ with $uM/k\equiv1\bmod b$. By the integral van der Put theorem there is an analytic unit $U$ with $U^k=F_A^u$. Its increments equal those of $f$ modulo $b$. Consequently there is a meromorphic $v$ with
\begin{equation}\label{eq:commonroot:2}
v^b=f/U,\qquad v^{bk}= f^k/F_A^u .
\end{equation}
The second equality implies that $v(\gamma z)/v(z)$ is a constant $bk$-th root of unity. It belongs to $F$ because the right side of \eqref{eq:commonroot:2} is rational over $F$ up to a constant, the action commutes with the local Galois group, and two roots differ by a constant. Here the analytic parametrization is over $F$ in each chosen embedding. It can also be checked on the coefficient functions of the lattice exponential, as in \S\ref{coordinates}. Thus the character has values in $\mathbb F_Q^\times$, and its order divides $b$. The unit $U$ is invariant. Its divisor is determined by the same rational combination of discriminant divisors on every component. Hence $\operatorname{div}(v^b)=bD-\operatorname{div}U$ is an $H_A$-divisor on each, transported by conjugation. The boundary coefficients descend because the cusps are separable. A geometrically principal rational divisor has a rational generator by base change of the space of sections. We may therefore normalize the $v$ so that $v^b$ form a tuple of conjugates. This proves the proposition.
\end{proof}

The character in Proposition~\ref{result:commonroot:2} satisfies the hypotheses of Theorem~\ref{result:characters:2} on the enlarged level. It remains to pass back to the given component at the original level.
\needspace{4\baselineskip}
\subsection{Removing the auxiliary prime}\label{auxprime}
\begin{prop}\label{result:auxprime:1}
Let $R\nmid\mathfrak n$ be a prime and $\mathfrak N=\mathfrak nR$. The forgetful pullback
\[
\operatorname{Pic}(U_{\mathfrak n,\mathbb C_\infty})
              \longrightarrow \operatorname{Pic}(U_{\mathfrak N,\mathbb C_\infty})
\]
is injective. Here the component upstairs is chosen with the same underlying $Y$. The assertion includes $\mathfrak n=A$.
\end{prop}

\begin{proof}
Work on a single full $\mathfrak N$ component and keep the central scalars. Let $G_{\mathfrak N}$ have upper triangular reduction at $\mathfrak n$ and arbitrary reduction at $R$, with common constant determinant. Let $B$ be triangular everywhere and $S_R=\mathrm{SL}_2(k_R)$ in the $R$-position alone. Thus $G_{\mathfrak N}=S_R B$ and $S_R$ is normal. If a divisor pulls back to a principal divisor on the higher open, lift a defining meromorphic function $v$ to this full component. Then $v$ is $B$-invariant and the interior divisor is $G_{\mathfrak N}$-invariant. Consequently the ratios of translates to $v$ give a cocycle, zero on $B$, with values modulo constants in the lattice $\mathscr W$ of weighted full-level units. We use a left action by inverse pullback for cocycles.

By Theorem~\ref{result:resolution:1} there is a $G_{\mathfrak N}$-equivariant exact sequence
\[
0\longrightarrow L_0\longrightarrow\mathscr W
         \longrightarrow (\mathbb D_{\mathfrak N}^+)^{\mathbb F_q^\times}
         \longrightarrow 0 .
\]
Here $L_0$ is the free lattice of saturated level-one twists with trivial action. The equivariance for the common determinant as well as for determinant one follows on the rational generators by changing division labels, and hence on the integral lattices, as in \S\ref{orbitbasis}. The scalar action on $\mathbb D^+$ multiplies all row labels at once.

In $\mathbb D_{\mathfrak N}^+$ the symbols of depth zero at $R$ form the lower-level lattice $\mathbb D_{\mathfrak n}^+$ (zero for the unit level). Denote the quotient by $E_R$. The filtration by sum of depths in \S\ref{resolution} is strict and integral. Its graded summands, per ideal class and profile, are tensor products of the local factors
\[
T_{P,0}=\mathbb Z,\qquad
 T_{P,a}=\mathbb Z[V_{P,a}]/\mathbb Z[V_{P,a-1}]\quad(a>0),
\]
where $V_{P,a}$ is the set of primitive rows of length two modulo $P^a$ before quotienting by constant scalars, $V_{P,0}$ is a singleton, and the map sends a row to the sum of its lifts. The all-zero profile is deleted. To recall why the inclusion from lower level is strict, the leading part of each distribution relation is the sum over the next fiber. In the graded resolution the two-term maps given by sums over fibers tensor together, each a split injection of free abelian groups by selecting one lift in each fiber. Positive homology vanishes. Removing highest filtration terms of relations gives precisely these graded modules and the lower profiles map identically to their namesakes. Thus $E_R$ has the profiles containing
\[
T_{R,1}=\mathbb Z[k_R^2-\{0\}]/\mathbb Z{\bf 1}.
\]
The $S_R$-invariants of this factor vanish modulo every positive integer. Indeed a representative function changes by a constant under each elementary matrix. The matrix fixes some nonzero row, so the constant is zero. Transitivity proves the assertion. All the other factors are free and $S_R$-trivial. The filtration therefore gives $E_R^{S_R}=0$ and $(E_R/aE_R)^{S_R}=0$ for all $a$. It follows that $H^1(S_R,E_R)=0$. Indeed, for a rational primitive $y$ of an integral cocycle choose $a>0$ with $ay\in E_R$. The class of $ay$ modulo $aE_R$ is fixed, so $ay\in aE_R$ and $y$ is integral. Also $H^1(G_{\mathfrak N},E_R)=0$, since after killing the restriction to $S_R$ the remaining values are $S_R$-invariant.
The projected cocycle therefore has a primitive in $E_R$, necessarily fixed by $B$ because the cocycle vanishes on $B$.

To lift that primitive we use the surjection on the basis symbols
\[
(\mathbb D_{\mathfrak N}^+)^B\twoheadrightarrow E_R^B .
\]
On a positive local factor first take invariants under the determinant-one triangular group. The lattice at the previous depth is a permutation lattice, so its first cohomology vanishes. Thus the cokernel on orbit sums gives the invariants in $T_{P,a}$. The independent local groups can be treated one at a time because the other free factors are trivial for that group. For the remaining common determinant, the map on orbit sums splits equivariantly by choosing a lift of each orbit at the previous depth. At depth one choose an endpoint. At higher depth an endpoint lifts to its endpoint, and on every middle orbit label the determinant acts freely, so choose a lift on a representative and transport it. This description follows from the label given by the product of the primitive part of one entry and the other unit entry, as in \S\ref{appendboundary} with entries swapped. The resulting graded invariants are therefore generated by $B$-orbit sums of rows. Each such sum at positive $R$-depth lifts in $\mathbb D_{\mathfrak N}^+$ by taking that same sum of symbols. Subtract and descend the filtration. This proves the surjection integrally.

In $\mathbb D_{\mathfrak N}^+$ subtract the coboundary of this $B$-fixed lift. The remaining values belong to the lower lattice, and on $S_R$ give a homomorphism into a trivial torsion-free lattice, hence zero. They still vanish on $B$, hence on $G_{\mathfrak N}$. The primitive in $\mathbb D_{\mathfrak N}^+$ is fixed by the common scalars because these belong to $B$. Lift it to $\mathscr W$. Any remaining cocycle in $L_0$ vanishes by finiteness of $G_{\mathfrak N}$.

The lift in $\mathscr W$ is $B$-fixed modulo constants, since its coboundary is the original cocycle. Weighted units are meromorphic at every cusp in a transverse frame. Indeed their rational expressions in the base twists and division reciprocals after taking a positive power have this property by \S\ref{orbit}, which implies it for the units themselves by the Laurent expansion. Dividing $v$ by the resulting weighted unit leaves a meromorphic form of some weight on the full component with scalar multiplier on $G_{\mathfrak N}$. Its character on $B$ has values in $\mathbb F_q^\times$ by \eqref{eq:orbitbasis:4}--\eqref{eq:orbitbasis:5}. Its character on $S_R$ is trivial by elementary generation in characteristic $p$. Thus the multiplier has values in $\mathbb F_q^\times$ on $G_{\mathfrak N}$ and factors through the original determinant and level diagonals. At each interior point its order is a multiple of the effective ramification index because its divisor comes from the lower coarse curve. Comparison of the leading term as in \S\ref{curveinject} gives admissibility also at elliptic points. \S\ref{curveinject} supplies a unit at the lower level with the same weight and character. Dividing again gives an invariant function with the required interior divisor, which proves the proposition.
\end{proof}

In particular it suffices for the upper bound to work at levels containing a prime of degree coprime to $2d$. Adjoin such a prime, using existence of places of every sufficiently large degree. Its factor in Theorem~\ref{result:curveinject:1} is trivial since $\gcd(\deg R,d)=1$. If the higher class is in the character subgroup, subtract the pullback of its original character class and apply Proposition~\ref{result:auxprime:1} and the geometric injectivity of \S\ref{curveinject}. We will use this reduction only away from the characteristic.
\begin{theorem}\label{result:auxprime:2}
For every coefficient ring and every component in \S\ref{components}, including the unit level, there are isomorphisms
\begin{equation}\label{eq:auxprime:1}
{\displaystyle
 \frac{J_0(Y,\mathfrak n)(H_A)_{\rm tors}}{C_{\rm fix}(H_A)}
    \ \simeq\ \mathscr D(\mathfrak n)
    \ \simeq\ \prod_{P\mid\mathfrak n}
               \mathbb Z/[\gcd(d,\deg P)]_q\mathbb Z .}
\end{equation}
The first isomorphism is inverse to the character construction. Cyclic identifications in the second need generators. In particular this quotient vanishes exactly when every level degree is coprime to $d$. No condition on the exponents, $g_C$, $h_A$, or $[\det Y]$ is imposed.
\end{theorem}

\begin{proof}
Theorem~\ref{result:curveinject:1} gives injectivity. For the primary part at $p$ combine Corollary~\ref{result:components:2} and Theorem~\ref{result:generalp:1}, repeatedly dividing a possible torsion relation. For a prime $\ell\ne p$ first impose the prime condition of Lemma~\ref{result:commonroot:1}. Every $\ell$-primary class in the quotient has an $\ell$-primary torsion lift, by primary decomposition of a torsion element. Proposition~\ref{result:commonroot:2} gives the meromorphic root with interior divisor pulled back from the given divisor and with roots of the same order for all conjugates. Theorem~\ref{result:characters:2} makes its character congruence. The converse of \S\ref{curveinject}, with weight zero, puts the class in the image of Theorem~\ref{result:curveinject:1}. For a general level adjoin a prime of degree coprime to $2d$ and apply Proposition~\ref{result:auxprime:1} as explained after its proof. The added character factor is trivial. This proves surjectivity and \eqref{eq:auxprime:1}.
\end{proof}

In particular
\begin{equation}\label{eq:auxprime:2}
|J_0(Y,\mathfrak n)(H_A)_{\rm tors}|
       =|C_{\rm div}(H_A)|\prod_{i=1}^t [\gcd(d,f_i)]_q .
\end{equation}
This proves the curve assertion used in section~\ref{parabolic}. In the polynomial case the vanishing and the integral unit lattice established above complete the curve argument of section~\ref{markings}.

\needspace{7\baselineskip}
\section{Integral distributions in higher rank}\label{integraldist}
Suppose $r\ge3$. In the polynomial calculation we use the exact first-column stabilizer
\[
 \Gamma_1^{\rm ex}(n)=
 \{\gamma\in\GL_r(A):\gamma e_1\equiv e_1\pmod n\}.
\]
Its image on the period space agrees with that of the group preserving the column up to constants. A power trivialization will mean a pair $(\mathcal L,\sigma)$ with $\sigma:\mathcal O\buildrel\sim\over\longrightarrow\mathcal L^{\otimes m'}$. Pullback to the period domain associates to it local exponents modulo $m'$. For analytic differentials we use ordinary coordinate derivatives as in \cite[Thm.~2.14, Rem.~2.15]{G26}. We first work over $k[T]$ and then make the changes for general $A$.
\needspace{4\baselineskip}
\subsection{The marked products and their distributions}\label{polyproducts}
Use $W_q=q^r-1$, $s=[r]_q$, $B=|n|^{r-1}$, $m=\deg n$, $\pi=T^{-1}$, $F=k((\pi))$, $\mathfrak o=k[[\pi]]$. A distribution on $\mathbb P_{\rm row}(F^r)$ is a finitely additive function on compact opens. Write $\mu_f$ for the distribution of the exponents of the linear forms in a homogeneous analytic unit $f$, with a linear form contributing a point mass. This convention gives total mass minus the weight. Appendix~\ref{local} proves the corresponding assertion for power trivializations. Put $a=r-2$, the number of coordinates of $y$ in $[1:x:y]$. In sums over the polynomial ring $D$ runs through monic polynomials.
A vertex is a row $\mathfrak o$-lattice $J$ up to homothety. Its cells consist of row lines with a prescribed reduction in $\mathbb P(J/\pi J)$. The vertex domain has periods in an adapted basis with all coordinates of the same norm and with independent scaled reductions over $k$. On making the last coordinate one, its reduction is affine space with the constant affine hyperplanes removed. In fact its algebra is the unit Tate algebra with a bounded inverse adjoined for the product of those linear forms. The norm of a polynomial divided by a power of that product equals its Gauss norm, by evaluating the reduction away from the finitely many hyperplanes and the numerator zero set. Completion gives the asserted reduction and a multiplicative norm. A homogeneous unit of degree $j$ on the cone has exponents at the omitted hyperplanes, including the last by homogenization so the sum is $j$. A linear form contributes one at precisely the cell of its row. Constants contribute zero.

Let $\mathfrak h$ be the product of $1/e_\Lambda(vz/T)$ over representatives of nonzero rows modulo $T$ up to $k^\times$. It has weight $s$, and $\mathfrak h^w$ equals $\Delta_\phi$ up to a constant by the leading coefficient of $\phi_T$. Its multiplier for basis changes is $\det^{-1}$. Indeed the product of the rescalings of projective representatives is a character, trivial on elementary shears of $p$-power order. For a first-coordinate diagonal scaling the $q^{r-1}$ lines with first entry one give the determinant, and taking reciprocals inverts it. The sections $V_{c'}$ on the cone are the reciprocal products for rows with first coordinate $c'$ modulo $n$.

Write $\mathscr B_j$ for the sum of point masses of all nonzero polynomial rows of maximum degree at most $j$ up to constant scaling, retaining repeated directions. Let $\mathscr B_{j,c'}$ keep only rows whose first entry modulo $n$ is in the chosen nonzero constant orbit $[c']$. Truncate the exponential product at row degree $j$. Then
\begin{equation}\label{eq:polyproducts:1}
\begin{aligned}
 \mu_{\mathfrak h}&=\lim_j(q^r\mathscr B_j-\mathscr B_{j+1}),\\
 \mu_{V_{c'}}&=\lim_j(w B\mathscr B_j-\mathscr B_{j+m,c'}).
 \end{aligned}
\end{equation}
Indeed the numerator for a reciprocal uses all nonzero lattice rows including all $w$ associates. Its denominator ranges over the rows $n b+v$ including $b=0$, using the chosen residues of degree $<m$. For a prescribed first residue precisely one associate contributes. For $\mathfrak h$ the omitted zero residue adds a numerator copy, giving $q^r$. On every vertex domain the exponential converges uniformly, by equivalence of the row norms with the coordinate norm. Thus each cell exponent stabilizes. Ordinary projective balls of arbitrary depth are such cells, by taking the row lattice generated by a central primitive vector and the reference lattice scaled one depth less. Every compact open is a finite disjoint union of these balls. This proves \eqref{eq:polyproducts:1} as distributions and proves equivariance, by moving the row lattice. The masses are $-s$ and $-B$. The distributions are $\Gamma_1^{\rm ex}(n)$-invariant.

\begin{prop}\label{result:polyproducts:1}
For every prime $l$ the $\Gamma_1^{\rm ex}(n)$-invariant distributions over $\mathbb F_l$ have basis $\mu_{\mathfrak h},(\mu_{V_{c'}})_{c'\in\mathcal S}$. The mass-zero condition is $s h+B\sum t_{c'}=0$ in these coordinates.
\end{prop}

\begin{proof}
First take $l\ne p$ and pass to a field containing a primitive $p$-th root of unity. On the chart $[1:x:y]$ with $x\in F$, $y\in F^a$, the upper shears and the action on the last $r-1$ coordinates give $A^{r-1}$-periodicity and $\mathrm{GL}_{r-1}(A)$ invariance. Restriction to this chart determines the distribution, since lower shears with entries in $nA$ give covering translates. Identify $F/A$ with $\mathbb T=\pi k[[\pi]]$. The character $\psi$ uses the coefficient of $\pi$ followed by the trace to $\mathbb F_p$ and the chosen root. On the finite partition of $\mathbb T$ by its first $j$ coefficients the polynomials of degree $<j$ give all characters by the nondegenerate trace pairing. The group order is a unit, so finite inversion determines the distribution at every resolution.

The constant coefficient on $\mathbb T^{r-1}$ is denoted $c_0$. By elementary transitivity and divisor inversion the remaining coefficients have the unique form
\[
c(v)=\sum_{D\mid\gcd(v)} |D|^{r-1} b(D),\qquad
                        0\ne v\in A^{r-1} .
\]
For a fixed monic first entry $D$ the projections of $(x,y)$ in $\mathbb T^{r-1}$ form $(D^{-1}A/A)^{r-1}$ and have transform $|D|^{r-1}\mathbf1_{D\mid v}$. Thus \eqref{eq:polyproducts:1} gives
\begin{equation}\label{eq:polyproducts:2}
\begin{array}{c|cc}
       &c_0&b(D)\\ \hline
 \mu_{\mathfrak h}&-1&W_q\\
 \mu_{V_{c'}}&-|\widetilde c'|^{r-1}&w B-\mathbf1_{D\bmod n\in[c']}
 \end{array}
\end{equation}
where $\widetilde c'$ is the representative of degree $<m$ before taking the norm. Indeed for degree $j\ge m$ the number of monics in the orbit is $w q^{j-m}$. Their constant coefficients cancel the first compact open subset, leaving the single smaller-degree monic associate. For $\mathfrak h$ sum $q^{rj}$ with the two cutoffs. Formula \eqref{eq:polyproducts:2} proves independence by subtracting the $b$ values from that at $D=n$, then using $c_0$. Every residue is represented by a monic polynomial, for instance by adding a sufficiently large monic multiple of $n$.

For spanning we prove periodicity of $b(D)$ up to constant scaling. Partially Fourier transform in $y$ with Haar volume one on $\mathbb T^a$. Translation invariance confines the dual variable to $\beta\in A^a$, because a nontrivial translation character minus one is invertible. More explicitly, dual tests are compactly supported locally constant functions, transformed using $\psi(\beta y)$. At an isolated $\beta$ the coefficient is the $x$-distribution obtained by testing $\psi(\beta y)$ on $\mathbb T^a$. This follows by transforming a sufficiently small ball at $\beta$, whose dual ball is a union of translates of $\mathbb T^a$ with the reciprocal volume factor. For $\beta\ne0$ this coefficient is
\begin{equation}\label{eq:polyproducts:3}
\sum_{D\mid\gcd(\beta)} |D|^a b(D)
                           \sum_{h\in A}\delta_{h/D},
\end{equation}
since its Fourier coefficients in $x$ are exactly the prescribed ones. At $(1/D,D e_1)$ the point coefficient is $|D|^a b(D)$.

Suppose $D'\equiv tD\pmod n$ for $t\in k^\times$ and put $D''=t^{-1}D'$. The lower shear on the first two entries with coefficient $D''-D$ belongs to $\Gamma_1^{\rm ex}(n)$. On the overlap put $\eta=1+(D''-D)x$. The chart map is $(x,y)\mapsto(x/\eta,y/\eta)$. On the partial transform it sends $(x,\beta)$ to $(x/\eta,\eta\beta)$ with point multiplier $|\eta|^a$ by substitution in the dual integral. This statement can be tested on small compact opens where $|\eta|$ is constant. The point above is carried to $(1/D'',D'' e_1)$. Comparison in \eqref{eq:polyproducts:3} gives $b(D')=b(D)$.

Subtract the products in \eqref{eq:polyproducts:2} to make $b(D)$ constant and $c_0$ zero. It remains to rule out a nonzero constant $b$. Over $\mathbb Z[1/p]$ define $\nu$ by $b(D)=1,c_0=0$, summing the grids above minus their masses times Haar measure. On each finite partition only finitely many degrees contribute, since a grid with denominator of sufficiently large degree is uniform there. Extend periodically. Then $W_q\nu=\mu_{\mathfrak h}+\mathrm{Haar}$ on the chart by \eqref{eq:polyproducts:2}, first over characteristic zero. The lower shear with $\eta=1+nx$ has Jacobian of norm $q^{-r}$ on a small ball with $|\eta|=q$ (take $x=T/n$ at the center). The difference of $\nu$ on the image and original ball is therefore $-q^{-r}$ times its volume. The calculation preceded reduction, and this difference stays a unit modulo $l$. Hence no nonzero multiple is invariant. This proves spanning and the coefficients descend by uniqueness.

\needspace{4\baselineskip}
\subsection{The characteristic calculation and the unit lattice}\label{polychardist}
We now prove the assertion for $l=p$. On $[t':1:y]$ with $y\in F^a$ put
\[
d(h)=\mu\{t'\in h+\mathbb T,\ y\in\mathbb T^a\}
                          \quad(h\in A).
\]
These numbers are periodic modulo $n$ and invariant under constant scaling, by the lower shears and the second diagonal entry. On these compact open products \eqref{eq:polyproducts:1} gives
\begin{equation}\label{eq:polychardist:1}
d_{\mathfrak h}(h)=-1,\qquad
       d_{V_{c'}}(h)=-\mathbf1_{h\bmod n\in[c']}\pmod p.
\end{equation}
In fact the first terms in \eqref{eq:polyproducts:1} vanish. Make the second coordinate monic in the other terms. In positive degree the free coordinates of $y$ give multiplicity $|D|^a$, and degree zero forces the row $(h,1,0,\ldots,0)$. The matrix including $h=0$ is invertible.

We show that these numbers determine $\mu$. For a compactly supported test $\varphi(t')$ invariant under a small additive ball $I$, the resulting distribution in $y$ is supported where
\[
n(A+\textstyle\sum A y_i)\cap I=\{0\}.
\]
Indeed each such displacement of $t'$ is allowed. A nonzero one in $I$ is locally constant modulo a smaller ball and nonzero there. Its translations of the smaller cosets have orbits of length $p$ with equal masses and test values. On that neighborhood the test gives zero. The support condition makes $A+\sum Ay_i$ discrete and hence closed, with finite intersection with $\mathbb T$. Its quotient by $A$ is therefore finite. Taking powers of $T$ on each coordinate proves $y$ rational. In lowest terms $y=v/D$ the group is $D^{-1}A$, so the same condition bounds $|D|$. On compact sets there are just finitely many possible atoms.

Let $\lambda_0(\varphi)$ be the coefficient at $y=0$, evaluated using sufficiently small neighborhoods. It is $nA$-periodic in $t'$. The coefficient at a reduced $v/D$ is $(S_D\lambda_0)(\varphi)$, where $S_D$ denotes pushforward by $t'\mapsto t'/D$. Indeed complete the primitive row $(D,v)$ to a basis in the lower block. It takes $y=0$ to $v/D$ and divides $t'$ by $D$ there. The substitution is valid on a small neighborhood by local constancy and compact support. Now the marginal $\nu_0$ obtained by inserting $y\in\mathbb T^a$ is supported on $A$. For $t'\in h+\mathbb T$ other than $h$, the shear $y_1\mapsto y_1+t'-h$ gives the same length-$p$ cancellation locally. Counting primitive numerator tuples gives
\[
\nu_0=\sum_h d(h)\delta_h=\sum_D J_a(D) S_D\lambda_0 .
\]
Modulo $p$, $J_a(D)$ equals the polynomial Möbius function by its prime-power formula. For every $nA$-periodic distribution $\lambda'$, $(S_D\lambda')(\varphi)=0$ for large $|D|$, since $n/D\in I$ then gives the same translation cancellation. Thus divisor inversion is locally finite and $\lambda_0=\sum_D S_D\nu_0$. This determines all the atoms and hence all tests. Translates of the chart cover projective space, using permutations of the last $r-1$ coordinates and a first-row shear. This proves Proposition~\ref{result:polyproducts:1}.
\end{proof}

For the marked group the number of boundary labels of Proposition~\ref{result:polyboundary:1} is $1+|\mathcal S|$, since the annihilator decomposition counts all nonzero residues up to constant scaling. Thus units modulo constants have rank at most $|\mathcal S|$ by divisors and the degree row. The products of weight zero in \eqref{markedinput} already give this rank by \eqref{eq:polyproducts:2}. To prove saturation suppose a prime power extraction begins with
\[
f^l=\Delta_\phi^j\prod V_{c'}^{t_{c'}}
\]
up to a constant for some prime $l$ and a marked unit $f$ over $\mathbb C_\infty$. Reduction exponents on every cell of an $l$-th power are divisible by $l$, so Proposition~\ref{result:polyproducts:1} gives $l\mid wj$ and $l\mid t_{c'}$. The candidate root $\mathfrak h^{wj/l}\prod V_{c'}^{t_{c'}/l}$ has weight zero and differs from $f$ by a constant, by connectedness. Its determinant multiplier must be trivial on $\Gamma_1^{\rm ex}(n)$, which has every determinant by the lower block. Thus $l\mid j$. This proves saturation at every prime and hence equality of the lattices, since the ambient group embeds in a finitely generated free group. Base change from $\bar K$ to $\mathbb C_\infty$ detects constants, and the displayed products are defined over $K$. This proves the unit assertion of \eqref{markedinput}.
\needspace{4\baselineskip}
\subsection{Vanishing at the finest quotient}\label{higherend}
\begin{proof}[Completion of the proof of Proposition~\ref{markedlattice} in higher rank]
It suffices to exclude prime orders. Work over $\mathbb C_\infty$ and let $(\mathcal L,s_0)$ be a marked algebraic pair of prime exponent $l$. Its pullback to $\Omega$ has invariant distribution. By Proposition~\ref{result:polyproducts:1} and Lemma~\ref{result:pairlemma:1} choose a monomial
\[
P=\mathfrak h^h\prod V_{c'}^{t_{c'}}
\]
matching that distribution modulo $l$. We can arrange $s h+B\sum t_{c'}=0$ integrally. Its initial value is divisible by $l$ by the mass equation, and $(s,B)=1$ lets us subtract $l$ times an exponent vector of the necessary weight. Thus $P$ is a unit of weight zero on the period space with multiplier $\det^{-h}$.

If $l=p$, raise $P$ to a power congruent to one modulo $p$ and zero modulo $w$. The product is now an algebraic unit on $Y_1$ by $\mathfrak h^w=\mathrm{const}\cdot\Delta_\phi$. Dividing the power section by this unit gives zero distribution and hence zero algebraic logarithmic differential by Lemma~\ref{result:pairlemma:1}. In a rational frame the coefficient is a $p$-th power in the function field. Indeed a separating transcendence basis over the perfect field $\mathbb C_\infty$ is a $p$-basis, since the remaining finite separable extension is linearly disjoint from the purely inseparable root extension. The coordinate derivatives on the resulting monomials of exponents less than $p$ leave only the constant monomial in their common kernel. In any regular frame the root and its inverse extend by normality, since they are integral. They glue by uniqueness and trivialize the line.

Suppose $l\ne p$. By Lemma~\ref{result:pairlemma:1} there is a nowhere zero analytic frame $v$ on $\Omega$ with $v^l=s_0/P$. The ratios $v(\gamma z)/v(z)$ in the pulled-back line have $l$-th powers $\det(\gamma)^h$. They are constants by connectedness and form a character of $\Gamma_1^{\rm ex}(n)$. Every such prime-to-$p$ character of the exact stabilizer factors through $\det$. In the determinant-one kernel the first column is $(a_0,n b)^t$ with $a_0\equiv1\pmod n$. Lower shears of level $n$ add multiples of $a_0$ to the entries of $b$. Make $b_1$ nonzero, then adjust $b_2$ by the Chinese remainder theorem to avoid the primes of $b_1$ not dividing $a_0$. At primes dividing both $a_0$ and $b_1$ the original column was already primitive and this property persists. Thus $b$ is primitive. Add a lower-row combination to the top row to change $a_0$ to $1$, clear the column and first row and reduce the lower special linear block by the Euclidean algorithm. All shears used belong to $\Gamma_1^{\rm ex}(n)$ and have order dividing $p$, so their characters vanish.

Write the remaining character $\det^j$, with $lj\equiv h\pmod w$. Choose integers $u,v'$ such that $s j+W_q u+B v'=0$. Then
\[
P'=\mathfrak h^j\Delta_\phi^u V_1^{v'}
\]
has the inverse multiplier. The frame $vP'$ is invariant and its $l$-th power is $s_0(P')^l/P$, an algebraic section on the marked space because $w\mid lj-h$. The torsor of roots of this last section is finite étale. Its analytic section picks out an open and closed branch of degree one, so it is algebraic by connected-component comparison for analytification of smooth algebraic varieties \cite[Thm.~5.1.3(1)]{Conrad}.

The resulting algebraic frame trivializes $\mathcal L$. This proves the vanishing over $\mathbb C_\infty$. If a line over $\bar K$ becomes trivial over $\mathbb C_\infty$, a trivialization and its inverse on a finite affine cover, with the compatibility identities, spread out over a nonzero finitely generated $\bar K$-subalgebra of $\mathbb C_\infty$ after localization. Specialize to a closed point, with residue field $\bar K$. For descent to $K$, choose a rational section of the original line and close its divisor on the compactification. Over $\bar K$ this cycle differs from a principal divisor by a boundary cycle. Each of its boundary primes descends with multiplicity one by Proposition~\ref{result:polyboundary:1}, whose proof uses the rank-one degeneration of the division polynomial. Subtract the descended cycle and use injectivity of base change on the class group of the proper model (\S\ref{parabolic}). Restriction to the open gives the desired trivialization over $K$.
\end{proof}

\needspace{4\baselineskip}
\subsection{Signed lattices at infinity}\label{signed}
Return to $F=K_\infty$, with residue field $\mathbb F_Q$, uniformizer $\pi$, $|\pi|=Q^{-1}$, $W_Q=Q^r-1$, $s=[r]_Q$, $m=w$ and $u=(Q-1)/w$. For a nonzero element $x$ of $F$, write $\operatorname{sgn}_\pi x$ for the residue of $\pi^{-v_\infty(x)}x$.
Write $\mathbb P_{\rm row}=\mathbb P(F^r)$ for row lines and $\mathcal D(R)=\operatorname{Hom}(\operatorname{LC}(\mathbb P_{\rm row},\mathbb Z),R)$ for finitely additive distributions. A subscript zero means zero total mass. On a noncompact chart we use locally constant compactly supported tests. The cell of a line in $J/\pi J$, with $J$ an $\mathfrak o$-lattice, consists of the row lines whose primitive representatives in $J$ reduce to that line. These tests determine a distribution, since balls of every depth are cells for suitable lattices.

Put $D=\mathbb F_Q^\times$, $D_k=\mathbb F_q^\times$, $\Lambda=\mathbb Z[1/p]$, $R_0=Q^r$ and
\[
\mathcal A=(F^r-\{0\})/\big(\pi^{\mathbb Z}(1+\pi\mathfrak o)\big).
\]
The free $D$-action makes $\mathcal A$ a locally trivial finite cover of $\mathbb P_{\rm row}$. Denote angular distributions by $\mathcal D'(R)$. Invariant distributions upstairs correspond to distributions downstairs by taking the mass on one section on each trivializing clopen. Independence follows by subdivision. Pushforward instead would multiply by $(Q-1)$.

Define $\mathscr S_I$ over $\Lambda$ by the following generators and relations. Use all symbols $(\zeta,v+Z)$ with $\zeta\in D$, $Z=bY$ for a fractional ideal $b$ and $v\in I^{-1}Z/Z$. Impose additivity for uniform refinements into such cosets and
\begin{equation}\label{eq:signed:1}
(\zeta,c(v+Z))=(\zeta\operatorname{sgn}_\pi c,v+Z)
                  \quad(c\in K^\times).
\end{equation}
One may take $b=m_\alpha^{-1}$ and $\zeta$ in fixed representatives of $D/D_k$, retaining the rows before quotienting by constant scalars. For a finite version use only the partitions obtained by taking a coset for $P^{-1}Z$ and partitioning it into cosets for $Z$, when the resulting labels are allowed. Use these relations as the definition. An allowed refinement to a common smaller scalar lattice follows one prime at a time, since all intervening labels are allowed. The action of $D$ is on $\zeta$. Reduction of $\operatorname{SL}(Y)$ acts on the labels.

Normalize the additive volume of $\mathfrak o^r$ to one and write
\[
\rho(Z)=q^{r(1-g_C)}[Z:P_0]/[A^r:P_0]
\]
with any common sublattice $P_0$. This is the coefficient of $R_0^l$ in $|Z\cap\pi^{-l}\mathfrak o^r|$ for $l$ large by Riemann--Roch. All such densities are units in $\Lambda$. Define
\begin{equation}\label{eq:signed:2}
A_I:\mathscr S_I\longrightarrow\Lambda/W_Q,\qquad
       (\zeta,v+Z)\longmapsto\rho(Z),\qquad
 \mathcal E_I=\ker A_I .
\end{equation}
The map respects partitions and \eqref{eq:signed:1} because scaling changes density by a power of $R_0$. It is onto.

For later use we describe the free filtration of $\mathscr S_I$. Filter by the sum of the local exact orders, writing $j_P$ for the exponent of the order of the $P$-part of the label, zero for a zero label. In each positive profile the graded space over $\Lambda$ is $h_A u$ copies of
\begin{equation}\label{eq:signed:3}
\bigotimes_{j_P>0}
   \big(\Lambda[V_{P,j_P}]/\Lambda[V_{P,j_P-1}]\big).
\end{equation}
The set at depth zero is a singleton. Pullback sends each indicator to the sum of the indicators of its lifts. The zero profile consists of $h_A u$ basis elements. For the resolution, in chain degree $b'$ take subsets $S$ of $b'$ level primes. Put $P_S=\prod_{P\in S}P$ and use the oriented cosets
\[
(\zeta,v+P_S^{-1}Z),\qquad v\in I^{-1}Z,
\]
with $Z$ recorded as the final refined lattice, subject just to \eqref{eq:signed:1} on all the data. The profile of the coset is measured relative to $P_S^{-1}Z$, so at primes in $S$ its depth is at most $v_P(I)-1$. For each $P\in S$ the differential lands in the summand for $S-\{P\}$. Take the sum of the refined cosets with final lattice $Z$, minus the same old coset with final lattice $P^{-1}Z$, with the alternating sign in the fixed prime order. This defines every matrix entry, including the shifts needed when changing the representative of $Z$. In local row coordinates at that place, at depth zero the partition has the unchanged zero term and all nonzero lifts at depth one. At positive depth it uses all lifts. Changing the ideal representative rescales the label and the angular sign as in \eqref{eq:signed:1}. These operations commute at distinct primes, since they are refinements of cosets in $K^r$ and \eqref{eq:signed:1} absorbs any difference of generator.

Filter by the profile plus the indicator of $S$, ordered by total sum. On a fixed graded profile only the sums over fibers remain, with no homothety in the refinement when the refined lattice is used to index the relation. This is the tensor product of the two-term inclusions by pullback, each split as a module by choosing one lift per fiber. Its positive homology vanishes and its degree-zero homology is \eqref{eq:signed:3}. Removing the highest terms of cycles and then of relations proves exactness and strictness of the filtration over $\Lambda$, as in \S\ref{resolution}. In particular inclusion of smaller levels is primitive. For $\mathcal E_I$ the only change in the graded description is to replace the zero layer by $\mathcal E_A$, since the zero symbols already map onto $\Lambda/W_Q$. All the positive quotients remain free.

\needspace{4\baselineskip}
\subsection{General infinity and the support filtration}\label{support}

We use the exponent convention for the integral van der Put theorem of Gekeler (\cite[Thms.~3.11, 4.16]{Gv}). A linear form $vz$ on the cone gives the point mass at $[v]$. A homogeneous unit of weight $k$ gives mass $-k$, by applying the theorem to its quotient by the linear power of degree $-k$. Modulo constants the homogeneous analytic units of all weights thus identify equivariantly with $\mathcal D(\mathbb Z)$, and the weight-zero units with $\mathcal D_0(\mathbb Z)$. The cell coordinates are the exponents of the omitted hyperplanes in the normalized vertex reduction, with the linear power restored in the homogeneous case. Indeed this holds for linear ratios and follows by the convergent approximation in \cite{Gv}. The integral distributions reduce onto $\mathcal D(\mathbb Z/c)$, also with zero mass on both sides. Lift the initial masses and then lift the masses in each successive partition with their sum prescribed on each fiber. The kernel consists exactly of the $c$-multiples.

Here a vertex domain in adapted coordinates has entries of absolute value one with residues linearly independent over $\mathbb F_Q$, taken projectively. We will also use the following direct construction. Given an integral distribution, approximate it by sums of point masses on successively finer partitions and multiply the corresponding linear forms, normalizing by their values at a fixed cone point. Choose representatives locally continuously in the space of lines. On any compact analytic test domain, sufficiently close rows give normalized ratios uniformly close to one, by independence and compactness. All integral powers of such ratios are at least as close to one, as are finite products. This proves convergence on an exhaustion, with the prescribed reductions. If finitely many cell values agree modulo $c$ at a sufficiently fine common depth, the corresponding products on a fixed compact domain agree up to constants, $c$-th powers and a factor of norm distance less than one from one. The last factor has a unique root near one when $(c,p)=1$. This estimate applies to negative exponents as well.

For $p\nmid c$, analytic Kummer theory therefore gives an equivariant isomorphism
\begin{equation}\label{eq:support:1}
\mathcal D_0(\mathbb Z/c)\xrightarrow{\ \sim\ } H^1_{\rm et}(\Omega_{\mathbb C_\infty},\mu_c).
\end{equation}
Indeed, for each prime $\ell\ne p$ represent an analytic line killed by $\ell$ by a pair with a power trivialization. Lemma~\ref{result:pairlemma:1} gives its mass-zero exponents. Lift them to an integral mass-zero distribution as above and remove the corresponding weight-zero analytic unit from the power section. The remaining pair has zero exponents, hence an analytic frame by the same lemma with residue cardinality $Q$. Thus $\operatorname{Pic}_{\rm an}(\Omega)[\ell]=0$ for each such prime, and induction on the prime factors gives vanishing for $c$. The Kummer sequence and divisibility of the constants now give \eqref{eq:support:1}, compatibly with the group action. For vanishing of the full analytic Picard group in equal characteristic see \cite[Thm.~A.1]{ZhangPic}.
For the corresponding description by the dual of the special representation and by harmonic cochains, see \cite[\S4, Cor.~17]{SS} and \cite[Thm.~3.1]{AA}.
Write $\Gamma^1(I)$ for the determinant-one principal kernel, using $\Gamma^1(A)=\operatorname{SL}(Y)$. For $I\ne A$ the determinant condition is automatic. We prove
\begin{equation}\label{eq:support:2}
\mathcal D(\mathbb F_p)^{\Gamma^1(I)}=W_r(I),\qquad
 \dim_{\mathbb F_p} W_r(I)=
 \begin{cases}
 h_A,&I=A,\\
 \dfrac{h_A}{m}\prod_{P^j\parallel I}|V_{P,j}|,& I\ne A,
 \end{cases}
\end{equation}
where $V_{P,j}$ denotes the primitive rows in $(A/P^j)^r$. The proof retains the finite characteristic throughout. Taking invariants of a characteristic-zero calculation would not prove \eqref{eq:support:2}.

For $Z=m_\alpha^{-1}Y$ and $v\in I^{-1}Z/Z$ count all nonzero rows of $v+Z$ on a projective test, cutting off in $\pi^{-l}J$ for large $l$, and reduce modulo $p$. Denote the result by $X(Z,v)$. These counts stabilize. Indeed after a fixed subdivision, a sufficiently distant shell on a test is a union of fibers of a finite jet restriction at infinity. For large $l$ these are affine spaces of positive dimension over $\mathbb F_q$ by Riemann--Roch, so the shell contributes zero. The same proof gives independence of $J$. Let $W_r(I)$ be their span. Partition of cosets and rational homothety are allowed. These are weighted unit distributions. For $v\ne0$ the reciprocal of $e_{Zz}(vz)$ gives $X(Z,0)-X(Z,v)$ by its normalized product. For $v=0$ the discriminant gives $W_Q X(Z,0)$ by the leading coefficient for a nonconstant $a\in A$, since summing the coset differences gives $(|a|^r-1)X(Z,0)$ and $|a|^r-1$ is a $p$-unit. Thus these are precisely the negatives of \eqref{eq:fullcoeff:2} in the exponent convention.

We prove linear independence of the indicated symbols, including the rank-two case needed for restriction.

First form the formal module on the same symbols with just homothety and partition imposed. Homothety includes common constant scaling. Partition a nonzero label of smaller local depth into primitive labels at the full depth by passing to a smaller lattice and then renormalizing its ideal class. A sum over all primitive labels at one place is the difference of two lower-support symbols, by subtracting the smaller ball from the full ball. Filter by the number of active primes in this description, in which a label is either zero or primitive at the full depth at each prime. For each support $S$ the graded space is
\begin{equation}\label{eq:support:3}
\bigoplus_{\alpha\in\mathcal C}
 \left(\bigotimes_{P\in S} M_{P,j}\right)_{\mathbb F_q^\times},
 \qquad M_{P,j}=\mathbb F_p[V_{P,j}]/\mathbb F_p{\bf1}.
\end{equation}
Here $\mathbb F_p[V]$ means functions with the point indicators as basis, and $P^j\parallel I$. Common scalar coinvariants may equally be taken as invariants by averaging. The empty tensor is $\mathbb F_p$. To verify that the evident surjections are isomorphisms, use the partition complex for $\mathscr S_I$ proved in \S\ref{signed} with all angular signs, now over $\mathbb F_p$ and without the augmentation. Its proof uses only split inclusions by pullback. Pass to coinvariants for $\mathbb F_Q^\times$, an exact operation since $p\nmid Q-1$. This removes the signs and imposes precisely the common constant scaling on the labels. The sum of the dimensions computed from \eqref{eq:signed:3} telescopes, since the successive pullbacks give all functions on the last set. This is the same as the sum of the dimensions in \eqref{eq:support:3}, by using the constant submodule and the quotient by it in each position. The common scalar action on a nonempty product of primitive rows is free. This proves \eqref{eq:support:3} and the dimension in \eqref{eq:support:2} for the formal module. Lowering a depth from $j$ to $j-1>0$ gives pullback under reduction on \eqref{eq:support:3}, up to permutations of twists and rescaling labels by local units. At depth one omission of the prime is the subspace without that support.

In every rank at least two the map from this formal module to the counting distributions is injective.

\begin{proof}[Proof of injectivity]
For a proper level the kernel is stable under the full product of the local general linear groups acting on the marking. To obtain all determinants we vary the full component. Multiply every symbol by $W_Q$, a unit in $\mathbb F_p$. Its distribution is that of the algebraic homogeneous product just described. In the twist $m_\alpha^{-1}Y$ take the derivative-one quotient by the $m_\alpha$-torsion. Since $m_\alpha$ is coprime to $I$, the $I$-marking is carried isomorphically to that on the quotient. Discriminants can be computed from the two leading coefficients in \S\ref{weights}. Thus the products use the same algebraic label operations on all components, up to constants. A zero relation modulo $p$ means that the weight is divisible by $p$ and the product has an analytic homogeneous $p$-th root, by \S\ref{support}. Lemma~\ref{result:transport:2} transports this weighted power equation to every full component, including for the inseparable exponent $p$. Conversely such a power gives the zero distribution modulo $p$. Changing the marking proves stability over $\mathbb F_p$ and hence after scalar extension. At unit level no finite marking action is needed.

Suppose the kernel is nonzero. Extend to $\overline{\mathbb F}_p$ and take a nonzero fixed vector for the product of the inverse images of the upper unitriangular groups. These are $p$-groups. In this fixed space take an eigenvector for the diagonal residue tori, lifted by the coefficient fields at each prime. In $M_{P,j}$ a fixed vector has a representative which is a function of the first unit position and the nonzero residue there. Indeed a constant displacement under an elementary operation or a diagonal scaling congruent to one is zero by a fixed primitive row. These operations generate the indicated group by elimination. They realize all changes with the same first unit position and residue, by clearing the other entries and changing the distinguished coordinate by a unit congruent to one. For a nontrivial eigencharacter the function is supported on just one first unit position, with a multiplicative character on its nonzero residue. At a trivial character take the tests that the first $i$ entries vanish modulo $P$, $1\le i<r$, modulo constants. The assertions on products follow by taking fixed spaces one factor at a time, with the common scalar projection. These vectors lift equivariantly for the indicated $p$-groups and tori by summing basis symbols with the stated coefficients. Subtract lifts of the top graded piece and descend the filtration. This expresses the original vector as a sum of such orbit functions. In particular we have used no exactness of invariants under a $p$-group.

At each place of nontrivial character the distinguished coordinate position is fixed throughout this sum. Let $I'$ be the product of these places. A condition fixing the first unit residue in position $i$ describes a coset in $P^{-j}Z$ of the lattice restricting the first $i$ coordinates by one power of $P$. Relative to that new lattice the coset is a nonzero vector on a specified residue line of order-$P$ labels. At a trivial character the first-$i$ test is the difference between the corresponding restricted lattice and $P^{1-j}Z$. Absence from the support gives the original lattice. After collecting scalar ideal shifts we thus have twists $bZ_0$ of a fixed shape at $I'$ and varying one-step flags at the other places. The flag restricts the first $i$ coordinates by $P$, $0\le i<r$. Labels are nonzero on the specified lines at $I'$ and zero elsewhere. These are identities of the formal symbols when expanded back to the original lattices. In particular coincident cosets obtained by different expansions agree there. Refine to the intersection of the expanding scalar lattices. Multiplication by $I$ takes the whole coset into both lattices, so the refinement uses allowed labels. Homothety is handled before refining.

We can separate any one tuple of the varying flags in a zero distribution. At a varying place $P$ take the smallest occurring index $i$ as reference. Away from $P,\infty$ impose preservation of all the relevant lattices and cosets on rational determinant-one matrices. These conditions contain sufficiently deep elementary congruences in each direction, in coordinates from an ideal splitting adapted at $P$. At $P$ the integral special linear group in the reference lattice preserves the portion of index $i$. That portion is also invariant under a shear of valuation $-1$ from coordinate $i+1$ to coordinate $r$, since all portions of larger index are preserved by it and the total is zero.

Here the integral group means the rational matrices with this local condition and the conditions off $P$. They are dense in the integral group at $P$ by elementary generation and ideal approximation, and the shear also exists by approximation. Together their closure at $P$ is the entire special linear group. Indeed the signed interchange identity gives a diagonal scaling of valuations $-1,1$, and conjugation and permutations give all elementary parameters. The generated rational group thus contains every rational determinant-one matrix with just the conditions off $P,\infty$, by meeting its open coset modulo the integral group at $P$. At $\infty$ this group is dense in $\operatorname{SL}_r(F)$ by Riemann--Roch approximation with an arbitrary pole at $P$. Invariance passes to the closure because clopen tests have open stabilizers. An invariant distribution in characteristic $p$ vanishes, since on any slope chart all translates of a small ball have equal mass and each ball splits into a power of $p$ translates of a smaller ball. This separates the portion of smallest index. Repeat by subtraction, one place at a time. This is the density argument of \S\ref{separate} applied to the counts themselves.

Fix the remaining shape $Z_0$. Split it as $L_0\oplus M_0$ with $L_0$ a line and with projection nonzero on every specified residue line at $I'$. This is possible by Steinitz and \eqref{eq:components:3}. Test the distribution in the slope chart on a compact open additive fundamental subgroup for $I'\operatorname{Hom}(L_0,M_0)$, as constructed in \S\ref{triangular}. For a twist $b$ and a permissible nonzero first entry $a_1\in (I')^{-1}bL_0$, the number of slopes in that test is
\[
[bM_0:a_1 I'\operatorname{Hom}(L_0,M_0)]
       =\left|(a_1)I'b^{-1}L_0^{-1}\right|^{r-1}.
\]
Indeed the slope coset has exactly this many classes modulo the period lattice. Use the first-coordinate norm as cutoff on this compact chart. All terms vanish modulo $p$ except when $a_1$ generates $(I')^{-1}bL_0$. The class of $L_0$ can be prescribed to select any one twist $b$, since the complementary module can absorb its determinant. If $I'=A$ the surviving count is $m$. Otherwise projection identifies each specified line with the quotient line. A generator determines exactly one common-scalar orbit of labels, with one generating first entry for a chosen representative. By prescribing the nonzero projection factors at the level places we select any required orbit, using the complement to adjust the determinant. This tests every coefficient separately. Hence all grouped expressions are already zero in the formal module, a contradiction.
\end{proof}

This proves \eqref{eq:support:3} for the distributions, including in rank two. It also gives the needed independence for the parabolic zero cosets at possibly repeated level. Indeed in a relation among twists of the $Y_j$ apply the same separation with successive exponents of the first coordinate at $P$, using the smallest exponent as reference and a shear from the first coordinate to another. For each fixed $j$ the last fundamental-domain test applies with $I'=A$.

For an order-$p$ transvection $g=1+N$ on $Y$ the fixed locus of the projective action is the hyperplane of the saturated kernel $Y_0$ of its defining functional. A $g$-invariant distribution restricts to this locus by using $g$-stable clopens. Indeed clopens there extend to such clopens by finite intersection, and a stable clopen disjoint from the fixed locus has a clopen fundamental set for the free cyclic action, hence contributes zero.

We require a slightly different assertion. If $(g-1)\nu$ belongs to $W_r(I)$, its symbol restrictions vanish on that hyperplane. The difference need not itself be $g$-invariant, and $g$ may permute its summands. Choose $0\ne a_0\in I$ and put $g'=1+a_0N$. Then $g'$ is a principal transvection fixing every individual label, with precisely the same fixed hyperplane. The commuting transformations $g,g'$ generate a finite group since $N^2=0$. Every clopen on the hyperplane therefore extends to a clopen stable under both. Its mass under $(g-1)\nu$ is zero by $g$-stability. Compute this same mass by restricting each symbol under $g'$, using an invariant cutoff lattice at infinity. The nonfixed row orbits have length $p$. The fixed rows give the lower-rank symbol with the same twist if every label lies in the reduced kernel, and zero otherwise. Splitting $Y_0\subset Y$ proves this assertion and preserves primitivity. On \eqref{eq:support:3} this gives ordinary restriction of functions modulo constants. Independence in rank two proved above applies when $r=3$. This use of a second transvection avoids any assumption that restrictions exist for arbitrary distributions on closed subsets.

We can prescribe the reduced kernel at the other places arbitrarily. Indeed lift a primitive column to a surjection $Y\to A$ with the required residues by \eqref{eq:components:3} applied to a fixed split projection. In its kernel lift the desired row by ordinary module reduction. Multiplying the column by this row gives a square-zero operator and adding the identity gives the transvection. A prescribed residual transvection at one place can thus be made the identity at every other place. This includes a last-layer operator with a primitive column and a row divisible by $P^{j-1}$.
\needspace{4\baselineskip}
\subsection{Unitriangular invariants}\label{triangular}
Let $I$ be squarefree, possibly $A$, and fix ordered residue bases at its primes. Let $U$ be the product of upper unitriangular groups and $\widetilde U$ its inverse image in $\operatorname{SL}(Y)$. We claim
\begin{equation}\label{eq:triangular:1}
\dim_{\mathbb F_p}\mathcal D(\mathbb F_p)^{\widetilde U}\le
 \begin{cases}
 h_A,& I=A,\\
 \dfrac{h_A}{m}\prod_{P\mid I}\big(r(|P|-1)\big),& I\ne A .
 \end{cases}
\end{equation}
In a product indexed by primes the factor $1/m$ occurs just once, outside the product. We give details since the use of nonprincipal summands and the order of the distinguished coordinates affect the proof.

For projective lattices $L,V$ write $\Hom_A(L,V)=V\otimes_A L^\vee$ and append a subscript $F$ for the corresponding local vector space. Each Hom module is a discrete cocompact additive lattice there by Riemann--Roch. It has a compact open additive fundamental subgroup. Take a small ball disjoint from the lattice except at zero and lift a vector-space complement over $\mathbb F_p$ in the quotient by that ball. The mass of a periodic distribution on a compact open fundamental domain is independent of the choice, by cutting one domain according to the translates of the other.

We repeatedly use cancellation. On a test invariant by a compact open additive subgroup $J$, a permitted nonzero displacement in $J$ kills the mass if the other variables are fixed by the transformation. The displacement may depend continuously on the other variables. Shrink their neighborhood until the displacement is a fixed nonzero class modulo some smaller ball inside $J$. The corresponding cosets in the support occur in orbits of length $p$. This proves the assertion locally and hence on a compact test by finite subdivision.

For an embedded saturated line $L\subset Y$, at each prime the first nonzero coordinate of a chosen ideal generator of $L/PL$ has position $j_P$ and value $a_P\ne0$. Fix one representing ideal for each line class, with local generators at the level, so simultaneous constant rescaling is the only ambiguity. By \eqref{eq:components:3} and upper operations we may work with reductions $a_P e_{j_P}$. Choose $Y=L\oplus V$ so that $V$ reduces to the other axes. Such complements are obtained by changing a splitting by a map into $L$. In the chart $[1:v]$ with $v\in\Hom_A(L,V)_F$ the translations from $L$ into $V$ with image in the strictly later axes modulo each $P$ are permitted. Record the mass on a compact open fundamental domain of this period lattice.

There is only one such datum for each listed label. Two normalized splittings with the same labels can be mapped onto one another with determinant one and identity reduction. Prescribe the indicated identification of the lines, and use Steinitz on the complements. Adjust the determinant on one summand and correct the residual maps by special linear reduction on the complement. The residual correction has determinant one because the line map and the desired full matrix do. Constant rescaling of the parametrization of the line does not change the mass. This proves the count on the right of \eqref{eq:triangular:1}. We prove that if all these data vanish, the distribution $\mu$ vanishes.

Use any splitting $Y=L\oplus M_1\oplus Z$ with $M_1$ a line, in which $L$ is normalized as above and $M_1$ reduces to axis $1$ if $j_P>1$ and axis $2$ if $j_P=1$. The other axes are occupied by $Z$ in the sense of their span. Let $Z'$ restrict $Z$ at each prime to the axes later than $j_P$, and take an additive fundamental subgroup $B$ for $\Hom_A(L,Z')$. In the chart $[1:x:y]$ the distribution $\mu(\,\cdot\,,{\bf1}_B)$ in $x$ is supported on the discrete lattice $\Hom_A(L,M_1)$. Indeed both $L\to Z'$ and $M_1\to Z'$ translations are allowed. If $x$ is nonintegral then $\{u\circ x:u\in\Hom_A(M_1,Z')\}$ is not contained in $\Hom_A(L,Z')$ since $Z'$ has positive rank and the assertion can be checked on local free modules, or by testing the products in the rational vector space first. Thus adding an element of $\Hom_A(L,Z')$ gives a nonzero displacement in $B$. Apply cancellation. The distribution is periodic by $I_1\Hom_A(L,M_1)$ with $I_1=\prod_{j_P>1}P$.

At an integral $x$ the coefficient means the eventual mass for $x$ in a shrinking neighborhood with $y\in B$. It is independent of $B$ by the period argument, since the translations by $\Hom_A(L,Z')$ are fixed. If $x\ne0\bmod P$ at a prime with $j_P>2$, the coefficient is zero. Indeed at that $x$ the translations $M_1\to Z$ with all earlier restrictions at the other primes and arbitrary image there enlarge the $y$ period lattice strictly, because axis $2$ occurs in $Z$ there. Use a nonzero element of the enlarged lattice reduced into $B$ and cancellation on a small neighborhood. This uses the Chinese remainder theorem on the Hom modules.

We now show that the coefficient at zero is zero for every such splitting, by induction on $\sum_P(j_P-1)$. The sum of the coefficients over $\Hom_A(L,M_1)/I_1\Hom_A(L,M_1)$ is the recorded mass, obtained by taking a product fundamental set. Apart from the zero residue the only possibly surviving terms have nonzero residues at some positions $j_P=2$ and nowhere else among the restricted primes. At primes with $j_P=1$ choose the representative zero modulo $P$.

At the other nonzero positions replace $L$ by the graph of $x$ in $L\oplus M_1$. The first nonzero coordinate modulo $P$ moves from position $2$ to position $1$. Normalize this line by an upper shear at these primes, lifted on the plane. Choose a new complementary line in the same plane reducing to the required other axis, by modifying a splitting. The shear leaves $Z$ unchanged and the restrictions defining $Z'$ have not changed. The coefficient at the old $x$ is the new coefficient at zero. Indeed the fractional linear change on the plane is a local homeomorphism there. In the transverse variable it rescales by a continuous scalar equal, at the center, to the identification from the graph parametrization. On a small enough neighborhood it therefore carries the old compact open test to the transported one. The latter is again fundamental. Induction kills this term. When all $j_P=1$, only the zero class was needed. This proves the induction including the empty level. In particular the entire distribution in $x$ just considered is zero.

Fix $Y=M\oplus V$ with $M$ first at every prime and $V$ its complement. For every saturated line $L\subset V$ and complement $Z$ there use the chart $[t:1:y]$, with $t\in\Hom_A(L,M)_F$ and $y\in\Hom_A(L,Z)_F$. For a compact test $\phi(t)$ constant under a ball $J$, consider the resulting distribution in $y$. The translations from $V$ into $IM$ give support only where
\begin{equation}\label{eq:triangular:2}
 \bigl(I\Hom_A(L,M)+\{u\circ y:u\in I\Hom_A(Z,M)\}\bigr)\cap J=0 .
\end{equation}
The sum in \eqref{eq:triangular:2} contains a full lattice and is uniformly discrete, so modulo that lattice it is finite. As an $A$-module the quotient is killed by a nonzero ideal. Testing the Hom generators implies that $y$ is rational. Write $D=\{c\in A:cy(L)\subset Z\}$. Then the sum is $I D^{-1}\Hom_A(L,M)$ by local bases. Its covolume is that of $I\Hom_A(L,M)$ divided by $|D|$. Injectivity of $J$ into the additive quotient bounds $|D|$, so only finitely many points occur in a compact $y$-test. We have a sum of point evaluations there. The coefficient at zero, denoted $\lambda_L(\phi)$, is intrinsic to the parametrized line. Changing the projection with the same line changes the $t$-test near the line only by a factor tending to one, immaterial by compactness and local constancy. At a rational $y$ the coefficient is the same construction for the saturated graph $L_y$ parametrized by $DL$ in $V$, with $t$ restricted in these coordinates. This follows by the identical change-of-chart argument. In particular the period is $I\Hom_A(DL,M)$.

For the zero coefficient normalize $L$ by upper operations on $V$ and take $Z$ with the complementary axes in $V$. These operations lift with determinant one on $V$ and do not change $M$. Use $B$ for $\Hom_A(L,Z')$ as above, with the positions of $L$ necessarily at least two. The slice calculation with $M_1=M$ gives $\mu(\phi,{\bf1}_B)=0$. Its expansion is $\lambda_L(\phi)$ plus the nonzero graph terms. Induct first on the integer
\[
\log_p\big(\operatorname{covol}(I\Hom_A(L,M))/\operatorname{vol}(J)\big),
\]
with volume normalized by additive lattices, and at fixed integer on the sum of the distinguished coordinate positions of $L$. Negative values already give zero by \eqref{eq:triangular:2}. The ratio is intrinsic under transport of line coordinates and uses only powers of $p$. Proper denominators $D$ strictly decrease it. For $D=A$ a nonzero graph in $B$ is integral but outside $\Hom_A(L,Z')$. Each $j_P$ weakly decreases and at least one strictly decreases. The induction kills every graph term and then the zero coefficient. This works for every choice of $L$ and test. The charts cover all lines with nonzero projection on $V$ by using a fixed ideal decomposition of $V$. An allowed shear moves the remaining line into one of them. This proves \eqref{eq:triangular:1}.

At squarefree level the support filtration \eqref{eq:support:3} splits equivariantly over $\mathbb F_p$ for the product of the finite special linear groups. Indeed $|V_{P,1}|=|P|^r-1$ is invertible in $\mathbb F_p$. Lift the quotient by constants by the sum-zero functions in each active position and use the corresponding basis symbols. Thus $W_r(I)$ has the representation of $h_A$ copies of the functions on the product of the $V_{P,1}$ modulo common scalars, with the empty product counted separately. Unitriangular orbits at a prime are classified by the first nonzero position and value. This gives equality in \eqref{eq:triangular:1} on $W_r(I)$ alone. In particular the full $\widetilde U$-fixed space is accounted for.

We give the cocycle argument since equality on a Sylow fixed space need not imply equality of modules in characteristic $p$. Suppose $\mu\in\mathcal D(\mathbb F_p)^{\Gamma^1(I)}$ has $U$-fixed image modulo $W_r(I)$, so $c(g)=(g-1)\mu$ is a cocycle on $U$ in that space of symbols. We use the left action convention, inverting the right action when necessary. For every lifted order-$p$ transvection the symbol restrictions of $c(g)$ sum to zero on its fixed hyperplane by the common stable clopens of \S\ref{support}. This conclusion does not require $c(g)$ itself to be $g$-invariant.

Consider the highest remaining support layer of $c$. For a transvection at $P$, the projected cocycle value, viewed as a function of the primitive rows modulo sums independent of a variable, has zero mixed differences on the fixed hyperplane there and arbitrary hyperplanes at the other primes in the support. This follows by \eqref{eq:support:3} in rank $r-1$. A mixed difference means choosing two rows in every variable and applying all their evaluation differences. Such tests detect the tensor of the quotients by constants by choosing one base point per variable. At other primes any two rows lie in some primitive hyperplane, also over a finite local principal ring by elementary divisor reduction of a two-row matrix and $r\ge3$. Thus if $P$ is absent the component of $c(g)$ is zero. If present the function in that variable, with values in the other tensor factors, is constant on the fixed primitive rows. Common scalars cause no exception, since one can use the canonical averaged representative.

At squarefree level restrict first to one $U_P$. Use the unique representative vanishing at the last standard row in the $P$-variable, fixed by $U_P$. For a transvection in it the constant just found is zero. A cocycle in functions on a finite set with trivial coefficient space on that factor is a coboundary precisely when its evaluations on all point stabilizers at their points vanish. This is degree-one Shapiro, or one constructs a primitive by transport from a representative of each orbit. The stabilizer of a distinguished coordinate row $a e_j$ is generated by elementary transvections omitting the off-diagonal entries of row $j$, by upper elimination. All other stabilizers are conjugate to these, so the test holds. Subtract the resulting coboundary with the base-point normalization and average over common scalars. For a product of the groups, after killing one factor the remaining cocycle takes values in its invariants by commutation. The same transport works there, or one can project the auxiliary vector space onto those invariants. Subtracting a coboundary preserves the hyperplane test.

Lift the primitives in the graded piece to $W_r(I)$ and continue down the filtration. Thus $\mu$ differs from a $\widetilde U$-invariant distribution by a symbol. By \S\ref{triangular} the invariant distribution is also a symbol. If the quotient in question were nonzero it would have a nonzero $U$-fixed vector, since the span of the orbit of any vector is finite dimensional and a finite $p$-group in characteristic $p$ has nonzero invariants on every nonzero finite module. This proves \eqref{eq:support:2} at squarefree level.
\needspace{4\baselineskip}
\subsection{The last congruence layer}\label{lastlayer}
Suppose now $P^j\parallel I$, $j\ge2$, and put $\kappa_P=A/P$. The last kernel $T$ in the special linear group at $P$ is the additive group of $\mathfrak{sl}_r(\kappa_P)$ under $D\mapsto1+\varpi_P^{j-1}D$, using a local parameter. On $V=V_{P,j}$ the stabilizer of $v$ is $S_b=\{D:bD=0\}$ for $b=v\bmod P$. Each fiber of reduction is an orbit, since $D\mapsto bD$ is onto by adjusting the trace in another row. The trace-zero rank-one matrices span $T$ over $\mathbb F_p$, allowing all scalar multiples. Besides the off-diagonal entries, differences of diagonal entries follow from $(e_i+e_j)(e_i^*-e_j^*)$ after removal of the cross terms, where here $e_i$ are columns. The same spanning holds in $S_b$ using a basis with $b=e_1^*$. In particular
\begin{equation}\label{eq:lastlayer:1}
(\mathbb F_p[V]/\mathbb F_p{\bf1})^T=\mathbb F_p[V_{P,j-1}]/\mathbb F_p{\bf1}.
\end{equation}
Indeed a constant displacement vanishes for a rank-one element by a fixed row, hence vanishes for all. Together with the lower-level inclusion on \eqref{eq:support:3} this gives $W_r(I)^T=W_r(I/P)$ by comparison on the filtration.

Again take a $T$-fixed class modulo symbols and its cocycle $c$. The mixed difference test of \S\ref{triangular} applies. For $D=u_0 l$ of rank one and trace zero it gives constancy in the $P$-variable on all rows fixed by $D$, in the quotient representative with coefficients in the other tensor factors. More precisely, one may choose any primitive lift of $u_0$ as the column defining the hyperplane. Two rows killed modulo $P$ by $u_0$, with independent reductions, can be killed simultaneously at full depth by such a lift by solving two independent equations. For proportional reductions connect them by a third row with independent reduction in the same hyperplane. Its dimension is at least two. At the other primes one may carry out every two-row test as before. If the prime $P$ is absent the value is zero by spanning.

\begin{lemma}[last congruence layer]\label{layercocycle}
Let $D_0$ be an $\mathbb F_p$-vector space with trivial $T$-action. Suppose a cocycle of $T$ with values in $(\mathbb F_p[V]/\mathbb F_p{\bf1})\otimes D_0$ has representatives constant on all the fixed rows of every trace-zero rank-one element. Then it is a coboundary.
\end{lemma}

\begin{proof}
First the cocycle lifts to a cocycle in all functions on $V$ with coefficients $D_0$. Indeed the obstruction is a central extension class in $H^2(T,D_0)$ restricting to zero on each $S_b$ by evaluation at a fixed row. Its alternating commutator is biadditive. It vanishes on every pair of rank-one generators since their images have a common nonzero annihilating row. Thus the extension is abelian. The $p$-power map from $T$ to $D_0$ given by lifting and multiplying by $p$ is now additive and vanishes on the same generators. The extension is a sequence of $\mathbb F_p$-spaces and splits. This includes $p=2$.

For the lifted cocycle, evaluation at $v$ on $S_b$ is additive. On each trace-zero rank-one matrix $ul$ all these evaluations at fixed rows agree, by the hypothesis. Call the common value $\mathsf J(u,l)$ for $lu=0$, taking it zero on zero matrices. It is additive in $l$ at fixed $u$ by using an annihilating row, and in $u$ at fixed $l$ by using a common annihilator of two columns. It depends only on the matrix. We prove it is the restriction of an additive function on $T$.

Subtract an additive function on the off-diagonal entries so that all $\mathsf J(e_i,c e_j^*)$ vanish for $i\ne j$. In computing $\mathsf J(u,l)$ one may ignore $l_i$ with $u_i=0$ by additivity in $l$ and the off-diagonal vanishing. Similarly one may ignore entries of $u$ where $l_i=0$. For two nonzero entries $u_i,u_j$ let $F_{ij}(x,c)$ be the value when $u_i/u_j=x$ and $l_i u_i=c=-l_j u_j$, with other entries zero. The value is well defined by inverse rescaling, and additive in $c$. Using three nonzero entries and adding the two rows $l$ at fixed $u$ gives
\begin{equation}\label{eq:lastlayer:2}
F_{ij}(x,c)+F_{jk}(y,c)=F_{ik}(xy,c)
 \qquad(i,j,k\text{ distinct}).
\end{equation}
Setting one argument at a time to one shows $F_{ik}(x,c)-F_{ik}(1,c)$ is a homomorphism from $\kappa_P^\times$ into $D_0$, hence zero. All pairs admit a third index. The values at one have the form $D_i(c)-D_j(c)$ for additive maps $D_i$ by \eqref{eq:lastlayer:2} and reversal of the pair. Decomposing $(l_i u_i)_i$ of sum zero into pair differences, at fixed $u$ on its support, proves the assertion by using $\sum_i D_i(l_i u_i)$ on the diagonal.

Subtract this common homomorphism as a constant-function cocycle. All stabilizer evaluations now vanish by the spanning statement for $S_b$. Transport along the orbits then gives the required coboundary.
\end{proof}

On each top support $S$ containing $P$ and each twist, take $D_0=\bigotimes_{P^\prime\in S-\{P\}}M_{P^\prime,v_{P^\prime}(I)}$, the other tensor factors of \eqref{eq:support:3} before taking common scalar invariants. This space is $T$-trivial. Apply Lemma~\ref{layercocycle} and average the primitives over the common scalars. Lift and repeat as in \S\ref{triangular}. The corrected distribution is $T$-invariant, hence belongs to $\mathcal D(\mathbb F_p)^{\Gamma^1(I/P)}$. Induction on the depth sum and the finite $p$-group fixed-vector argument prove \eqref{eq:support:2} in general.

\begin{cor}\label{result:lastlayer:1}
On a geometric component at a proper principal level there is no open Picard $p$-torsion.
\end{cor}
\begin{proof}
In \eqref{eq:support:2} lift a mass-zero distribution to weighted units, using that the denominators in \S\ref{support} are prime to $p$. Its weight is zero modulo $p$. A weight-one division reciprocal corrects the weight by a multiple of $p$ without changing the distribution. Apply the zero test of Corollary~\ref{residues}.
\end{proof}

At each nonempty support the invariants in $M_{P,j}$ for the local parabolic at fixed determinant one are the functions of the truncated valuation of the first coordinate, modulo constants. A function invariant modulo constants has zero constant displacement on the upper shears, the elementary matrices in the lower block, and paired determinant-one diagonal scalings. Each fixes a primitive row by $r\ge3$. These generate the local parabolic. When the first coordinate is a unit the last $r-1$ coordinates can be cleared. Otherwise these coordinates form a primitive vector. The lower special linear group normalizes it, and an unused coordinate in this block compensates the first scaling. Thus the invariant dimension is $j$. Take these independent subgroups in the product, and then common scalars. Equation \eqref{eq:support:3} bounds the full parabolic invariant dimension by $h_A\prod_i(a_i+1)$.

The same number of independent distributions is supplied by the $\Delta_{Z_{\alpha j}}$, by the last zero-coset calculation of \S\ref{support} and $p\nmid W_Q$. These are units with trivial character. Their weight image is $W_Q\mathbb Z$, so a mass-zero combination modulo $p$ can be corrected to weight zero by adding $p$ times a combination. The argument includes level one, using $\Gamma^1(A)$ in \eqref{eq:support:2}. Corollary~\ref{residues} proves that the open parabolic stack, hence also its coarse class group, has no $p$-torsion.

\Needspace{7\baselineskip}
\section{Angular distributions and descent}\label{angular}

\subsection{Regularization and the Fourier coefficients}\label{regular}
For a test $B$ on $\mathcal A$ let $\widehat B$ be its inverse image among rows of norm one. For a symbol count the nonzero rows of $v+Z$ of norm $\le Q^l$ whose angular class multiplied by $\zeta$ belongs to $B$. Call the count $N_l(B)$. Set
\begin{equation}\label{eq:regular:1}
\Theta(\zeta,v+Z)(B)
     = N_l(B)-\frac{R_0^{l+1}}{W_Q}\rho(Z)\operatorname{vol}(\widehat B),
                         \qquad l\gg0 .
\end{equation}
This is well defined in $\mathbb Q$. The increment at $l$ is exactly $R_0^l\rho(Z)\operatorname{vol}(\widehat B)$ for large $l$ by subdivision into residue balls and Riemann--Roch. A shift of the cutoff proves \eqref{eq:signed:1}, and partition gives additivity. The same expression is obtained by any lattice norm with the corresponding unit shell. Partition by the bounded difference of the two integer heights on row directions. On each piece the new sphere is obtained by a power of $\pi$, scaling volume by the compensating power of $R_0$. Equivalently subtract the finite geometric sum of the intervening shells. This proves equivariance for the stabilizer of $Y$, including the action on labels. Formula \eqref{eq:regular:1} is $\Lambda$-valued on $\mathcal E_I$. For $I=A$ this notation means the zero layer of \eqref{eq:signed:2}.

\begin{theorem}[angular distributions]\label{angularthm}
For every positive integer $c$ prime to $p$, \eqref{eq:regular:1} induces an isomorphism
\begin{equation}\label{eq:regular:2}
\mathcal E_I/c\mathcal E_I
       \xrightarrow{\ \sim\ }
       \mathcal D'(\mathbb Z/c)^{\Gamma^1(I)} .
\end{equation}
In particular the projective invariant distributions are $(\mathcal E_I/c\mathcal E_I)^D$. \end{theorem}

\begin{proof}
We prove the theorem first over a finite splitting field $k_\ell$ of characteristic $\ell\ne p$ containing $\mu_p$. Extension of coefficients here is finite free and commutes with the distribution spaces and invariants. Split $Y=A\oplus M$ with $d'=r-1\ge2$. In the chart with first coordinate nonzero use its angular sign $\sigma\in D$ and the slope in $M_F$. Restriction determines a distribution invariant by the principal subgroup, since lower shears with coefficients in $I$ move the omitted points into the chart. Choose a rational differential to define the usual additive character of $F$ by residue and trace to $\mathbb F_p$. Write $\omega$ for the fractional ideal of coefficients of differentials regular away from $\infty$ in this coordinate. The annihilator of $A$ is $\omega$ by the residue theorem and Riemann--Roch duality. More explicitly the inclusion follows by the sum of residues, and equality on each finite jet quotient follows from the perfect residue pairing of principal parts with differentials by Serre duality. Applying this to ideal summands gives the frequency lattice
\[
\mathcal L=\operatorname{Hom}_A(M,I^{-1}\omega)
\]
for the periods $IM$. Fourier coefficients on $M_F/IM$ determine a periodic distribution, by finite Fourier inversion on the quotients by small balls. All orders inverted are powers of $p$.

For $v\ne0$ in $\mathcal L$ write $v(M)=D_v I^{-1}\omega$ with $D_v$ integral. Use the frequencies primitive modulo every prime of $I$, meaning $(D_v,I)=1$. At level one use all nonzero frequencies. At fixed content and fixed residue $\xi=v\bmod I\mathcal L$ the special linear principal group on $M$ acts transitively. Indeed split the two surjections to $D_v I^{-1}\omega$. Identify their kernels by Steinitz and tune the determinant on a kernel summand. Modulo $I$ the induced quotient maps coincide, so the residual discrepancy is a translation and a determinant-one kernel map, both liftable by Hom reduction and \eqref{eq:components:3}. This works also with a rank-one kernel. Every such residue occurs by the same reduction argument. Thus we may write the coefficients uniquely by divisor inversion as
\begin{equation}\label{eq:regular:3}
c_\sigma(v)=\sum_{J\mid D_v}|J|^{d'} B_\sigma(J,\xi).
\end{equation}
We claim that
\begin{equation}\label{eq:regular:4}
B_\sigma(J,\xi)=B_{\sigma\operatorname{sgn}_\pi\eta}(\eta J,\xi)
 \quad\text{if }\eta\equiv1\bmod I,\quad J,\eta J
                  \text{ integral and coprime to }I .
\end{equation}
At level one the congruence is vacuous.

Split $M=X_1\oplus Z$ with $X_1$ a line and choose a frequency $\beta$ on $Z$ with image $J I^{-1}\omega$. Such a splitting exists since $Z$ can be taken to contain $J I^{-1}\omega$ as a summand and $X_1$ absorbs the determinant. Write the slopes as $(x,y)$. Fourier transform only in $y$, with $IZ$ of volume one and the dual measure giving its annihilator volume one. The transform is supported on the discrete dual lattice in that variable by translations. At a fixed $\beta$ its coefficient in $x$ has ordinary Fourier coefficients $c_\sigma(v_1,\beta)$. To verify the normalization, test a small coset of $\beta$ in the dual space. Its transform is its volume times the character on the annihilator ball. The number of period domains in that ball is the reciprocal volume. This uses only finite sums.

Take $x\in J^{-1}X_1$ of exact denominator $J$ relative to $X_1$. Near $(x,\beta)$ we get an isolated point of mass
\begin{equation}\label{eq:regular:5}
\frac{|J|^{d'-1}}{|I|}
     \sum_{\xi_1} B_\sigma(J,(\xi_1,\bar\beta))\,\psi(-v_1 x).
\end{equation}
Here $v_1\in J\operatorname{Hom}(X_1,I^{-1}\omega)$ lifts $\xi_1$ and $\psi$ is the additive character, with the inverse sign for inversion. Indeed for a divisor $J'$ of $J$ the corresponding frequencies form a coset of $J'\operatorname{Hom}(X_1,\omega)$. Its inverse transform is the character on the grid $(J')^{-1}X_1/IX_1$, divided by $|I||J'|$. Exact denominator isolates $J'=J$. The displayed summation at level one has one term.

Use a determinant-one transformation of $A\oplus X_1$ with entries $(a,b;c_1,d_1)$, acting by
\[
x'=(b+d_1 x)/(a+c_1x),\quad y'=y/(a+c_1x),
     \qquad \sigma'=\sigma\operatorname{sgn}_\pi(a+c_1x).
\]
Choose it congruent to one modulo $I$ with $a+c_1x=\eta$. In fact $A+x X_1^{-1}=J^{-1}$ and $\eta-1\in IJ^{-1}$. Solve for $a-1\in I$, $c_1\in I X_1^{-1}$. The first column can be made primitive by varying it by $(-x t,t)$, $t\in I J X_1^{-1}$. Only primes of $\eta J$ can obstruct primitivity. At them the variation has a unit coordinate in local bases since $x$ has exact denominator and $I$ is coprime. Avoid the one bad residue by the Chinese remainder theorem. Complete the column by splitting and adjust the second column by the first to get the required reduction. The new denominator of $x'$ is exactly $\eta J$. The residue of $x'$ at $I$ agrees with that of $x$.

On the partial Fourier transform the change of test is multiplication by $|\eta|_\infty^{d'-1}$ and substitution $(x,\beta)\mapsto(x',\eta\beta)$ at this point. This is the Jacobian in the dual $y$ variable. Point evaluation in $x$ introduces no further factor. One may restrict to small neighborhoods on which the norm and sign are constant. Since $|\eta J|=|\eta|_\infty|J|$, the factors in \eqref{eq:regular:5} cancel. One can take $\eta v_1$ as the new lifts, and the phases agree by reduction at $I$, using the global residue pairing. More explicitly $v_1x$ and $(\eta v_1)x'$ are in $I^{-1}\omega$ and their difference is in $\omega$ because they agree at $I$. Vary $x$ over all residues at $I$ while keeping exact denominator, by the Chinese remainder theorem. Fourier inversion proves the claim at $\bar\beta$. Acting on the distribution by the whole $\operatorname{SL}(M)$, which normalizes the principal subgroup, gives all primitive $\xi$ by \eqref{eq:components:3}. This proves \eqref{eq:regular:4}.

\needspace{4\baselineskip}
\subsection{Primitive and imprimitive characters}\label{primitive}
At level one the pairs $(J,\sigma)$ in \eqref{eq:regular:4} form $h_A u$ classes. A zero-label lattice $bY$ with orientation $\zeta$ contributes the indicator of one such class to $B$. In fact write a row as $(a_1,z)$, $0\ne a_1\in b$. The slope grid is $J^{-1}M$ with $J=(a_1)b^{-1}$ and the required sign is $\operatorname{sgn}_\pi a_1=\sigma/\zeta$. For that ideal and sign there is exactly one generator if the conditions are met. The grid on a period domain contributes $|J|^{d'}$ on the annihilating frequencies and zero on the others. All pairs are obtained by varying $b$ and $\zeta$. Here one can count with $|a_1|\le Q^l$ on the chart. On bounded sets the regularization then uses the unit shell of the first coordinate, by the cutoff comparison in \S\ref{regular}.

The dimension calculation also applies when $\ell\mid W_Q$. Normalize additive volume in the slopes by the ambient coordinates at infinity, and let $\rho$ be the density sum for the $h_A u$ coefficients just found. For fixed compact chart tests and large $l$, the distribution is the corresponding truncated count plus $\mathsf J_\sigma(l)$ times slope volume. Indeed the two have identical nonzero Fourier coefficients on the finite test quotient once the finitely many contributing grids are present. The zero coefficient, taken on a period domain, defines $\mathsf J_\sigma(l)$ independently of the test. With the first sign prescribed the distant shell mass is $\rho R_0^l/Q$ times slope volume. Lower shears on small open balls realize every sign of $1+c_1x$ with norm one, hence all $\mathsf J_\sigma(l)$ coincide for $l$ sufficiently large. A shear of norm $Q$ maps a ball to one of volume $R_0^{-1}$ times the old volume, and the count with cutoff $l$ to that with cutoff $l+1$. The volume follows from the first slope changing distances by $Q^{-2}$ and the remaining ones by $Q^{-1}$. Thus for the common value
\begin{equation}\label{eq:primitive:1}
W_Q \mathsf J(l)=-\rho R_0^{l+1}/Q.
\end{equation}
The shears exist by taking any nonzero $c_1$ and varying $x$ in $F$. Tests of unit volume up to a power of $p$ suffice. When $\ell\mid W_Q$, this imposes one nonzero linear condition on the $h_A u$ data and leaves at most one Haar parameter. Otherwise that parameter is determined. This gives the upper bound $h_A u$. For injectivity of \eqref{eq:regular:2}, nonzero coefficients detect the image of $\mathcal E_A$ in $\mathscr S_A\otimes k_\ell$. If $\ell\mid W_Q$ the remaining kernel is one dimensional and represented by $W_Q$ times one zero symbol, seen by its nonzero Haar term in \eqref{eq:regular:1}. This proves the level-one statement.

For proper $I$ take a primitive character $\xi$ of the additive subgroup of translations $M/IM$. Being in its eigenspace forces the Fourier support in the chart to lie in the prescribed residue, with no zero frequency. The number of $(J,\sigma)$ in \eqref{eq:regular:4} is now $h_A u\varphi(I)$, where $\varphi(I)=|(A/I)^\times|$. Indeed the ordinary ray group has size $h_A\varphi(I)/m$ and no nonidentity constant satisfies the congruence. This bounds the dimension of that eigenspace.

To see equality use symbols for $bY$ with primitive first label $a_0\in I^{-1}b/b$, zero label in $M$, and orientations in $D/D_k$. Project onto the character by finite translation averaging. This operation maps $\mathscr S_I$ into $\mathcal E_I$ after adjoining $\mu_p$ since the augmentation is trivial as a representation and the character is nontrivial. Equivalently use differences of translates, which cancel the regularizing term. A first entry $a_1\equiv a_0\bmod b$ now gives
\[
J=(a_1)I b^{-1},\qquad
          \text{slope grid } I J^{-1}M,\qquad
          \operatorname{sgn}_\pi a_1=\sigma/\zeta .
\]
For each pair $(J,\sigma)$ exactly one twist, orientation representative and first residue works. The remaining scalar ambiguity in the generator is resolved by the sign of the generator. Conversely the pairs for fixed data differ precisely as in \eqref{eq:regular:4}. The grid transform on the $IM$ period domain gives $|J|^{d'}$ at the prescribed frequencies with $J\mid D_v$. Hence these projected symbols give independent indicators, attaining the bound. They exhaust the primitive eigenspace of the source also. Indeed in the filtration \eqref{eq:signed:3}, only the full profile can contribute. In the permutation module on its labels a primitive translation character requires a unit first coordinate at every prime in local torsion coordinates, and there is one copy per such coordinate. Terms at the preceding depth have no such character. This proves bijectivity there.

Use the finite group $\prod_{P^j\parallel I}\operatorname{SL}_r(A/P^j)$. For each $P$ let $N_P$ be its kernel for reducing $I$ to $I/P$ at that place. We need
\begin{equation}\label{eq:primitive:2}
(\mathcal E_I\otimes k_\ell)^{N_P}=\mathcal E_{I/P}\otimes k_\ell,\qquad
 H^1(N_P,\mathcal E_I\otimes k_\ell)=0 .
\end{equation}
When $j>1$ the kernel is a $p$-group, transitive on each fiber of reduction, so \eqref{eq:signed:3} and averaging suffice. When $j=1$ it is $\operatorname{SL}_r(A/P)$. It is perfect by elementary commutators in three indices. Its primitive-row stabilizer is generated by $p$-elements by elimination on the remaining $r-1$ coordinates. The invariants of functions modulo constants are zero by perfectness and transitivity. Degree-one cohomology of the permutation space is zero by Shapiro. Further, $H^2(N_P,k_\ell)=0$. In a central extension the $p$-subgroups split uniquely over the prime-to-$p$ kernel. The lifted elementary root subgroups therefore satisfy the Steinberg relations, each tested inside a unipotent $p$-subgroup. For every finite field $\mathbb F$ and $r\ge3$, \cite[\S6, Thm.~9 and the following example]{St} gives $\operatorname{St}_r(\mathbb F)\xrightarrow{\sim}\SL_r(\mathbb F)$. Indeed in type $A_{r-1}$ the root additivity and commutator relations already imply torus multiplicativity over a finite field. The lifts thus give a splitting. The exact sequence for constants proves the degree-one vanishing for the quotient. Apply the filtration to obtain \eqref{eq:primitive:2}, since the other tensor factors are trivial for this group. Comparing graded pieces gives the fixed-space equality without assuming exactness of invariants in general.

Induct on the sum of depths. A nonzero kernel or cokernel of \eqref{eq:regular:2} over $k_\ell$ contains a simple submodule, since the group is finite. Extend the field finitely if necessary to split its representations. For each $N_P$ the kernel has zero invariants by induction, and after injectivity the same holds for the cokernel by \eqref{eq:primitive:2} and induction. Indeed on distributions the fixed space is exactly the one for the smaller level. In a simple module on which none of these normal subgroups acts trivially, a primitive translation character must occur. For each prime the conjugates of the last row-shear layer generate $N_P$, by elementary generation at depth one and the trace-zero spanning argument at greater depth. The layer therefore acts nontrivially, so diagonalizing the abelian translation group yields a character primitive at $P$. For the direct product the simple modules over a splitting field are exterior tensor products, as follows by factoring the group algebras by their radicals. Thus the choices can be made simultaneously. The primitive calculation rules out both kernel and cokernel, since character projection is exact. This proves the field case.

For a prime power lift a distribution by matching its reduction, subtract and divide its values by the prime. This retains invariance with the shorter coefficient length. The same induction proves injectivity because $\mathcal E_I$ is free. Descent of the finite coefficient extension and the Chinese remainder theorem finish \eqref{eq:regular:2}.
\end{proof}

Let $\mathcal U^{\rm wt}_I$ denote the principal homogeneous invariant units modulo constants for proper $I$. Under \eqref{eq:regular:2} their distribution lattice over $\Lambda$ is exactly $\mathcal E_I^D$. Over $\mathbb Q$ summing an oriented symbol over $D$ and taking one section gives the regularized projective count, with rows counted individually. On differences $X(Z,0)-X(Z,v)$ it gives the division reciprocal, by the exponential product as in \S\ref{support}. The leading coefficient identity gives $\Delta_Z/W_Q$ on the zero symbol. In these assertions \eqref{eq:regular:1} has the same linear extension over $\mathbb Q$ on every symbol. Thus $\Theta(\mathcal E_I^D)$ is in the rational weighted unit span and spans it by the full rank in Appendix~\ref{orbit}, or by the dimension of \eqref{eq:signed:3} after taking rational scalar invariants. In particular its elements have bounded denominators as projective distributions. Being $\Lambda$-valued, they become integral after multiplication by a power of $p$. An integral invariant distribution in this rational span corresponds by \cite{Gv} to a homogeneous unit whose multiplier on the principal group has finite exponent, by taking a power in the given span. The multiplier is trivial by \S\ref{parachar}. The unit is algebraic modulo constants by Lemma~\ref{result:transport:1} after correcting the weight. This proves inclusion into $\mathcal U^{\rm wt}_I\otimes\Lambda$. It is saturated at every $\ell\ne p$ by injectivity in \eqref{eq:regular:2} and primitivity of $\mathcal E_I^D\subset\mathcal E_I$. This proves equality.

For proper principal level the weight map is onto. Combining \eqref{eq:support:1}, \eqref{eq:regular:2}, Kummer theory and \S\ref{parachar} gives an injection
\begin{equation}\label{eq:primitive:3}
\operatorname{Pic}(Y_{\Gamma_Y(I),\mathbb C_\infty})[c]
       \lhook\joinrel\longrightarrow
 \frac{(\mathcal E_I/c\mathcal E_I)^D}{\mathcal E_I^D/c\mathcal E_I^D}
       = H^1(D,\mathcal E_I)[c].
\end{equation}
In detail the pullback of a power-trivialized pair has a class in \eqref{eq:support:1} on invariants. A zero class means the torsor on $\Omega$ is trivial and its descent is a character to $\mu_c$, hence trivial on the principal group. The analytic section of the finite étale torsor is algebraic by connectedness of analytification of each algebraic connected component. On passing from pairs to lines one divides by weight-zero units. Every class in the indicated quotient has a mass-zero representative, obtained by subtracting a multiple of the distribution of a weight-one unit. If such a residue comes from an integral weight, its integral weight is then divisible by $c$ and the same frame corrects it to exact mass zero without altering the residue. This proves injectivity. The equality is the cohomology exact sequence for multiplication by $c$. In particular the entire principal torsion has exponent dividing $(Q-1)$.
\needspace{4\baselineskip}
\subsection{Parabolic invariants and the transgression}\label{transgression}
Fix $c$ prime to $p$. We may take the first summand in the parabolic flag free by \eqref{eq:components:3}. Use $Y=A\oplus M$ with this flag. Index the lattices $Z_{\alpha j}$ simply by $Z$, writing $n_Z=[Z:L]$ and $L=Y_{\mathfrak n}$. Write $R=\mathbb Z/c$. 
\begin{prop}\label{parabolicinvariants}
With no mass condition, $\mathcal D(R)^{\Gamma_0}$ is isomorphic to
\begin{equation}\label{eq:transgression:1}
\left\{((b_Z)_Z,z)\in R^{h_A\prod(a_i+1)+1}:
            u\left(msz-\sum_Z n_Z b_Z\right)=0\right\}.
\end{equation}
The subgroup $msz=\sum n_Z b_Z$ consists of reductions of the homogeneous products in \eqref{eq:parachar:3}. The quotient is $R[u]=\{b\in R:ub=0\}$, via $\sum n_Z b_Z-msz$. Its element $b\in R[u]$ is represented by $b$ times the unregularized count of $\mathbb F_q$-lines in $L$, with any sufficiently large cutoff on each projective test.
\end{prop}

\begin{proof}
The first chart has periods $M$ and full lower block. Use \eqref{eq:regular:3} without signs, with every nonzero frequency, and $I=A$ for the periods. Now the shear only requires $c_1\in\mathfrak n X_1^{-1}$. It shows that the parameters $B(J)$ depend only on the ordinary class and $(J,\mathfrak n)$. Indeed if $J'=\eta J$ has the same truncated valuations, solve $a+c_1 x=\eta$, $a\in A$, $c_1\in\mathfrak n X_1^{-1}$ at an $x$ of exact denominator $J$. The possible sums are $A+\mathfrak n J^{-1}=(J,\mathfrak n)J^{-1}$. At a level prime with $v_P(J)<a_P$ the resulting $a$ is a unit by equality of the valuations. If $v_P(J)\ge a_P$ the first entry can be made a unit by the variation $(-xt,t)$ with $t\in(J\cap\mathfrak n)X_1^{-1}$. At the other primes of $J'$ avoid the common zero as in \S\ref{regular}. Complete the column. This proves the assertion by the isolated mass \eqref{eq:regular:5}. Fourier calculations over $R$ can be made in the finite free extension adjoining a primitive $p$-th root. The coefficients here already lie in $R$ since the lower scalar group permutes the nonzero trace fibers transitively and the sum of the nontrivial powers of the root is $-1$.

Count one row per $\mathbb F_q$-line in each $Z=m_\alpha^{-1}(j\oplus M)$. As in \S\ref{primitive} it gives the grid indicator $[J]=\alpha$ and $j\mid J$, with first coordinate now taken up to constant scaling. These indicators are a unimodular basis of the possible $B(J)$, by divisor inversion on the truncated valuations. Denote their coordinates by $b_Z$. The distant shell with first norm $Q^l$ has slope density
\[
\frac{u}{Q}\rho(L)R_0^l\sum_Z n_Z b_Z .
\]
This is the full shell divided by $m$ over the integers before reduction. The analog of \eqref{eq:primitive:1} for the residual volume coefficient $\mathsf J(l)$ is therefore
\[
W_Q \mathsf J(l)=-\rho(L)R_0^{l+1}(u/Q)\sum_Z n_Z b_Z .
\]
Put $z=-Q \mathsf J(l)/(\rho(L)R_0^{l+1})$. The increment relation for $\mathsf J(l)$ makes this independent of large $l$. Since $W_Q=u m s$, we obtain \eqref{eq:transgression:1}. The chart determines the distribution.

For the converse the regularized projective count on $Z$ per constant line corresponds rationally to $\Delta_Z/(mW_Q)$ in additive unit notation by \S\ref{primitive}. Thus $\mathfrak h_L$ gives $b_L=ms,z=1$, and $T_{\alpha j}$ gives $b_L=n_Z,b_Z=-1,z=0$ for $Z\ne L$, other entries zero. These generate the asserted subgroup over $R$ by eliminating the distinguished coordinate. If $ub=0$, on a projective test each distant shell of the lattice count per constant line contributes a multiple of $u$, since the nonzero angular directions run over $\mathbb F_Q^\times/\mathbb F_q^\times$ with equal jet counts. The same argument gives independence of the cutoff lattice, by comparing heights on a finite partition. Thus the extra distributions are invariant and have $b_L=b,z=0$. This proves \eqref{eq:transgression:1} over every $R$.
\end{proof}

Choose continuous representatives $v(x)$ of the row lines $x\in\mathbb P_{\rm row}$, for instance by setting the first coordinate of maximal norm equal to one. Put
\[
v(x)g=\alpha(g,x)v(xg),\qquad
 L(g,x)=\log_{\zeta}\operatorname{sgn}_\pi\alpha(g,x)\in\{0,\ldots,(Q-1)-1\}
\]
with $\zeta$ a generator of $D$. If $(Q-1)=1$ use zero. For an invariant distribution $\mu$ modulo $c$ on any subgroup define the additive cocycle
\begin{equation}\label{eq:transgression:2}
\mathscr T_c(\mu)(g,h)=
 \int_{\mathbb P_{\rm row}}
   \frac{L(g,x)+L(h,xg)-L(gh,x)}{(Q-1)}\,d\mu(x)\quad\bmod c.
\end{equation}
The division in the integrand is exact over the integers. For zero mass this is the obstruction, up to the harmless choice of inverse convention, to descent of its analytic Kummer torsor in \eqref{eq:support:1}.

Lift $\mu$ to an integral distribution $\nu$, of mass $k_0$, and form the multiplicative integral $U(z)$ of $v(x)z$ by the construction of \S\ref{support}. The integral of any continuous nonzero scalar function is defined by the same products, with uniform approximation on clopen partitions. For invariant $\mu$ the difference $(g_*\nu-\nu)/c$ is integral. A $c$-th root of $U(gz)/U(z)$ is obtained by multiplying the integral of $v(x)z$ against that difference by the multiplicative integral against $\nu$ of a continuous root of $\alpha(g,x)$. Choose the root by a fixed root of $\pi$, the unique root near one on principal units, and $\zeta_{c(Q-1)}^{L(g,x)}$ with $\zeta_{c(Q-1)}$ of order $c(Q-1)$ and $\zeta_{c(Q-1)}^c=\zeta$. Such a primitive choice exists by lifting a unit residue modulo $(Q-1)$ to one modulo $c(Q-1)$.

Comparing the product for $g$ at $hz$ and for $h$ at $z$ with the root for $gh$ cancels the linear integrals. The exponent for the scalar of $h$ changes from $\nu$ to $g_*\nu$. The remaining factor is exactly \eqref{eq:transgression:2}, identifying the cyclic kernel by $\zeta_{c(Q-1)}^{Q-1}$. If $c\mid k_0$ the normalization on the section contributes an integral power of $j$ with zero defect. Conversely any other choices of lifts on the connected space differ by constants in $\mu_c$, so vanishing of the class is necessary and sufficient. This also defines an additive test on distributions of arbitrary mass. A homogeneous unit with trivial multiplier on the group has zero test, since on the cone the ratio is one. This last assertion follows equally by choosing its integral distribution lift, regardless of its weight.
\needspace{4\baselineskip}
\subsection{A central extension and its pushouts}\label{central}
For two $\mathfrak o$-lattices $T',T$ of equal volume in $F^r$ put
\[
\det(T':T)=\det_{\mathbb F_Q}(T'/B)\otimes
                       \det_{\mathbb F_Q}(T/B)^{-1},
                       \qquad B\subset T'\cap T .
\]
Here $B$ is any smaller lattice. We use the coefficient field in the local field of equal characteristic. Refinement by a common subspace gives canonical identifications by exterior powers, and cancellation gives transitivity. The two quotients have equal dimension, so a common reordering of the two filtrations gives cancelling signs. With the right action the nonzero vectors in $\det(Tg:T)$ form the fibers of a central extension of $\operatorname{SL}_r(F)$ by $D$. Multiply by transporting the first vector by $h$ and composing with the second vector. A different $T$ yields the same extension by the relative determinant identifications, also for different volumes by using a fixed vector between the reference lattices and its inverse.

\begin{lemma}\label{result:central:1}
If the pushout by a character $\chi:D\to Z_0$ into a finite abelian group of order prime to $p$ splits on a proper principal congruence subgroup of any projective lattice, then $\chi$ kills $\ker(\operatorname{Nm}_{\mathbb F_Q/\mathbb F_q})$.
\end{lemma}

\begin{proof}
Restrict the pushed out extension to $\operatorname{SL}_r(K)$. A splitting on one principal subgroup gives the lifted smaller principal subgroups as a basis of neighborhoods of the identity. This is a Hausdorff group topology. For conjugation by a rational matrix, a sufficiently deep principal subgroup is contained in both required subgroups by commensurability of the lattices and the congruence conditions. The two splittings there agree since their ratio is a character excluded by \S\ref{parachar}. This proves the conjugation axiom, and the remaining subgroup basis axioms are immediate. On the given split open subgroup this is the finite congruence topology.

Take the two-sided group completion. It gives a central extension by the same $Z_0$ of $\operatorname{SL}_r(\mathbb A_f)$. Indeed the split open subgroup completes to the corresponding compact open subgroup by \eqref{eq:components:3} and inverse limits. The rational group is dense in the finite-adelic group, either by strong approximation or by elementary generation locally, approximation in the finite adeles and density of finite-support products. For the latter argument elementary matrices with one prescribed adelic parameter are limits of rational elementary matrices by the Chinese remainder theorem for fractional ideals. The completed image contains an open subgroup and is dense, hence is the whole group. Over that open subgroup the preimage is the finite union of translates of its split completion by $Z_0$, by approximating a point by rational lifts. In particular the kernel has neither shrunk nor grown. The same construction can be made by completing each open coset separately.

At every finite place the completed extension splits on $\operatorname{SL}_r(\mathcal O_v)$. To see this, a sufficiently deep pro-$p$ subgroup already splits by the split neighborhood. Its continuous splitting is unique, hence normal over the local compact group for a normal congruence subgroup. In the remaining finite quotient the reduction kernel is a $p$-group and again splits uniquely. The residue group splits by the same unique unipotent lifts and the type $A_{r-1}$ presentation \cite[\S6, Thm.~9]{St}, now for a finite prime-to-$p$ central kernel. This proves the assertion. Lifts at distinct places commute because their commutator is bimultiplicative on two perfect groups.

Consider the commutator of lifts of the commuting diagonal matrices
\[
d_1(x)=\operatorname{diag}(x,x^{-1},1,\ldots),\qquad
      d_2(y)=\operatorname{diag}(y,1,y^{-1},\ldots).
\]
It is bimultiplicative on the torus. At infinity a unit $y$ stabilizes $T=\mathfrak o^r$ and acts on $\det(Td_1(\pi):T)$ by $y^{-1}$ in the residue field. Indeed coordinate one is lost and coordinate two gained. Thus for $v_\infty(f)=1$ the commutator at $(f,y)$ on units is $\chi(\bar y)$ up to inversion. Unit-unit commutators vanish there and at every finite place.

Fix such a rational $f$ and let $N$ be the exponent of $Z_0$. Pair the rational $d_1(f)$ with $d_2$ of a finite idèle in the completion, and divide by the corresponding infinite-place commutator with the infinite idèle entry. This is a continuous finite idèle-class character on the full idèle group, trivial on $K^\times$ because the two extensions agree on rational points. Continuity at infinity also follows directly from the lattice formula. It is unramified away from the divisor of $f$ and infinity, and its Frobenius at every other prime where $f$ is a local $N$-th power is trivial. Here use distinct-place commutation, density of finite-support products and bimultiplicativity.

By global class field theory and Chebotarev the character factors through $\operatorname{Gal}(\allowbreak K(\mu_N,f^{1/N})/K)$. Indeed all but finitely many primes splitting completely there split in its character field, so apply Chebotarev in the compositum. The subgroup over $K(\mu_N)$ is cyclic in $\mu_N$ and contains the inertia at infinity because the roots of unity give a constant extension. Conjugation by a lift of constant $q$-Frobenius acts on it by the $q$-th power. An abelian character therefore has inertia image killed by $q-1$. Local reciprocity identifies the unit image with that inertia image. Hence $\chi(D)$ has exponent dividing $m$, and $\chi$ kills $D^m=\ker\operatorname{Nm}$.
\end{proof}

\begin{lemma}\label{result:central:2}
The test \eqref{eq:transgression:2} on the extra $R[u]$ of \eqref{eq:transgression:1} is injective in cohomology after restriction to any sufficiently deep proper principal subgroup preserving $L$ and contained in a principal subgroup for $L$.
\end{lemma}

\begin{proof}
Let $b\in R[u]$, of order $c_1>1$. Write $b/c=t_0/c_1\bmod\mathbb Z$ with $(t_0,c_1)=1$. Thus $c_1\mid u$. Embed the obstruction values by $j\mapsto j/c\bmod\mathbb Z$ in the finite group $(1/(c(Q-1)))\mathbb Z/\mathbb Z$. We calculate the class there. Fix a reference lattice $T$ at infinity. Let $\mathcal S_l(T)$ be the set of $\mathbb F_q$-lines in $L\cap\pi^{-l}T$, keeping occurrences distinct even if their projective directions agree. Put
\[
B_l(g)=\sum_{x\in\mathcal S_l(T)} L(g,x).
\]
In \eqref{eq:transgression:2} sum the carries on this finite cut. For each fixed pair $g,h$ in the given group it gives the obstruction for large $l$. Subtract the coboundary of $t_0 B_l/(c_1 (Q-1))$. The remainder is
\begin{equation}\label{eq:central:1}
\frac{t_0}{c_1 (Q-1)}
       \left(\sum_{x\in\mathcal S_l(Tg)}L(h,x)
                         -\sum_{x\in\mathcal S_l(T)}L(h,x)\right)
                       \pmod{\mathbb Z}.
\end{equation}
We may pass to a single cochain by taking a diagonal subsequence along which the finitely valued cochains stabilize on each group element. The rational group is countable.

We explain the determinant represented by \eqref{eq:central:1}. For a finite-dimensional $\mathbb F_Q$-space $V$, a choice of one vector on each line defines a volume element of $\det V$. In coordinates normalize each representative so that its last nonzero coordinate is one. Multiply the basis wedge by the product of the scaling factors of the chosen vectors relative to these normalized representatives. This is basis independent. The rescaling product for a change of basis is its determinant, verified on elementary matrices (the product character kills $p$-elements) and on a diagonal generator (the relevant number of lines is a power of $Q$). For a subspace and quotient, taking the subspace basis first, the convention factors using all the lifts of the chosen quotient representatives, with the usual determinant rule. Indeed in a basis extending the subspace basis the standard representatives off the subspace are precisely all lifts of the standard quotient representatives. Rescaling such a quotient representative by $a$ contributes $a^{Q^{\dim(\text{subspace})}}=a$.

For two equal-volume lattices choose a common sufficiently small $B$ and assign representatives on lines of each quotient by $B$ outside their common part using the normalization $v(x)$. Explicitly multiply a nonzero lift $v$ by the inverse of the sign of the scalar relating $v$ to $v([v])$. This specifies the vector in the residue-field line independently of its initial scaling. For rows outside the intersection it is independent of the lift modulo $B$ once $B$ is sufficiently small, by compactness away from zero. On the common part make identical arbitrary choices. The ratio of the two volume elements defines $o(T',T)\in\det(T':T)^\times$. Refining $B$ does not change the ratio. For each old quotient line outside the intersection the new lines above it are all lifts of its representative by the smaller kernel space, and the normalized sign is unchanged. Common choices cancel. The determinant rule for a subspace proves the assertion. With three lattices use $B$ sufficiently small for all and the same normalizations outside the triple intersection. Common lines cancel pairwise, giving transitivity of $o$.

Apply $h$ to $o(Tg,T)$, using $B$ and $Bh$ in the two calculations. The factor relative to $o(Tgh,Th)$ is the product of the signs $\operatorname{sgn}_\pi\alpha(h,x)$ on the $\mathbb F_Q$-lines of $Tg/B$ divided by the product on those of $T/B$, ignoring common lines. Indeed each transported normalized vector differs by precisely this scalar. Take $B$ small enough for the sign functions also. By transitivity this factor is the cocycle of the section $g\mapsto o(Tg,T)$ of the relative determinant extension.

For large $l$, multiplication by $\pi^l$ maps $L\cap\pi^{-l}Tg$ onto $Tg/B$, and similarly for $T$, with common kernel of size $q^{\chi_l(B)}=|L\cap\pi^{-l}B|$. This is again jet surjectivity by Riemann--Roch. Each noncommon $\mathbb F_Q$-line in the quotient occurs exactly $u q^{\chi_l(B)}$ times in the $\mathbb F_q$-line sum. Common terms cancel. Moreover
\[
q^{\chi_l(B)}\equiv \rho(L)\pmod (Q-1) ,
\]
since all changes from the lattice at infinity and the cutoff are powers of $Q$. Thus \eqref{eq:central:1} is the pushout of the relative determinant cocycle by the character
\begin{equation}\label{eq:central:2}
\zeta^j\longmapsto
           \frac{t_0 (u/c_1)\rho(L)\,j}{(Q-1)}\pmod{\mathbb Z},
\end{equation}
where $\rho(L)$ is read as a unit modulo $(Q-1)$. Since $m=q-1$ and $Q-1=mu$, the generator $\zeta^m$ of the norm kernel maps to
\[
 \frac{t_0(u/c_1)\rho(L)m}{Q-1}
       =\frac{t_0\rho(L)}{c_1}\pmod{\mathbb Z}.
\]
Its order is exactly $c_1$ since $c_1\mid u$ and both $t_0$ and $\rho(L)$ are units modulo $c_1$. This contradicts Lemma~\ref{result:central:1} if the original class were zero. The argument works on any such principal subgroup, by using a still smaller principal subgroup of $L$ if necessary.
\end{proof}

\begin{theorem}\label{geomexhaust}
For $r\ge3$ the weights and characters of \S\ref{parachar} exhaust the geometric parabolic open Weil torsion, with presentation \eqref{geoanswer}. The Cartier subgroup is given by \eqref{eq:parachar:5}.
\end{theorem}
\begin{proof}
The $p$-primary part vanishes by \S\ref{lastlayer}.
Let a parabolic stack line have order dividing $c$ prime to $p$ and choose a power trivialization. Its pullback to $\Omega$ corresponds under \eqref{eq:support:1} to an invariant distribution as in Proposition~\ref{parabolicinvariants}. Its distribution has mass zero and the obstruction \eqref{eq:transgression:2} vanishes. Restrict to a deep principal group on which all the products of \S\ref{weights} have trivial character. Lemma~\ref{result:central:2} forces the extra coordinate to be zero. Thus the torsor comes from an integral monomial $U$ in \eqref{eq:parachar:3} of weight $k$ divisible by $c$.

On $\Omega$ an isomorphism of the power torsors gives a frame in which the given section is $U$ times the $c$-th power of the frame. One divides the tautological vector on the torsor by the scalar root of $U$ and descends. The factor of the frame line has $c$-th power $j^k\chi(U)$, so after division by $j^{k/c}$ it is constant on the connected space for each group element. The cocycle identity makes these constants a character of finite exponent. By \eqref{eq:parachar:1} it is algebraic on the stack. The unit section is algebraic up to constants as in \S\ref{weights}. On a smooth fine cover the space of isomorphisms of the two pairs is finite étale. An analytic section cuts out a connected component of degree one and is algebraic by connectedness of analytification of algebraic connected components. The descent compatibilities hold algebraically by the same comparison. This proves exhaustion by weights and characters. Together with \S\ref{lastlayer} and \eqref{eq:components:5} it proves \eqref{geoanswer} for the entire geometric open torsion and gives its entire Cartier subgroup. The argument includes the empty level.
\end{proof}

Consequently the calculations in sections~\ref{parabolic} and~\ref{markings} give Theorems~\ref{thA}, \ref{thB} and~\ref{thB1} in all ranks.

\needspace{7\baselineskip}
\section{Cuspidal representatives and splitting}\label{cuspsplit}
\needspace{4\baselineskip}
\subsection{A family controlled by resultants}\label{resultants}
We first return to $k[T]$ in rank two, with $W_q=q^2-1$ and $B=|n|$. Write $\mathcal K_{H,2}$ for the kernel of pullback to $Y_1$. By section~\ref{curvend} it is the full $\mathcal P_{2,H}$. We use the diamond operators on points, so a constant cocycle is a character on $H/k^\times$.
Assume $q>2$, $t\ge3$, $f_1=1$, and $w\mid f_i$ for $i\ge2$. Start with squarefree $n$. Since $q^f=(1+w)^f\equiv1+fw\bmod w^2$, choose a generator $\zeta$ of $k^\times$ and compatible elements $z_i$ of order $w^2$ in $k_i^\times=(A/P_i)^\times$ with $z_i^w=\zeta$, for $i\ge2$. Put $I=\{2,\ldots,t\}$ and write $z$ for the tuple with first entry 1 and these remaining entries. Use
\begin{equation}\label{eq:resultants:1}
G_H=\{(1,z_2^b,z_3^b\varepsilon_3,\ldots,z_t^b\varepsilon_t):
                   b\in C_{w^2},\ \varepsilon_i\in k^\times\},
 \qquad H=k^\times G_H .
\end{equation}
Thus $H$ contains the independent local constant groups at all the primes. The relation between the local constants at $i\ge2$ and the common generator is $z^w=\prod_{i\in I}\zeta_i$, where $\zeta_i$ is $\zeta$ in coordinate $i$ alone.

\begin{theorem}\label{result:resultants:1}
In this family the kernel is canonically described, with the constants just chosen, by
\begin{equation}\label{eq:resultants:2}
\mathcal K_{H,2}\simeq
 E_I=\{(e_i)\in C_w^I:\textstyle\sum_{i\in I}e_i=0\}
        \simeq C_w^{t-2}.
\end{equation}
For $i\ne j$ in $I$ define $r_{ij}\in C_w$ by
\begin{equation}\label{eq:resultants:3}
\zeta^{r_{ij}}=\operatorname{Nm}_{k_j/k}(P_i\bmod P_j)
                     =\operatorname{Res}(P_j,P_i).
\end{equation}
These are symmetric, since the resultant sign is one in the given degrees. With $\mathbf e_i$ denoting the coordinate vector, set
\begin{equation}\label{eq:resultants:4}
L_I=\left\langle\,2r_{ij}(\mathbf e_i-\mathbf e_j):
                        i<j,\ i,j\in I\,\right\rangle \subset E_I .
\end{equation}
Then the kernel's intersection with $C_{\rm fix,H}/C_{\rm div,H}$ is $L_I$. Its image in $J_H(K)_{\rm tors}/C_{\rm fix,H}$ is $E_I/L_I$. These describe a subgroup and a quotient. They need not split as a direct sum.
\end{theorem}

We first identify the arithmetic group. Since $P_1$ is linear, $t_1=1$ and its relation in Theorem~\ref{thB} eliminates the weight. The central condition then leaves a constant cocycle on $H/k^\times$, represented on the section in \eqref{eq:resultants:1}. We have $G_H\simeq C_{w^2}\oplus C_w^{t-2}$. The first projection character on the section is trivial, and each other one takes $z$ to $\zeta$ and is trivial on the individual constants. Restrict a character to the individual constants and write its value at $\zeta_i$ as $\zeta^{e_i}$. The sum of the $e_i$ vanishes since a character to $k^\times$ kills $z^w$. Conversely any such vector extends by choosing the value at $z$ arbitrarily in $k^\times$. The ambiguity is precisely the common projection character, so Theorem~\ref{thB} gives \eqref{eq:resultants:2}.
\needspace{4\baselineskip}
\subsection{Integral relations among division values}\label{actualrows}
For now take any squarefree $n$. Decompose a torsion label in $(n^{-1}A/A)^2$ as $\sum_i v_i/P_i$ with $v_i\in k_i^2$. The support $J$ consists of its nonzero coordinates. Write $A_i^\flat=k_i^2\setminus\{0\}$. Use a free abelian symbol for each tuple on each support, including the empty tuple. For $i\notin J$ impose
\begin{equation}\label{eq:actualrows:1}
X(v)+\sum_{a\in A_i^\flat} X(v,a)-X(\tau_i v)=0,
       \qquad (\tau_i v)_j=P_i v_j \quad(j\in J).
\end{equation}
Let $\mathbb D$ be the quotient, and $\mathbb D^+$ its quotient by the empty tuple. Nonempty symbols map to the corresponding reciprocal $E_v$ modulo constants and the rational span of $\Delta$, in additive notation for multiplication. Indeed the product over all lifts in the $P_i$-fiber of a nonzero division argument is its $P_i$-image times the inverse leading coefficient of $\phi_{P_i}$ before reciprocation. This leading coefficient is $\Delta^{(|P_i|^2-1)/W_q}$ by composing the leading term of the $T$-action. At the zero tuple use the product of all nonzero $P_i$-torsion values and the derivative $P_i$. This proves \eqref{eq:actualrows:1} for the map. The zero tuple maps to zero.

We give the resolution explicitly. Its degree $h$ term $K_h$ is the direct sum of the free symbols with a subset $S$ of size $h$ disjoint from $J$. The boundary removes an $i\in S$ by the left side of \eqref{eq:actualrows:1} with the sign of its position, starting with $+$. These face operations commute before signs, since each outside shift permutes a whole lifting fiber. Filter by $|J|+|S|$. At each fixed $J\cup S$ the graded complex is the tensor product of the split injections
\[
\mathbb Z\longrightarrow\mathbb Z[A_i^\flat],
                 \qquad 1\longmapsto\sum_{a\in A_i^\flat}a .
\]
Here and below an element of a finite set denotes also its basis vector. Selecting a distinguished coordinate in each set splits the injections over $\mathbb Z$. The graded complex is exact in positive degrees, with free degree-zero quotient. Removing the highest part of a cycle by a boundary proves the same for $K_\bullet$. Applying the removal to a degree-one chain whose boundary has lower filtration proves strictness of the boundary image. Thus the graded pieces of $\mathbb D$ are the tensor products of the local function groups modulo constant functions, with the empty piece $\mathbb Z$. The empty piece splits off since \eqref{eq:actualrows:1} at $v=\varnothing$ has zero empty part. For $\mathbb D^+$ delete that piece in degree zero only.

Let $\mathscr P$ be the primitive columns in $(A/n)^2$ modulo common $k^\times$, and let $C_*=k^\times$ act by common scalar multiplication and $\mathcal N=\sum_{\lambda\in C_*}\lambda$. Over $\mathbb Q$, the map to weighted products just defined identifies the coinvariants of $\mathbb D^+$ with the span of the reciprocals modulo the base $\mathbb Q[\Delta]$ and constants. Indeed the permutation characters of the graded pieces telescope to those of $\prod A_i^\flat$ less the empty symbol, with the latter subtraction interpreted as subtraction of one trivial representation. Coinvariants have dimension $|\mathscr P|-1$. This is the rank from \S\ref{fullrank}, since weight can be removed rationally by $\Delta$. The norm identifies these rational coinvariants with the rational invariants. Write $\Phi$ for the resulting coordinate map. In particular $\Phi(E_v)=\mathcal N X(v)$ and $\Phi(\Delta)=0$.

\begin{lemma}\label{result:actualrows:1}
If $u$ is a geometric unit on a full component, or an integral weight product of such a unit with division reciprocals, then $\Phi(u)$ lies in $\mathbb D^+\otimes\mathbb Z[1/p]$. The map is equivariant for level changes preserving the component.
\end{lemma}

\begin{proof}
Weight-zero units are rational combinations of division products by \S\ref{fullrank}. The distinction between rational and integral coordinates matters at primes dividing $w$. We specialize the integral calculation of \S\ref{framed} to the polynomial ring.

First take an expression up to constants for $u^l$ by division reciprocals and a base power. We may clear denominators and take $l>0$. Suppose its supports are contained in a single nonempty $J$ and put $\delta=\prod_{i\in J}P_i$. Use row numerators modulo $\delta$, which change the local coordinates by units. Write $a(x,y)$ for the sum of exponents on a common constant line, assigned to each of its members. At period $\delta A$ take the increment coefficient at frequency $1/\delta$ using the edge radius $q^{\deg \delta-2}$ and the character $\psi(-y_0/\delta)$ of the center $y_0$. For the numerator in a reciprocal the polynomial rows $(c,b)$ run over its residue class and contribute
\[
-{\bf1}_{\,|y_0+b/c|\le q^{\deg \delta-2}}\quad(c\ne0).
\]
The terms from the lattice denominators and the base have period $A$ and give zero. For fixed $c$ the period is $(\delta/c)A$, so the average vanishes unless $c$ is constant and nonzero. For constant $c$, periodizing each ball contributes $q^{-1}\psi(b/(c\delta))$, by its Haar volume relative to $\delta A$. Summing over these $c$ counts each exponent on a line with first coordinate 1 exactly once. Thus the coefficient is
\begin{equation}\label{eq:actualrows:2}
-q^{-1}\sum_{y\in A/\delta}a(1,y)\psi(y/\delta).
\end{equation}
The computation can be truncated by degree in $c$, with the bound in the other coordinate taken sufficiently large for the bounded fundamental region. In the exponential product the shifted and unshifted increments agree termwise at sufficiently large lattice norm, uniformly on this finite set of edges. A numerator with large fixed $c$ has the same count in every ball and contributes zero at this frequency. This justifies the separate averages. The cochain for $u$ itself need only have the period of the power after division of its increments by $l$. All averages have $p$-power denominators.

We may apply \eqref{eq:actualrows:2} after any invertible change of the two row coordinates modulo $\delta$. For determinant constant this follows by the weight action and lifting. For arbitrary determinant, Lemma~\ref{result:transport:2} transports the weighted $l$-th power equation with its labels to the required component. Returning by a change of marking gives the full finite linear group. In particular all primitive frequencies on every affine chart with a linear functional equal to 1 give sums divisible by $l$ over $\mathbb Z[\zeta_p,1/p]$, where $\zeta_p$ here is a complex primitive $p$-th root of unity.

Take a mixed difference of the chart function in one direction at each prime. Imprimitive frequencies disappear since one local coordinate of the frequency is zero. Fourier inversion shows that every such mixed difference is divisible by $l$ in $\mathbb Z[1/p]$ (intersect the cyclotomic ring with $\mathbb Q$). For any two independent local rows a functional takes value 1 on both. Two proportional nonzero rows can be joined through a third independent row. Telescoping and Chinese remaindering therefore give the same bound for every mixed difference on $\prod_{i\in J}A_i^\flat$. These are precisely the coordinates in the top graded quotient, by differences against a distinguished coordinate in each factor. Lower supports do not contribute to \eqref{eq:actualrows:2}, whose first coordinate is a unit everywhere. This proves top integrality in the single-support calculation.

If several supports of the same maximal size occur, fix $J$ of that size and apply $\prod_{i\in J}(1-g_i)$ with $g_i\in\mathrm{SL}_2(k_i)$ acting only there. This kills every other support and all smaller ones not containing $J$. On functions modulo constants over any coefficient group the local special linear invariants vanish. Each elementary generator has a fixed nonzero row, so its constant difference has to be zero. Transitivity then gives constancy. Applying this fact one coordinate at a time modulo the denominator proves integrality of the original top components.

Induction on the support size gives the same denominator bound for the lower coordinates. In a top piece $T_J=\bigotimes_{i\in J}(\mathbb Z[A_i^\flat]/\mathbb Z)$ the group $T_J^{C_*}/\mathcal N T_J$ has trivial action by the product of the local special linear groups. Indeed tensor the defining local sequence with the remaining factors. Its middle term is free for the cyclic action, since the scalar acts freely on nonzero rows. The exact sequences of the two-periodic complex with arrows $1-\sigma,\mathcal N$ for a generator $\sigma$ shift the computation down to the trivial module, equivariantly. For $w=1$ the norm is already the identity. Thus the top part of $(g-1)\Phi(u)$ is a norm for every such level change $g$. Subtract norms of free lifts, realized by division reciprocals, clearing only $p$-powers if necessary. The remainder comes from a lower-step weighted product. By induction it is integral away from $p$. In making this argument, membership in a lower rational step gives a power expression on the smaller supports by the rational isomorphism above.

It follows that the class of $\Phi(u)$ modulo $\mathbb D^+[1/p]$ is fixed by the product of the special linear groups. There are no such nonzero classes of finite order. For a common denominator prime to $p$ use the free filtration modulo that denominator and the same vanishing of invariants in each nonempty graded piece. This proves the lemma.
\end{proof}

\needspace{4\baselineskip}
\subsection{The cyclic calculation and subgroup positions}\label{cyclic}
\begin{proof}[Proof of the position assertion of Theorem~\ref{result:resultants:1}]
Return to \eqref{eq:resultants:1} and put $\mathscr Q_i=k_i^\times/k^\times$. On the full component let $L$ be the product over the primes of the groups generated by the local shears and $\operatorname{diag}(\lambda_i,\lambda_i^{-1})$, $\lambda_i\in k^\times$, acting independently. This lies in the determinant-one group above $\Gamma_H$. Its local orbits on nonzero rows before quotienting by constant scalars have the following two types, indexed in each case by $\mathscr Q_i$.
\begin{equation}\label{eq:actualrows:3}
\begin{array}{c|c|c}
 \text{type}&\text{rows}&\text{size}\\ \hline
 X_i&x\in k^\times x_0,\quad y\in k_i &w|k_i|\\
 Y_i&x=0,\quad y\in k^\times y_0 & w
 \end{array}
\end{equation}
The symbols of type $X_i,Y_i$ below denote the sums over these orbits. Each local set of orbits is written $A_i'$. The invariants $(\mathbb D^+)^L$ have exactly the presentation \eqref{eq:actualrows:1} on the $A_i'$, replacing the sum by the sum of all local orbits. Indeed in the local graded piece an invariant function modulo constants has constant differences, hence is invariant since the group is finite and the coefficients torsion-free. The groups act on separate tensor factors. The invariant graded pieces are therefore tensor products of functions on the orbit sets modulo constants. Each has a lift by orbit sums. Removing highest terms proves generation, and the orbit presentation has the very same graded groups by the split-injection argument, proving injectivity. This also proves the assertion after inverting $p$. The determinant factor $\operatorname{diag}(1,\delta)$ with $\delta\in k^\times$ acts trivially on the new symbols. The remaining common generator acts by
\begin{equation}\label{eq:actualrows:4}
\sigma:\quad X_i(x)\mapsto X_i(z_i x),\qquad
              Y_i(y)\mapsto Y_i(z_i^{-1}y)\quad(i\ge2)
\end{equation}
and trivially at $i=1$. Its effective order on the symbols is $w$. At each nonempty support an orbit sum is invariant under common scalars, and is the $\Phi$-image of the product of one reciprocal per common scalar line of that orbit. Use these products for every integral linear combination of symbols.

The product $h_T$ of one reciprocal per constant line in the $T$-division plane has weight $q+1$, $h_T^w$ a constant times $\Delta$, and multiplier $\det^{-1}$ on $\mathrm{GL}_2(A)$. The product of the scalars used to return a permuted set of line representatives to the chosen ones is the determinant. It is a character, trivial on elementary transvections of $p$-power order and equal to $\lambda$ on $\operatorname{diag}(\lambda,1)$ by counting the $q$ lines with first coordinate one. This proves the multiplier assertion. In particular $h_T$ is invariant after the weight action on $\Gamma(n)$, which has determinant one.

Any product of zero $\Phi$-coordinate and integral weight $a$ has a power equal to a power of $\Delta$ up to a constant. Its increment at infinity at the edge $r=-1$ is $-aw/W_q=-a/(q+1)$ by \eqref{eq:polyp:4}. Indeed on this edge the increment of $X(z)$ is one, and $X(Taz-\lambda z)$ and $X(Taz)$ have equal increments for $a$ monic and $\lambda\in k$. The correction factors in the discriminant product therefore have zero increment. Thus $q+1\mid a$ and the product equals $h_T^{a/(q+1)}$ up to a constant. This argument applies to ratios with a geometric unit as well.

For a geometric unit $u$ on $Y_1$ with $G_H$-invariant class the only relevant multiplier is $a(u)/u$. Pull it to a full component. Its $\Phi$-image belongs to the $\sigma$-invariants of the orbit presentation by Lemma~\ref{result:actualrows:1}, and a $p$-power clears the denominators. The chosen orbit products therefore give that power up to a base factor. Conversely an integral $\sigma$-invariant class in the orbit presentation gives a product transforming, after the weight action, by constants under $\Gamma_H$. Indeed every transform has the same rational $\Phi$-coordinate, and the quotient has weight zero and thus is constant. Its character kills the shears, which have $p$-power order in the finite level group. Cancel its character on $\operatorname{diag}(1,\delta)$ by a power of $h_T$, and cancel the resulting weight by powers of $V_{c_*}$ and $\Delta$, using $\gcd(B,W_q)=1$. Here $c_*=n/P_1$. These last two adjustments have trivial character on $\operatorname{diag}(1,\delta)$ and on all the individual determinant-one constants for $j\ge2$. The corrected product has weight zero, is invariant by $\Gamma_1^{\rm pr}(n)$ including the scalar center, and gives a geometric unit on $Y_1$. To see algebraicity one can take a power clearing $h_T$, then use the meromorphic expansion at every cusp and algebraization on the proper curve. Its cusp divisor, if constructed over $\mathbb C_\infty$, is over $\bar K$ and the function descends up to a scalar by base change for sections.

On the individual local constant at $j$ the exponent of the inverse multiplier is given modulo $w$ by
\begin{equation}\label{eq:actualrows:5}
F_j=\sum_{x\in \mathscr Q_j}\operatorname{coeff}_{X_j(x)}
              -\sum_{y\in \mathscr Q_j}\operatorname{coeff}_{Y_j(y)} .
\end{equation}
Only symbols of singleton support $\{j\}$ enter. In fact on a larger support normalize a different nonzero local coordinate, so the common scalar is unchanged. For a singleton of type $X_j$ the inverse multiplier at $\lambda_j$ is $\lambda_j^{|k_j|}=\lambda_j$, and for type $Y_j$ it is $\lambda_j^{-1}$. Formula \eqref{eq:actualrows:5} kills \eqref{eq:actualrows:1}, since the two types have equal label counts and the other terms are permutation differences. The base factor is trivial on these determinant-one elements.

It remains to compute the possible vectors $(F_j)_{j\in I}$. Their signs have no effect on the resulting subgroup. The first prime may now be removed. In the orbit presentation with the empty symbol restored, eliminate $X_1$ on every support containing it by \eqref{eq:actualrows:1}, since $\mathscr Q_1$ is trivial. The other prime shifts act trivially at index 1. One thus obtains two copies of the presentation on $I$ with empty symbol restored, one with no label at 1 and one with $Y_1$ attached. To check the elimination, the other faces commute with the first face, the lifts inserted in the other places are permuted by $\tau_1$, and the two retained pieces have the total required free rank by the graded calculation. The decomposition is $\sigma$-equivariant. Only the first copy contributes to \eqref{eq:actualrows:5}. The empty symbols do not contribute. This reduces the calculation to the orbit presentation on $I$ with the empty symbol deleted.

Write $\mathbb D_I^+$ for this last lattice. The action of $\sigma$ on every nonempty tuple is free of order $w$. Therefore each $F_j$ kills norms of arbitrary vectors, and we have to compute its value on invariants modulo norms.

Use the complex $K^+_\bullet$ of \eqref{eq:actualrows:1} on $I$ with local sets $A_i'$ and with the empty symbol removed in degree zero. Apply the two-periodic vertical complex with outgoing arrows $1-\sigma$ in even degrees and $N=1+\cdots+\sigma^{w-1}$ in odd degrees. In total degree use vertical degree minus chain degree and the usual sign on one differential. Taking horizontal homology first computes the cyclic cohomology of $\mathbb D_I^+$, since the horizontal resolution is exact off degree zero. Equivalently use the augmented exact rows and eliminate a cocycle from the lowest to the highest chain degree. There are at most $|I|+1$ columns in each total degree. The terms with nonempty support form a subcomplex with exact vertical columns, by freeness of the orbits. Its total complex is exact, by eliminating in the opposite order. In the remaining quotient there is one trivial $\mathbb Z$ for each nonempty subset $S\subset I$ at chain degree $|S|$, with horizontal differential zero. The vertical arrows are zero and multiplication by $w$. This proves the isomorphism
\begin{equation}\label{eq:cyclic:1}
(\mathbb D_I^+)^\sigma/N\mathbb D_I^+
           \simeq\bigoplus_{\substack{S\subset I,\ |S|>0\\ |S|\ {\rm even}}}
                                 C_w .
\end{equation}
No extension of these factors is involved. A lift of a basis element on the right is obtained by putting a 1 on the indicated empty-label face, then solving alternately through $N$ and $1-\sigma$ on the nonempty labels, decreasing chain degree. The component in degree zero represents the invariant. Exactness on each nonempty orbit makes this procedure integral.

To evaluate $F_j$ discard all supports other than $\varnothing,\{j\}$ while lifting, since faces never decrease support. A face with $j\notin S$ cannot contribute. For $j\in S$ the first step inserts the all-ones vector of each of the two types at $j$. Put $L=(q^{f_j}-1)/w$ and take a generator $t_0$ of $\mathscr Q_j$. Identify each type with its cyclic permutation ring, writing $t_0$ also for translation by this generator. On the first type write $t_0^{L/w}=\sigma^v$ with $v$ a unit modulo $w$. On the second type $v$ is replaced by $-v$. If $P_i\bmod P_j$ has class $t_0^{b_i}$, $\tau_i$ acts by $t_0^{b_i}$ on both types. For a nonnegative integer $b$ use $[b]_s=1+\cdots+s^{b-1}$ with $[0]_s=0$, and use nonnegative representatives for cyclic exponents.

A norm preimage of the all-ones vector on either type is $[L/w]_{t_0}$ applied to the identity basis vector. The next horizontal operation there is
\begin{equation}\label{eq:cyclic:2}
(1-t_0^{b_i})[L/w]_{t_0}
                  =(1-\sigma)[v]_\sigma[b_i]_{t_0}.
\end{equation}
Take the indicated preimage through $1-\sigma$ with the horizontal signs. The next horizontal operation on these preimages is zero, since for any two indices
\[
(1-t_0^{b_i})[b_h]_{t_0}
             =(1-t_0^{b_h})[b_i]_{t_0}.
\]
This uses the same $v$ for all shifts in a given type. All further singleton components can be chosen zero. The calculation can be made simultaneously for all singletons, since solving the vertical equations preserves support. Thus a face of size at least four contributes zero, and a two-element face $\{i,j\}$ gives at $j$, up to the boundary sign, $vb_i-(-v)b_i=2vb_i$ modulo $w$. At $i$ the sign is opposite.

Raising the class of $P_i$ in $\mathscr Q_j$ to $L/w$ gives the class of $z_j^{vb_i}$, and then raising representatives to $w$ gives $P_i^L=\zeta^{vb_i}$ in $k_j$. This proves $vb_i=r_{ij}$ by the finite-field norm. The two boundary signs and the symmetry of \eqref{eq:resultants:3} give exactly \eqref{eq:resultants:4}. This derivation uses the order-$w$ permutation of projective local labels and the two opposite actions on their types.

An explicit lift of a pair is useful for computation. Take $i<j$ and let $r_i,r_j$ be sums of one representative per $\sigma$-cycle in the two local label sets, including both types. Put $N=1+\cdots+\sigma^{w-1}$. Choose $g_{ij}$ with $(1-\sigma)g_{ij}=(1-\tau_j)r_i$ on the labels at $i$, and similarly $g_{ji}$. Such vectors exist since the differences sum to zero on each cycle. One representative on supports of size at most two is
\begin{equation}\label{eq:cyclic:3}
g_{ij}-g_{ji}
       +\sum_{0\le a<b<w}\sigma^a r_i\otimes\sigma^b r_j .
\end{equation}
The $1-\sigma$ difference of the sum is $r_i\otimes N r_j-N r_i\otimes r_j$. Hence the full difference is the boundary of the two degree-one terms $r_i[j]-r_j[i]$, whose norm is the boundary of the empty two-prime face. This verifies the lift directly. Changing a transversal changes $r_i$ by $(1-\sigma)v$, hence changes a corresponding $g_{ij}$ by $(1-\tau_j)v$ up to a norm. Its type sums modulo $w$ are unchanged. Formula \eqref{eq:cyclic:3} therefore permits independent checks with the least polynomial on each cycle.

A class of \eqref{eq:resultants:2} is represented by a constant cocycle. It dies on the geometric open precisely when that cocycle is a coboundary of a geometric unit on $Y_1$. In fact a geometric trivialization pulls back to a nowhere zero invariant frame. Its ratio with the original frame is a unit with the required coboundary. Conversely such a unit gives an invariant frame, which descends by the invariant structure sheaf formula. For the necessity, a $p$-power of such a unit has the orbit presentation above by Lemma~\ref{result:actualrows:1}. Raising to that power is invertible on $E_I$. For sufficiency, each vector from \eqref{eq:cyclic:3} is realized by the geometric product with the determinant and weight corrections above. Its multiplier on the common $z$ has $w$-th power 1, because the sum of its singleton exponents at $i\ge2$ is zero. Thus it is a character to $k^\times$. The arbitrary difference on $z$ is removed by an arithmetic orbit product from \S\ref{markings}. This proves both inclusions for $L_I$ and proves Theorem~\ref{result:resultants:1} by the localization sequence of Theorem~\ref{thC}.
\end{proof}

At a prime $\ell\mid w$ with $b=v_\ell(w)$, form for $1\le h\le b$ the graph on $I$ whose edges have $v_\ell(2r_{ij})<h$, using $v_\ell(0)=+\infty$. If it has $c_h$ components, $E_I/L_I$ has $c_h-1$ cyclic $\ell$-factors of order at least $\ell^h$. To see this choose a forest by adding edges in increasing valuation whenever they join two components and complete it to a tree by edges of valuation $b$ if needed. The differences along the tree give an integral basis of the sum-zero group. Each discarded edge of valuation $a$ has a path of edges with valuations at most $a$ and contributes no new relation. The tree gives the diagonal description, including the factors of $L_I$ of orders $\ell^{b-\min(a,b)}$ in the same coordinates. Here valuations at least $b$ are indistinguishable.

Taking all resultants equal to 1 makes every class survive outside the geometric cusp group. Such levels exist with arbitrarily many factors for each fixed $q>2$.

Inductively choose $P_j\equiv1$ modulo the preceding product, of degree a multiple of $w$. For the opposite extreme one may prescribe, at each earlier $P_i$ with $i\ge2$, any unit having given norm in $k^\times$, since norm is onto. There are monic primes of every sufficiently large degree in the resulting invertible progression, by the polynomial prime number theorem in arithmetic progressions. Equivalently use the Carlitz splitting field of the previous level together with a constant extension of degree $w$. Its finite cyclotomic part has full group of residue units and constant field $k$, by Eisenstein at the separate level primes and generation of the group by their inertia subgroups. The Frobenius prescriptions and the degree condition are therefore compatible. The argument by twists in \S\ref{polytraces} gives the required existence. With all pair exponents $r_{ij}=1$ one gets $L_I=2E_I$. Thus the factor 2 is sharp. In odd characteristic the entire elementary quotient modulo 2 always survives, and in even characteristic the whole kernel can consist of geometric cusp classes.

Put $a_0=(2,w)$ and take the basis $\mathbf e_j-\mathbf e_2$, $3\le j\le t$. For prescribed $a_0\mid b'_j\mid w$ choose $2r_{2j}\equiv b'_j\bmod w$, with all other edges trivial. The norm of a residue field onto $k$ is surjective. When a new prime is chosen, prescribe these norms at the previous primes by the Chinese remainder theorem, then use the prime theorem in progressions in a sufficiently large degree divisible by $w$. The sign in interchanging the two resultants is one since the degrees are even when $q$ is odd. The prime count is positive in every sufficiently large degree by the Weil bound for the ray characters (the cyclotomic field has constants $k$). At each stage retain one partial tuple of primes for every pattern constructed so far. For every extension of a pattern choose the prescribed residues at that tuple. There are only finitely many resulting progressions. Choose one new degree divisible by $w$ above the maximum of their thresholds and a prime of that degree in each progression. Induction gives one degree tuple for the entire list.

Conversely the preimage of $L_I$ in $\mathbb Z^{t-2}$ lies between $w\mathbb Z^{t-2}$ and $a_0\mathbb Z^{t-2}$. Smith reduction gives precisely this list up to automorphism. The quotient has factors $C_{b'_j}$. The Chinese remainder theorem gives a splitting if $(b'_j,w/b'_j)=1$ throughout. If a prime divides both numbers for some $j$, the sum of the ranks at that prime of the outer terms exceeds the rank of the middle group. This proves the criterion. The examples in Appendix~\ref{examples} illustrate the two extremes and a nonsplit case.

\needspace{4\baselineskip}
\subsection{Even degrees and the extremal quotient}\label{even}
\begin{theorem}\label{result:even:1}
For every prime power $q$ and every $t\ge2$ there are infinitely many squarefree levels with $t$ primes, all of even degree, and intermediate groups with no interior ramification such that
\begin{equation}\label{eq:even:1}
{\displaystyle
       C_{\rm fix,H}=C_{\rm div,H},\qquad
       J_H(K)_{\rm tors}/C_{\rm fix,H}
       \simeq\mathcal K_{H,2}\simeq C_{W_q}\oplus C_w^{\,t-2}.}
\end{equation}
Thus the universal exponent $q^2-1$ is sharp at each $q$. For $q=2$ the example gives $C_3$ entirely from the weight.
\end{theorem}

\begin{proof}
Write $d_0=2w$, $d_1=2wW_q$. Choose $P_1$ of degree $d_0$. For $i\ge2$ choose $P_i$ of degree $d_1 d_i'$ with $(d_i',W_q)=1$, such that
\begin{equation}\label{eq:even:2}
t_1=W_q,\qquad t_i=W_q^2\quad(i\ge2),\qquad
 \frac{|P_i|-1}{w t_i}\text{ is integral and prime to }W_q
\end{equation}
where the $t_i$ are the prescribed orders of $H_i/k^\times$. Require the residues of $P_i$ modulo $P_j$ for $i\ne j$ to have order prime to $W_q$. We justify the prime choices below. In each $k_i^\times$ take an element $\theta_i$ of order $w t_i$ such that $\theta_i^{t_i}=\zeta$ for the same generator $\zeta$ of $k^\times$. Such a choice follows by adjusting a generator of the cyclic subgroup, since reduction of units modulo $w t_i$ onto units modulo $w$ is surjective. Put
\[
z=(\theta_i)_i,\qquad H=(k^\times)^t\langle z\rangle .
\]
Then $[H_i:k^\times]=t_i$ for every $i$. The projective components of $z^a$ have respective orders $W_q/\gcd(W_q,a)$ and $W_q^2/\gcd(W_q^2,a)$. Equality of these orders requires both to be 1, by taking valuations at each prime of $W_q$. A nonscalar elliptic element would have equal, nontrivial projective orders everywhere. Thus there is no interior ramification.

Write the arithmetic pair as $(x,\chi)$ with $x\in C_{W_q}$ and forward multiplier $\eta=\chi^{-1}$. All projection characters send $z$ to $\zeta$ and are trivial on the independent constants. All relation weights vanish modulo $W_q$. We can and must normalize a character modulo the relations to be trivial on $z$. The intersection of $\langle z\rangle$ with the independent constants is generated by $z^{W_q^2}=(1,\zeta,\ldots,\zeta)$. Consequently for the local constant exponents $e_i\in C_w$ of a normalized character the only conditions are
\begin{equation}\label{eq:even:3}
\sum_{i\ge2}e_i=0,\qquad e_1=x\bmod w .
\end{equation}
This proves the kernel formula in \eqref{eq:even:1}. Below we prove geometric survival for this construction and a second one with equal projection orders.

The following common argument allows either $d_*=2wW_q$ for the primes after $P_1$ in \eqref{eq:even:2}, or $d_*=2w$ for every prime of the second construction. Set $k'=\mathbb F_{q^{d_*}}$. Choose each new $P_j$ of degree $d_* d_j'$ with $(d_j',W_q)=1$ so that $k_j=A/P_j$ contains $k'$, and
\begin{equation}\label{eq:even:4}
\begin{aligned}
  (|P_j|-1)/((d_*/2)W_q)&\text{ is an integer prime to }W_q,\\
  P_i\bmod P_j&\text{ has order prime to }W_q\quad(i\ne j).
 \end{aligned}
\end{equation}
For the first assertion, the valuations of $(1+W_q)^{(d_*/2)d_j'}-1$ at primes of $W_q$ are those of $W_q$ plus those of $d_*/2$. This also checks \eqref{eq:even:2} for the initial $P_1$ with $d_*=2w$ and $d_1'=1$. This follows by binomial expansion, first for exponents prime to the residue characteristic and then for successive prime powers. At 2, when present, $8\mid W_q$, so every doubling increases the valuation by one.

For the simultaneous residue assertion choose successively a monic irreducible $\mathsf V_j\in k'[T]$ of degree $d_j'$ congruent to 1 modulo $\prod_{i<j}P_i$ in this polynomial ring, with distinct conjugates under $\operatorname{Gal}(k'/k)$. Take $P_j$ to be their product. Primes in this progression exist with $d_j'$ arbitrarily large prime to $W_q$ by the prime argument of \S\ref{polytraces} over $k'$. More explicitly the count of points there gives at least a positive constant times $|k'|^{d_j'}/d_j'$ such primes for each sufficiently large $d_j'$. Monic polynomials of this degree with nontrivial stabilizer number at most $d_* |k'|^{d_j'/2}$ in total, so they can be excluded. The single orbit of prime factors makes $P_j$ irreducible over $k$. For $i<j$ we have $P_j\equiv1\bmod P_i$. Conversely identify $k_j$ with $k'[T]/\mathsf V_j$. Then
\[
\operatorname{Nm}_{k_j/k'}(P_i)=\operatorname{Res}(\mathsf V_j,P_i)=1
\]
by the congruence and the even degree of $P_i$. The order consequently divides $(|P_j|-1)/(|k'|-1)$, which is prime to $W_q$ by the valuation calculation. This proves \eqref{eq:even:4}.

Here let $t\ge4$ and $d_*=2w$ throughout. It gives the slightly smaller group $C_{W_q}\oplus C_w^{\,t-3}$ and will provide the explicit binary example below. Use the indicated embeddings of $k'$ to choose a common element $\theta$ of order $wW_q$, and put $\zeta=\theta^{W_q}$, of order $w$. For $(u_1,u_2)\in C_{wW_q}^2$ put
\[
(l_1,l_2,l_3,l_4,l_5,\ldots,l_t)
                     =(u_1,u_2,u_1+u_2,u_1-u_2,u_1,\ldots,u_1).
\]
Take $J$ to be the subgroup of the tuples $(\theta^{l_i})$, and $H=(k^\times)^t J$. The intersection $J\cap(k^\times)^t$ is obtained exactly at $u_1,u_2\in W_q C_{wW_q}$. Each projection has order $wW_q$, so $t_i=W_q$. In the local projective groups $\mathscr Q_i$ the classes of $\theta$ have order $W_q$. An element in an elliptic torus has projective coordinates with exponents $a$ or $-a$ relative to these classes, for a common $a\in C_{W_q}$ of order dividing $q+1$. This follows because $\mathbb F_{q^2}^\times\subset\langle\theta\rangle$ and conjugation on its quotient by $k^\times$ is inversion. If the first two coordinates are each $\pm a$ then one of their sum and difference is zero. The third and fourth coordinates therefore force $a=0$. An elliptic scalar is diagonal. This proves freeness on the open.

In \S\ref{markings} all relation weights are zero. The first two projection characters restrict to the independent characters $(u_1,u_2)\mapsto\zeta^{u_1},\zeta^{u_2}$ on $J$ and are trivial on $(k^\times)^t$. The others are their prescribed combinations. After quotienting by these relations every character has a unique representative trivial on $J$. Write its exponents on the individual constants as $e_i\in C_w$ relative to $\zeta$. The intersection and scalar conditions are exactly
\begin{equation}\label{eq:even:5}
e_1+e_3+e_4+\sum_{i\ge5}e_i=0,\qquad
 e_2+e_3-e_4=0,\qquad
 \sum_i e_i=x\bmod w .
\end{equation}
The last sum after eliminating $e_1,e_2$ is $-e_3+e_4$. Thus $x\in C_{W_q}$ and $e_4,\ldots,e_t\in C_w$ are free parameters. This proves the arithmetic calculation.
Suppose that the descended line of a normalized pair in \eqref{eq:even:3} or \eqref{eq:even:5} is trivial on the geometric open. Lift $x$ to an integer. Since every degree is even, $B=|n|\equiv1\pmod {W_q}$, so multiplying by a power of the discriminant identifies the given type with $(Bx,\eta)$. Choose a nowhere vanishing section of that line and pull it back to the full component. In the frame convention of \S\ref{markings} its evaluation on the cone is a homogeneous unit $F_0$ of weight $Bx$ with multiplier $\eta$ on the full preimage of the marking group. In particular its multiplier is trivial on the shears and on $\operatorname{diag}(1,\delta)$ for $\delta\in k^\times$.

For a nonzero division label $v$, the quotient $F_0/E_v^{Bx}$ is an ordinary geometric unit on the full component. Apply Lemma~\ref{result:actualrows:1} to this quotient and add back $Bx\,\mathcal N X(v)$. The resulting $\Phi(F_0)$ is fixed by the independent local groups of \eqref{eq:actualrows:3} and by the determinant-one lifts of $\langle z\rangle$ or $J$, respectively, since the multipliers are constants. For some $c\ge0$ the class $p^c\Phi(F_0)$ is integral. Represent it by the orbit sums of \eqref{eq:actualrows:3} and form their product $P_0$ with one reciprocal per common scalar line. The quotient has zero $\Phi$-coordinate, so the base calculation following \eqref{eq:actualrows:4} gives $F_0^{p^c}/P_0=\mathrm{const}\cdot h_T^a$ for an integer $a$.

Let $X_i',Y_i'$ be the sums of the coefficients of the two types in singleton support $i$, and $A_S$ the total sum on support $S$ of size at least two. For the chosen representative we have
\begin{equation}\label{eq:even:6}
\begin{aligned}
       p^c e_i &\equiv X_i'-Y_i' \pmod w,\\
       p^c Bx &\equiv
            \sum_i(X_i'-qY_i')
               +\sum_{|S|\ge2} w^{|S|-1} A_S \pmod {W_q} .
 \end{aligned}
\end{equation}
For the first line use \eqref{eq:actualrows:5} for the inverse multiplier. To see the second, a symbol on $S$ contributes weight $w^{|S|-1}\prod_{i\ {\rm of\ type}\ X}|P_i|$, hence $w^{|S|-1}\bmod W_q$ by the degrees. The inverse multiplier for $\operatorname{diag}(1,\delta)$ is trivial when there is any $X$-label, by normalizing at its first coordinate. On pure $Y$ it is $\delta$ to the number $w^{|S|-1}$ of lines. Thus only singleton $Y$ contributes modulo $w$. The target has trivial multiplier on this diagonal. Since $h_T$ has inverse multiplier $\delta$ and weight $q+1$, $a\equiv-\sum_iY_i^{\prime}\pmod w$. The correction to the weight is therefore $-(q+1)\sum_iY_i'$ modulo $W_q$. This gives \eqref{eq:even:6}.

Map each $\mathscr Q_i$ onto $C_{W_q}$ so that the class of $\theta_i$ in the first construction, or $\theta$ in the second, maps to 1 in additive notation. Indeed its cyclic subgroup has order $W_q$ or $W_q^2$ and index prime to $W_q$ by \eqref{eq:even:2} or \eqref{eq:even:4}. Project to this subgroup and then reduce exponents modulo $W_q$. Every $\tau_j$ acts trivially on the projected labels. Keep the two types distinct and put
\[
M_i=\mathbb Z[\{X,Y\}\times C_{W_q}]\big/\mathbb Z \mathcal N_i,\qquad
          \mathcal N_i=\sum_{a\in C_{W_q}}\big((X,a)+(Y,a)\big).
\]
There is an equivariant map of the orbit presentation to
\begin{equation}\label{eq:even:7}
\bigoplus_{\varnothing\ne S\subseteq\{1,\ldots,t\}}
                      \bigotimes_{i\in S} M_i
\end{equation}
by sending every tuple to its projected tuple on the same support. In \eqref{eq:actualrows:1} the old and shifted terms now cancel. The inserted sum maps to an integer multiple of $\mathcal N_i$. This proves well-definedness. In factor $i$ the shifts on $X,Y$ are $+1,-1$ for $z$, or $+l_i,-l_i$ in the second construction. The projections onto the individual cyclic actions are surjective.

On a singleton, an invariant in $M_i$ has a representative constant on each of the two cycles. Indeed the difference under one step is a multiple of $\mathcal N_i$, and its integral sum is zero, forcing that multiple to vanish. Consequently $X_i',Y_i'$ are both divisible by $W_q$. For a larger support fix one $i\in S$ and apply total augmentation modulo $W_q$ on every other factor, legitimate since $\mathcal N_j$ has sum $2W_q$. This gives a cyclic invariant in $M_i/W_q M_i$. For a representative over $C_{W_q}$ its one-step difference is a multiple $b\mathcal N_i$. Along each of the two cycles in its own direction the entries form an arithmetic progression with the same step up to the common choice of sign. Their combined sum is zero modulo $W_q$, since the constant terms give multiples of $W_q$ and the two progressions contribute $\pm b W_q(W_q-1)$. This proves $A_S=0\bmod W_q$ also when $W_q$ is even.

Equation \eqref{eq:even:6} now gives $e_i=0$ and $x=0$, because $p$ and $B$ are prime to $W_q$. This proves the asserted geometric survival. Theorem~\ref{thB} gives the two full equalities in \eqref{eq:even:1}.
\end{proof}

For the first construction at $q=2$ take $P_1=T^2+T+1$ and $P_2=T^6+T^5+T^3+T^2+1$. Their binary encodings are $7,109$ and one can take $\theta_1=T$, $\theta_2=T^5+T^4+T^2+T+1$. Here $\theta_1$ has order three, and $\theta_2^9=1$ but $\theta_2^3\ne1$ modulo $P_2$. The residues of $P_2$ modulo $P_1$ and of $P_1$ modulo $P_2$ have orders one and seven, since $P_2\bmod P_1=1$ and $P_1\not\equiv1\equiv P_1^7\pmod{P_2}$. The kernel $C_3$ for $G_H=C_9$ survives geometrically.

For the second construction take in order
\[
\begin{aligned}
 P_1&=T^2+T+1,\\
 P_2&=T^8+T^6+T^5+T^3+1,\\
 P_3&=T^{10}+T^9+T^8+T^4+T^3+T^2+1,\\
 P_4&=T^{10}+T^9+T^8+T^6+T^5+T+1.
 \end{aligned}
\]
For these four polynomials the values of $\sum a_i2^i$ are $7,361,1821,1891$. Reduction modulo each $P$ of degree $f$ gives $T^{2^f}\equiv T\pmod P$ and $\gcd(P,T^{2^{f/l}}-T)=1$ for each prime $l\mid f$. For fixed target $P_j$ the three residues $P_i\bmod P_j$, $i\ne j$, have common order $1,5,31,31$ for $j=1,2,3,4$, respectively. Thus $(P_i\bmod P_j)^{(2^{f_j}-1)/3}=1$ for all twelve ordered pairs. This verifies the residue condition in \eqref{eq:even:4}. Choose either nontrivial cube root in each local field to define the four exponents. The group $G_H=C_3^2$ has no element with all four coordinates nontrivial. Its arithmetic kernel is $C_3$ and survives geometrically.

At $q=2$ we get the general bound $\mathcal K_{H,2}\subseteq C_3$ as an abstract isomorphism type from Theorem~\ref{thB1}, with examples of equality. At every $q>2$, the weight is just one possible additional cyclic factor. The families of \S\ref{resultants} already give unbounded generator rank at that fixed $q$.

\needspace{4\baselineskip}
\subsection{An integral splitting}\label{split}
Put $m=w$, $s=Q+1$, $W_Q=Q^2-1$, $M=mW_Q$, $u_i=\gcd(d,f_i)$, $n_i=c_i=[u_i]_q$, and let $g_0$ be the integer in \eqref{curveweight}, equal to $G$ by Lemma~\ref{ranktwoorder}. The class of an integral ideal $m_\alpha$ of degree $b_\alpha$ prime to the level is $\alpha$. Recall $B_x=-W_Q Z_{-x}(q)$ from Appendix~\ref{ordermatrix}.
We first give an integral presentation of $J_0(H_A)_{\tor}$. Use $N_i=q^{f_i}$, write $h_i=v_{P_i}(l)$, and set
\[
\begin{aligned}
 \eta_l&=\begin{cases}1&I_l=A,\\m&I_l\ne A,\end{cases}
 &t_l&=m/\eta_l,& b_l&=|U_{I_l}|,\\
 e_l&=\eta_l\prod_i N_i^{\max(a_i-2h_i,0)},&
 \mathcal I&=\prod_i N_i^{a_i-1}(N_i+1).
 \end{aligned}
\]
Use $a,\alpha\in\mathcal C$ and divisors $l,j$ of the level. Put
\begin{equation}\label{eq:split:1}
\mathsf B_{(a,l),(\alpha,j)}
      =e_l\,\frac{|(j,l)|^2}{|j|}\,B_{a+[(j,l)]-\alpha}.
\end{equation}
Let $S_{a,l}$ be the reduced sum of the $b_l$ cusps. Fix one rational endpoint $O$ and write $z_{a,l}=[S_{a,l}-b_l O]$ (the distinguished coordinate $z_O=0$). Define the lattice
\begin{equation}\label{eq:split:2}
\begin{aligned}
  \mathscr L=\{c:\ &\sum c_{\alpha j}=0,\quad
  \sum c_{\alpha j}\left(q^{2b_\alpha}|\mathfrak n/j|-ms b_\alpha\right)
                                  \equiv0\bmod m^2s,\\
       &\sum c_{\alpha j}(a_i-v_{P_i}(j))\equiv0\bmod m
                                        \quad\text{for each }i\},
 \end{aligned}
\end{equation}
where $b_\alpha=\deg m_\alpha$, distinct from the height subscript in $b_l$. By \S\ref{orbit}, $C_{\rm fix}(H_A)$ has these generators $z_{a,l}$, with relations the columns of $\mathsf B\mathscr L/M$ interpreted in the generators, together with $z_O=0$. Indeed the degree row on the undivided cusp sums is $(b_l)$. The principal columns have degree zero and deleting the distinguished coordinate identifies the degree kernel with a free coordinate lattice.

\begin{theorem}\label{result:split:1}
To this presentation adjoin $y_i$ for every $i$ with $n_i>1$. Impose just the additional relations
\begin{equation}\label{eq:split:3}
{\displaystyle
 n_i y_i=\sum_{a,l}\left(
    \frac{\mathsf B_{(a,l),(0,\mathfrak n/P_i)}
             -N_i\mathsf B_{(a,l),(0,\mathfrak n)}}{M}
       +\frac{[f_i]_q}{t_l}\,\mathbf1_{h_i=a_i}
                     \right) z_{a,l}.}
\end{equation}
The coefficients in parentheses are integers. The resulting group is $J_0(Y,\mathfrak n)(H_A)_{\rm tors}$, with its specified subgroup of cusp classes.
\end{theorem}

\begin{proof}
Embed $\mathbb F_{q^{u_i}}$ in $\mathbb F_Q$ and use
\[
\xi_i=\operatorname{Nm}_{k_i/\mathbb F_{q^{u_i}}},\qquad
 k_i'=-\frac{N_i-1}{q^{u_i}-1}=-[f_i]_q/n_i .
\]
The character is a generator before and after taking the indicated quotient. This weight cancels the character on constant scalars. In the elliptic case $u_i$ is odd and $f_i/u_i$ even, so modulo $q^2-1$ the same geometric sum in $q^{u_i}$ equals $(q+1)f_i/(2u_i)$. It therefore cancels the restriction on either eigenline as required. Let $\sigma_i$ be a nonzero rational section over $H_A$ of the line of this pair on $U$. Its open divisor $D_i$ yields a lift $y_i=[D_i-\deg(D_i)O]$ to $J(H_A)$. It is torsion because $n_i$ times its image on $U$ vanishes and the cusp group is finite.

There is a full-level weighted unit $R_i$ with
\[
R_i^M=\Delta_{Y_{\mathfrak n/P_i}}\Delta_{Y_{\mathfrak n}}^{-N_i},
     \qquad\operatorname{wt}(R_i)=-[f_i]_q,\qquad
     \chi_{R_i}=\operatorname{Nm}_{k_i/\mathbb F_q}(\gamma_{i,1}).
\]
Indeed take the product of division values over representatives of the $\mathbb F_q$-lines of $Y_{\mathfrak n/P_i}/Y_{\mathfrak n}$ in the exponential for $Y_{\mathfrak n}$, adjusting a scalar. The line product identity \S\ref{separate} gives the power equation. The multiplier is the determinant on that quotient. Equivalently the two exponents have volume moment $N_i-N_i=0$ and the single complementary height moment one.

The function $F_i=\sigma_i^{n_i}/R_i$ is invariant on the geometric parabolic curve. Its divisor is defined over $H_A$. In detail, its $M$-th power up to a scalar is a function over $H_A$ by the displayed equation. The character on the arithmetic full marking is killed by $M$. Ratios of the discriminants are defined over $H_A$ up to scalars by the ideal-isogeny construction, and $\Delta_Y$ itself as a weighted form is so defined up to scalar by using the leading coefficients of actions with two consecutive sufficiently large pole orders, whose exponents in \S\ref{weights} are coprime. The ordinary orders off the boundary are $n_iD_i$, and the boundary orders of $F_i$ are constant on each orbit by separability. This is enough for the calculation.

At a cusp use a splitting into the quotient ideal and kernel. First take the parameter for the subgroup of translations of the parabolic stabilizer in that splitting. The remaining effective inertia has order $t_l$ by \S\ref{appendboundary}. In the transverse frame the order of $R_i$ in this parameter is $t_l$ times the first fraction in \eqref{eq:split:3} by \eqref{eq:ordermatrix:2}--\eqref{eq:ordermatrix:3}. This also follows by dividing the full order by the translation index, a power of $p$. To determine the order $r$ of $\sigma_i$ modulo $t_l$ there is only a test at heights with $h_i\in\{0,a_i\}$ for every $i$. In that case the remaining diagonal $\lambda$ in the first position, with second position one, acts on the parameter to first order by $\lambda^{-1}$. Indeed the transformation is $z\mapsto\lambda z+b$ in the splitting, and the parameter is a reciprocal exponential. The weight factor in this frame is one. The action on the first quotient at $P_i$ is $\lambda$ if the cusp column lies along the first coordinate ($h_i=a_i$), and one if it is transverse ($h_i=0$). This follows also by writing inertia as $1+c z'$ with $c$ the cusp column as in \S\ref{appendboundary}. Thus
\[
r\equiv k_i'\mathbf1_{h_i=a_i}\pmod{t_l}.
\]
At every other height $t_l=1$, so the same congruence is automatic. Dividing the order of $F_i$ by the remaining inertia degree now gives its coarse order modulo $n_i$ as the negative of the parenthesis in \eqref{eq:split:3}. In particular that parenthesis is integral, and it vanishes identically for $h_i<a_i$ by \eqref{eq:split:1}.

The principal divisor of $F_i$ expresses $n_i y_i$ as the negative sum of the boundary orders times $z_{a,l}$. Changing an order in this expression by $n_i$ times an integer is absorbed by changing the lift $y_i$ by the corresponding cusp class. This gives exactly \eqref{eq:split:3} for suitable lifts. The generators map onto the whole group by \eqref{eq:auxprime:1}, and any relation projects to a multiple of each cyclic relation there. Subtracting the displayed relations leaves precisely the original cusp relations. This proves the presentation.
\end{proof}

\begin{lemma}\label{result:split:2}
For every ideal class $c$, prime $P$ of degree $e$, $N=q^e$, and nonnegative integer $b$ one has
\begin{equation}\label{eq:split:4}
\frac{B_{c-[P]}-N^2 B_c}{W_Q}\in\mathbb Z,\qquad
   q^b\,\frac{B_{c-[P]}-N^2 B_c}{W_Q}+[e]_q
                 \equiv0\pmod{q^{\gcd(d,e)}-1}.
\end{equation}
\end{lemma}
\begin{proof}
In each compatible degree $j\equiv-\deg c\bmod d$, let $E_j$ count effective divisors of the complete curve in the unique degree-$j$ lift of $-c$. Set it to zero for $j<0$. Write $E'_{j+e}$ for the corresponding count with $-c+[P]$ instead of $-c$. The finite-ideal count is the complete count minus the count with one copy of infinity removed. Consequently
\[
Z_{-c+[P]}(T)-N T^e Z_{-c}(T)
         =(1-T^d)\sum_{j\equiv-\deg c\bmod d}
                      (E'_{j+e}-N E_j) T^{j+e}.
\]
All nonzero terms have $j+e\ge0$. For $j>2g_C-2$ the difference of the counts is $[e]_q$ by Riemann--Roch. Start that constant tail at any sufficiently large compatible degree $J$. After multiplication by $1-T^d$ it contributes exactly $[e]_q T^{J+e}$. Evaluate the polynomial at $T=q$ and negate. The first quantity in \eqref{eq:split:4} is therefore an integer congruent to $-q^{J+e}[e]_q$ modulo $(Q-1)$. The remaining difference $(1-q^{b+J+e})[e]_q$ is divisible by $m[\gcd(d,e)]_q$ because $m$ divides the first factor and $[\gcd(d,e)]_q$ divides the second. This proves \eqref{eq:split:4}.
\end{proof}

\begin{theorem}[splitting]\label{result:split:3}
For every projective row lattice $Y$ of rank two, on its component over $H_A$ there exists a direct sum decomposition
\begin{equation}\label{eq:split:5}
{\displaystyle
       J_0(Y,\mathfrak n)(H_A)_{\rm tors}
        \simeq C_{\rm div}(H_A)\ \oplus\
                    \bigoplus_{i=1}^t\mathbb Z/n_i\mathbb Z }
\end{equation}
with the given cuspidal subgroup. The extra generators can be taken from the individual prime levels. The choice of embeddings of residue subfields is part of this construction.
\end{theorem}

\begin{proof}
The simply transitive component action of \S\ref{components} transports the Jacobian, the rational cusp divisors and the restriction sequence together. On the conjugate tuple it also transports the ideal correspondences. We may therefore work with any chosen $Y$. For $h_i=a_i$ put $c=a+[l]$ and
\[
q^b=\frac{e_l |l|^2}{\eta_l |\mathfrak n|N_i}
             =N_i^{-1}\prod_j N_j^{\max(2h_j-a_j,0)} .
\]
The exponent $b$ is nonnegative because the $i$-th factor contributes $N_i^{a_i}$. The coefficient in \eqref{eq:split:3} equals
\[
\frac{\eta_l}{m}\left(
 q^b\frac{B_{c-[P_i]}-N_i^2 B_c}{W_Q}+[f_i]_q\right).
\]
By Lemma~\ref{result:split:2} it is divisible by $n_i$. All other coefficients are zero. Hence the relations in \eqref{eq:split:3} split after shifting each lift by a cusp class. More intrinsically the function $F_i$ in the proof of Theorem~\ref{result:split:1} has all orders divisible by $n_i$, and $[\operatorname{div}(F_i)/n_i]$ has order exactly $n_i$ by Theorem~\ref{result:curveinject:1}. It is rational, and its class is unchanged on multiplying the section by a rational function. Perform this construction at level $P_i$ alone and pull the generator back to the given level. Its image is the $i$-th generator by flag compatibility in Theorem~\ref{result:curveinject:1}, so its order cannot decrease. These lifts give \eqref{eq:split:5}.
\end{proof}

Congruence \eqref{eq:split:4} supplies the correction to the cusp orders with the coarse factor $t_l$ even at primes dividing both $m$ and $n_i$.
\needspace{4\baselineskip}
\subsection{The good Hecke action}\label{hecke}
Use the $K$-conjugate tuple of an $H_A$-point as in Lemma~\ref{result:idealchanges:1}, and then project back to the chosen component. These two operations identify $J(H_A)$ with the rational points of the product over the orbit, and give an action of the good Hecke operators in the pullback convention of \S\ref{idealchanges}. Write $\mathbb T^{\rm good}$ for the unital integral algebra generated by $T_P,Z_P$ for $P\nmid\mathfrak n$ on these tuples. The central $Z_P$ depend only on the class of $P$ and generate the whole class action. Indeed, by approximation multiply a fractional representative by a principal ideal to give valuation zero at all level primes. Clear the remaining denominators by an element congruent to one at the level, using the Chinese remainder theorem. Factoring the resulting integral ideal into good primes and composing the ideal operations gives the required class operator. Inverses are powers since $\mathcal C$ is finite. Write $Z_a$ for that action, $a\in\mathcal C$. On a single component it is the point action $\mathsf Z_a^{-1}\circ\sigma_{2a}$, where $\mathsf Z_a$ is the full ideal quotient on curves and $\sigma_{2a}$ the component translation by $2a$. Indeed a line quotient enlarges the lattice, and arithmetic Frobenius of class $a$ shifts the determinant label by $a$, as in \S\ref{idealchanges}.

\begin{prop}\label{result:hecke:1}
The ideal generated by $T_P-|P|-Z_P$ annihilates the full group $J(H_A)_{\rm tors}$, including the characteristic. On the quotient \eqref{eq:auxprime:1} one has, with $N=|P|$,
\[
Z_P=N^2,\qquad T_P=N+N^2 .
\]
In particular if $n_*=\operatorname{lcm}_i n_i$, with empty lcm one, the exact annihilator of \eqref{eq:auxprime:1} in $\mathbb T^{\rm good}$ is
\[
(\,n_*,\ Z_P-|P|^2,\ T_P-|P|-|P|^2:
                                    P\nmid\mathfrak n\,).
\]
\end{prop}
\begin{proof}
Lemma~\ref{result:idealchanges:1} gives the first assertion away from $p$. For the cusp classes we give the direct count, which does not use injectivity of good reduction. Write $S_{x,l}$ for the orbit sum at quotient class $x$ and height $l$ in \S\ref{components}. On pushing points forward, the line correspondence sends this sum to
\[
S_{x,l}+N S_{x-[P],l}
\]
on the target component. Indeed, in a splitting into the rank-one quotient ideal and the kernel, exactly one of the $N+1$ lines enlarges the kernel, preserving the quotient ideal. Each other line enlarges its image by $P^{-1}$. The height is unchanged since the map is an isomorphism on the level structure locally at the level primes. These line counts give the divisor multiplicities at a cusp. One may first mark the $P$-division points as well. The ordered branches have the indicated limits by the lattice description, and their unordered sum extends on the smooth curve to the symmetric power by properness, including repetitions. This extension agrees with the correspondence divisor by equality on the dense open and flat pullback of points along the finite source map. The output is Galois invariant over $H_A$, and each target orbit of the specified class and height has the same length as the input orbit. This gives the coefficients displayed above.

The full quotient sends the class $x$ to $x-[P]$ under pushforward. Consequently the transpose line correspondence acts on orbit sums in the rational tuple by $N S_{x,l}+S_{x+[P],l}$, and $Z_P$ acts by $S_{x+[P],l}$. This proves the relation on their degree-zero combinations and hence on the remaining torsion by Theorem~\ref{result:generalp:1} and Corollary~\ref{result:components:2}.

On the line bundles of Theorem~\ref{result:curveinject:1} the target component for $Z_P$ is the Galois translate by $2[P]$. Its characters are therefore the original ones raised to $N^2$, by the action on the constants. Pullback along the full prime-to-level isogeny preserves the diagonal labels and identifies the Lie lines by the derivative. The weight discrepancy relative to the $N^2$-th tensor power is immaterial by \S\ref{curveinject}. Hence $Z_P$ acts on \eqref{eq:auxprime:1} by $N^2$, proving the second assertion. One can also see $N(N+1)$ directly from $N+1$ transported flags with the $N$-power character. Finally the displayed generators reduce every element of the algebra to an integer, and exactly the multiples of $n_*$ among integers annihilate this group. This proves the claim.
\end{proof}

In particular on torsion every $Z_a$ is a product of operators $Z_P=T_P-|P|$, so equivariance under all good $T_P$ implies equivariance under the whole class action.
Write $\mathsf Z_a$ for the point map given by the full ideal quotient of class $a\in\mathcal C$, using an integral representative prime to the level. It is defined on the entire moduli scheme over $K$. Composition adds ideal classes, and a principal ideal gives the identity on the coarse scheme since the marking is a subgroup. Indeed on periods the operation replaces $Y$ by $\mathfrak a^{-1}Y$, and transports the flag by the prime-to-level isogeny. Its inverse is a class operation of the same kind and it extends by properness of the smooth curves. The component label increases by $2a$.
For $a\in\mathcal C=\Pic(A)$ write $b=2a$, and $\sigma_b$ for the Galois translation on components with this label. On our component $Z_a=\mathsf Z_a^{-1}\sigma_b$ is the pullback action on a rational tuple. On the lattice $\mathscr S$ of orbit sums $S_{x,l}$ its action is $T_a:S_{x,l}\mapsto S_{x+a,l}$. Indeed Galois transport preserves the quotient ideal class and the height by \S\ref{fullrank}, while the inverse ideal operation tensors the quotient ideal with an ideal of class $a$. Write $\mathscr P_{H_A}=\mathsf B\mathscr L/M$ for the principal sublattice over $H_A$.
Take the lifts $y_i=[\operatorname{div}(F_i)/n_i]$ of Theorem~\ref{result:split:3} at the given level. They split the group over $H_A$. For the exponent columns put
\[
E_i=\mathbf e_{0,\mathfrak n/P_i}-N_i\mathbf e_{0,\mathfrak n},
\]
where $\mathbf e$ denotes a standard basis vector. Use $T_a$ also for translation of the twist index in exponent columns. Thus $\mathsf B T_a=T_a\mathsf B$ by \eqref{eq:split:1}. For $b=2a$ choose $r_a=q^e$ where $e\ge0$ lifts the degree of $b$ modulo $d$. The action on constants is the $r_a$-power. Let $\widetilde{\mathscr L}$ be \eqref{eq:split:2} with the sum condition removed. By \S\ref{orbit} there is $c_i(a)\in\widetilde{\mathscr L}$ of sum $m k_i'(1-r_a)$, representing a weighted invariant unit of weight $k_i'(1-r_a)$ via its $M$-th power. Indeed $m\mid 1-r_a$ and $g_0\mid k_i'$ by the calculation at the start of Theorem~\ref{result:split:1}.

We claim the following equality, in which brackets on the right mean the class of an integral degree-zero cusp divisor.
\[
Z_a y_i-r_a y_i
             =\left[\frac{\mathsf B}{M}
                      \left(c_i(a)+\frac{r_a E_i-T_aE_i}{n_i}\right)\right].
\]
To verify it, transport the meromorphic section $\sigma_i$ of Theorem~\ref{result:split:1} by $b$ and pull back by $\mathsf Z_a$. This is the action on sections for the indicated action on divisors. The transported section has weight $k_i'$ and character $\xi_i^{r_a}$ on the first diagonal. Indeed the construction of \S\ref{curveinject} is equivariant for the arithmetic labeling, and the prime-to-level ideal isogeny identifies the marked quotient and the Lie line by its derivative. In the analytic lattice frames the derivative can be taken to be one, by using the exponential with the enlarged lattice. Thus the transported section divided by $\sigma_i^{r_a}$ and by the chosen weighted invariant unit is a meromorphic modular function of weight zero.

For the unit $R_i$ in Theorem~\ref{result:split:1}, transport of its $M$-th power replaces its two lattices by the enlarged lattices, exactly the twist $T_aE_i$. Here the action of $b$ before the ideal operation contributes only a scalar to the discriminant expressions in their common frame, by the ideal-isogeny construction in \S\ref{split}. Any change of representatives for the enlarging ideal likewise contributes only a scalar. Equivalently use the normalized leading coefficients of \eqref{eq:coordinates:7} in the frames related by the derivative-one isogeny. In $Z_a F_i/F_i^{r_a}$ the meromorphic modular function just constructed then occurs to the $n_i$-th power. Removing its principal divisor and using \eqref{eq:split:1} proves the equality. The displayed divisor is integral since both original divisors of $F_i$ were divisible by $n_i$ and the removed principal divisor was integral after division. It is constant on the $H_A$-orbits by its formula. It has degree zero by the chosen sum of $c_i$.
Together with Proposition~\ref{result:hecke:1} and the permutations $T_a$ of the cusp sums, this is an integral description of the entire good Hecke action, including the extension between the two terms of \eqref{eq:split:5}.

\begin{theorem}\label{result:hecke:2}
The short exact sequence with kernel $C_{\rm fix}(H_A)$ and quotient \eqref{eq:auxprime:1} splits as a module for all the good Hecke operators if and only if
\[
\gcd(q-1,n_*)=1,\qquad\text{equivalently}\qquad
               \gcd(q-1,d,f_i)=1\quad\text{for every }i .
\]
More precisely it splits at every prime $\ell\nmid q-1$. For $\ell\mid q-1$ no nonzero vector in the $\ell$-torsion of the quotient has a lift killed by $\ell$ that is an eigenvector for all the good operators with those eigenvalues. The same assertions hold if only the $T_P$ are required, by Proposition~\ref{result:hecke:1}.
\end{theorem}

\begin{proof}
A section can be tested separately on each primary part of the finite groups. Use coefficients in $\mathbb Z_\ell$ and the integral lattice $\mathscr S$ with the degree coordinate retained. For $\ell\nmid m$ it suffices to consider $\ell\mid n_i$, so $\ell$ is odd, divides $(Q-1)$ and does not divide $s$. The congruences of \eqref{eq:split:2} disappear, leaving just the sum-zero condition on the exponents. Moreover $\mathsf B/M$ is integral at $\ell$, since every $B_x$ is a multiple of $(Q-1)/m$ and the other factors in \eqref{eq:split:1} are integral. Indeed, take $J\equiv-\deg x\bmod d$ with $J-d>2g_C-2$. At degree $J+kd$ the number of ideals in class $-x$ equals $q^{J+kd+1-g_C-d}(Q-1)/m$, by subtraction of the Riemann--Roch counts with and without infinity. In the evaluation of \eqref{eq:ordermatrix:1} at $q$, the ratio of successive terms is $Q^2$. Multiplication by $-W_Q=1-Q^2$ gives $B_x\equiv q^{2J+1-g_C-d}(Q-1)/m\bmod W_Q$, as required. Put
\[
U_i=\mathbf e_{0,\mathfrak n/P_i}
                      -\mathbf e_{0,\mathfrak n},\qquad
             Z_i'=\mathsf B U_i/(Mn_i).
\]
This is an integral degree-zero divisor over $\mathbb Z_\ell$. Indeed $\mathsf B E_i/(Mn_i)$ is integral since the correction in \eqref{eq:split:3} after division by $n_i$ involves only $[f_i]_q/n_i$ and $1/t_l$, both integral at $\ell$. The remaining term in $Z_i'$ uses $(N_i-1)/n_i$ times the last column of $\mathsf B/M$. Also $n_i[Z_i']=0$ by \eqref{eq:split:2}. Replace $y_i$ by $y_i+[Z_i']$ on this primary part. The new difference under $Z_a-r_a$ has exponent
\[
c_i(a)+(T_a-r_a)(U_i-E_i)/n_i .
\]
It is integral and has sum zero, since $U_i-E_i=(N_i-1)\mathbf e_{0,\mathfrak n}$ and $\sum c_i(a)=-(N_i-1)(1-r_a)/n_i$. Thus it gives a principal divisor. These adjusted lifts split the primary sequence and have all the required eigenvalues.

Conversely, let $\ell\mid m$ and suppose a simultaneous eigenvector killed by $\ell$ has nonzero projection. Write it as
\[
\sum_{\ell\mid n_i} b_i(n_i/\ell)y_i+[Z],
      \qquad Z\in\mathscr S,\quad\deg Z=0,\quad \ell[Z]=0 ,
\]
with some $b_i\not\equiv0\bmod\ell$. Put $u=\ell M\mathsf B^{-1} Z\in\mathscr L$. The eigenvalue is one modulo $\ell$ for every $Z_a$ since $q\equiv1\bmod\ell$. Applying $\ell M\mathsf B^{-1}$ to the principal differences from the lift formula gives
\[
(T_a-1)\left(u-\sum_{\ell\mid n_i} b_i E_i\right)
                                  \equiv0\bmod\ell
                     \qquad(a\in\mathcal C).
\]
In this reduction the terms $b_i n_i c_i(a)$ vanish. The column in parentheses is therefore constant in the class index at each height. Since $n_i\equiv\gcd(d,f_i)\bmod\ell$, the nonzero projection forces $\ell\mid d\mid h_A$. Every complementary height moment of such a column is zero modulo $\ell$. Those of $u$ are already zero by \eqref{eq:split:2}, while the $j$-th moment of $E_i$ equals $\mathbf1_{i=j}$. This forces every $b_i$ to vanish modulo $\ell$, a contradiction. The gcd criterion follows from the same congruence for $n_i$.
\end{proof}

This proves Corollary~\ref{thA1}. The example at $q=3$ in Appendix~\ref{examples} has $d=f_1=2$ and illustrates the failure at two.

\needspace{7\baselineskip}
\section{Degrees and orders of torsion lifts}\label{degrees}

\subsection{The boundary of a marked quotient}\label{polyboundary}
Assume $r\ge3$. In the polynomial calculation let $F_0$ denote $K$ or $\bar K$ and put $W_q=q^r-1$, $s=[r]_q$, $m=\deg n$, and $B=|n|^{r-1}$. Write $D_{F_0}=\Hom(H,F_0^\times)$. In the labels of a boundary prime $\delta$ denotes a monic divisor of $n$.
The level-one model $X_{\rm b}=\mathbb P_{F_0}(1,[2]_q,\ldots,[r]_q)$ is obtained by taking Proj of the coefficient ring and dividing all weights by $w$. The chart $g_1\ne0$ is affine space with coordinates $g_i/g_1^{[i]_q}$. Its complement is a single prime $L_{\rm b}$ freely generating the class group by localization, since the chart is factorial with constant units. The weights of $g_2,g_3$ are coprime. Near the generic point of $L_{\rm b}$ a Laurent monomial in them has weight one in this grading, so dividing $g_1$ by it is a uniformizer. The divisor of $\Delta_\phi/g_1^s$ gives $D_{\rm b}=s L_{\rm b}$ in classes for the boundary prime $D_{\rm b}$.
Thus $L_{\rm b}$ has grading degree one and normalized divisor degree $1/s$, while $D_{\rm b}=sL_{\rm b}$ has normalized divisor degree one.

For the composite map $\pi_{\rm b}:X_H\to X_{\rm b}$ push Weil divisors forward with total residue degrees. The result on a principal divisor is the divisor of the field norm. Indeed, over a discrete valuation ring the finite integral closure is free, reduction modulo a uniformizer has length $\sum e'f'$, and the determinant of multiplication computes the valuation of the norm by the same length calculation. For every base prime $D'$ this gives $\sum_{D\mid D'}e(D/D')f(D/D')=\deg\pi_{\rm b}=s_H I$. Give a class degree equal to the coefficient of $L_{\rm b}$ in its pushforward divided by $s$. Put
\begin{equation}\label{eq:polyboundary:1}
J_j(b)=|b|^j\prod_{P\mid b}(1-|P|^{-j}),\qquad
              \nu_{\rm b}=\deg\pi_{\rm b}=J_r(n)/|H|=s_H I .
\end{equation}
The degree counts primitive columns modulo $H$, which acts freely on those columns. The open is the inverse image of the open downstairs. For example, one may first take the finite étale frame choices over the coefficient cone, then take finite quotients and the grading quotient. The invariant rings on the usual homogeneous charts are finite over the corresponding base rings by integrality and finite generation. Normality and the common function field identify the open with the normalization there.

The following computation gives inertia before any intermediate quotient. On the chart normalized by $g_1=1$, the residual ambiguity is a common $k^\times$-scalar, already absorbed in $H$. Work over $\kappa((t_0))$, where $\kappa=F_0(g_2,\ldots,g_{r-1})$, $t_0=\Delta_\phi$ in this chart. Put $q_{\rm low}=q^{r-1}$ and $v(t_0)=1$. In
\[
\phi_T(X)=TX+X^q+\cdots+g_{r-1}X^{q_{\rm low}}+t_0 X^{qq_{\rm low}}
\]
the integral roots of $\phi_n$ lift the $B=q_{\rm low}^m$ roots of the lower division equation by Hensel's lemma, since $n\ne0$. They form an $R$-module $U'$ free of rank $r-1$, defined over the unramified extension given by the lower frame field. All nonzero integral roots have valuation zero.

There are exactly $wB$ roots of valuation $-1/(wB)$. For a variable of valuation $-a$, $0<a<1/(wq_{\rm low})$, the term of degree $q_{\rm low}$ dominates strictly. At $a=1/(wq_{\rm low}^m)$ the first $m-1$ iterates thus have unique leading monomials, and at the last step two degrees $q_{\rm low}^m,qq_{\rm low}^m$ tie. Lower iterates have strictly smaller Gauss norm. The same two extreme degrees occur in the monic combination $\phi_n$, so the Newton polygon gives the count. For one such root $X_0$,
\begin{equation}\label{eq:polyboundary:2}
v(\phi_D(X_0))=-|D|^{r-1}/(wB)
                   \quad(0\ne D\in A,\ \deg D<m).
\end{equation}
Thus $X_0$ generates a free cyclic quotient modulo $U'$ by cardinality and \eqref{eq:polyboundary:2}. The roots of its valuation are $\xi X_0+u'$ for $\xi\in k^\times$, $u'\in U'$. Over the unramified lower splitting field its degree is at most $wB$ by this list, and at least $wB$ by the valuation denominator. Hence the splitting extension there is totally ramified of degree $wB$, with inertia
\begin{equation}\label{eq:polyboundary:3}
X_0\longmapsto\xi X_0+u',\qquad U'\text{ fixed pointwise}.
\end{equation}
In particular the full residue extension is separable and no common scalar acts nontrivially in \eqref{eq:polyboundary:3} while fixing the entire frame projectively. For intermediate fields, residue extensions remain separable. The ramification index from the splitting field to any fixed field is therefore the size of the corresponding inertia subgroup. This also follows from the degree equality over complete discrete valuation rings, since in a finite Galois extension with separable residue field extension the residue automorphisms lift, by Hensel lifting a primitive residue generator. This step is essential for wild levels.

The residual action on the lower frame contains $\mathrm{SL}_{r-1}(R)$ modulo common scalars. To justify the precise transitivity used here, on a principal component change the lower period basis by a lift of a special linear matrix, available by \S\ref{markedproducts}. The two choices remain on the same component by the connected period uniformization. Removing $g_1=0$ preserves irreducibility of that smooth component. Its generic frame choices on the chart are conjugate, and passing from normalized frames to frames modulo scalars only adds a common constant scalar. This scalar is absorbed by projective rescaling and the independent first-coordinate scalar in \eqref{eq:polyboundary:3}. The argument holds over $\bar K$ and hence gives the necessary permutations over $K$ as well.

For $\delta\mid n$ put $b=n/\delta$. Take one boundary label
\begin{equation}\label{eq:polyboundary:4}
\mathcal J=\{(\delta,a):\delta\mid n,\quad a\in(A/\delta)^\times/H_\delta\},
\end{equation}
using a single label at $\delta=1$. Define
\[
\begin{aligned}
 K_\delta&=\{\xi\in k^\times:\exists u\in H,\quad u\equiv\xi\pmod \delta,
                                      \quad u\equiv1\pmod b\},\\
 k_\delta'&=|K_\delta|,\qquad
 j_\delta=|\{u\in H:u\equiv1\pmod{\operatorname{lcm}(\delta,b)}\}|.
 \end{aligned}
\]
If $(\delta,b)=1$ the lift $u_\delta(\xi)$ is unique and $j_\delta=1$. Otherwise $K_\delta=1$, and we may take $u_\delta(1)=1$. The group counted by $j_\delta$ is a $p$-group because every prime dividing $n$ divides the least common multiple.

\begin{prop}\label{result:polyboundary:1}
The boundary primes are precisely $D_{\delta,a}$ with labels \eqref{eq:polyboundary:4}. Each is defined over $K$ and has geometric multiplicity one. The ramification and total residue degrees are
\begin{equation}\label{eq:polyboundary:5}
E_\delta=\frac{w|b|}{k_\delta' j_\delta},\qquad
 F_\delta=\frac{|H_\delta| J_{r-1}(b)|b|}{|H| E_\delta},\qquad
                         E_n=F_n=1 .
\end{equation}
\end{prop}
\begin{proof}
Use the frame beginning with $X_0$. Write a branch as a column $(x_0,v')^t$ modulo $H$. The vector $v'$ of the last $r-1$ coordinates has content $\delta$ in $R$. Lower special linear changes move between all vectors of this content, by division by $\delta$, transitivity modulo $b$ and lifting. Upper translations change $x_0$ by arbitrary multiples of $\delta$, so its remaining value is a unit modulo $\delta$. First-coordinate constant scalars already belong to $H_\delta$. This gives \eqref{eq:polyboundary:4}. There are $J_{r-1}(b)$ vectors with content $\delta$, $|H_\delta||b|$ permitted first entries for the label, and $|H|$ elements per free marking orbit. No larger decomposition action can merge different labels, since the full local action preserves the content of $v'$ and sends $X_0$ to a constant multiple plus a lower root.

A map \eqref{eq:polyboundary:3} preserves the branch precisely if the functional after precomposition is $u$ times the given functional for some $u\in H$. On $v'$ this imposes $u\equiv1\pmod b$, and the first entry is solvable precisely when $u\equiv\xi\pmod \delta$. For each such $u$ the translations form a coset of size $B/|b|$. These cosets are disjoint by surjectivity of the functional. There are $j_\delta$ choices for each $\xi\in K_\delta$. The stabilizing inertia therefore has order $k_\delta' j_\delta B/|b|$. Dividing $wB$ by it gives $E_\delta$. The decomposition orbit divided by $E_\delta$ gives $F_\delta$.

The same labels occur arithmetically and geometrically. More explicitly an arithmetic boundary residue field embeds in the finite separable lower frame extension of $\kappa$. It is separably generated over $K$, so tensoring it with $\bar K$ gives a reduced ring. Localizing the base change of a boundary discrete valuation ring at a geometric generic point therefore gives a one-dimensional local ring in which the original uniformizer generates the maximal ideal. This proves regularity and multiplicity one there. The open is geometrically normal by smoothness upstairs and finite invariants. The algebraic constant extension is integral and flat with zero-dimensional fibers. Local dimensions are unchanged by incomparability and going down, and regular sequences persist. Hence $S_2$ persists, and $R_1$ just proved gives normality. There is only one generic geometric component by the open calculation. Each arithmetic prime has at least one geometric component. Equality of the two label counts and compatibility of the content labels therefore give one geometrically integral divisor for each label, with the residue degree in \eqref{eq:polyboundary:5}. Generic reducedness suffices since the base change on any integral affine chart injects into the base change of its fraction field.
\end{proof}

We now descend the calculation to $K$. For an open Weil class that becomes trivial over $\bar K$, take its closure and subtract a boundary cycle representing its geometric class. The cycle descends with multiplicity one by Proposition~\ref{result:polyboundary:1}. Apply injectivity of base change on the class group of the proper model (\S\ref{parabolic}). In particular the geometric marked torsion assertion implies the arithmetic one. All units in \eqref{markedinput} are defined over $K$ and a remaining constant for a ground-field unit belongs to $K$ by geometric integrality. This argument includes purely inseparable extension of constants.

By \eqref{markedinput} every unit of $Y_H$ modulo constants has orbit exponents $t_{\mathscr O}$, with exactly the conditions
\begin{equation}\label{eq:polyboundary:6}
W_q\mid\sum_{\mathscr O} |\mathscr O|t_{\mathscr O},\qquad \sum_{\mathscr O} t_{\mathscr O}\eta_{\mathscr O}=0.
\end{equation}
Indeed a pullback is invariant, and conversely invariance of the monomial itself descends a unit through the finite quotient. Both conditions are finite congruences. The orbits are indexed by the annihilators $\delta\ne1$ and units modulo $\delta$ up to $H_\delta$, hence number $|\mathcal J|-1$. On $X_H$, divisors of units modulo constants give an injective lattice of this rank in the kernel of the integral degree row $(F_\delta)_{\delta,a}$. The injection uses normality and properness. All principal boundary divisors arise this way since the function and its inverse are regular on the normal open. The degree-zero boundary image is therefore finite. Lemma~\ref{degprinciple} applies, with $D_*$ any label above $\delta=n$ of degree one. The identical boundary labels and principal lattices over the two fields give the same degree-zero boundary group $\mathcal B_H$.

For the polynomial parabolic quotient Zhang \cite[Lemma~5.1, Prop.~5.2]{ZhangPic} counts these components and identifies the rational span of the principal orders with the residue-degree hyperplane. Here we compute the integral lattice for each marking.
\needspace{4\baselineskip}
\subsection{Local contributions to the degree}\label{localdegree}
Recall that $L_{\rm b}$ has grading degree one and normalized divisor degree $1/s$, and $D_{\rm b}=sL_{\rm b}$ has normalized degree one. A class of weight $x$ upstairs before boundary corrections has degree $\nu_{\rm b}x/W_q$. We shall obtain the degree character
\begin{equation}\label{degreeform}
 (x,\eta)\longmapsto s_H(I-[r]_q r^{t-1})x/W_q\bmod\mathbb Z .
\end{equation}
Let $x$ now be an integral weight representative. For $\eta\in D_{F_0}$ write $\nu_\delta(\eta)\in C_{k_\delta'}$ for the exponent defined by
\[
\eta(u_\delta(\xi))=\xi^{-\nu_\delta(\eta)}\qquad(\xi\in K_\delta).
\]
Take a nonzero rational section $f$ of the type on the large free locus, possible over the indicated field because of the central condition. Write $o_{\delta,a}(f)$ for its order in the frame $g_1=1$ of the splitting field, divided by the ramification index $k'_\delta j_\delta B/|b|=wB/E_\delta$ from that field to the branch field. This order is independent of the chosen conjugate with its transported frame. Then
\begin{equation}\label{eq:localdegree:1}
o_{\delta,a}(f)\equiv \nu_\delta(\eta)/k_\delta'\pmod{\mathbb Z}.
\end{equation}
In fact an inertia element $\sigma$ with $l\circ\sigma=u l$ transports the marking to $u^{-1}l$. Thus $\sigma f=\eta(u)f$ in the fixed additive coordinate. Stabilizing translations have trivial character, as their orders are powers of $p$. Descend first by these translations. If $k_\delta'=1$ this proves integrality. Otherwise $j_\delta=1$ and the stabilizing translations number $B/|b|$, a power of $q$. The product of their translates of $1/X_0$ is a uniformizer in their fixed field, by \eqref{eq:polyboundary:2} and total ramification. Its leading multiplier under the remaining scalar $\xi$ is $\xi^{-B/|b|}=\xi^{-1}$. Inertia fixes the residue of every unit. Comparing leading terms gives \eqref{eq:localdegree:1}.

For a vector $v$ of rational numbers with $v_{\delta,a}\equiv\nu_\delta(\eta)/k_\delta'$ modulo integers, form the integral divisor class
\begin{equation}\label{eq:localdegree:2}
[x,\eta,v]=\left[\overline{\operatorname{div}_{Y_H}(f)}
                  +\sum_{\delta,a}(o_{\delta,a}(f)-v_{\delta,a})D_{\delta,a}\right].
\end{equation}
A change of section changes the expression by a principal divisor. In particular a pure boundary vector has a minus sign in the $v$ coordinate. Multiply by a positive integer $l$ killing $\eta$ with $W_q\mid lx$ and clearing the denominators of $v$. The ratio $f^l/\Delta_\phi^{lx/W_q}$ is a rational function. The discriminant has normalized order $E_\delta$ at the label and no interior zero. Using $\sum E_\delta F_\delta=\nu_{\rm b}$ with labels counted separately gives
\begin{equation}\label{eq:localdegree:3}
\deg[x,\eta,v]=\frac{\nu_{\rm b}x}{W_q}-\sum_{\delta,a}F_\delta v_{\delta,a}.
\end{equation}
For reference this computes even the full inverse image of $\Cl(Y_{H,F_0})_{\tor}$ in $\operatorname{Cl}(X_H)$, with no assumption on the rest of the group. Use triples as in \eqref{eq:localdegree:2} with the central and fractional conditions. Quotient by the rows
\begin{equation}\label{eq:localdegree:4}
\begin{aligned}
 &(W_q,0,(E_\delta)_{\delta,a}),\qquad
 (B|\mathscr O|,\eta_{\mathscr O},(U_{\delta,a,\mathscr O})_{\delta,a}),\\
 &U_{\delta,a,\mathscr O}=\frac{1}{k'_\delta j_\delta}
       \sum_{c'\in \mathscr O}\ 
       \sum_{\substack{0\ne D\in A,\ \deg D<m\\Da\equiv c'\bmod \delta}}|D|^{r-1}.
 \end{aligned}
\end{equation}
For the second row, in the coset $\phi_D(X_0)+U'$ a given value $c'$ occurs $B/|b|$ times if $Da\equiv c'\pmod \delta$ and zero otherwise. The reciprocal valuation is \eqref{eq:polyboundary:2} with reversed sign. Divide by the ramification index $wB/E_\delta=k'_\delta j_\delta B/|b|$ from the splitting field to the branch, as in the definition preceding \eqref{eq:localdegree:1}. The $D=0$ summands have order zero. This proves \eqref{eq:localdegree:4} and the independence from representatives, also clear from the intrinsic orbit product.

Surjectivity follows by localization and \eqref{weilpres}, using its geometric version over $\bar K$. If \eqref{eq:localdegree:2} is zero, dividing by a function representing the displayed divisor leaves a section invertible in codimension one on the open upstairs. It and its inverse extend by normality. The monomial argument of \S\ref{markings} gives exactly the rows \eqref{eq:localdegree:4}. Conversely those rows give zero by construction. The rows are independent over $\mathbb Z$, since a dependence would give a weight-zero invariant product of zero divisor on $X_H$, hence a constant, contradicting \eqref{markedinput} unless every exponent vanishes. In particular the row lattice is free and fixed pointwise under Galois. A fixed class of triples has a fixed representative, since the differences of its conjugates form a finite-image homomorphism to this lattice. All boundary labels are rational and the fixed character values lie in $k^\times$. Hence the representative is arithmetic. By injectivity of base change on the class group of the proper model (\S\ref{parabolic}), $\Cl(X_H)_{\tor}$ identifies with the Galois invariants of $\Cl(X_{H,\bar K})_{\tor}$.

\par\smallskip\noindent\emph{Prime level.}
For $n=P$ and $H=k_P^\times$ put $N=|P|$, $b_P=(N-1)/w$, $g=[\gcd(r,\deg P)]_q$ and $F_1=[r-1]_N$. In the order of the divisors $1,P$, \eqref{eq:polyboundary:5} gives the residue row $(F_1,1)$. There is a single nonzero orbit of size $b_P$, whose character has order $w$. By \eqref{eq:polyboundary:6} its exponent $t'$ satisfies $w\mid t'$ and $W_q\mid b_P t'$. Since $\gcd([r]_q,b_P)=g$, the least positive exponent is $W_q/g$. The order at the first boundary prime of the corresponding weight-zero product follows from \eqref{eq:localdegree:4}. For each label in the orbit the nonzero polynomials of degree below $\deg P$ contribute $w[\deg P]_{q^r}$ before division by $w$, and the discriminant has order $N$. The resulting order is
\[
 \frac{W_q}{g}\, b_P\left([\deg P]_{q^r}-\frac{N^r}{W_q}\right)=-\frac{b_P}g .
\]
The principal boundary lattice is $L_\partial=(b_P/g)\mathbb Z(1,-F_1)$. For $r>2$ the ordinary difference has nonzero degree and infinite order. Multiplying the principal orders by their residue degrees gives a subgroup of the sum-zero lattice of index
\[
 F_1 b_P/g=(N^{r-1}-1)/\gcd(N-1,q^r-1).
\]

At level $T$ the reciprocal coordinates of the full-level space give an explicit equation for each boundary component.

Let $V=\mathbb F_q^r$ be a row space, $U=\{v_1=0\}$, and write $V=\mathbb F_q X\oplus U$, regarding its vectors as linear forms in independent variables. Use the reciprocal ring
\[
\mathcal R_V=\mathbb C_\infty[1/v:0\ne v\in V],\qquad \deg(1/v)=1.
\]

By \cite[Thm.~17.1, (17.2)--(17.3), Cor.~17.4]{BBP}, $X(T)=\operatorname{Proj}\mathcal R_V$. The group for $X_0^r(T)$ acts on row vectors by the parabolic preserving $U$, and the quotient is the Proj of the invariant ring. For the last assertion one may use the finite quotient of \cite[Prop.~4.8]{Pink} and the invariant principal opens in Proj. Norms of homogeneous elements nonzero on an entire finite orbit provide such opens.

Put
\[
E_U(Z)=Z\prod_{0\ne u\in U}(1-Z/u)
       = Z+\sum_{i=1}^{r-1}\xi_i Z^{q^i},\qquad
 y=1/E_U(X),\quad Y_*=y^w,\quad A_{\rm top}=\xi_{r-1}.
\]

Adjoining one direction at a time gives $E_{U+\Fq v}=E_U-E_U^q/E_U(v)^w$ for $v\notin U$, since both sides have the same simple roots and derivative one at zero. Thus $E_U$ is additive, and logarithmic differentiation gives $y=\sum_{u\in U}(X+u)^{-1}$. We claim that
\begin{equation}
\mathcal R_V^{\Gamma_0^r(T)}=\mathbb C_\infty[\xi_1,\ldots,\xi_{r-1},Y_*]. \label{ex17}
\end{equation}

We compute the invariant ring \eqref{ex17} by taking invariants first under the translations $X\mapsto X+u$. Their invariant ring is $\mathcal R_U[y]$. Indeed $\mathcal R_V$ is integral over this ring, since $Z=1/(X+u)$ satisfies the monic equation
\[
Z^{q^{r-1}}-yZ^{q^{r-1}}E_U(1/Z)=0.
\]

The fraction fields have degree at most $q^{r-1}$, and already the translations give that many distinct automorphisms. The smaller ring is normal by \cite[Thms.~11.1(c), 17.1]{BBP} in rank $r-1$ and by polynomial extension, with the rank-one case immediate. Here $y$ is transcendental over the lower field. Thus equality of invariant fields gives equality of rings.

The lower $\mathrm{GL}(U)$ fixes $y$ and has invariant ring $\mathbb C_\infty[\xi_1,\ldots,\xi_{r-1}]$ on $\mathcal R_U$ by \cite[Thm.~17.5(a)]{BBP} applied in the lower rank, since the $T$-coefficient forms are $T \xi_i$. In dimension one this also follows by taking invariants of the scalings. Finally $X\mapsto\lambda X$ sends $y$ to $\lambda^{-1}y$. This proves \eqref{ex17}. After dividing the weights by $w$ the result is the weighted projective space
\begin{equation}
X_0^r(T)_{\mathbb C_\infty}\simeq
 \mathbb P\left(1,\,\frac{q^2-1}{w},\,\ldots,\,\frac{q^{r-1}-1}{w},\,1\right),
 \label{ex18}
\end{equation}
where the first $r-1$ weights are $(q^i-1)/w$, $1\le i\le r-1$.

By the coefficient calculation following \cite[\S17, (17.2)--(17.3)]{BBP}, the normalized $T$-polynomial is $E_V=E_U-Y_*E_U^q$. Thus $\Delta_1=-T Y_* A_{\rm top}^q$. Exactly two coordinate primes occur on the boundary. Also the product of the reciprocal division values on $U\setminus0$ is $A_{\rm top}$ up to a constant. Formula \eqref{isog}, applied to the superlattice $T^{-1}\mathscr L_T z$, or \cite[Lemma~6.9]{PW}, gives
\begin{equation}
\Delta_1/\Delta_T\doteq \frac{A_{\rm top}^{W_q}}{\Delta_1^{q^{r-1}-1}}
   \doteq\frac{A_{\rm top}^w}{Y_*^{q^{r-1}-1}}. \label{ex19}
\end{equation}

Here $\doteq$ denotes equality up to a nonzero constant. To verify the first equality directly, the superlattice has index $q^{r-1}$ over the original lattice, the normalized isogeny has leading coefficient $\doteq A_{\rm top}$, and comparison of the leading coefficients in the $T$-action gives $T^{W_q}\Delta_T=\Delta_1^{q^{r-1}}A_{\rm top}^{-W_q}$ up to a constant.

For $r\ge3$ the chart $\xi_1\ne0$ meets both generic primes and is affine space, with coordinates including $Y_*/\xi_1$ and $A_{\rm top}/\xi_1^{(q^{r-1}-1)/w}$. Thus the two Weil orders in \eqref{ex19} are $w$ and $1-q^{r-1}$. For $r=2$ use the two ordinary charts of $\mathbb P^1$. The component $Y_*=0$ is $\infty$, as the $U$-division values there have nonzero leading reciprocals, or by the pole in \cite[arXiv v2, p.~45]{PW}.

If $h=(q^{r-1}-1)/w$, the rational function $A_{\rm top}/Y_*^h$ has divisor $[A_{\rm top}=0]-h[Y_*=0]$. The class $[Y_*=0]$ has infinite order since a positive multiple would be a nonzero effective principal divisor on a normal projective variety. Therefore the difference of the two reduced primes has infinite order for every $r>2$. For $q=3,r=3$ the surface is $\mathbb P(1,4,1)$, the orders of $\Delta_1/\Delta_T$ are $2,-8$, and the primitive relation is $(1,-4)$.

The ring calculation descends to $K$ since the coefficients of the normalized isogeny of the prescribed subgroup and of the induced rank-one isogeny are defined over $K$ in their respective weights. The graded map is an isomorphism over $\mathbb C_\infty$, hence over $K$.

Write $\sigma$ for summation and $\mathsf F=\operatorname{diag}(F_1,F_P)$. For $q=r=3$, in the order $A_{\rm top}=0$, $Y_*=0$, we have $\mathsf F=\operatorname{diag}(4,1)$ and $L_\partial=\mathbb Z(1,-4)$. Thus $(1,-1)$ has degree $3$ and $\mathsf F L_\partial=\mathbb Z(4,-4)$, giving
\[
 \frac{\ker\sigma}{L_\partial\cap\ker\sigma}\simeq\mathbb Z,\qquad
 \frac{\ker(\sigma\mathsf F:\mathbb Z^2\to\mathbb Z)}{L_\partial}=0,\qquad
 \frac{\ker\sigma}{\mathsf F L_\partial}\simeq C_4 .
\]
\begin{remark}\label{primesremark}
Papikian and Wei \cite[Def.~7.7, Thm.~7.8]{PW} and Armana, Ho and Papikian \cite[\S6.1, Thm.~6.1, (6.2)]{AHP} consider differences of cuspidal primes and state finiteness and a formula for the order at prime level. At prime level in rank $r\ge3$ the difference of the two reduced boundary divisors generates $\ker\sigma/(L_\partial\cap\ker\sigma)\simeq\mathbb Z$, while the stated order is that of the quotient $\ker\sigma/\mathsf F L_\partial\simeq (\mathsf F^{-1}(\ker\sigma))/L_\partial$ obtained by weighting the principal divisors by the residue degrees. Here $\mathsf F^{-1}(\ker\sigma)\subset\mathbb Q^2$ is the image under the inverse rational matrix, namely the lattice of $v\in\mathbb Q^2$ with $\mathsf Fv\in\ker(\sigma:\mathbb Z^2\to\mathbb Z)$. The integral degree kernel is $\ker(\sigma\mathsf F:\mathbb Z^2\to\mathbb Z)$. In a Galois cover of degree $D'$ the unweighted sum of the orders of a pullback above a prime is $D'/f$ times the order below, where $f$ is the residue degree. For the norm to level one the degree row is $\sigma \mathsf F=(F_1,F_P)$.
\end{remark}

\par\smallskip\noindent\emph{The degree character for arbitrary markings.}
Since $\bar k^\times$ is divisible, extend $\eta$ to a $\bar k^\times$-valued character of $\prod_i k_i^\times$ and write it as $\prod_i u_i^{z_i}$ with integral exponents. We use this extension to evaluate \eqref{eq:localdegree:1}. The central condition is $x+\sum z_i\equiv0\pmod w$. A nonintegral term can occur only at $\delta$ coprime to $b=n/\delta$. Write $\delta=\prod_{i\in J}P_i^{a_i}$ there. We may take $\nu_\delta=-\sum_{i\in J}z_i$ modulo $k'_\delta$ even when $k'_\delta=1$. With $\varphi(\delta)=|(A/\delta)^\times|$ and $\varphi(1)=1$, \eqref{eq:polyboundary:5} gives
\[
\sum_{a}\frac{F_\delta}{k'_\delta}
                  =\frac{\varphi(\delta) J_{r-1}(b)}{w|H|}.
\]
Consequently the coefficient of $z_i$ added to $\nu_{\rm b}x/W_q$ modulo integers is
\[
\begin{aligned}
 &\frac{\varphi(P_i^{a_i})}{w|H|}
            \prod_{j\ne i}\big(\varphi(P_j^{a_j})+J_{r-1}(P_j^{a_j})\big)\\
 &\qquad=\frac{s_H}w\prod_{j\ne i}
      \big(1+N_j^{(a_j-1)(r-2)}[r-1]_{N_j}\big)
      \equiv\frac{s_H r^{t-1}}{w}\pmod{\mathbb Z}.
 \end{aligned}
\]
With $A_0=I-sr^{t-1}$ the central condition now gives the degree $s_H A_0x/W_q$ modulo integers, as in \eqref{degreeform}. The coefficient of $x$ has denominator $\mathfrak d_H$, where
\[
 \mathfrak d_0=\frac{W_q}{\gcd(W_q,A_0)},\qquad
 \mathfrak d_H=\frac{\mathfrak d_0}{\gcd(\mathfrak d_0,s_H)} .
\]
To bound this denominator, first observe that $I\equiv r^t\equiv sr^{t-1}\pmod w$, so $\mathfrak d_0\mid s$. Next
\[
b_i[r]_{N_i}=s[f_i]_{q^r},\qquad
 [f_i]_{q^r}\equiv b_i\pmod w .
\]
Thus $b_i I/s$ is integral and congruent to $b_i r^{t-1}$ modulo $w$. This says $W_q\mid b_i A_0$ and proves $\mathfrak d_0\mid b_i$ for every $i$. Euclidean division of the exponents in $q^j-1$ gives $\gcd(s,b_1,\ldots,b_t)=g=[e]_q$. Therefore the compatible diagonal $\mu_{w\mathfrak d_0}$ exists in all coefficient fields and in $k_e$.

Every $s_H$-th power of $R^\times$ belongs to $H$. More generally put $a_H=g/\gcd(g,s_H)$. Then $\mathfrak d_H\mid a_H$. In the cyclic group $\mu_{w\mathfrak d_0}/\mu_w$ taking $s_H$-th powers has image of order $\mathfrak d_H$. Restoring the constant scalars gives
\[
\Delta\mu_{w\mathfrak d_H}\subset H.
\]
Realize this diagonal group by \eqref{stablocus}. At a generator $\xi$, $\xi^x\eta(\Delta\xi)=1$ gives $\xi^{wx}=1$ since the character takes values in $k^\times$. Thus $\mathfrak d_H\mid x$, proving $\mathcal P_{r,H}\subseteq O_H$. Equivalently, comparing the tuples of embeddings and their simultaneous Frobenius shifts eliminates the marking character. For any allowed triple with integral degree the class obtained by subtracting its degree times the distinguished boundary prime is a torsion lift. This proves the polynomial degree assertion of Theorem~\ref{thD}.

\needspace{4\baselineskip}
\subsection{Parabolic degrees over the component field}\label{generaldegree}
Return to arbitrary $A$, with $m=w$, $s=S$, $W_Q=Q^r-1$. In the following calculation the coefficient field is $H_A$, the local orders are $g_i(H_A)=c_i$, and the exponents $s_i(H_A)=s_i$ are as in \eqref{numbers}. The geometric case uses $g_i=b_i$ and $s_i=1$.
The boundary primes $D_{x,l}$ of \S\ref{appendboundary} have labels $x\in\mathcal C$, $l=\prod P_i^{h_i}\mid\mathfrak n$. A surjection of rows $Y\to\mathfrak a$ gives $x=[\mathfrak a]$, and the last $r-1$ coordinates of its primitive reduction column have common content of valuation $h_i$ truncated at $a_i$. The freedom of one unused coordinate in this block makes this the complete orbit invariant, by local special linear elimination. Put
\begin{equation}\label{eq:generaldegree:1}
\begin{aligned}
 I_{\mathfrak n}&=\prod_i I_{P_i} N_i^{(a_i-1)(r-1)},&
 I_{P_i}&=[r]_{N_i},\\
 E_l&=\eta_l\prod_i N_i^{(a_i-2h_i)_+},&
 \eta_l&=\begin{cases}1&(l,\mathfrak n/l)=A,\\m&\text{otherwise},\end{cases}\\
 F_l&=\prod_i C_i(h_i)/E_l,\qquad&
 C_i(\mathsf J)&=\begin{cases}
 N_i^{1+(a_i-1)(r-1)}[r-1]_{N_i},&\mathsf J=0,\\
 N_i^{(a_i-\mathsf J-1)(r-1)}(N_i^{r-1}-1),&0<\mathsf J<a_i,\\
 1,&\mathsf J=a_i .
 \end{cases}
 \end{aligned}
\end{equation}
Here $I_{\mathfrak n}$ is the covering degree over level one. $E_l,F_l$ are ramification index and residue degree. In particular $F_{\mathfrak n}=1$ and $\sum_l E_l F_l=I_{\mathfrak n}$. The factor $\eta_l$ occurs only once, even when several heights are intermediate.

For orientation, at full level inertia in the effective finite group is represented at a primitive column $v$ by $1+vz$ for rows $z$ with $1+zv\in\mathbb F_q^\times$. Its order is $m|\mathfrak n|^{r-1}$. The reciprocal exponential for the translation lattice has order change $|\mathfrak n|^{r-1}$ and the level-one parameter takes the $m$-th power, as in \cite[(10.1.4)]{G7}. This proves equality of inertia order and ramification index and separability of the remaining residue extension. Intersecting with the flag group imposes a fraction $N_i^{-(a_i-2h_i)_+}$ of the translation choices locally and forces the common scalar to be one at any intermediate height. This gives $E_l$. Counting primitive columns at the given height gives $E_l F_l=\prod C_i(h_i)$, including the residue factor.

Define the partial series and the integer order vector
\begin{equation}\label{eq:generaldegree:2}
Z_x(T)=\sum_{[J]=x,\ J\subset A,\ J\ne0}T^{\deg J},\qquad
 B_x=-W_Q Z_{-x}(q^{r-1}),\qquad S_B=\sum_x B_x.
\end{equation}
The argument of $Z$ denotes rational continuation. Count effective divisors in each compatible degree by $[h^0]_q$ in its unique lift of that degree, subtract those containing $\infty$, and sum the geometric tails beyond degree $2g_C-2+d$. The ratio in each tail is $q^d T^d$. In particular $S_B=-W_Q(1-q^{d(r-1)})Z_C(q^{r-1})$ for the ordinary curve zeta function. To distinguish the order entries from the character classes $B_i$, a subscript $x$ here always denotes an ideal class.

For $Z=Z_{\alpha j}$ let $V_Z$ be the vector
\begin{equation}\label{eq:generaldegree:3}
(V_Z)_{x,l}=E_l\,\frac{|(j,l)|^r}{|j|}
                       B_{x+[(j,l)]-\alpha}.
\end{equation}
It is the boundary order of the weight $W_Q$ discriminant measured in the lower Lie frame. In fact \cite[Cor.~10.4]{G7} applied to a principal ideal, then division of the leading coefficient order by $(|a|^r-1)/W_Q$, gives $B_x$ at level one. The projection ideal of $Z$ relative to $Y$ at $(x,l)$ is $(j,l)m_\alpha^{-1}$, and the index $[Y:Z]$ in relative volume is $|j|/|m_\alpha|^r$. The change of the translation lattice contributes the $r$-th power of the norm of the projection ideal divided by this index. This proves \eqref{eq:generaldegree:3} with the stated sign of the twist, also for nonfree lattices. The matrix of columns \eqref{eq:generaldegree:3} is nonsingular by Theorem~\ref{result:ordermatrix:1}. In the class characters one gets nonzero partial-zeta transforms by the Weil theorem and local matrices proportional by column scalings to $(z^{\min(\mathsf J,j')})_{\mathsf J,j'}$ with $|z|=N_i^r$. Consecutive row differences give a triangular determinant.

The degree row on $\mathcal D_\partial$ is $\partial D_{x,l}=F_l$. It kills every unit divisor. The row at level one is constant because the translates of $B_x$ have equal sums and differences of rank $h_A-1$. Pushforward of a principal divisor uses residue degrees. In particular
\begin{equation}\label{eq:generaldegree:4}
\partial V_Z=I_{\mathfrak n} S_B .
\end{equation}
The independent differences of \eqref{eq:generaldegree:3} have rank $h_A\prod(a_i+1)-1$, so the image of the boundary has rank one, with primitive degree row $\partial$. Fix $D_*=D_{0,\mathfrak n}$.
Define a Weil lift $\mathcal L$ of $L_Y$ by the lower Lie frames. For a nonzero rational section on the open, take its interior divisor and add its orders in the lower frames at the boundary. More precisely on a full-level branch choose a nonzero lower torsion label. Its reciprocal is a frame of weight one at the generic boundary since its specialization is nonzero. The inertia representatives with lower action the identity fix this label. For weight $m$ any scalar ambiguity is killed. The order of the coefficient divided by the full-to-intermediate ramification index is therefore integral, since the coefficient is fixed by inertia and the residue extension is separable. Another lower frame differs by a unit there. Full-level choices give the same orders by equivariance. At level one take an auxiliary proper marking. Changing the rational section changes the divisor by a principal divisor. Equivalently one can begin with an arithmetic closure of the open class and make these boundary corrections geometrically. All the primes are defined over the base and injectivity of base change on the class group of the proper model then gives the same lift there.

For the indices $Z\ne L$ of \eqref{eq:parachar:3} and integers $z_0,c_Z$ impose
\begin{equation}\label{eq:generaldegree:5}
z_0+\sum_Z b_\alpha' c_Z=0\bmod m,\qquad
        \sum_Z\ell_i c_Z=0\bmod m\quad\text{for all }i .
\end{equation}
The complete relations on $\mathcal L$ and the boundary are the following, one per lattice basis vector of \eqref{eq:generaldegree:5},
\begin{equation}\label{eq:generaldegree:6}
\frac{s z_0+\sum_Z (n_Z-1)c_Z/m}{m}\,\mathcal L
    =\frac{z_0}{(Q-1)}V_L+
             \sum_Z\frac{c_Z}{mW_Q}\big(n_Z V_L-V_Z\big).
\end{equation}
For each exponent vector satisfying \eqref{eq:generaldegree:5}, the combined boundary vector on the right is integral. Indeed \eqref{eq:generaldegree:5} is the triviality of the character of $\mathfrak h_L^{z_0}\prod T_Z^{c_Z}$. The center forces the weight to be a multiple of $m$ and the lower frame calculation gives integer orders. Taking powers in the unit equations \eqref{eq:parachar:3} computes those orders before imposing relations. Conversely any dependence, represented by a function, gives by division or multiplication by the corresponding rational Hodge section a unit of that weight with trivial multiplier on the open. \S\ref{weights} gives precisely \eqref{eq:generaldegree:5}--\eqref{eq:generaldegree:6}. By injectivity under base change, these are also all the relations over $H_A$. This proves the presentation without cancellation of a potentially noninvertible group order.

Triangular elimination gives the following basis of \eqref{eq:generaldegree:5}. Use $z_0=m$ with all other entries zero. At each neighbor $Z_i=Y_{\mathfrak n/P_i}$ use $c_{Z_i}=m$. For each remaining $Z$ use $c_Z=1$, $c_{Z_i}=-\ell_i$ for every $i$, and $z_0=-b_\alpha'$, with unspecified entries zero. The subgroup of the boundary relations is obtained by taking combinations with zero coefficient of $\mathcal L$.

At level $P_i$ and class $x$ let
\begin{equation}\label{eq:generaldegree:7}
z_i(x)=\frac{N_i^r B_x-B_{x-[P_i]}}{W_Q}.
\end{equation}
Define $\mathcal R_i$ at the given full parabolic modulus by pulling back
\begin{equation}\label{eq:generaldegree:8}
\sum_x\frac{b_i-z_i(x)}{m}\,D_{x,P_i}
                        \quad\text{from level }P_i .
\end{equation}
Pullback here is pullback of Weil cycles under the finite forgetful map, by the discrete valuation indices. In coordinates include just $h_i\ge1$, with coefficient $E_l(b_i-z_i(x))/m$, since the aligned prime has index one over level one at $P_i$. We show that \eqref{eq:generaldegree:7} is integral and congruent to $b_i\bmod m$, and that there are geometric lifts $\mathcal Z_i$ of $B_i$ with
\begin{equation}\label{eq:generaldegree:9}
b_i\mathcal Z_i=\mathcal R_i .
\end{equation}
It suffices to work at $P=P_i$ with $N=N_i,b=b_i$. The marked kernel has superlattice $Z=P^{-1}Y_P$. Take the derivative-one isogeny with that kernel and let $R_P$ be the product of its values on lifts of one representative of each constant line of the quotient. This has weight $-b$ and character $b\alpha_i$, giving a unit section of $b B_i$. Its $m$-th power is, up to a scalar, the inverse leading coefficient of the isogeny from $Z$ to $P^{-1}Y$. By transfer its $mW_Q$-th power has the orders of
\[
\Delta_{P^{-1}Y}/\Delta_Z^{N}.
\]
At alignment the two discriminant orders before the exponent $N$ are $B_{x-[P]}$ and $N^{r-1}B_x$ by \eqref{eq:generaldegree:3}, also valid with representatives changed by homothety. At the other cusp they are $N B_{x-[P]}$ and $B_{x-[P]}$. Thus the orders of $R_P$ in the divided frame convention are $-z_i(x)/m$ and zero. In particular the shift belongs to the term without $N^r$ with our label $x$.

Choose a rational section $v$ of $B_i$. On the aligned full branch the translations fixing its lower frame act trivially on the coefficient and have full ramification of order $N^{r-1}$. Its fine order is $N^{r-1}j$ for some integer $j$. A first-coordinate scalar $a\in\mathbb F_q^\times$ sends the reciprocal parameter to $a^{-1}$ times itself and fixes the lower data, while the coefficient transforms by $a$. Hence $-N^{r-1} j\equiv1\bmod m$, or $j\equiv-1\bmod m$. The order in the divided frame is $-1/m$ modulo integers. At the other cusp use a column supported in the last $r-1$ coordinates for the branch. The first quotient action of the inertia representatives is trivial, so the divided order there is integral. The function $v^b/R_P$ now has integral ordinary orders. At alignment they are $(bj+z_i(x))/m$, proving the asserted integrality and congruence. Add $(j+1)/w$ at the aligned cusp to the closure of the interior divisor of $v$. Subtracting the principal divisor of $v^b/R_P$ from $b$ times this corrected class gives the coefficient
\[
       b(j+1)/w-(bj+z_i(x))/w=(b-z_i(x))/w.
\]
At the other cusp add the integral order of $v$ itself, giving coefficient zero. This proves \eqref{eq:generaldegree:9} with the sign in \eqref{eq:generaldegree:8}. The convention agrees with the polynomial value $z_i=[f_i]_{q^r}$.

Over $H_A$ adjoin a generator $\mathcal Z_{i,H_A}$ restricting to $s_i B_i$, with relation
\begin{equation}\label{eq:generaldegree:10}
c_i\mathcal Z_{i,H_A}=\mathcal R_i.
\end{equation}
Indeed the geometric lift $s_i\mathcal Z_i$ differs from the closure of an arithmetic lift by a geometric boundary cycle, and this cycle is defined integrally over $H_A$. Use injectivity of base change on the class group of the proper model (\S\ref{parabolic}). Relations \eqref{eq:generaldegree:6} and \eqref{eq:generaldegree:10} are complete for the preimage of open torsion. By independence in \eqref{arithmetic} one can first eliminate every character coefficient in a relation using \eqref{eq:generaldegree:10}, then use the completeness of \eqref{eq:generaldegree:6}.

Define rational degrees
\begin{equation}\label{eq:generaldegree:11}
\theta_0=\frac{m I_{\mathfrak n}S_B}{W_Q},
  \qquad \theta_i=\frac{h_A I_{\mathfrak n}/I_{P_i}-\theta_0}{m}.
\end{equation}
These are the degrees of $\mathcal L,\mathcal Z_i$, respectively. The first follows by applying \eqref{eq:generaldegree:4} to $\Delta_Y$. For the second sum \eqref{eq:generaldegree:8} over classes and use $\sum_x z_i(x)=(N_i^r-1)S_B/W_Q$. A pullback multiplies degrees by $I_{\mathfrak n}/I_{P_i}$ by the DVR degree formula.

\begin{theorem}\label{result:generaldegree:1}
On the component over $H_A$ the image of $\Cl(X_0)_{\tor}$ under restriction is the finite abelian group
\begin{equation}\label{eq:generaldegree:12}
{
 O_0=\ker\left(
 C_G\oplus\bigoplus_i C_{c_i}
   \xrightarrow{\ (\theta_0,(s_i\theta_i)_i)\ }
                   \mathbb Q/\mathbb Z\right).}
\end{equation}
The identification in \eqref{eq:generaldegree:12} is by restriction. In particular if $D_{H_A}$ is the least common multiple of the reduced denominators of these entries, the order of $O_0$ is $G\prod_i c_i/D_{H_A}$. The invariant factors can be obtained by a single congruence. For $T=\operatorname{diag}(G,c_1,\ldots,c_t)$ and $v=D_{H_A}(\theta_0,(s_i\theta_i)_i)$, choose a column basis $J$ of $\{x\in\mathbb Z^{t+1}:v x=0\bmod D_{H_A}\}$. Take Smith factors of $J^{-1}T$. This gives the structure even at common divisors of all orders.
\end{theorem}

\begin{proof}
By \eqref{eq:generaldegree:3} and \eqref{eq:generaldegree:4}, the boundary image has rank one and its degrees fill $\mathbb Z$. The group presented by \eqref{eq:generaldegree:6} and \eqref{eq:generaldegree:10} is finite over it, so its torsion is exactly degree zero. Put $U=(\mathcal L,\mathcal Z_{1,H_A},\ldots,\mathcal Z_{t,H_A})$. For any integral representative $x$ in the kernel a distinguished torsion lift is
\begin{equation}\label{eq:generaldegree:13}
V(x)=\sum_j x_j U_j-
                    \left(x_0\theta_0+\sum_i x_i s_i\theta_i\right)D_* .
\end{equation}
Necessity is the same degree argument. Localization of Weil divisors is exact by closure of prime divisors using the same function field, so the kernel on torsion is $\mathcal B_0$.
\end{proof}

\needspace{4\baselineskip}
\subsection{The role of the base curve}\label{integerdegree}
\begin{proof}[Proof of Corollary~\ref{thD1}]
Write $P_C$ for the numerator of the zeta function of $C$, $g_C$ for its genus, and $h_A=dP_C(1)$. By the sum of the partial zeta values in Appendix~\ref{orbit} the degrees before multiplication by the arithmetic indices are
\begin{equation}\label{paradegree}
 \theta_0=\frac{I[d]_{q^{r-1}}P_C(q^{r-1})}{[r]_q},\qquad
 \theta_i=\frac{h_A I/I_i-\theta_0}{w}.
\end{equation}
Use the polynomials
\[
 D(X)=\frac{[e]_X}{[b]_X},\quad
 I(X)=\prod_i X^{f_i(a_i-1)(r-1)}[r]_{X^{f_i}},\quad
 F(X)=I(X)[d]_{X^{r-1}}P_C(X^{r-1}).
\]
At a nontrivial $r$th root of unity of order $j$, some $[r]_{X^{f_i}}$ vanishes unless $j\mid e$. If also $j\mid d$, the factor $[d]_{X^{r-1}}$ vanishes since $(j,r-1)=1$. Thus $F_1(X)=F(X)D(X)/[r]_X$ is integral by monic division. Now $F_1(q)=D\theta_0$ and $F_1(1)=h_A r^{t-1}D(1)$. In particular
\[
 u_0=\frac{D\theta_0-Dh_A r^{t-1}}w\in\mathbb Z,\qquad
 s_i\theta_i\equiv-s_i u_0/D\pmod{\mathbb Z}.
\]
The second assertion uses $I/I_i\equiv r^{t-1}\bmod w$. With $\delta_i=(d,f_i)$ one has $(e,\delta_i)=b$. Therefore $\gcd([e]_q,c_i)=[b]_q$ and $[e]_q\mid c_i s_i$ imply $D\mid s_i$. This proves integrality on every arithmetic local summand, including at divisors of $w$.

The same root calculation gives $J(X)=I(X)/[r/e]_{X^e}\in\mathbb Z[X]$. At every nontrivial $e$th root of unity, $I(X)=r^t$ and $[r/e]_{X^e}=r/e$, so
$J(X)\equiv er^{t-1}\bmod [e]_X$.
In $\mathbb Z/[e]_q$ we may replace $q^{r-1}$ by $q^{-1}$. The functional equation $P_C(1/q)=q^{-g_C}P_C(1)$ gives
\[
 [d]_{q^{r-1}}P_C(q^{r-1})
 \equiv q^{1-d-g_C}[d]_q h^+\pmod{[e]_q}.
\]
Cancelling $\gcd([d]_q,[e]_q)=[b]_q$ gives $\operatorname{den}(\theta_0)=\Lambda$ as asserted. This includes $e=1$ directly. Since $(e',b)=1$, $A_*\mid D$. Thus $\Lambda\mid A_*$ is equivalent to $D/A_*\mid e r^{t-1}h^+$ and the intersection is $\langle\operatorname{lcm}(A_*,\Lambda)L\rangle\oplus\mathcal D_\infty$. The two special cases follow from $D=1$ and $D=A_*$ respectively. For the polynomial parabolic level the order of $O_0$ is $\gcd([e]_q,er^{t-1})$.
\end{proof}

For fixed $q,r,d,e,h^+$ this criterion has a useful threshold. Put $n_\ell=v_\ell(D/A_*)-v_\ell(eh^+)$. A positive $n_\ell$ at $\ell\nmid r$ precludes inclusion for every $t$. Otherwise inclusion holds just when
\[
 t\ge1+\max_{\ell\mid r}\left\lceil\frac{\max(0,n_\ell)}{v_\ell(r)}\right\rceil .
\]
This is the valuation of the preceding divisibility. Additional primes of degree divisible by $e$ preserve $e$.

Under the hypotheses of Proposition~\ref{thM}, in particular $4\mid f$ and $5\nmid f$, the rank-four calculation on the line with $q=2$ and $d=2$ gives $D=G=5$, $A_*=1$ and $\Lambda=5$. If $5\nmid s_H$ and $\pi_H^*L$ lifted, pushforward would lift $s_H L$, hence $L$. If $5\mid s_H$ then $\pi_H^*L=0$ by section~\ref{mixed}. This completes Proposition~\ref{thM}.

On the smooth completion of $y^2+y=x^5+x$ over $\mathbb F_2$, the genus is two by the ramification at the pole. Counting over $\mathbb F_2$ and $\mathbb F_4$ gives $5,9$ points, and the functional equation gives
$P_C(T)=1+2T+4T^2+4T^3+4T^4$.
Newton's identities give $17$ points over $\mathbb F_{16}$, hence two places of degree four. Remove a quadratic point and choose either quartic prime. Since $h^+=15$, now $\Lambda=1$ and the full $C_5\oplus C_3$ lifts.

On $\mathbb P^1/\mathbb F_3$ remove a cubic point and use a sextic prime in rank six. Then $D=G=28$, $A_*=4$, $c_1=13$, $\Lambda=14$. Thus
\[
 \mathcal C_{6,0}=C_{28}\oplus C_{13},\quad
 \mathcal P_{6,0}\simeq C_7\oplus C_{13},\quad O_0\simeq C_2\oplus C_{13}.
\]
Their intersection is the local $C_{13}$. Each of the two subgroups contains a class outside the other.

\needspace{4\baselineskip}
\subsection{Orders of lifts and repeated primes}\label{liftorders}
Let $y\in O_H$ have order $m'$ and let $z$ be any torsion lift. Write $c'=m'z\in\mathcal B_H$ and use subscripts $\ell$ for primary parts. The least order of a lift is
\begin{equation}\label{least}
 m'\prod_{\ell\mid m'}\ell^{j_\ell},\qquad
 j_\ell=\min\{j\ge0:\ell^j c'_\ell\in\ell^j m'\mathcal B_H[\ell^\infty]\}.
\end{equation}
Indeed the orders are $m'$ times the orders of $c'+m'b'$ for $b'\in\mathcal B_H$. Choose the components of $b'$ independently, cancelling those away from $m'$. Appendix~\ref{examples} exhibits the increase from seven to forty-nine.

For polynomial levels $m_1\mid n$ with the same support, assume $H_{m_1}$ is the image of $H_n$. The finite map $\pi$ of compactifications has degree
\[
 a=\frac{J_r(n)|H_{m_1}|}{J_r(m_1)|H_n|}
   =\frac{|n/m_1|^r}{|\ker(H_n\to H_{m_1})|},
\]
a power of $p$. At each codimension-one valuation downstairs, $\sum_{D\mid D^\prime}e(D/D^\prime)f(D/D^\prime)=a$ with total residue degrees, by the discrete valuation calculation of \S\ref{components}. The boundary is the inverse image of the boundary, so restriction to the open commutes with both operations. Pullback is injective on the prime-to-$p$ parts by $\pi_*\pi^*=a$. The presentations identify the orders of $\mathcal P$ and $\mathcal C$ at the two levels. For $O$ one can also see equality directly: writing $\rho=|n/m_1|$, $I_n=\rho^{r-1}I_{m_1}$ and $s_{H_n}/s_{H_{m_1}}=\rho/|\ker(H_n\to H_{m_1})|$, the two degree rows differ by the unit $a$ on the prime-to-$p$ target, since $\rho^{r-1}\equiv1\bmod w$. The same weight and residue characters pull back. All three groups are prime to $p$, so these injections are isomorphisms. In rank two the separate localization sequence of Theorem~\ref{thC} gives $O_H=\mathcal P_{2,H}=\mathcal C_{2,H}$.

On the prime-to-$p$ part of $\mathcal A_{H_n}$ use the idempotent $a^{-1}\pi^*\pi_*$, interpreting the inverse modulo the exponent. Its kernel lies in the boundary since it is the identity on the restriction image. It preserves $\mathcal A_{H_n}^{\rm Cart}$ by the identified pullback on $\mathcal P$, and all the $p$-part lies in the boundary. Consequently for $\mathcal D=\mathcal A,\mathcal B,\mathcal A^{\rm Cart}$ one has
\[
 \mathcal D_{H_n}=\pi^*(\mathcal D_{H_{m_1}}[p'])\oplus
 \mathcal B_{H_n}[p^\infty]\oplus(\mathcal B_{H_n}\cap\ker\pi_*)[p'] .
\]
Here $[p']$ denotes the prime-to-$p$ subgroup. Projecting a lift cannot increase its order, and pullback preserves the prime-to-$p$ order. This proves equality of least orders. Projection and inclusion also transport sections in both directions. Passing to the radical compares any two levels with the same residue image.

\needspace{4\baselineskip}
\subsection{Line bundles on the compactification}\label{compactpic}
For polynomial markings use the periods of section~\ref{polyproducts}.
The translation argument applies at every prime because we cancel the translation order in $\mathbb Z$ before reduction.

Work over $\mathbb C_\infty$ with $|T|=q$, $\pi=1/T$, $\mathfrak o=k[[\pi]]$, $\mathbb T=\pi\mathfrak o$. Put $z_r=1$. Let the minimum norm of all polynomial combinations involving at least one of the first $r-1$ periods tend uniformly to infinity. In the level-one chart the image tends to the rank-one point. Indeed on any bounded disc the factors for those combinations in
\[
e_\Lambda(X)=X\prod_{0\ne v\in\Lambda}(1-X/v)
\]
tend uniformly to one in product, by the ultrametric bound. The remaining product is $e_A(X)$. Comparing coefficients successively in $e_\Lambda(TX)=\phi_T(e_\Lambda(X))$ gives convergence of the coefficients, with nonzero first coefficient at the limit. This argument works for Gauss norms as well. Since $X_1$ is finite over the proper base, the images upstairs eventually belong to any chosen union of disjoint analytic neighborhoods of the finite fiber. Indeed the complement is compact with image missing the limit point. A connected test domain then uses a single such neighborhood.

Let $l$ be prime and $\mathcal L\in\Pic(X_1)[l]$. Its restriction is trivial by \eqref{markedinput}, hence it has a Cartier representative $D$ supported on the boundary. Write $lD=\operatorname{div}(f)$. The unit on the marked open has the form
\begin{equation}\label{eq:compactpic:1}
f=\Delta_\phi^j\prod V_{c'}^{t_{c'}},\qquad W_q j+B\sum t_{c'}=0
\end{equation}
up to constants. At each point of the finite fiber choose a local rational equation $b$ for $D$. On a sufficiently small neighborhood $f/b^l$ is an invertible function differing from a nonzero constant by strictly less than its norm. The pullback of $b$ is an analytic unit on every test in the open in this neighborhood.

For a product as in \eqref{eq:compactpic:1}, $\mu_f$ denotes its distribution on projective row lines. A linear factor $v z$ contributes the point mass at $[v]$, and one takes signed sums in truncated exponential products, then the stable limit. Section~\ref{polyproducts} proves this rule and the counts used here. For $L_0>0$ consider the following two cells
\begin{equation}\label{eq:compactpic:2}
\begin{aligned}
 &[1:x:y],\qquad x\in V'=b'+\pi^u\mathfrak o^{r-2},\quad y\in T^{L_0}\mathbb T,\\
 &[a:1:x:y],\qquad a\in b'+\mathbb T,\quad x\in\mathbb T^{r-3},\quad
                                           y\in T^{L_0}\mathbb T .
 \end{aligned}
\end{equation}
Here $u\ge1$ is arbitrary in the first line, $b'\in F_\infty^{r-2}$ there and $b'\in A$ in the second. For the first cell take an adapted basis of row forms beginning with $(1,b',0)$, followed by the middle rows scaled by $\pi^{u-1}$ and the last row $T^{L_0}e_r$. For the second use $(b',1,0,\ldots,0)$, then $e_1$, the remaining middle rows and $T^{L_0}e_r$. Denote the values in either basis by $Z_i$. Fix $Z_r=T^{L_0}$ and the other $Z_i$ for $i>1$ of this norm with independent scaled reductions. Vary
\[
q^{L_0-1}<|Z_1|<q^{L_0}.
\]
All polynomial combinations involving at least one of the first $r-1$ periods have the required uniform lower bound as $L_0$ grows. The change of basis in the first $r-1$ coordinates is fixed and invertible, and the distinct fractional radius of $Z_1$ and the independent residues of the remaining block prevent cancellation. The annulus thus uses one local equation $b$ as in \S\ref{compactpic}.

The slope of $\log_q|f|$ against $\log_q|Z_1|$ is the mass of the cell. For each linear form it is one exactly when its first coefficient strictly dominates all others at the outer vertex, and zero otherwise. The coefficients are in $F_\infty$, so no change occurs in the open interval. Truncating the exponential proves the assertion for $f$ on any closed subannulus. By polynomial translations of the last row variable the mass is $q^{L_0}$ times the mass with $y\in\mathbb T$.

More is true of the slope of $b$. In the first test $Z_1\mapsto Z_1+v$ changes only $z_1$ by $v$, in the second only $z_2$. Every $v\in A$ of degree $<L_0$ gives an allowed shear in $\Gamma_1^{\rm ex}(n)$ and preserves the annulus. The unit $b$ is invariant. Its slope is a multiple of $q^{L_0}$. To see this, the monic product $P(Z)=\prod_{\deg v<L_0}(Z+v)$, including $v=0$, is the quotient by these translations. It is separable with nonzero constant derivative, by its distinct roots and additivity, or by translating one basis direction at a time. On the annulus $|P(Z)|=|Z|^{q^{L_0}}$, and the full inverse image of the corresponding annulus is the original annulus. The finite étale map is a torsor, so $b$ descends. The slope of an analytic unit on an annulus is integral by its Laurent series. Equivalently one may work on a smaller interval of a single dominating term. This proves the assertion.

It follows from $f=b^l$ times a unit of constant norm that the masses in \eqref{eq:compactpic:2} with $y\in\mathbb T$ are divisible by $l$, after cancellation of $q^{L_0}$ in $\mathbb Z$. In particular this conclusion holds for $l=p$.

Write $\mathfrak h$ for the weight-$s$ product of section~\ref{polyproducts}, with $\mathfrak h^w$ a constant times $\Delta_\phi$. If $l\ne p$, the first line of \eqref{eq:compactpic:2} gives zero modulo $l$ for every Fourier coefficient on $\mathbb T^{r-1}$ at frequencies $(v,0)$, including zero. The lower $\mathrm{GL}_{r-1}(A)$ moves every frequency to one of these since $r-1\ge2$. The counts in section~\ref{polyproducts} now give $l\mid t_{c'}$ for all $c'$ and $l\mid wj$. For $l=p$ the second line gives the same conclusion by \eqref{eq:polychardist:1} in \S\ref{polychardist}, evaluated at $h=0$ and at one representative of each nonzero residue orbit.

It remains to prove $l\mid j$ when $l\mid w$. On the period slice
\[
u=\mathfrak h^{wj/l}\prod V_{c'}^{t_{c'}/l}
\]
has weight zero and $u^l=f$ after a constant adjustment. Take the Gauss point with the first $r-1$ periods of radius $q^{L_0}$ and last coordinate $1$. It approaches the finite fiber as above. At this point $u/b$, scaled by a constant, has reduction whose $l$-th power is a nonzero constant. Its reduction is therefore itself a constant, since the residue constants are algebraically closed. Each $\operatorname{diag}(1,\ldots,1,\xi)$ with $\xi\in k^\times$ belongs to $\Gamma_1^{\rm ex}(n)$, fixes this Gauss point on the slice and acts trivially on $b$ and on constants. On $u$ it acts by $\xi^{-wj/l}$, by the determinant multiplier of $\mathfrak h$. Reducing forces that multiplier to be one for every $\xi$. Thus $l\mid j$ even at the primes dividing $w$. By \eqref{eq:compactpic:1} the divided exponents define a marked unit. Comparing divisors gives $D$ principal. This excludes all torsion on $X_1$.

Put $G_H=H/\Delta k^\times$. The quotient $X_1/G_H$ equals $X_H$ by normality and equality of the function fields. Each $a\in H$ fixes a point on $X_1$ over rank one. For the proof lift $\operatorname{diag}(a,a^{-1},1,\ldots,1)$ modulo $n$ in the upper left $(r-1)$-block to $\gamma'\in\mathrm{SL}_{r-1}(A)$. A change of this block on the periods induces the given marking change or its inverse. Join the standard norm on the first $r-1$ row coordinates to its transform by a bounded path of norms. For example pass through the maximum of the two norms by scaling one down to zero and up again, always taking the maximum. The associated Gauss seminorms vary continuously and equivariantly, as verified in Appendix~\ref{local}. Multiply these norms by $q^{L_0}$ and adjoin the independent last coordinate $1$. The minimum polynomial length grows uniformly. The endpoints in $X_1$ are translates, and the path lies in one member of a system of disjoint small neighborhoods of the finite fiber. Choose these neighborhoods equivariantly for the finite group, by intersecting translates. The point indexing that member must be fixed by $a$.

A torsion line on $X_H$ pulls back to a trivial line on $X_1$. The natural $G_H$-linearization in a global frame is a constant character by properness and integrality. At the fixed point just proved it is trivial for the specified element, since it comes from downstairs. Hence the frame is invariant and descends, by the invariant structure sheaf formula on the quotient. Thus $\Pic(X_{H,\mathbb C_\infty})$ is torsion-free. The same holds over $\bar K$ and $K$ by base change for sections on the proper model as in \S\ref{parabolic}.
For arbitrary $A$ at parabolic level, Appendix~\ref{compactlocal} proves torsion-freeness of the geometric Picard group by a rank-one degeneration and a two-period valuation. A line on a proper geometrically integral scheme which is trivial after scalar extension is trivial by base change for sections. This finishes Theorem~\ref{thD}.

\needspace{7\baselineskip}
\section{A cohomological realization}\label{cohomology}
\needspace{4\baselineskip}
\subsection{The finite group of characters}
In this section $A=k[T]$ and $r\ge3$. We explain the two actions entering Proposition~\ref{thE}. Use $\Omega$ only to identify the division products. The lattices in the construction will be finite free $\mathbb Z_\ell$-modules equipped with a continuous action of the absolute Galois group. Give $U$ the structure of a constant group and $\mu_{W_q}$ its usual action. In particular a frame change has a fixed label under Galois transport. Put
\[
 D_H=(\mu_{W_q}\times U)/\{(a,\Delta a):a\in k^\times\}.
\]
On $D_H$ the functions $\psi_i(z,u)=z^{Bt_i}\kappa_i(u)^{-1}$ are characters. Indeed $B\equiv1\bmod w$ and $\kappa_i(\Delta a)=a^{t_i}$. Their common kernel is $\Delta_H$. This construction uses the division-value relations before imposing the stabilizer conditions. In particular the labels entering the group are determined by the level even when no effective stabilizer occurs.

For a finite abelian group $D$ of order prime to $p$ write $D^\vee=\Hom(D,\bar k^\times)$, with the action $(\sigma f)(d)=\sigma(f(\sigma^{-1}d))$. Restriction of characters gives
\begin{equation}\label{dualgroup}
 D_H^\vee/\langle\psi_i\rangle \xrightarrow{\ \sim\ }\Delta_H^\vee .
\end{equation}
In fact, a character of a subgroup extends one cyclic step at a time by extracting a root in $\bar k^\times$. The annihilator of the common kernel is the image of the dual of the map $D_H\to\prod_i\mu_{W_q}$ with components $\psi_i$. This proves both assertions of exactness.

A character on the left is given by $z^x\eta(u)$ with the central condition. It is arithmetic before passage to the quotient exactly when $\eta$ takes values in $k^\times$. Each $\psi_i$ has this property. Thus the quotient of the arithmetic pairs injects into \eqref{dualgroup}, since if two representatives become equal their difference is already an integral combination of arithmetic relations. By \eqref{weilpres} this is precisely the map from $\mathcal C_{r,H}$. The further condition $\mathfrak d_H\mid x$ cuts out $O_H$. On the $\ell$-primary part we obtain the inclusion
\[
     O_H\otimes\mathbb Z_\ell\ \lhook\joinrel\longrightarrow\ \Hom(\Delta_H,(\mathbb Q_\ell/\mathbb Z_\ell)(1))^{G_K},
\]
using the identification of the torsion Tate twist with all $\ell$-power roots of unity. This argument uses the arithmetic representatives themselves, so it also specifies the subgroup to be retained upon restriction to a finite extension.

There is a useful direct description of the map. On the full frame cover divide the Hodge trivialization by the discriminant relation, so that the remaining first coordinate has order $W_q$. For a normalized additive coordinate and a change $u$ of the quotient labeling, a representative $c'$ on the orbit of annihilator $P_i$ is replaced by $\epsilon(u,c')\widetilde{uc'}$. The $t_i$ factors contribute the product of these constants to the power $-B$. The product is $\kappa_i(u)^{-1}$, by $B\equiv1\bmod w$, while the weight contributes $z^{Bt_i}$. This recovers $\psi_i$ and also shows that the pairing on $\Delta_H$ is independent of every chosen representative. In particular a principal boundary divisor, computed before taking the degree kernel, maps to the trivial character. For an integral triple of \eqref{eq:localdegree:2} of degree zero the resulting character simply has the value $z^x\eta(u)$. Thus the evaluation can be made either before or after choosing a torsion lift.

Consider, for example, the parabolic marking $H=R^\times$. Then $\kappa_i=\operatorname{Nm}_{k_i/k}\circ\operatorname{pr}_i$ and $t_i=b_i$. For a first coordinate $z$ to occur one must have $z^{Bw b_i}=1$ for all $i$. Since $(B,W_q)=1$, this is equivalent to $z\in\mu_E$. Conversely the independent surjectivity of the norms supplies all these first coordinates. There is consequently an exact sequence of finite Galois modules
\[
 1\longrightarrow\prod_i\ker\bigl(\operatorname{Nm}_{k_i/k}:k_i^\times\longrightarrow k^\times\bigr)
 \longrightarrow\Delta_H\longrightarrow\mu_E/\mu_w\longrightarrow1 .
\]
The last map sends the class of $(z,u)$ to the class of $z$. For the kernel, multiplying by a unique diagonal scalar makes the first coordinate one. Under this projection the character of $L$ is $\xi\mapsto\xi^w$. Its order on the quotient is $[e]_q$, in agreement with \eqref{geoanswer} at $d=1$. The subgroup selected by the degree condition consists of its multiples by $\Lambda$ of Corollary~\ref{thD1}. In this case one may use the effective group of scalars of degree dividing $e$. The full group $\Delta_H$ retains in addition the independent contributions of the marking.

\needspace{4\baselineskip}
\subsection{Normalized cochains and restriction}
\begin{proof}[Proof of Proposition~\ref{thE}]
Let $\Delta=\Delta_H$ and write $R_\ell=\mathbb Z_\ell$, $V_\ell=\mathbb Q_\ell$, $D_\ell=V_\ell/R_\ell$. Give these modules with twist one the trivial internal $\Delta$-action. A normalized cochain vanishes when any argument is the identity. The external action is
\[
 (\sigma u)(g_1,\ldots,g_j)=
  \sigma\bigl(u(\sigma^{-1}g_1,\ldots,\sigma^{-1}g_j)\bigr).
\]
With $d$ the inhomogeneous differential, there is a short exact sequence of continuous Galois modules
\begin{equation}\label{cochainseq}
\begin{split}
 0\longrightarrow C^1_{\rm norm}(\Delta,R_\ell(1))
 &\xrightarrow{d} Z^2_{\rm norm}(\Delta,R_\ell(1))\\
 &\longrightarrow\Hom(\Delta,D_\ell(1))\longrightarrow0 .
\end{split}
\end{equation}
For an integral two-cocycle $b$ define
$u(g)=|\Delta|^{-1}\sum_{h\in\Delta} b(g,h)$.
Summing the cocycle equation in the last variable gives $du=b$. The rational primitive is unique since a finite group has no nonzero homomorphism to $V_\ell(1)$. Reducing $u$ modulo the lattice therefore gives the last map, whose kernel is the image of $d$. Conversely lift the values of a character to a normalized rational one-cochain. Its differential is integral and maps to that character. The same uniqueness proves injectivity on the left and equivariance of the construction. The two lattices carry their $\ell$-adic topologies, and the last group is finite.

After any finite extension $K'/K$ choose a further finite constant extension fixing all arguments in $\Delta$. Over that extension the rational one-cochains are a sum of copies of $V_\ell(1)$. An arithmetic Frobenius on the constants acts by a positive power of $q$, so there is no nonzero fixed vector. The unique rational primitive gives the same conclusion for the middle lattice in \eqref{cochainseq}, first over the further extension and therefore over $K'$. The connecting map is injective. Explicitly, if $b$ lifts an invariant character, the cocycle at $\sigma$ is the unique integral one-cochain with differential $\sigma b-b$. Its continuity follows because $d$ is an isomorphism of the compact first lattice onto its closed image. A change of lift adds a coboundary. Restricting to the arithmetic subgroup constructed above gives the asserted injection, compatible with further restriction.

We can specify the image and its order inside the cohomology of the first lattice. Set $N=C^1_{\rm norm}(\Delta,R_\ell(1))$ and $N_\mathbb Q=N\otimes_{\mathbb Z_\ell}\mathbb Q_\ell$. The isomorphism
\begin{equation}\label{torsioncochains}
 (N_\mathbb Q/N)^{G_{K'}}\xrightarrow{\ \sim\ }
      H^1(G_{K'},N)_{\tor}
\end{equation}
is given by $u\bmod N\mapsto(\sigma\mapsto\sigma u-u)$. Indeed a class killed by a power of $\ell$ has a representative that becomes a coboundary after division by this power in the rational lattice. Conversely a single rational cochain has bounded denominator and consequently determines a torsion class whenever its residue is fixed. The vanishing of the rational fixed space proves injectivity. For a character the same lift $u$ gives $b=du$ in \eqref{cochainseq}, so the two formulas for the connecting class agree, including their sign.

Let the exact constant field of $K'$ have order $q^h$. Partition $\Delta-\{1\}$ into orbits of the $q^h$-Frobenius on the arguments. An invariant normalized function is given by one value at a representative of each orbit, with its successive values obtained by raising to $q^h$. An orbit of length $j$ therefore contributes
\[
                 \mu_{q^{hj}-1}[\ell^\infty]
\]
to \eqref{torsioncochains}. In these coordinates Proposition~\ref{thE} picks out the functions given by evaluating the arithmetic pairs from \eqref{weilpres} satisfying $\mathfrak d_H\mid x$. In particular the order of the image of a class is the least common multiple of the orders of its evaluations. Passing to a finite extension divides each orbit into smaller ones and retains all the values, which also proves preservation of the order directly.
\end{proof}

\needspace{4\baselineskip}
\begin{example}[A marking with trivial effective interior stabilizers]
Take $q=r=3$, two distinct quadratic primes and
\[
 H=\{(u,\epsilon u):u\in\mathbb F_9^\times,\ \epsilon\in\mathbb F_3^\times\}.
\]
This marking has order sixteen. Both projections are surjective, and $t_i=[H_i:k^\times]=4$ for $i=1,2$. Since $e=1$, the only stabilizers are constant. The simultaneous square quotient has order two, with the character $(0,\epsilon)$ generating $\mathcal P_{3,H}=O_H=C_2$. The element $(1,(1,-1))$ belongs to $\Delta_H$ and its value under this character is $-1$. Here $W_q=26$, $B=3^8$, and the two equations for the kernel both read
\[
                     z^{4B}=u^4.
\]
The left side has order dividing thirteen and the right side has order dividing two. Thus $z=\pm1$ and $u\in\mu_4$. Normalizing $z$ to one identifies $\Delta_H$ with the constant group $\mu_4(\mathbb F_9)\times\{1,-1\}$, in which the factor $\mu_4(\mathbb F_9)$ is a group of labels. At $\ell=2$ over $K$ the seven nonidentity arguments therefore give seven copies of $\mu_2$ in \eqref{torsioncochains}. The image generator has value $-1$ precisely at the four arguments with $\epsilon=-1$. Its order remains two over every finite extension of $K$. This describes a Galois class detected entirely by a change of marking on a quotient with trivial effective interior stabilizers.
\end{example}

\appendix
\needspace{7\baselineskip}
\section{Integral orbit products and principal relations}\label{orbit}
In this appendix $s=[r]_Q$, $W_Q=Q^r-1$, $M=wW_Q$, $m=w$, $u=(Q-1)/w$. Write $R_{\mathfrak n}=A/\mathfrak n$, $N=|\mathfrak n|$, $\mathcal C=\Pic(A)$ and $\kappa=[\Omega_C^1]$. For each class $\alpha$ choose an integral ideal $m_\alpha$ coprime to $\mathfrak n$ with $m_0=A$, $b_\alpha=\deg m_\alpha$, and set $Z_{\alpha j}=m_\alpha^{-1}Y_j$. A weighted unit is a homogeneous analytic unit on the cone invariant under the indicated group, taken modulo constants. We denote their group by $\widetilde{\mathcal U}_\Gamma$, its weight-zero subgroup by $\mathcal U_\Gamma$.
\needspace{4\baselineskip}
\subsection{Analytic units and transport}\label{transport}
\begin{lemma}\label{result:transport:1}
On each component $\mathcal U_\Gamma$ identifies with the rational functions with divisor on $\Sigma_\Gamma$, modulo constants. In particular the divisor map on this group is injective.

\end{lemma}
\begin{proof}
Work first at a fine principal level contained in $\Gamma$, shrinking it if necessary. At every rational hyperplane move to the corresponding cusp coordinates by a rational basis change. The appropriate translation subgroup and its reciprocal exponential are those of that cusp. By \cite[Thm.~4.16, Prop.~5.4]{BBP}, or \cite[\S7.18]{G7}, an invariant analytic unit has a Laurent expansion on a punctured tube, with coefficients analytic on the connected lower-rank space. The same holds for its inverse. At a lower-rank point avoiding the zero sets of all nonidentically zero coefficients, the Laurent series is an invertible function on a punctured disc. Such a point exists by the identity principle and the Baire theorem on a small complete closed polydisc. In rank two the base is a point.

On each circle of radius in $|\mathbb C_\infty^\times|$ a unique term has maximal norm. Normalize the series and its inverse by their Gauss norms, use multiplicativity of the norm, and reduce to the units of a Laurent polynomial ring over a field. On a compact interval of radii strictly in the disc only finitely many terms can dominate. A change of dominant exponent forces a tie at a radius in $|\mathbb C_\infty^\times|$, since that group is divisible. The same exponent therefore dominates down to zero. Any nonzero coefficient at a lower exponent would contradict this at small radius. Our choice of point proves a finite lower bound for the coefficient functions. There are finitely many cusp representatives (\cite[Prop.~1.9]{G7}), and this argument uses no transitivity of $\Gamma_Y$ on all hyperplanes.

A sufficiently large power of $\Delta_Y$ clears those poles at every cusp, by \cite[Props.~16.3--16.4]{BBP} and the cusp expansion criterion. Its product with the unit and the clearing power itself are two holomorphic forms of the same weight. By \cite[Lemma~10.7, Thm.~10.9]{BBP} they give algebraic sections on the chosen component, whose ratio is rational. Finite quotient descent is by the fixed field, in any characteristic. The quotient and its inverse have no divisor on the interior, and conversely such rational functions lift to analytic units by normality. A rational function with zero divisor on a normal projective integral variety is constant.
\end{proof}

Put $f_c=\prod_{\alpha,j}\Delta_{Z_{\alpha j}}^{c_{\alpha j}}$ for integral exponents of arbitrary sum.
\begin{lemma}\label{result:transport:2}
For $\sum c_{\alpha j}=0$ the functions $f_c$ in the flag convention \eqref{eq:components:2} are restrictions of a single rational function over $K$. More generally, fix a proper nonzero full level, the abstract flag and the division labels. For integers $k\ge1$ and $a$, let $F$ be a rational section of weight $ka$ on the universal full marking over $K$, invertible on the interior, for example a product of flag discriminants and twisted division reciprocals. If $u^k=F$ up to a constant for an invariant homogeneous unit $u$ of weight $a$ on one principal component, then this equation has a root of weight $a$ on every principal component over $\bar K$ with the same labels. The initial root may be analytic over $\mathbb C_\infty$.

\end{lemma}
\begin{proof}
On a sufficiently deep full level use the universal Drinfeld module and a local coordinate on its line. Take $a_0\in\mathfrak n-\{0\}$. For each $j$, the lattice $a_0^{-1}Y_j$ contains $Y$. The corresponding subgroup of the $a_0$-torsion is labeled by $a_0^{-1}Y_j/Y$, that is by rows of $Y/a_0Y$ satisfying the hyperplane condition modulo $j$. This condition is preserved by the full adelic parabolic, including changes of labeling with nonconstant finite determinant. Quotient using the derivative-one isogeny in \S\ref{weights}. Then quotient by the $m_\alpha$-torsion of the resulting module. The final lattice in the original analytic coordinate is $a_0^{-1}m_\alpha^{-1}Y_j$. Galois invariance defines the kernel products over the given function field.

More explicitly the quotient polynomial is additive by induction on the dimension of the finite $\mathbb F_q$-kernel, adjoining one line at a time. Composing it with the action polynomials gives translation-invariant polynomials in the argument, hence polynomials in the quotient isogeny. This follows from division by its leading term and the distinct translations on the generic fiber. It defines the quotient Drinfeld module over the same field. Each construction commutes with coordinate scaling. Computing the canonical discriminant using \eqref{isog} with the two fixed sign-one elements of \S\ref{weights}, and multiplying by $a_0^{-W_Q}$, gives $\Delta_{Z_{\alpha j}}$ in the chosen trivialization. The product of total weight zero is coordinate independent. \cite[(8.8)--(8.10)]{BBP} identifies the same label operations on every component. Thus the function descends over $K$, including its normalization. The argument at level one uses $a_0=1$. For a twist by $m_\alpha^{-1}$ prime to the level, the derivative-one quotient by $m_\alpha$-torsion carries the full marking isomorphically to the new level torsion. Its labeled reciprocals are thus rational sections of weight one on the same scheme.

Choose the reciprocal $E_v$ of any nonzero division label. Both $u/E_v^a$ and its inverse descend analytically to the full component, so Lemma~\ref{result:transport:1} makes this quotient algebraic. After rescaling over $\mathbb C_\infty$ the equation is
\[
                 (u/E_v^a)^k=F/E_v^{ka}.
\]
The right side is a single rational function of the universal marking. A rational root over $\mathbb C_\infty$ already exists over $\bar K$. On an affine open over $\bar K$ choose a finite-dimensional span of coordinate monomials containing the numerator and denominator after scalar extension. Use a $\bar K$-basis of this span and normalize one nonzero denominator coordinate to one. After clearing denominators, comparison in a basis of the span of the resulting products gives polynomial equations over $\bar K$. Specialize by the Nullstellensatz. This argument includes inseparable powers. Transport the resulting equation by the transitive Galois action of \S\ref{components}. Every interior valuation of the transported quotient is zero by the power equation, so normality gives a unit there. Multiplication by the transported frame $E_v^a$ recovers a root of weight $a$. For an invariant function of weight zero one can apply the same argument directly without a frame. At level one a proper full refinement suffices for the divisibility tests.
\end{proof}

\needspace{4\baselineskip}
\subsection{Boundary primes and residue degrees}\label{appendboundary}
For a level change group $J\subseteq\GL_r(R_{\mathfrak n})$ write $\mathscr J=J\cap G^\#_{\mathfrak n}$ for the subgroup preserving the chosen full component. We include constant scalars in $J$ when passing to the effective quotient. Denote the set of boundary primes of the resulting quotient by $\Sigma_\Gamma$.
In this section $\mathfrak n\ne A$. A rational hyperplane of the row space is the kernel of a nonzero column functional. Scale the image of $Y$ to a fixed representative $a$ of its ideal class, chosen prime to $\mathfrak n$. The surjection $Y\to a$ splits. Its kernel has determinant $\det Y/a$, so two surjections onto $a$ differ by an automorphism of $Y$ by Steinitz classification. The residual choice of scaling is $\mathbb F_q^\times$. At the principal level the labels of the boundary primes are
\begin{equation}\label{eq:appendboundary:1}
\mathscr S=\{([a],c):[a]\in\mathcal C,\quad
           c\in R_{\mathfrak n}^{\,r}\ \text{primitive column}/\mathbb F_q^\times\}.
\end{equation}
Here $c$ is reduction of the map to $a/\mathfrak n a=R_{\mathfrak n}$, using the local identifications at the level primes. A primitive column has entries generating the ring. Every one occurs by \eqref{eq:components:3}. If two reductions are identical after constant scaling, an automorphism relating the maps can be corrected by an automorphism fixing the map exactly. In split coordinates the correction lifts an arbitrary upper row and the lower block with determinant in $\mathbb F_q^\times$ by Hom reduction and \eqref{eq:components:3}. This proves the orbit assertion. The full-level charts and the orbit description of \cite[Prop.~1.9, Thms.~4.8, 7.16]{G7} identify these orbits with the codimension-one strata of the Eisenstein compactification.

To apply this parametrization and the transverse coordinates to the normal model in Lemma~\ref{result:transport:1}, we compare the two compactifications. At any nontrivial principal level the dual Lie line $\mathscr L_{\rm Hdg}$ of the extended generalized Drinfeld module on the component of the Satake compactification in \cite{BBP} is ample (\cite[\S10]{BBP}, \cite[Thm.~5.3]{Pink}). Its section algebra contains Gekeler's graded Eisenstein ring. Indeed the coefficients of the action polynomials are the sections of weights $q^i-1$ generating the level-one ring by \cite[(2.1.4)]{G7}. Under \cite[(8.8)--(8.10)]{BBP} these coefficients agree on the interior, and therefore agree as sections wherever extended. The remaining generators are the weight-one reciprocals of nonzero labeled division values by \cite[(2.6.3), (2.8.1)]{G7}, which are sections by \cite[Thm.~13.16, Lemma~10.7]{BBP}. The two descriptions use the same lattice coordinate, with a common change of trivialization allowed in each weight.

These homogeneous coordinates have no common zero. At each geometric point the generalized module has positive rank, so for any fixed nonconstant $a\in A$ some positive-weight coefficient of its action is nonzero. Passing to a sufficiently divisible Veronese therefore gives a morphism to Gekeler's projective model pulling back its very ample sheaf to a positive power of $\mathscr L_{\rm Hdg}$. The morphism is finite, since it is proper and an ample line cannot be trivial on a positive-dimensional projective fiber. It is dominant by the density in \cite[Thm.~4.8]{G7} and birational on the interior. For the latter assertion, trivialize the line by a single nonzero torsion value. Ratios of the weight-one coordinates recover every labeled torsion point in this coordinate and ratios with the appropriate powers of the chosen weight-one coordinate recover the action of every generator of $A$. These data recover the fine moduli point over the target function field itself, giving a rational inverse and ruling out any purely inseparable degree. Hence the normal component of the Satake compactification in \cite{BBP} is the normalization, compatibly with the group action by agreement on the dense interior. Equivalently compare \cite[Thm.~5.4(iii)--(v), Rem.~7.19]{G7} with \cite[Lemma~10.7]{BBP}.

By \cite[Cor.~7.17]{G7} the Eisenstein model is already smooth at the open codimension-one strata. Normalization introduces no additional branch there. Intermediate levels are finite quotients, as in \cite[(4.7), Prop.~4.8]{Pink}, so their primes are the $\mathscr J$-orbits in \eqref{eq:appendboundary:1}.

Use the effective group $G_{\rm eff}=G^\#_{\mathfrak n}/\mathbb F_q^\times I_r$ and write $\overline{\mathscr J}$ for the image of $\mathscr J$. The scalar kernel of the projective action on the full interior is exactly the indicated one. For example, choose a point not fixed projectively by any nonscalar rational matrix, possible by Baire on a polydisc. An element acting trivially on the quotient differs from a principal element by a rational scalar preserving $Y$, hence by a constant.

Let $D_c$ and $I_c$ denote the decomposition and inertia groups over level one. Then
\begin{equation}\label{eq:appendboundary:2}
\begin{aligned}
 D_c&=\{g\in G_{\rm eff}:g c\in\mathbb F_q^\times c\},\\
 I_c&=\{I_r+c z:\ z\text{ a row over }R_{\mathfrak n},\
                              1+zc\in\mathbb F_q^\times\}
                              \quad\text{in }G_{\rm eff},\\
 |I_c|&= w N^{r-1}.
 \end{aligned}
\end{equation}
For $c=e_1$ one may represent $D_c$ by a matrix with upper-left entry one, arbitrary upper row after that entry and lower block in $G^\#_{\mathfrak n,r-1}$. Its action on the lower-rank boundary is through that lower block. The projective kernel there is the constant scalar subgroup by the same generic-point argument. In rank one the lower group already consists of constants. Normalizing this block to the identity gives exactly the second formula. Conjugation gives the expression for any $c$, and these representatives of inertia are unique.

In coordinates $Y=a\oplus Y'$ adapted to the hyperplane, write $z=(z_1,z')$. The translation parameter at full level, the unipotent parameter at level one, and the coarse parameter at a generic level-one point are respectively
\[
t_{\mathfrak n}=e_{\mathfrak n a^{-1}Y'z'}(z_1)^{-1},\qquad
 t_1=e_{a^{-1}Y'z'}(z_1)^{-1},\qquad t_1^{w}.
\]
These are the charts of \cite[(7.15.2), Thms.~7.11, 7.16]{G7}. For nested translation lattices the reciprocal exponential of the larger has order the index in the parameter of the smaller, by the normalized isogeny of \S\ref{weights}. Here the index is $N^{r-1}$, as also in \cite[(10.1.4)]{G7}. The exponent $r-1$ here is the rank of the translation lattice. The lower block modulo scalars acts generically freely, so it adds no transverse power. Thus the ramification index is $|I_c|$.

For a finite Galois cover of normal varieties the DVR degree formula is $|D|=e f$, with $f$ the \emph{total} residue-field degree. It follows by taking the rank of the integral closure over the DVR and reducing at its maximal ideal. The action of $D/I$ on the residue field gives $f\ge|D/I|$, here equality. In particular the residue extension is separable. Separability passes to all intermediate residue extensions. To check the inertia equality there, lift any element fixed by the intermediate decomposition group to simultaneous conjugate residues in the semilocal integral closure by the Chinese remainder theorem. The orbit polynomial over the intermediate group reduces to a power of a single linear factor at the chosen prime. The fixed element is therefore purely inseparable over the lower residue field and hence belongs to it. The fixed-field theorem and the DVR degree formula prove
\begin{equation}\label{eq:appendboundary:3}
\begin{array}{ll}
 e_c^{\rm up}=|I_c\cap\overline{\mathscr J}|,&
 f_c^{\rm up}=|D_c\cap\overline{\mathscr J}|/e_c^{\rm up},\\
 e_c^{\rm down}=|I_c|/e_c^{\rm up},&
 f_c^{\rm down}=[D_c:D_c\cap\overline{\mathscr J}]/e_c^{\rm down}.
 \end{array}
\end{equation}
Here ``up'' means full level over the intermediate one and ``down'' the intermediate level over level one. In particular an order of an invariant function in the full-level parameter is divided by $e_c^{\rm up}$, with no residue-degree factor in that order.

Write $c=(x,y)^t$ with lower block $y$ of length $r-1$. Its height $l=\prod_i P_i^{h_i}$ is defined by the ideal generated by the entries of $y$ modulo $\mathfrak n$. Set
\begin{equation}\label{eq:appendboundary:4}
m(l)=(l,\mathfrak n/l),\qquad
 \eta_l=\begin{cases}1&m(l)=A,\\ w&m(l)\ne A,\end{cases}
 \qquad V_l=\prod_i N_i^{\max(a_i-2h_i,0)} .
\end{equation}
Use $\varphi(I)=|(A/I)^\times|$ with $\varphi(A)=1$. The number of geometric primes at a fixed $([a],l)$ is
\begin{equation}\label{eq:appendboundary:5}
b_l=\begin{cases}
             1&r\ge3,\\
             \varphi(m(l))/\eta_l&r=2 .
             \end{cases}
\end{equation}
For $r\ge3$ work locally with determinant one. An $\mathrm{SL}_{r-1}$-block sends the primitive part of a nonzero $y$ to the first coordinate of the lower block, allowing a lift from a shorter quotient. For $h_i=0$ an upper shear adjusts $x$. For $h_i>0$, $x$ is a unit and scaling it to one can be compensated on an unused coordinate of $y$. This also works for $y=0$. Combine the operations with \eqref{eq:components:3}.

For $r=2$ denote a local uniformizer by $\varpi_i$. At $0<h_i<a_i$ the label is
\begin{equation}\label{eq:appendboundary:6}
x(y/\varpi_i^{h_i})\bmod P_i^{\min(h_i,a_i-h_i)}.
\end{equation}
Upper triangular action multiplies it by the determinant. The shear drops out because $y^2/\varpi_i^{h_i}$ is divisible by $P_i^{h_i}$. At fixed determinant one it is complete. Indeed one can prescribe the bottom scaling $d'$ modulo $P_i^{a_i-h_i}$ to carry $y$ to the required lower entry. The top scaling $(d')^{-1}$ must carry $x$ to the required top entry modulo $P_i^{h_i}$, after which a shear suffices. Compatibility of these two congruences is exactly equality in \eqref{eq:appendboundary:6}. At the endpoints there is only one orbit. Globally one divides by a \emph{single} $\mathbb F_q^\times$, since the determinant is a common constant and scalar rescaling of the column contributes only a square of a constant. Thus the fiber is $(A/m(l))^\times/\mathbb F_q^\times$ for $m(l)\ne A$. Its identification depends on the local generators, its size does not.

\begin{theorem}\label{result:appendboundary:1}
For each such geometric boundary prime the ramification and residue degrees over level one are
\begin{equation}\label{eq:appendboundary:7}
{\displaystyle e_l=\eta_l V_l,\qquad
 f_l=\frac{\prod_i C_i(h_i)}{b_l e_l},}
\end{equation}
where with $v=N_i,\ e=a_i,\ j_0=h_i$ the factors are
\begin{equation}\label{eq:appendboundary:8}
C_i(j_0)=
 \begin{cases}
 v^{1+(e-1)(r-1)}(v^{r-1}-1)/(v-1),& j_0=0,\\
 v^{(e-j_0-1)(r-1)}(v^{r-1}-1),&0<j_0<e,\\
 1,&j_0=e .
 \end{cases}
\end{equation}
In particular $f_l=1$ for $r=2$, $f_{\mathfrak n}=1$ for every rank, and $f_1>1$ for $r\ge3$ and nontrivial level.
\end{theorem}

\begin{proof}
For $z=(z_1,z')$ in \eqref{eq:appendboundary:2} the conditions at a place are $yz_1=0$ and $xz_1+z'y=\lambda-1$ with $\lambda\in\mathbb F_q^\times$ common to all places. For $j_0=0$ one has $z_1=0$ and exactly $v^{e(r-2)}$ choices for $z'$ at fixed $\lambda$. For $j_0=e$ all $v^{e(r-1)}$ choices of $z'$ work with $z_1$ then determined. For $0<j_0<e$, $x$ is a unit and $z_1$ must be in $P^{e-j_0}$. Hence $\lambda=1$. The single condition $z'y\in P^{e-j_0}$ leaves the fraction $v^{-\max(e-2j_0,0)}$ of the $z'$. So the inertia intersection has size $w N^{r-1}/(\eta_l V_l)$, giving $e_l$.

The set of primitive columns at height $l$, before dividing by constants, has size $\varphi(\mathfrak n)\prod_i C_i(h_i)$. Count first entries freely when $j_0=0$, as units otherwise, and count lower blocks $y$ of exact valuation $j_0$. The $b_l$ orbits have equal size since the full parabolic normalizes the geometric one and acts transitively on the labels \eqref{eq:appendboundary:6}. The product $ef$ for such an orbit is its fraction of the full cusp fiber times the covering degree
\[
\mathcal I=[\Gamma_Y:\Gamma_0]
       =\prod_i N_i^{(a_i-1)(r-1)}
                    \frac{N_i^r-1}{N_i-1}.
\]
This follows directly by orbit-stabilizer in \eqref{eq:appendboundary:3}, since $\mathcal I$ is the number of projective columns over the level ring. Division gives \eqref{eq:appendboundary:7}. In rank two the partial local factor is $(v-1)v^{e-j_0-1}$, which is the local totient of $m(l)$ times $v^{\max(e-2j_0,0)}$. This proves the remaining assertions and
$\sum_{l\mid\mathfrak n} b_l e_l f_l=\mathcal I$.
\end{proof}

\needspace{4\baselineskip}
\subsection{The order matrix}\label{ordermatrix}
For $x\in\mathcal C$ write
\begin{equation}\label{eq:ordermatrix:1}
Z_x(T)=\sum_{[I]=x,\ I\subset A,\ I\ne0}T^{\deg I},\qquad
                         B_x=-W_Q Z_{-x}(q^{r-1}).
\end{equation}
The evaluation uses the rational continuation. A finite computation is to count effective divisors on $C$ in the class and degree and subtract those containing $\infty$. In a compatible degree $m$, the lift of the class to degree $m$ is unique, and its number of effective divisors is $(q^{h^0}-1)/w$. For $m-d>2g_C-2$ this subtraction gives the difference of $(q^{m+1-g_C}-1)/w$ and $(q^{m-d+1-g_C}-1)/w$. The tail has common ratio $q^d T^d$ in the series. These formulas also account for the constant field in \eqref{eq:components:1}.

At level one the order of the weight $W_Q$ form $\Delta_Y$ over $[a]$ is $B_{[a]}$. Indeed apply \cite[Cor.~10.4]{G7} to a principal ideal $(b)$ and divide the order by $(q^{r\deg b}-1)/W_Q$ using \eqref{isog}. It is strictly positive. Orders here are taken in the specified transverse trivialization. The order of a quotient of equal weight is the ordinary Weil order. The integers $B_x$ and their translates have nonsingular convolution matrix since all its character values are $-W_Q$ times $L_A(\chi,1-r)$ up to inversion of $\chi$. The nonvanishing is \cite[Thm.~10.7]{G7} and its proof, or follows from the Euler product identity of \S\ref{separate} and the Weil theorem. In particular $\sum_x B_x>0$.

Let a functional at a cusp map $Y$ to $a$ with kernel $Y'$. Let $Z$ be a second lattice with image $a_Z=a J$, kernel $Z'$ and relative index $b=[Y:Z]$, understood as $[Y:P]/[Z:P]$ for a common sublattice $P$. In the principal parameter at a sufficiently deep level $\mathfrak m$ its order is
\begin{equation}\label{eq:ordermatrix:2}
w|\mathfrak m|^{r-1}\,\frac{|J|^r}{b}\, B_{[aJ]} .
\end{equation}
This holds for a common fine level making the translation inclusions below valid. The functions $Z$ used at level $\mathfrak n$ in \eqref{isog} have this property already at $\mathfrak n$.

To prove the formula split the projection for $Z$ as well. In a common rational coordinate system the first variable in its exponential is $z_1+\lambda z'$, with a fixed linear shift, and the translation lattice is $a_Z^{-1}Z'z'$. The lattice $\mathfrak m a^{-1}Y'z'$ is inside it when $\mathfrak mY\subset Z\subset Y$, and at a sufficiently deep level for any $Z$. Simultaneous ideal scaling of $Z$ leaves $a_Z^{-1}Z'$ unchanged. The shift changes the exponential by an additive constant along this transverse variable, which does not change the leading power. The index is
\[
[a_Z^{-1}Z':\mathfrak m a^{-1}Y']
    =|\mathfrak m|^{r-1}|J|^{r-1}/[Y':Z']
    =|\mathfrak m|^{r-1}|J|^r/b .
\]
The power $w$ comes from the level-one coarse chart. These computations use only quotient and kernel modules and the finite isogeny, so require no principal ideal generator or simultaneous splitting of the two lattices.

At the flag \eqref{eq:components:2} and a height $l$, projection of $Y_j$ has image $a(j,l)$. This is checked locally from the entries $x,y$ of the column. For $h_i>0$, $x$ is a unit and the valuation is $\min(v_{P_i}(j),h_i)$. At $h_i=0$ the entries of $y$ already generate the unit ideal. For $Z_{\alpha j}$ the index is $|j|/|m_\alpha|^r$, and $J=(j,l)/m_\alpha$. It follows from \eqref{eq:appendboundary:3}, \eqref{eq:ordermatrix:2} that the order matrix with one row per $([a],l)$ is
\begin{equation}\label{eq:ordermatrix:3}
{\displaystyle
 \mathsf B_{([a],l),(\alpha,j)}
       = e_l\,\frac{|(j,l)|^r}{|j|}\,
         B_{[a]+[(j,l)]-\alpha}.}
\end{equation}
Each such row is repeated $b_l$ times on the geometric boundary. The entries are integral. Indeed $e_l$ contains the full $p$-power needed in the denominator since $r\ge2$ and $j\mid\mathfrak n$. Specifically $v_{P_i}(j)-r\min(v_{P_i}(j),h_i)\le(a_i-2h_i)_+$.

Let $\mathcal U_{\Gamma_0}$ denote the group of modular units modulo constants. Write $\mathcal D$ for the subgroup of ratios of equal-weight discriminants from all $Z_{\alpha j}$, and $\mathcal D_{\rm flag}$ for that obtained by fixing $\alpha=0$. Superscript $\mathrm{sat}$ denotes saturation in $\mathcal U_{\Gamma_0}$.
\begin{theorem}\label{result:ordermatrix:1}
The matrix \eqref{eq:ordermatrix:3} is nonsingular. On the full level-one boundary the degree row is the all-ones row up to a common positive factor. At an arbitrary intermediate level, let $f_\sigma=f^{\rm down}_c$ for its prime $\sigma$. Every unit divisor $z$ satisfies
\begin{equation}\label{eq:ordermatrix:4}
\partial z=\sum_{\sigma\in\Sigma_\Gamma}f_\sigma z_\sigma=0.
\end{equation}
On the parabolic quotient the standard discriminant divisors span exactly the subspace of \eqref{eq:ordermatrix:4} constant within each pair $([a],l)$. In particular
\begin{equation}\label{eq:ordermatrix:5}
\begin{aligned}
 \mathcal D^{\rm sat}
   &=\{v\in\mathcal U_{\Gamma_0}:\operatorname{ord}_\sigma v
             \text{ depends only on }([a],l)\},\\
 \mathcal U_{\Gamma_0}/\mathcal D^{\rm sat}
   &\simeq\mathbb Z^{\,h_A\sum_l(b_l-1)},\\
 \mathcal U_{\Gamma_0}/\mathcal D_{\rm flag}^{\rm sat}
   &\simeq\mathbb Z^{\,h_A\sum_l b_l-\tau}.
 \end{aligned}
\end{equation}
The two rank formulas use the full-rank theorem proved in \S\ref{fullrank}.
\end{theorem}

\begin{proof}
Remove the nonzero row factors $e_l$ and transform in the class variable. For each character $\chi$, a nonzero scalar from \eqref{eq:ordermatrix:1} remains, times the tensor product of the local matrices
\begin{equation}\label{eq:ordermatrix:6}
\bigl(N_i^{-j'} T_i^{\min(h',j')}\bigr)_{0\le h',j'\le a_i},
      \qquad T_i=N_i^r\chi([P_i])
\end{equation}
with possible inversion of $\chi$ according to the transform convention. Subtract successive rows starting at the bottom. The determinant is
$N_i^{-a_i(a_i+1)/2} T_i^{a_i(a_i-1)/2}(T_i-1)^{a_i}$, nonzero since $|T_i|=N_i^r$. This proves nonsingularity and provides the determinant including all class and local factors.

At level one the column sums are equal. Their differences are $h_A-1$ independent principal divisors. The degree for any ample polarization annihilates principal divisors and is strictly positive on each prime, so it must be proportional to the all-ones row. This also covers $h_A=1$. Push forward the divisor of a unit under the finite forgetful map. The result is the divisor of its norm, with each coefficient multiplied by the \emph{residue degree}. This proves \eqref{eq:ordermatrix:4}. Equivalently use the pullback polarization and the projection formula.

In \eqref{eq:ordermatrix:3} the row \eqref{eq:ordermatrix:4} is $(b_l f_l)_{a,l}$ after collapsing repeated rows. The differences of the $h_A\tau$ columns give $h_A\tau-1$ independent unit divisors in its kernel. Thus they span that kernel rationally. If a geometric unit has orders in this subspace, an integral multiple agrees with a discriminant divisor, and injectivity in Lemma~\ref{result:transport:1} proves saturation. Conversely the stated equalities persist under division of orders. By \S\ref{fullrank} the full unit rank is the number of primes minus one. Quotients by saturated subgroups of finitely generated free groups are free, giving \eqref{eq:ordermatrix:5}. For $r\ge3$ the first free quotient in \eqref{eq:ordermatrix:5} vanishes by \eqref{eq:appendboundary:5}. For $r=2$ it vanishes exactly when $(A/\mathfrak n_*)^\times/\Fq^\times=1$, with the trivial group at unit modulus. Indeed every $m(l)$ divides $\mathfrak n_*$, this maximum occurs, and reduction on residue units is surjective.
\end{proof}

In particular $\mathcal U_{\Gamma_0}/\mathcal D$ is the direct sum, noncanonically, of the finite group $\mathcal D^{\rm sat}/\mathcal D$ given by the root congruences \eqref{rootcongs} with $\sum c_{\alpha j}=0$ and the first free quotient in \eqref{eq:ordermatrix:5}. For each fixed column $(\alpha,j)$ the identity
\begin{equation}\label{eq:ordermatrix:7}
\sum_{[a]\in\mathcal C}\sum_{l\mid\mathfrak n} b_l f_l\,\mathsf B_{([a],l),(\alpha,j)}
       =\mathcal I\sum_{x\in\mathcal C}B_x
\end{equation}
follows by subtracting the column at $j=A,\alpha=0$ and using \eqref{eq:appendboundary:7}.
\needspace{4\baselineskip}
\subsection{Full boundary rank}\label{fullrank}
Kapranov proved torsion of differences of cuspidal divisors at principal level over the polynomial ring \cite[Thm.~2.4]{Kap}. We prove the assertion over arbitrary $A$ suggested in \cite[Rem.~10.8]{G7} and determine the degree hyperplane on each intermediate quotient. For a normal projective variety all boundary primes together have a positive degree functional, so the group they generate in the Weil class group cannot be finite. The finite group is the degree-zero part.

Choose $\rho\in K^\times$ generating $\mathfrak n$ at its support, without imposing any other generator condition. Use the same $\rho$ to identify $\mathfrak n^{-1}Y/Y$ with $R_{\mathfrak n}^r$ by multiplication locally at the level. For a fractional ideal $b$ prime to $\mathfrak n$ the same identification applies to $\mathfrak n^{-1}bY/bY$. Take $b=m_\alpha^{-1}$ for all classes. For every nonzero row $v\in R_{\mathfrak n}^r$, let
\[
E_{b,v}=1/d_{bY,\tilde v},
 \qquad \rho\tilde v\equiv v\pmod{\mathfrak n}
                       \text{ in the local coordinates}.
\]
These are weight-one forms on the cone. The order of their principal-level expansion at $([a],c)$ is
\begin{equation}\label{eq:fullrank:1}
\begin{aligned}
 k_I(vc)&=S_0^{\,D-\deg I}
       \bigl(Z_{z,I}(S_0)-Z_{0,I}(S_0)\bigr),\\
 I&=ab,\quad D=\deg\mathfrak n,\quad S_0=q^{r-1},\qquad
 Z_{z,I}(S)=\sum_{0\ne x\in z+I} S^{\deg x},\\
 z&\in\mathfrak n^{-1}I/I,\qquad \rho z\equiv vc\bmod\mathfrak n .
 \end{aligned}
\end{equation}
Here $\deg x=-d v_\infty(x)$. The individual series use continuation. Their difference is finite by translation beyond a sufficiently large ball. This is \cite[Thm.~9.13, Rem.~9.14(ii)]{G7}, applied to $bY$. The image ideal is $ab$, and the translation lattice $\mathfrak n(ab)^{-1}bY'=\mathfrak n a^{-1}Y'$ is common to all the rows. We have $k_I(0)=0$ and $k_I(y)>0$ for $y\ne0$.

\begin{theorem}\label{result:fullrank:1}
The differences of the rows of \eqref{eq:fullrank:1} span, over $\mathbb Q$, the sum-zero hyperplane on $\mathscr S$. On each intermediate quotient the orbit products in \eqref{eq:fullrank:6} below span $\ker\partial$ rationally. In particular $\operatorname{rank}\mathcal U_\Gamma=|\Sigma_\Gamma|-1$ at every level and $\ker\partial/\operatorname{div}\mathcal U_\Gamma$ is finite.
\end{theorem}

Choose a rational differential $\omega$ with valuation zero at every $P\mid\mathfrak n$, using approximation. Let $\mathfrak k$ denote its finite divisor as a fractional ideal and let $v_\infty(\omega)=b_\infty$. The additive character
\[
\xi(y)=\psi\!\left(\sum_{P\mid\mathfrak n}
       \operatorname{Tr}_{k(P)/\mathbb F_q}
         \operatorname{res}_P(y\,\omega/\rho)\right)
\]
uses local lifts of $y$ and a nontrivial additive character of $\mathbb F_q$. The pairing $\xi(ty)$ on $R_{\mathfrak n}$ is perfect by local residue duality. Explicitly a nonzero entry of valuation $i<a_P$ can be paired with one of valuation $a_P-1-i$, choosing the residue by trace duality and setting other components zero. Let $[(t)]_{\mathfrak n}$ be the ray class of the principal ideal of any global lift of $t\in R_{\mathfrak n}^\times$ that is a unit at the support. The induced map on units modulo $\mathbb F_q^\times$ identifies that group with $\ker(\mathcal C_{\mathfrak n}\to\mathcal C)$.

\begin{lemma}\label{result:fullrank:2}
For $t\in R_{\mathfrak n}^\times$ one has
\begin{equation}\label{eq:fullrank:2}
{\displaystyle
 \sum_{y\in R_{\mathfrak n}} k_I(y)\xi(ty)=
 C_0\!\!\sum_{\substack{J\ {\rm integral},\ (J,\mathfrak n)=1\\
           [J]_{\mathfrak n}=[\mathfrak k I(t)]_{\mathfrak n}}}
                         |J|^{-r},\quad
 C_0=\frac{1-S_0^d}{1-(qS_0)^{-d}}\,
           q^{1-g_C}(qS_0)^{D+2g_C-2}.}
\end{equation}
In particular the factor is nonzero, independent of $I,t$. The positive argument $r$ of the ray series is essential.
\end{lemma}

\begin{proof}
Write $\mathcal K_C=\operatorname{div}(\omega)$, $i=\deg I$, and use divisors for the fractional ideals. Put
\[
L_j=H^0\bigl(\mathcal O(j\infty-I+\mathfrak n)\bigr),\qquad
 T_j=H^0\bigl(\mathcal O(\mathcal K_C+I-j\infty)\bigr).
\]
Let $A_j(t)=\sum_{x\in L_j}\xi(t\rho x)$, including $x=0$. Under the pairing above the annihilator of the image of $L_j$ by $x\mapsto\rho x\bmod\mathfrak n$ is precisely the image of $T_j$ by reduction. Inclusion follows from the residue theorem for $x\beta\omega$. The dimensions add to $D$ by Riemann--Roch applied to the two spaces and their kernels, obtained by subtracting $\mathfrak n$ from the divisors. The images are $\mathbb F_q$-subspaces, so annihilation with a nontrivial additive character is equivalent to vanishing of the underlying trace form on the whole subspace. Consequently
\begin{equation}\label{eq:fullrank:3}
A_j(t)=q^{jd+D-i+1-g_C}
             \#\{\beta\in T_j:\beta\equiv t\bmod\mathfrak n\}.
\end{equation}
If the fiber exists its size is $q^{h^0(\mathcal K_C+I-\mathfrak n-j\infty)}$, and \eqref{eq:fullrank:3} is just $q^{\dim L_j}$. Otherwise both sides vanish.

The transform of the subtracted term $Z_{0,I}$ is zero. The transform of the first term, grouped by exact pole order, is
\begin{equation}\label{eq:fullrank:4}
S_0^{D-i}\sum_j S_0^{jd}\bigl(A_j(t)-A_{j-1}(t)\bigr)
   =(1-S_0^d)S_0^{D-i}\sum_j S_0^{jd} A_j(t).
\end{equation}
The first sum is finite since $A_j=1$ far to the left and $A_j=0$ far to the right. This also justifies first forming the transformed Laurent polynomial before evaluating the series beyond their initial domains. The second sum converges since $S_0>1$.

For a nonzero $\beta$ occurring in \eqref{eq:fullrank:3}, $J=(\beta)\mathfrak k I$ is integral and prime to $\mathfrak n$. The residue condition specifies exactly the displayed ray class, with each such ideal occurring for a unique $\beta$. Existence follows from the ray relation and uniqueness from $A^\times=\mathbb F_q^\times$ and $t$ a unit at nonempty level. Its range of $j$ is
$j\le v_\infty(\beta)+b_\infty$, whose upper endpoint times $d$ equals $2g_C-2+i-\deg J$. Substitution in \eqref{eq:fullrank:4} and summation of the geometric series proves \eqref{eq:fullrank:2}. All terms in the sum after \eqref{eq:fullrank:3} are nonnegative before multiplication by the common factor. The final series is absolutely convergent.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{result:fullrank:1}]
Suppose $z_{a,c}\in\mathbb C$ annihilates all differences of rows. For every $b$ the function of $v$ given by $\sum_{a,c} z_{a,c} k_{ab}(vc)$ has a common value $A_0$ for $v\ne0$ and value zero at zero. Take the unnormalized additive Fourier transform in $v$ at any primitive column $x$. The result is $-A_0$. The summand for $c$ vanishes unless $x=t c$, by summing along the kernel of the surjection $v\mapsto vc$. This can also be checked by completing $c$ to an invertible matrix over $R_{\mathfrak n}$. If it occurs, $t$ is a unit and the transform of the summand is $N^{r-1}$ times \eqref{eq:fullrank:2}.

Fix a projective column line with generator $c_0$, write $x=u'c_0,\ c=v'c_0$, and vary $u',v'$ modulo constant units. The row parameter $[b(u')]_{\mathfrak n}$ and column parameter $[a(v')^{-1}]_{\mathfrak n}$ each run once through $\mathcal C_{\mathfrak n}$. The coefficient matrix, apart from the common factor and translation by $[\mathfrak k]$, has entries
\begin{equation}\label{eq:fullrank:5}
(L_{xy})_{x,y\in\mathcal C_{\mathfrak n}},\qquad
     L_z=\sum_{[J]_{\mathfrak n}=z}|J|^{-r}.
\end{equation}
It is invertible. Invert the column labels and diagonalize by characters. Its character sums are absolutely convergent Euler products
$\prod_{P\nmid\mathfrak n}(1-\chi(P)|P|^{-r})^{-1}\ne0$.
The constant row sum is nonzero and identical in every projective block. The unique solution of this system with constant right side is therefore constant across all of $\mathscr S$. This proves a lower bound of $|\mathscr S|-1$ on the rank. The differences are divisors of weight-zero units. Formula \eqref{eq:appendboundary:3} gives a common residue degree at principal level, so \eqref{eq:ordermatrix:4} gives the reverse bound and identifies the hyperplane. The rank is the same over $\mathbb Q$, proving the principal assertion.

For a subgroup $\mathscr J$ as in \S\ref{components} take orbits $O$ of pairs $(b,v)$ with $v\ne0$ under right multiplication on the row, without dividing rows by constants. Choose one $O_0$, put $g_O=\gcd(|O|,|O_0|)$, and form
\begin{equation}\label{eq:fullrank:6}
V_O=
 \left(\prod_{(b,v)\in O}E_{b,v}\right)^{|O_0|/g_O}
 \left(\prod_{(b,v)\in O_0}E_{b,v}\right)^{-|O|/g_O}.
\end{equation}
These have weight zero and trivial multiplier because the group permutes the factors. Their principal-level order vectors are the corresponding sums from \eqref{eq:fullrank:1}. At a quotient prime divide by $e_c^{\rm up}$ of \eqref{eq:appendboundary:3}. Over $\mathbb Q$ averaging the spanning differences over the finite group gives the entire invariant hyperplane, and the averages are differences of orbit means. The coordinate change by the ramification indices identifies this space with \eqref{eq:ordermatrix:4}, by \eqref{eq:appendboundary:3} or the degree formula. The rank and finiteness statements of Theorem~\ref{result:fullrank:1} follow.
\end{proof}

On the full scheme the rows $E_{b,v}$ of \S\ref{fullrank} use $b=m_\alpha^{-1}$ with $(m_\alpha,\mathfrak n)=1$. Quotient the universal line by its $m_\alpha$-torsion using derivative one. Its $\mathfrak n$-labeling is obtained by applying that isogeny to the original labels since the ideals are coprime. Thus every ratio of two of these rows is a rational function on the integral full-level scheme over $K$, with exactly the labeling convention of \eqref{eq:fullrank:1}. The Galois action transports the principal boundary labels \eqref{eq:appendboundary:1} unchanged from one full-level component to another. Indeed the order tables on every component are the same by \eqref{eq:fullrank:1}, and their differences separate all labels by Theorem~\ref{result:fullrank:1}.

We give details on fields of definition, as setwise invariance over an imperfect field alone would leave a possible multiplicity. Work first over the full component field $K_{\mathfrak n}$. At a given $([a],c)$ choose $b$ so that $[ab]=[\mathfrak n]$. Then $ab/\mathfrak n$ has a generator $z$. Choosing $v$ with $vc=\rho z\bmod\mathfrak n$ in \eqref{eq:fullrank:1} gives order one. In fact $(z)=ab/\mathfrak n$, and $z$ is the unique shortest member of its coset modulo $ab$. For $0\ne x\in ab$, $\deg x\ge\deg ab>\deg z$. All those contributions cancel in the difference of zeta series. A nonzero row with $vc=0$ gives order zero, so the ratio is a rational function with simple order at that prime.

Under extension to an algebraic closure a prime divisor over a field has its geometric components in a single Galois orbit, with common multiplicity. This follows by passing first to a separable closure (finite separable steps are étale, with transitive conjugates above the prime), then using that purely inseparable base change is radicial. At the generic points the multiplier of the discrete valuation in the pullback is the multiplicity, by taking the length modulo a uniformizer. Geometric normality here follows from the Satake comparison and the finite quotient description over $\mathbb C_\infty$, with normality descending under field extension. The order-one function makes the multiplicity one. Thus every prime in \eqref{eq:appendboundary:1} is geometrically integral over $K_{\mathfrak n}$. One can equivalently work with the reduced closed subvariety, since generic reducedness under base extension for a variety over a field implies geometric reducedness, by injection of coordinate rings into the base change of the generic field. The image in a finite quotient is again geometrically integral over this splitting field by the analogous injection for a dominant map. Descent through any remaining separable extension now uses ordinary Galois orbits.

For any divisor supported on these primes that is principal geometrically and invariant over its field of definition, a generating function descends up to a scalar. For precision, remove a closed subset of codimension at least two so that the divisor is Cartier and the model is regular there. On this open the space of sections of $\mathcal O(-D)$ commutes with scalar extension by a finite affine cover and flatness. Over the algebraic closure, if $\operatorname{div}f=D$, every section as a function is a scalar times $f$, by normality and projectivity on the whole variety. Therefore the original space is one-dimensional and supplies the generator. The codimension condition persists on base change and one may use the open where the relevant height-one ideals are invertible. This argument handles both $p$-powers and descent from $\mathbb C_\infty$. It also proves that on a geometrically integral component the rational unit lattice modulo constants is exactly the fixed part of the geometric principal lattice.

For general $J$ the action over $F_{\mathcal K}$ on the $\mathscr J$-orbits \eqref{eq:appendboundary:1} is computed by level changes in $J$. A Galois automorphism takes a chosen full component to a translated one. Return it by a label change with the inverse component translation and apply that change to the column labels. Choices differ by $\mathscr J$, and the image consists of all permutations from $J/\mathscr J$. More explicitly, for an action on the labels by $v\mapsto vg$ the pullback pairs $v$ with $gc$, since $(vg)c=v(gc)$. This specifies the direction of the permutation once the level action has been chosen. The full components above the given one form the torsor under $\det J/(\det J\cap\mathbb F_q^\times)$, as in \eqref{eq:components:4}. This argument also describes transport between different lower components, by choosing a full lift of each.

For the parabolic $J$, the residual action in rank two is simultaneous multiplication on \eqref{eq:appendboundary:6} by the reductions of
\begin{equation}\label{eq:fullrank:7}
(A/\mathfrak n_*)^\times/\mathbb F_q^\times,\qquad
                \mathfrak n_*=\prod_i P_i^{\lfloor a_i/2\rfloor}.
\end{equation}
Use the trivial group at unit modulus. The class $[a]$ and height $l$ are unchanged. Indeed the label is multiplied by the determinant at every partial place, all determinants occur, and the largest $m(l)$ detects the whole indicated group. In rank at least three the action on the chosen component's primes is trivial. Hence the image of the $H_A$-rational unit group modulo constants is exactly $\mathcal D^{\rm sat}$ by \eqref{eq:ordermatrix:5}. On the canonical scheme the $K$-rational answer has this same image on each component, with values on conjugate components determined by transport. A tuple on the disjoint geometric union descends modulo componentwise constants precisely if its divisor tuple obeys those permutations. For descent of the function itself on a component the scalar multiplying a chosen descended generator must belong to the indicated field, with the conjugate functions obtained by transport.
\needspace{4\baselineskip}
\subsection{Separating twists at fixed volume}\label{separate}
To justify saturation at level one we give the section calculation. For integral $c$ put $\ell_c=\sum c_{\alpha j}\ell_{Z_{\alpha j}}$. Consider differences on balls of equal volume. The test that they vanish modulo $k$ makes sense for a product of arbitrary weight. Such balls are conjugate under $\SL_r(F)$ by changing the determinant by a unit in the stabilizer.
Put $D_j=-[\det Y_j]$, $\alpha^*=\kappa-D_j-\alpha$ and choose $0\le\delta_{\alpha j}<d$ congruent to $\deg(\alpha^*-\alpha)$ modulo $d$. The required bounds are $k\mid M c_{\alpha j}$ in higher rank or at a fixed point, and in rank two on a two-element orbit
\begin{equation}\label{serrepair}
 k\mid M(Q-1)c_{\alpha j},\quad
 k\mid M(Q-1)c_{\alpha^* j},\quad
 k\mid M(c_{\alpha j}+q^{\delta_{\alpha j}}c_{\alpha^* j}).
\end{equation}
\begin{lemma}\label{result:separate:1}
If $\ell_c\bmod k$ depends only on volume, then each partial sum with $j$ fixed also depends only on volume modulo $k$.

\end{lemma}
\begin{proof}
In a current subcollection having the stated property, choose a prime $P$ with at least two different exponents in $j$, and let $a$ be their minimum. Split the sum into the portion with $v_P(j)=a$ and the rest. The first portion is fixed by all rational determinant-one transformations preserving its lattices. It is also fixed modulo $k$ by any determinant-one transformation preserving all lattices of the rest, since the sum has the stated property.

Here and below a rational transformation acts on balls by right multiplication or its inverse. The corresponding stabilizers coincide. Use a decomposition into fractional ideals compatible with $Y=L_1\oplus Y'$. Away from $P,\infty$ impose simultaneous preservation of all $Y_j$ in the subcollection. Let $G_{P,\infty}$ be the determinant-one group rational over $K$ satisfying those conditions, with no restriction at $P,\infty$. At $P$ use the lattice $P^a L_1\oplus Y'$ as reference in local coordinates and put $B_P=G_{P,\infty}\cap\mathrm{SL}_r(\mathcal O_P)$ in these coordinates. It preserves the first portion. Its closure at $P$ contains the entire integral special linear group. For each elementary direction the parameters satisfying the imposed integral conditions form a fractional ideal with the indicated integral local parameter module at $P$, dense there by reduction modulo all powers. Use local elementary generation as in \eqref{eq:components:3}.

The stabilizer of the rest in $G_{P,\infty}$ contains a transvection in direction $12$ of valuation $-1$ in the reference coordinates. Indeed the first row coordinate of each remaining lattice is divisible by the local maximal ideal relative to that reference. The other local conditions are finitely many ideal bounds and the exact valuation is obtained by approximation in a fractional ideal. Scalar twists of a lattice do not change these conditions. In the closure the transvection and the integral group yield the diagonal with entries $t,t^{-1}$ on the first pair for $v_P(t)=-1$, by the signed interchange identity. Conjugation by its powers and signed permutations gives all root groups over $K_P$.

The subgroup generated by $B_P$ and this transvection is therefore dense in $\mathrm{SL}_r(K_P)$ and equals $G_{P,\infty}$. For $g\in G_{P,\infty}$, meet the open coset $g\mathrm{SL}_r(\mathcal O_P)$ by a generated element. The discrepancy belongs to $B_P$. At $\infty$ the group $G_{P,\infty}$ is dense in $\mathrm{SL}_r(F)$. Its elementary parameters allow arbitrary poles at $P$ and have only fixed finite bounds elsewhere. Such parameters approximate any prescribed finite jet at $\infty$ by Riemann--Roch, after allowing a sufficiently large pole at $P$. The action on the discrete set of balls is continuous. This proves the assertion for the first portion. Subtraction and iteration prove the lemma.
\end{proof}

Fix one $Y_j$, write $D=D_j$ and $c_\alpha=c_{\alpha j}$ in this subsection. As $T$ varies, the bundles $\mathcal E(Y_j,T)$ include all rank $r$ bundles with determinant class $D$ modulo $\infty$. Indeed on $C-\{\infty\}$ the Steinitz classification identifies their modules with $Y_j$. After choosing this identification, the remaining datum is the lattice at $\infty$. Their degrees at fixed volume agree, since the determinant line has fixed finite module and the determinant valuation at $\infty$ measures the volume. The twist $m_\alpha^{-1}Y_j$ corresponds to $\mathcal E(m_\alpha)$ with unchanged lattice at $\infty$.

For two bundles $\mathcal E,\mathcal E'$ of the same degree and finite determinant class define the integer
\begin{equation}\label{eq:separate:1}
A_\alpha(\mathcal E,\mathcal E')
 =\sum_{l\in\mathbb Z}
 \frac{q^{h^0(\mathcal E(m_\alpha+l\infty))}
       -q^{h^0(\mathcal E'(m_\alpha+l\infty))}}{w}.
\end{equation}
The tails vanish by Riemann--Roch and all numerators are divisible by $w$. By \eqref{count} the difference of the two partial potentials is
\begin{equation}\label{eq:separate:2}
-M\sum_\alpha c_\alpha A_\alpha .
\end{equation}
The factor $q-1$ in $M$ comes from counting sections over the exact constant field.

Use extensions
\begin{equation}\label{eq:separate:3}
0\longrightarrow V\longrightarrow \mathcal E_e
   \longrightarrow \mathcal G\longrightarrow0,\qquad
 e\in \mathcal T=H^1(V\otimes \mathcal G^{-1}),
\end{equation}
where $\mathcal G$ is a line, $V$ has rank $r-1$ and their determinant classes sum to $D$. Write $U=m_\alpha+l\infty$ and $B_e(U)=q^{h^0(\mathcal E_e(U))}$. A section $x\in H^0(\mathcal G(U))$ lifts exactly when $xe=0$ in $H^1(V(U))$, in which case it has $q^{h^0(V(U))}$ lifts. For $x\ne0$ the map on $H^1$ is onto since the cokernel sheaf of the injection by $x$ has finite support.

Fix a nontrivial complex additive character of $\mathbb F_q$ and a nonzero
$\lambda\in\mathcal T^\vee=H^0(\Omega_C^1\otimes V^\vee\otimes \mathcal G)$.
By character orthogonality and Serre duality, with the indicated perfect pairing,
\begin{equation}\label{eq:separate:4}
\begin{aligned}
 \frac{1}{|\mathcal T|}\sum_e\psi(-\langle e,\lambda\rangle)B_e(U)
   &=q^{\chi(V(U))}\#\mathcal F_\lambda(U),\\
 \mathcal F_\lambda(U)
   &=\{(x,y):0\ne x\in H^0(\mathcal G(U)),\\
   &\hspace{15mm}y\in H^0(\Omega_C^1\otimes V^\vee(-U)),\ xy=\lambda\}.
\end{aligned}
\end{equation}
In fact $x=0$ contributes zero, and for $x\ne0$ the dual of the surjection on $H^1$ is multiplication by $x$, with zero kernel. Its image is the annihilator of the kernel on $H^1$, and the normalized character sum on that kernel gives $q^{-h^1(V(U))}$ when the character is trivial there. This proves \eqref{eq:separate:4}.

Assume the partial potential is constant at fixed volume modulo $p$. Fix $\alpha_0$, choose $\mathcal G=\mathcal O(-m_{\alpha_0})$, and take $V$ a sum of lines with the required determinant class and all degrees sufficiently negative, by twisting them by negative multiples of $\infty$. Thus $H^0(V\mathcal G^{-1})=0$ and $\dim\mathcal T>0$. Sum the potential over $\mathcal T$ without dividing by its size. In \eqref{count} the constant terms and the common terminal counts contribute zero modulo $p$. The contribution from $x=0$ in each $B_e(U)$ is also zero modulo $p$. A fixed nonzero $x$ contributes to $\sum_e B_e(U)$ the integer
\begin{equation}\label{eq:separate:5}
q^{\dim\mathcal T+h^0(V(U))-h^1(V(U))}
       =q^{(r-1)\deg \mathcal G(U)} .
\end{equation}
Here $\dim\mathcal T=-\chi(V\mathcal G^{-1})$. Nonzero sections force nonnegative degree, and degree zero forces the line $\mathcal G(U)$ to be trivial. This happens exactly for $(\alpha,l)=(\alpha_0,0)$. There are then $q-1$ choices of $x$. Use a common large cutoff since $\mathcal T$ is finite. The sum is zero modulo $p$ by constancy, so $-W_Q(q-1)c_{\alpha_0}=0\bmod p$. Every coefficient is divisible by $p$. Dividing the fixed-volume congruence and iterating proves the exact $p$-bound. This avoids using ordinary derivatives to detect higher Frobenius powers.

Let $k'$ denote the part of $k$ coprime to $p$. Apply a nontrivial Fourier coefficient to \eqref{count} for \eqref{eq:separate:3}. Its value belongs to $k\mathbb Z[\zeta_p,1/p]$ by the fixed-volume assumption. By \eqref{eq:separate:4} the result is rational, and the intersection with $\mathbb Q$ is $k'\mathbb Z[1/p]$, by clearing powers of $p$ and rational algebraic integrality. The constant terminal term vanishes. The remaining coefficient is $-W_Q$ times the indicated sum in \eqref{eq:separate:4}.

If $r\ge3$, prescribe $\alpha_0$, use the same $\mathcal G$ as above and choose $V$ with first summand $\Omega_C^1\otimes \mathcal G$. At least one other summand is available to make the determinant correct. Let $\lambda$ be projection onto the specified summand, viewed as a map $V\to\Omega_C^1\otimes \mathcal G$. It is everywhere onto. The factor $x$ of a factorization in \eqref{eq:separate:4} can have no zeros. Thus only $\alpha_0,l=0$ occurs, with $w$ factorizations. This proves $k'\mid M c_{\alpha_0}$. Conversely those divisibilities at all indices suffice for the prime-to-$p$ part at fixed volume by \eqref{eq:separate:2}.

If $r=2$, $V$ is a line. Choose again $\mathcal G=\mathcal O(-m_\alpha)$. For an effective divisor $T'$ of class $\kappa-D-2\alpha$ modulo $\infty$, take
$V=\Omega_C^1\otimes \mathcal G(-T')$ and $\lambda$ with zero divisor $T'$. If $\alpha^*=\alpha$, use $T'=0$ to obtain $k'\mid Mc_\alpha$. Otherwise use a single prime divisor, away from $\infty$, of degree $a$ in that class. The divisor of $x$ is either zero or $T'$. In the second case the unique class of the twist is $\alpha^*$, and the integer $l$ is unique because equality modulo the subgroup generated by $\infty$ is precisely equality after some such twist. Each choice contributes $w$ factorizations. The two Euler characteristics differ by $a$. Hence
\begin{equation}\label{eq:separate:6}
k'\mid M(c_\alpha+q^a c_{\alpha^*}).
\end{equation}
Apply the argument of \S\ref{polytraces} to $H_A/K$, whose constants are $\mathbb F_Q$. It supplies primes in the class $\kappa-D-2\alpha$ of every sufficiently large degree $a\equiv\deg(\kappa-D-2\alpha)\bmod d$. Subtract \eqref{eq:separate:6} at $a$ and $a+d$. Since $q$ is invertible modulo $k'$, this gives $k'\mid M(Q-1) c_{\alpha^*}$, then $k'\mid M(Q-1) c_\alpha$, and permits replacing $a$ by $\delta_{\alpha j}$.

We record the Euler product used in \S\ref{ordermatrix}. For characters of $\mathcal C$ the series $\sum_{I\subset A}\chi(I)z^{\deg I}$, over nonzero integral ideals, are rational by counting effective divisors in each divisor class by Riemann--Roch. For characters nontrivial on $\operatorname{Pic}^0(C)$ they are polynomials, since for sufficiently large degree the coefficient of each compatible class is the same. For the $d$ degree characters these series are $Z_A(\xi z)$ with $\xi^d=1$. Their product over all characters is the zeta function of the integral closure in $H_A$ by the Euler factors, as in \cite[(10.7.3)]{G7}. The Weil theorem on the zeta functions of $C$ and of the curve of $H_A$ over its exact constants shows that the polynomial factors have inverse roots of modulus at most $\sqrt q$. Indeed away from the poles of the degree factors this follows from the product, and at the simple poles $z=\xi/q$ there can be no cancellation since the product has a pole there as well. Deleting split places at infinity adds only unit-modulus factors.

Conversely take $\mathcal E,\mathcal E'$ as in \eqref{eq:separate:1}. Their determinants are isomorphic because the class modulo $\infty$ and the degree agree. In rank two
$\mathcal E^\vee\simeq\mathcal E\otimes(\det\mathcal E)^{-1}$.
Serre duality therefore replaces the twist $\alpha,l$ by $\alpha^*,l_0-l$ for the same integer $l_0$ in both terms. Riemann--Roch gives
\begin{equation}\label{eq:separate:7}
A_\alpha(\mathcal E,\mathcal E')
   \equiv q^{-\delta_{\alpha j}}A_{\alpha^*}(\mathcal E,\mathcal E')
                      \pmod (Q-1) .
\end{equation}
To verify the modulus after division by $w$, each difference of counts on the dual side is already divisible by $w$. Its multiplier is $q^{\chi(\mathcal E(m_\alpha+l\infty))}$, whose exponent is $-\delta_{\alpha j}\bmod d$. This is valid in $\mathbb Z[1/p]$, also for negative Euler characteristics. Sum over all integers $l$. By \eqref{eq:separate:2} and \eqref{eq:separate:7} the divisibilities in \eqref{serrepair} suffice at fixed volume. The fixed-point condition suffices without duality. Combined with \S\ref{separate} this proves necessity and sufficiency for $k$, including its $p$-primary part.
For a principal-level invariant homogeneous root of a product of level-one twists we may use every finite determinant class by Lemma~\ref{result:transport:2}. In rank two choose the determinant making any given $\alpha$ fixed by Serre duality, namely $-[\det Y]=\kappa-2\alpha$. The fixed-point test just proved gives $k\mid Mc_\alpha$ also in that rank. For each pair $(\alpha,j)$ in a parabolic product choose $-[\det Y]$ so that $-[\det Y_j]=-[\det Y]-[j]=\kappa-2\alpha$. Transport the entire equation with all other exponents fixed and apply the equal-volume test for this flag. Put $L=Y_{\mathfrak n}$ and $n_{\alpha j}=[Z_{\alpha j}:L]$. For every finite quotient $Z/L$ choose one nonzero representative of each $\mathbb F_q$-line and let $U_Z$ be the product of the corresponding $d_{L,v}$. Put $a_Z=([Z:L]-1)/w$. Then
\begin{equation}\label{eq:separate:8}
D_{Z|L}^{-1}=(-1)^{a_Z}U_Z^{w},\qquad
 \Delta_Z=\Delta_L^{[Z:L]}U_Z^M,\qquad
 f_c=\mathfrak h_L^{\,(Q-1) S}\prod_{\alpha,j} U_{Z_{\alpha j}}^{M c_{\alpha j}}.
\end{equation}
Here $S$ in the exponent denotes $\sum n_{\alpha j} c_{\alpha j}$ and $U_Z=T_{\alpha j}^{-1}$. Primitivity from section~\ref{weights} forces $k\mid (Q-1)\sum n_{\alpha j}c_{\alpha j}$. Conversely division of the exponents gives the homogeneous root. On a principal group the determinant and all residue multipliers are trivial. On a parabolic group the determinant and the residue norms of the quotient are independent. By the table of section~\ref{weights}, for $k=M$ invariance therefore amounts to
\begin{equation}\label{rootcongs}
 \sum_{\alpha,j} c_{\alpha j}(n_{\alpha j}-ws b_\alpha)\equiv0\bmod w^2s,\qquad
 \sum_{\alpha,j} c_{\alpha j}(a_i-v_{P_i}(j))\equiv0\bmod w .
\end{equation}
These imply the weight integrality condition. The invariant weights of these products are $w\gcd(s,\beta_A,b_1,\ldots,b_t)\mathbb Z$, by the relation elimination of section~\ref{parachar}, which here applies to the products in any rank. In rank two this is the weight lattice of the products fixed also under the residual action. The orbit calculation below gives the full weight image.

\needspace{4\baselineskip}
\subsection{Integral coefficients on the full cover}\label{fullcoeff}
Let $\Gamma_{\rm f}=\Gamma_Y(\mathfrak n)$ at a proper nonzero level. By the preceding calculation the saturation of the level-one twists in its weighted units is
\begin{equation}\label{eq:fullcoeff:1}
\mathscr A_\varnothing=
  \left\{\frac1M\sum_\alpha c_\alpha[\Delta_{m_\alpha^{-1}Y}]:
            c_\alpha\in\mathbb Z,\quad
            ws\mid\sum_\alpha q^{rb_\alpha}c_\alpha\right\}.
\end{equation}
Indeed $N^r$ is a unit modulo $ws$. Define $\mathscr A_{\mathfrak n}$ to be generated by \eqref{eq:fullcoeff:1} and the weight-one forms $E_{m_\alpha^{-1},v}$ of \S\ref{fullrank} for every nonzero label. We use additive notation for products modulo constants.
In the last formula $w$ is the order of the constant scalars. Put $C_{\rm gen}=\widetilde{\mathcal U}_{\Gamma_{\rm f}}/\mathscr A_{\mathfrak n}$. We will need the integral quotient by $\mathscr A_\varnothing$.
For a lattice $Z$ and $v\in K^r$ define in rational weighted symbols
\begin{equation}\label{eq:fullcoeff:2}
{\mathcal F}(v+Z)=
 \begin{cases}
  [1/d_{Z,v}]-[\Delta_Z]/W_Q,&v\notin Z,\\
  -[\Delta_Z]/W_Q,&v\in Z .
 \end{cases}
\end{equation}
This symbol is unchanged by simultaneous scalar homothety modulo constants. It is additive on partitions into cosets of a sublattice. In fact for $L\subset Z,\ v\notin Z$,
\begin{equation}\label{eq:fullcoeff:3}
\prod_{u\in Z/L}d_{L,v+u}^{-1}
                =D_{Z|L}\,d_{Z,v}^{-1}
\end{equation}
by the exponential isogeny with derivative one. The zero-coset case uses just the definition of $D_{Z|L}$. Now \eqref{isog} proves additivity in both cases. Equivalently use compact open cosets of the completed lattices, which have rational representatives by approximation. At a pair of equal-volume balls $T,T'$, the difference of the logs of \eqref{eq:fullcoeff:2} is exactly
\begin{equation}\label{eq:fullcoeff:4}
\sum_{l\in\mathbb Z}
   \big(\#((v+Z)\cap\pi^{-l}T)-\#((v+Z)\cap\pi^{-l}T')\big).
\end{equation}
This follows by truncating the exponential product on the two balls and cancelling the contribution of the common lattice by \eqref{count}. Both ends of the difference vanish, so \eqref{eq:fullcoeff:4} has no denominator.

We first prove that $C_{\rm gen}$ has no $p$-part. Work over $\mathbb Z_{(p)}$, inverting all integers coprime to $p$. By \eqref{eq:fullcoeff:1} and $p\nmid M$, the lattice $\mathscr A_{\mathfrak n}$ over this ring is generated by
\begin{equation}\label{eq:fullcoeff:5}
{\mathcal F}(v+bY),\qquad b=m_\alpha^{-1},\qquad
               v\in\mathfrak n^{-1}bY/bY
\end{equation}
including $v=0$. Scale by constants only once, diagonally. Write $C_*=\mathbb F_q^\times$, let $V_{P,i}$ denote the primitive rows modulo $P^i$ in rank $r$ before quotienting by constant scalars, and $V_{P,0}$ a singleton. For this subsection set
\[
W_P'=\operatorname{Map}(V_{P,a_P},\mathbb Z_{(p)})
                               /\mathbb Z_{(p)}{\bf1}.
\]
It suffices in \eqref{eq:fullcoeff:5} to take labels at each prime either zero or primitive at the full depth. Indeed if a local label is nonzero of valuation $a>0$, partition the coset into cosets of $P^a bY$. The new labels there are primitive at full depth relative to this smaller lattice, and at other primes their zero status or valuation is unchanged. Replace the new ideal by a representative up to homothety. This operation only rescales the other labels by units. Repeat.

Filter by the number of nonzero places of the resulting labels. For any support $S$ the sum over all primitive $P$-components, $P\in S$, with the others fixed, is a difference of two lower-support symbols. At $P$ it is the difference of the entire $P^{-a_P}$ ball and its $P^{1-a_P}$ subball, with the other coordinates unchanged. Both have zero $P$-label relative to their new lattice. Thus each graded piece is a quotient of the sum over its $S,\alpha$ of
\begin{equation}\label{eq:fullcoeff:6}
\left(\bigotimes_{P\in S}W_P'\right)_{C_*}.
\end{equation}
The subscript denotes coinvariants, imposing equality with every common scalar translate. The empty tensor gives one copy of the coefficient ring, per class. These surjections are isomorphisms. The sources are free since $w$ is invertible and averaging splits the coinvariants, and the sum of their ranks is $h_A\prod_P |V_{P,a_P}|/w$. Indeed the character of $1\oplus W_P'$ in characteristic zero is that of all functions on $V_{P,a_P}$, and the diagonal scalar action on the product is free. The target has exactly this total rank by Theorem~\ref{result:fullrank:1} and the additional weight direction. The kernel is a rank-zero submodule of a free module, hence zero. In particular the filtration remains exact on reduction modulo $p$.

Consider the kernel, modulo $p$, of all the equal-volume differences of \eqref{eq:fullcoeff:4} over all markings and components, extending scalars to $\overline{\mathbb F}_p$. This is well defined on the lattice. Indeed \eqref{eq:fullcoeff:5} after multiplication by $W_Q$ is labeled algebraically on the full scheme by Lemma~\ref{result:transport:2} and \S\ref{fullrank}. A relation up to a scalar on one component persists on all components by Galois transport. Alternatively the displayed distribution relations suffice after the rank argument. The kernel is stable under the product of the local general linear groups by changing markings. If the $p$-part of the index were nontrivial this kernel would be nonzero. A nonzero class divisible by $p$ in the full weighted lattice has differences divisible by $p$ on all components, since after multiplication by $W_Q$, prime to $p$, Lemma~\ref{result:transport:2} transports the homogeneous $p$-th power equation. For any integral homogeneous unit the differences are integers by restricting to the section and accounting for the integral power of the last coordinate.

Suppose then that the kernel is nonzero. Take a nonzero vector fixed by the product of the inverse images of the upper unitriangular residue groups in $\mathrm{GL}_r(A/P^{a_P})$. These form a finite $p$-group. One may first take fixed vectors over $\mathbb F_p$ by the standard orbit-counting argument, then extend scalars. The fixed space is stable under all diagonal residue tori, lifted by the coefficient fields of the finite local rings (equivalently by their prime-to-$p$ unit subgroups). Choose a simultaneous eigenvector, since their orders are prime to $p$.

In \eqref{eq:fullcoeff:6} the fixed vectors of a single factor are functions of the first unit position $j$ and its nonzero residue $a$, modulo constants. Indeed a difference by a constant under an elementary operation or a diagonal scaling congruent to one is zero, as each fixes a primitive row in another coordinate. These operations generate by elimination, and the asserted orbits follow by clearing the other entries and changing the distinguished coordinate by a unit congruent to one. Invariants for the product are the tensor products of these invariant spaces, by taking one group at a time over a field. The common scalar invariants are imposed by averaging.

A nontrivial torus eigencharacter at a place must therefore be a nontrivial multiplicative character on one position $j_P$. The corresponding function is supported at that first unit position with the prescribed character of its residue, up to inversion according to the action convention. A trivial torus character is represented by a linear combination of the conditions that the first $k$ entries vanish modulo $P$, $1\le k<r$, on the primitive rows. These invariant eigenvectors have lifts of exactly the same kind to \eqref{eq:fullcoeff:5}, by summing the labels with the prescribed coefficients. Their common scalar character must be trivial, and the sum over labels differs from an orbit sum by the unit $w$ if the support is nonempty. Subtracting lifts of the leading piece and iterating down the support filtration expresses the original eigenvector by these sums.

Let $S_1$ be the places of nontrivial torus character. They occur in every summand with the same $j_P$. Use \eqref{eq:fullcoeff:2} to describe the sums as single cosets or differences of cosets, place by place.
At $P\in S_1$, for a given nonzero residue $\lambda_P$, the local set of vectors with that first unit position and residue is, in the ambient $P^{-a_P}Y_P$, a coset of the lattice restricting the first $j_P$ coordinates by one power of $P$. The center has only entry $j_P$ nonzero in the reduced label. Its image in the order-$P$ labels for this new lattice runs through a fixed line minus zero.

At a place with trivial character a first-$k$ zero condition on primitive rows is the difference between the sublattice restricting the first $k$ entries by $P$ and the one restricting all $r$ entries by $P$. A place absent from the support contributes the original lattice there. These are zero cosets.

After collecting the common local ideal shifts and taking the chosen class representatives, the vector is thus a sum of twists of one-step flags at the places outside $S_1$, with $0\le k\le r-1$. At the places of $S_1$ the lattice shape is fixed, and the labels are the nonzero entries on the specified local lines, modulo common constants. Changing representatives rescales these lines by units and does not change that description. These rewritings are identities in the localized lattice by additivity, also if the shape is an arbitrary product of the indicated local choices.

To separate the varying flags, fix a place outside $S_1$ where the current lengths differ. Let $a$ be the least length and use its lattice as the local reference. In every longer flag the coordinate $a+1$ acquires a further factor $P$, whereas the last coordinate stays unrestricted. Thus the transvection in direction $(a+1,r)$ of relative valuation $-1$ preserves every longer flag. Together with the integral special linear stabilizer of the shortest flag this gives the two dense subgroups used in the proof of Lemma~\ref{result:separate:1}. Subtraction and induction first separate the lengths at this place and then isolate every tuple. At the other places one now imposes preservation of all centers modulo the indicated coset lattices as well. This only adds finite congruence bounds on the elementary parameters. The transformation of a count in \eqref{eq:fullcoeff:4} preserving the coset is exact. The density proof therefore applies to these sums over $\overline{\mathbb F}_p$. If $S_1$ is empty, \S\ref{separate} already proves vanishing of the coefficients at each fixed tuple.

Otherwise let $Z$ be the single remaining lattice before twisting, let $\mathfrak m=\prod_{P\in S_1}P$, and use ambient $\mathfrak m^{-1}Z$. The centers are tuples of nonzero vectors on the specified residue lines of $Z/\mathfrak m Z$, using local uniformizers as in \S\ref{fullrank}. Fix a class $\alpha_0$ and one such label $v_0$ modulo common constants. Apply the unnormalized sum over the framed extensions \eqref{eq:framed:2} with $\mathcal G=\mathcal O(-m_{\alpha_0})$, choosing $V$ a sum of sufficiently negative lines of the requisite determinant class. Identify the quotient to the $\mathcal G$-coordinate at the level so that $v_0$ maps to one at every prime. This is possible by a primitive local functional, with determinant adjustment on the kernel, and \eqref{eq:components:3}. Thus within the labeled product of lines the inverse image of $\mathbb F_q^\times$ is just the chosen common-scalar orbit.

For every nonzero $x\in H^0(\mathcal G(U))$ and prescribed $y$ in \eqref{eq:framed:2} the total number of lifts in this sum is
\[
q^{\dim\mathcal T'+\chi(V(U)(-\mathfrak m))}
                       =q^{(r-1)\deg \mathcal G(U)}
\]
as in \eqref{eq:separate:5}, since $H^0(V\mathcal G^{-1}(-\mathfrak m))=0$. Terms with $x=0$ contribute multiples of $p$, and all positive degrees vanish modulo $p$. Only $\alpha_0,l=0$ remains. For the chosen orbit representative there is exactly one matching $x\in\mathbb F_q^\times$, and the label prescribes $y$ as well. No other orbit contributes. Summing the equal-volume congruence against a fixed reference bundle as in \S\ref{separate} now forces that coefficient to vanish. This works for each orbit and twist. All the rewritten sums are zero, contradicting the nonzero eigenvector. This proves the characteristic assertion.
\needspace{4\baselineskip}
\subsection{The marked Fourier calculation}\label{framed}
For the separation used here consider submodule indicators at a common modulus $\mathfrak m$, on all marked bundles. Let $R'=A/\mathfrak m$, and let $\phi_\alpha$ be the sum with integral coefficients of the indicators in $(R')^r$ for the twist by $m_\alpha$. Assume the log potential obtained from these counts by \eqref{count} has differences divisible by $k$ at equal volumes, and write $k'$ for its prime-to-$p$ part. First suppose the functions are invariant under $(R')^\times$.
We claim that for every decomposition $(R')^r=R't\oplus V_0$ and every additive character $\xi'$ of $V_0$ nontrivial on $P^{i_P-1}V_{0,P}$ at each $P\mid\mathfrak m$,
\begin{equation}\label{eq:framed:1}
M\sum_{z\in V_0}\phi_\alpha(t+z)\xi'(z)
                                \ \in\ k'\mathbb Z[\zeta_p,1/p].
\end{equation}
Here the indicated submodule at $P$ is embedded with the other local coordinates zero.

Fix $\alpha$, put $\mathcal G=\mathcal O(-m_\alpha)$, and take
\[
V=\Omega_C^1\otimes \mathcal G(\mathfrak m)\ \oplus V',
             \qquad \operatorname{rk}V'=r-2 .
\]
In rank two this choice dictates the finite determinant class. Otherwise choose the determinant of $V'$ so that $V\oplus \mathcal G$ restricts to the given $Y$ on the affine curve. Use the projection
$\lambda_0:V\to\Omega_C^1\otimes \mathcal G(\mathfrak m)$,
a nowhere vanishing section in the dual of
\[
\mathcal T'=H^1(V\mathcal G^{-1}(-\mathfrak m)).
\]
An element $e$ defines an extension of $\mathcal G$ by $V(-\mathfrak m)$. Push it out to $V$, obtaining $\mathcal E_e$ with a specified splitting over $\mathfrak m$. Indeed the original middle term maps on the level to the new one through $\mathcal G|_{\mathfrak m}$, since $V(-\mathfrak m)\to V$ is zero there. This gives the splitting. On the affine curve a splitting inducing this one exists by projectivity and reduction of Hom, and can be used to identify the finite module with the same $V\oplus \mathcal G$ for every $e$. In particular the volumes agree.

For $U=m_\gamma+l\infty$ the sections of $\mathcal E_e(U)$ are evaluated in the chosen level splitting, using the canonical trivialization of $\mathcal O(U)$ at $\mathfrak m$. A section above $x\in H^0(\mathcal G(U))$ with prescribed $V$-coordinate $y\in V(U)|_{\mathfrak m}$ exists exactly when
\begin{equation}\label{eq:framed:2}
xe+\delta(y)=0\quad\text{in }H^1(V(U)(-\mathfrak m))
\end{equation}
up to the sign convention for the connecting map $\delta$ of restriction. In fact on two local lifts the difference coming from the extension is $xe$, and the corrections giving the required value at the level have differences representing $\delta(y)$. Equivalently apply the boundary map to the sheaf surjection from $\mathcal E_e(U)$ to $\mathcal G(U)\oplus V(U)|_{\mathfrak m}$, whose kernel is $V(U)(-\mathfrak m)$. Its two restrictions give the original extension and the restriction exact sequence. The number of lifts in the solvable case is $q^{h^0(V(U)(-\mathfrak m))}$.

For each $U$ count these sections with weight $\phi_\gamma$ of their marked value. This counts exactly the corresponding linear combination of the $b_l$ in \eqref{count}. The terminal counts are independent of $e$ at large cutoff by Riemann--Roch, and all lower tails stabilize. Take the normalized Fourier coefficient in $e$ at $\lambda_0$, using a fixed nontrivial additive character of $\mathbb F_q$. By hypothesis it belongs to $k'\mathbb Z[\zeta_p,1/p]$. The common terms of \eqref{count} vanish in this coefficient, leaving $-W_Q$ times the sum of the coefficients of these section counts.

As in \eqref{eq:separate:4}, $x=0$ contributes nothing. For $x\ne0$, multiplication by $x$ on $H^1$ is onto. By \eqref{eq:framed:2} the sum is zero unless $\lambda_0=x\lambda_1$, with
$\lambda_1\in H^0(\Omega_C^1\otimes V^\vee(\mathfrak m)(-U))$.
In that case it has the same factor $q^{\chi(V(U)(-\mathfrak m))}$ as in \eqref{eq:separate:4} with the indicated twist, times the additive character of $\pm\langle\delta(y),\lambda_1\rangle$. Because $\lambda_0$ is nowhere vanishing, $x$ has no zero. This forces $\gamma=\alpha,l=0$ and $x\in\mathbb F_q^\times$ under the canonical trivialization of $\mathcal G(U)$. Changing $y$ to $x y$ makes the $w$ contributions identical by scalar invariance of $\phi_\alpha$. For $x=1$, the residue description of Serre duality identifies the character with the sum of the trace residues of the first component of $y$ in $\Omega_C^1(\mathfrak m)|_{\mathfrak m}$, up to sign. This follows directly by representing $\delta(y)$ by local lifts supported at the level and pairing with the projection. Its local character is primitive at every level prime.

It remains to justify the range of markings in \eqref{eq:framed:1}. Over each local ring the residue pairing of \S\ref{fullrank} identifies additive characters of a free module with dual rows, with a choice of local generator of the differential module. Nontriviality on the last power means that the dual row is primitive. All such rows are conjugate by the general linear group. Thus send $1$ in the $\mathcal G$ summand to $t$, send the other summand to $V_0$, and match the character with $\xi'$. In the all-markings case this is allowed. In rank at least three the kernel of the primitive functional in $V_0$ has a free summand of rank at least one. Scaling one of its basis vectors adjusts the determinant arbitrarily while retaining all the conditions. Relative to a chosen finite-module isomorphism the requested marking can therefore be made of determinant one and lifted by \eqref{eq:components:3}. This proves \eqref{eq:framed:1}, including the assertion for a single marking.

Put $b=k'/\gcd(k',M)$. Use Fourier inversion on $V_0$, with denominators powers of $p$. Take a mixed difference of $\phi_\alpha(t+z)$ using one increment supported on $P^{i_P-1}V_{0,P}$ at each $P\mid\mathfrak m$. Every nonprimitive frequency is killed by one such difference. Equation \eqref{eq:framed:1} therefore makes each of these integer differences zero modulo $b$, by rational algebraic integrality as in \S\ref{separate}. For each $P$ take a chosen lift and the omitted lift in the same fiber at depth $i_P$. They lie in a common affine chart. When $i_P=1$, a linear functional nonzero on both rows exists because two proper linear hyperplanes do not cover a vector space, even over the two-element field. For $i_P>1$ the reductions already agree projectively. Normalize by this functional, so the two rows differ in the last digit. Put the local choices together by Chinese remaindering. These pairs give exactly the mixed differences just considered on the chart where the chosen functional is one.
We apply this argument to cosets, keeping the scalar sum inside the Fourier coefficient.
For a profile $\mathbf i$ let $|\mathbf i|=\sum i_P$, let $\mathfrak m=\prod P^{i_P}$, and for $P\mid\mathfrak m$ write
\begin{equation}\label{eq:framed:3}
T_{P,i_P}=\operatorname{Map}(V_{P,i_P},\mathbb Z)/
                \operatorname{Map}(V_{P,i_P-1},\mathbb Z),\qquad
 T_{\mathbf i}=\bigoplus_{\alpha\in\mathcal C}
                        \bigotimes_{P\mid\mathfrak m} T_{P,i_P}.
\end{equation}
The denominator uses pullback by reduction, including the constants at depth one. All these groups are free. A coordinate system for the quotient is given by differences against a chosen lift in every fiber. In the tensor product use the mixed differences, one in each factor. Set $T_{\bf0}=\mathbb Z^{h_A}$ with trivial action. The same $C_*$ acts diagonally at every depth.

Let $\mathscr A(j)$ be generated by $\mathscr A_\varnothing$ and all division forms in \eqref{eq:fullcoeff:5} with nonzero label of exact order $\mathfrak m$ of size $|\mathbf i|\le j$. Here the generators at a nonzero label are the reciprocals $E_{b,v}$ themselves. Their local coordinates relative to $\mathfrak m$ are primitive rows at each prime of $\mathfrak m$ before quotienting by constant scalars. Let $\mathscr U(j)$ be its saturation in the weighted principal group, with $\mathscr U(0)=\mathscr A_\varnothing$. There are surjections
\begin{equation}\label{eq:framed:4}
\bigoplus_{|\mathbf i|=j}(T_{\mathbf i})_{C_*}
                           \longrightarrow \mathscr A(j)/\mathscr A(j-1)
                   \qquad(j>0).
\end{equation}
Indeed a sum on a reduction fiber for $i_P>1$ corresponds to all lifts of a fixed coset under $P^{-1}bY/bY$, hence reduces by \eqref{eq:fullcoeff:3} to a lower-order division value and an ideal discriminant. Replacing $P^{-1}b$ by a fixed representative only rescales the remaining labels. At depth one take the sum over the nonzero residue vectors. If another component is nonzero, subtract the term at the zero $P$-component from the sum over all lifts. If no other component is present, the product is the ideal discriminant itself. All ideal discriminants thus appearing lie in $\mathscr A_\varnothing$ by \eqref{isog}. The common scalar action changes each form by a constant.

The maps \eqref{eq:framed:4} are rational isomorphisms. Their total rational rank including $j=0$ is $h_A\prod_P |V_{P,a_P}|/w$, by telescoping the permutation characters and taking common scalar coinvariants, as in \eqref{eq:fullcoeff:6}. This is the exact rank by \S\ref{fullrank}. In particular a class of $\mathscr U(j)/\mathscr U(j-1)$ has well-defined rational top coordinates
\begin{equation}\label{eq:framed:5}
\frac1k\,{\mathcal N}\bar a_{\mathbf i}
                         \in (T_{\mathbf i}\otimes\mathbb Q)^{C_*},
             \qquad {\mathcal N}=\sum_{\lambda\in C_*}\lambda.
\end{equation}
Here choose $k>0$ with the $k$-th power in $\mathscr A(j)$, represent the exponents of this power on the basis symbols and take their class $\bar a_{\mathbf i}$ in \eqref{eq:framed:3}. Norm from coinvariants to invariants is an isomorphism over $\mathbb Q$. The resulting joint coordinate map is injective by saturation.

The coordinates \eqref{eq:framed:5} are integral. At $p$ this follows from \S\ref{fullcoeff} and \eqref{eq:framed:4}, which is an isomorphism over $\mathbb Z_{(p)}$ since its source is free there. Thus every step of the conductor filtration is primitive in the next after localization at $p$. We prove integrality at the other primes without assuming $w$ invertible.

A homogeneous unit whose $k$-th power is the indicated product transports, up to constants, to every full marking and component, as in \S\ref{fullcoeff}. Therefore the log differences of the product at equal-volume balls are divisible by $k$ at every marking. As in \S\ref{framed} first consider a single top profile and terms of smaller or equal depth at every prime. Take ambient $\mathfrak m^{-1}Y$ and level $\mathfrak m$, with each base lattice $bY$ now the kernel of reduction on its twist of the ambient module. In the equal-volume potential for a division form the count of its coset has coefficient $+1$, by \eqref{eq:fullcoeff:4}, together with the normalized base-discriminant term. Base terms, including the rational powers from $\mathscr A_\varnothing$, contribute zero to the framed Fourier coefficient used in \eqref{eq:framed:1}. Indeed $bY$ is the whole ambient twist multiplied by $\mathfrak m$, so its potential depends on the underlying extension without its splitting on the level. The character of the projection $\lambda_0$ is nontrivial on the kernel of
\[
H^1(V\mathcal G^{-1}(-\mathfrak m))\longrightarrow H^1(V\mathcal G^{-1}),
\]
because the image of the dual map consists of sections vanishing on the level as sections of the twisted sheaf. Hence the Fourier coefficient vanishes before any denominators for the base terms are introduced.

In \eqref{eq:framed:2} only $x\in\mathbb F_q^\times$ occurs for the chosen twist, and the marked value is $x(t+z)$ after the same rescaling of $y$. It is primitive at every prime, so division labels of lower conductor do not contribute. This time the coefficients of the cosets need not be scalar invariant. The sum over $x$ is exactly ${\mathcal N}a_\alpha(t+z)$. There is no additional $w$ and no factor $W_Q$ in the coset counts. Consequently, up to a power of $q$, the primitive Fourier coefficients of ${\mathcal N}a_\alpha$ on each affine chart are divisible by the prime-to-$p$ part $k'$ of $k$ in $\mathbb Z[\zeta_p,1/p]$.

The inversion argument of \S\ref{framed} applies to primitive vectors before quotienting by constant scalars with one small change. Two such vectors in a reduction fiber can be joined by a chain of pairs admitting a functional equal to one on both, without rescaling either vector. At depth one independent vectors work directly, and proportional ones can be joined through an independent vector. At higher depth write $v'=v+\varpi_P^{i_P-1}z$. If the residue of $z$ is independent of that of $v$, impose value zero on $z$ and value one on $v$. Otherwise, for unequal vectors, first change the last digit by a vector independent of the residue of $v$, then make the remaining change, also independent modulo $P$. Thus every required mixed difference is a sum of those on the charts by telescoping in each coordinate. This gives divisibility of ${\mathcal N}\bar a_{\mathbf i}$ by $k'$ in $T_{\mathbf i}$.

To isolate one profile of size $j$, choose independently $g_P\in\SL_r(A/P^{a_P})$ reducing to the identity at depth $i_P-1$ for $P\mid\mathfrak m$. Let it act trivially away from $P$. The operation $\prod_{P\mid\mathfrak m}(1-g_P)$ preserves divisibility at equal volume, by lifting with \eqref{eq:components:3}. Any different profile of size at most $j$ has a smaller coordinate on the support of $\mathfrak m$. The operation kills its labeled terms. The norm commutes with these operators. At depth one the special linear elementary operations each fix a primitive vector and generate a transitive group. At higher depth the congruence kernel is a $p$-group acting transitively on the lifts of each primitive row. To see this, take the row at the previous depth to the first basis row, prescribe the desired lift by operations in the last digit, and compensate the first diagonal unit on another coordinate. In the quotient by functions pulled back from the previous depth, a fixed class is represented by a function whose displacement under every generator is constant on each fiber. At depth one the fixed row makes that displacement zero. At greater depth the displacement on a fiber is a homomorphism from a $p$-group to a module killed by $k'$, so again is zero. Transitivity makes the representative constant on the fiber. This holds with every other factor as coefficients. Removing $1-g_P$ one at a time, using every choice of $g_P$, proves the asserted divisibility for the original profile.

By \eqref{eq:framed:4}--\eqref{eq:framed:5} the quotient
$\mathscr U(j)/(\mathscr U(j-1)+\mathscr A(j))$
embeds in
\begin{equation}\label{eq:framed:6}
\bigoplus_{|\mathbf i|=j}
                T_{\mathbf i}^{C_*}/{\mathcal N}T_{\mathbf i}.
\end{equation}
The inclusion uses the integrality just proved, and the norm subgroup in the image is the image of the generators. We compute the right side directly.

If some $i_P>1$, choose an equivariant section of reduction on the primitive vectors at this place. This is possible since $C_*$ acts freely on the set at the preceding depth. Differences from this section identify $T_{P,i_P}$ with a permutation module on free orbits. Tensoring a free permutation module with any free abelian group carrying a $C_*$-action, with the diagonal action, again gives a sum of copies of the regular module. In fact on the copy at $g$ apply $g^{-1}$ to its coefficient to remove the extra action. On a regular module every invariant is a norm. The summand is therefore zero.

If all nonzero $i_P=1$, each local factor is the quotient of a regular permutation module (a sum of regular modules) by the constant $\mathbb Z$. For a generator $\sigma$ of $C_*$, consider the two-periodic complex alternating $1-\sigma$ and $\mathcal N$. A free permutation module has zero cohomology, since on a regular orbit the vectors of sum zero are exactly the differences and the constant vectors are the norms. Tensor the local short exact sequence with the other factors. The middle term again has zero cohomology and the sequence stays exact since the factors are free abelian. The long exact sequence therefore shifts the cohomology by one. After all $j$ shifts the result is the cohomology of $\mathbb Z$ with trivial action, namely $\mathbb Z/w$ in even degrees and zero in odd degrees, with degree zero denoting invariants modulo norms. This proves that a nonzero summand of \eqref{eq:framed:6} occurs only for squarefree profiles with even $j$, when it is $C_{w}^{h_A}$.
\needspace{4\baselineskip}
\subsection{An integral resolution}\label{resolution}
Set $C_*=k^\times$, $m=w$, $\mathcal C_0=\langle[P_i]\rangle$, $h_0=[\mathcal C:\mathcal C_0]$. The following description keeps the individual rows before dividing by constant scalars.
\begin{theorem}\label{result:resolution:1}
On every principal component at a proper nonzero level, for all $r\ge2$,
\begin{equation}\label{eq:resolution:1}
{\displaystyle
       C_{\rm gen}
       =\widetilde{\mathcal U}_{\Gamma_Y(\mathfrak n)}/\mathscr A_{\mathfrak n}
          \ \simeq\ C_m^{\,h_0(2^{t-1}-1)} .}
\end{equation}
The same formula holds after taking weight-zero kernels on both sides of the inclusion of unit lattices. All classes have representatives pulled up from the radical of the level. More precisely there is a free integral group $\mathbb D$ on cosets modulo distribution relations, with an action of $C_*$, and $\mathbb D^+$ is its quotient by the zero-label symbols. There are compatible identifications
\begin{equation}\label{eq:resolution:2}
{\begin{aligned}
   \widetilde{\mathcal U}_{\Gamma_Y(\mathfrak n)}/\mathscr A_\varnothing
                   &\ \simeq\ (\mathbb D^+)^{C_*},\\
   \mathscr A_{\mathfrak n}/\mathscr A_\varnothing
                   &\ \simeq\ {\mathcal N}\mathbb D^+,\qquad
                           {\mathcal N}=\sum_{\lambda\in C_*}\lambda .
 \end{aligned}}
\end{equation}
\end{theorem}
\begin{proof}
Put $B_\alpha'=m_\alpha^{-1}$ and $\alpha+i=\alpha+[P_i]$. Choose generators satisfying
\begin{equation}\label{commsquare}
 P_i^{-1}B_\alpha'=c_{\alpha,i}B_{\alpha+i}',\qquad
 c_{\alpha,i}c_{\alpha+i,j}=c_{\alpha,j}c_{\alpha+j,i}.
\end{equation}
Indeed the principal fractional ideals involved generate a free abelian group. Choose lifts of a basis and extend multiplicatively. At $P_i$ fix a uniformizer $\varpi_i$ and one local basis of $Y$, used on all $B_\alpha'Y$. For a local label of exact order $P_i^{j_i}$, use $\varpi_i^{j_i}$ to obtain the primitive row $v_i\in V_{i,j_i}$ as in \S\ref{fullcoeff}. Depth zero has one label, zero. For the profile ${\bf j}$, with $0\le j_i\le a_i$, use
\[
X(\alpha,{\bf j},v),\qquad v\in\prod_i V_{i,j_i}.
\]
It denotes the coset of $B_\alpha'Y$ with those labels, including the zero coset. If using \eqref{eq:fullrank:1} at the full modulus one simply converts to the corresponding row modulo $\mathfrak n$ by multiplication by $\rho$. At this stage we retain all labels before taking the quotient by common scalars. Let $L_{\bf j}$ be the free abelian group on these symbols over all $\alpha$.

There are commuting shifts $\tau_i$ on this system. They replace $\alpha$ by $\alpha+i$, multiply a nonzero $v_j$ for $j\ne i$ by $c_{\alpha,i}^{-1}$ locally, and multiply a nonzero $v_i$ by $(\varpi_i c_{\alpha,i})^{-1}$. These are local units by the choice of the $m_\alpha$. Write $1_i$ for the profile with just the single entry one at $i$. For $j_i<a_i$ define $F_i$ on $L_{\bf j}$ by the following rule.

At $j_i>0$ take the sum over all lifts of $v_i$ at depth $j_i+1$.

At $j_i=0$ take the symbol itself plus the sum over all nonzero first-depth rows in that position.

Keep all other entries fixed. In terms of cosets in $K^r$ this is the partition of a coset of $P_i^{-1} B_\alpha'Y$ into cosets of $B_\alpha'Y$, before applying the homothety $c_{\alpha,i}^{-1}$. After applying it one obtains $\tau_i X$. Choose the relations
\begin{equation}\label{eq:resolution:3}
(F_i-\tau_i)X=0,\qquad
   \mathbb D=\bigoplus_{\bf j} L_{\bf j}\Big/\langle\text{these relations}\rangle,
   \qquad
   \mathbb D^+=\mathbb D/L_{\bf0}.
\end{equation}
Here and below the quotient in the middle is taken on the whole direct sum. These relations hold for \eqref{eq:fullcoeff:2}, by additivity including at the zero label. Modulo the base span the nonzero symbols can equivalently be sent to the division reciprocals themselves. The shifts, partitions and reduction maps at distinct places commute by the scalar squares and the permutation of each full lifting fiber.

In chain degree $j$ take
\begin{equation}\label{eq:resolution:4}
K_j=\bigoplus_{\substack{S\subseteq\{1,\ldots,t\},\, |S|=j\\
                     0\le j_i\le a_i-{\bf1}_{i\in S}}} L_{\bf j}[S].
\end{equation}
The bracket indicates an additional index, with no group action. The differential removes $i\in S$ and applies $F_i-\tau_i$ with sign $(-1)^{\#\{b\in S:b<i\}}$. It squares to zero by commutation. Filter by $|{\bf j}|+|S|$, where $|{\bf j}|=\sum j_i$. In the associated graded keep the total profile ${\bf j}+{\bf1}_S$ fixed. The differential now uses just the sums over lifts, including only nonzero lifts at depth one. For each class the resulting complex is a tensor product over the positive entries of the total profile of the two-term complexes
\[
\mathbb Z[V_{i,l-1}]\longrightarrow\mathbb Z[V_{i,l}],
            \qquad v\longmapsto\sum_{u\mapsto v} u .
\]
The notation on the right means basis elements. Each injection is split over $\mathbb Z$ by selecting one lift of each row at the preceding depth, since the fibers are disjoint and nonempty. These complexes are direct sums of contractible complexes and their free cokernels in degree zero. Thus the graded complex is exact in positive degrees, with degree-zero groups the $T_{\bf j}$ of \eqref{eq:framed:3}, identifying a basis element with its indicator. This includes $L_{\bf0}$ for the zero profile.

The same assertions on exactness and the filtration of degree-zero homology follow integrally for \eqref{eq:resolution:4}. One can successively remove the highest filtered part of any positive-degree cycle by subtracting a boundary. The same removal on a chain of degree one whose boundary has lower filtration shows strictness of its image. Thus $K_\bullet$ resolves $\mathbb D$, the image of $L_{\bf0}$ is free and primitive, and the induced filtration has precisely these free graded groups. Quotienting $K_0$ by $L_{\bf0}$ gives a resolution $K_\bullet^+$ for $\mathbb D^+$. All constructions commute with the common scalar action, and with the coordinate actions of the local special linear groups. The splittings obtained by selecting lifts need not be equivariant.

Consequently the rank computation of \S\ref{framed} gives an isomorphism
\begin{equation}\label{eq:resolution:5}
(\mathbb D^+\otimes\mathbb Q)_{C_*}
       \ \xrightarrow{\ \sim\ }\
       (\widetilde{\mathcal U}_{\Gamma_Y(\mathfrak n)}
                               /\mathscr A_\varnothing)\otimes\mathbb Q,
         \qquad X(\alpha,{\bf j},v)\longmapsto [E_{B_\alpha',v}]
                         \quad({\bf j}\ne{\bf0}).
\end{equation}
Indeed the target is spanned by these images by Theorem~\ref{result:fullrank:1}, and the equal dimensions follow by telescoping the permutation characters. Use the just specified conversion of labels. Define $\Phi$ on the target to be the inverse followed by the norm to rational invariants. It maps the generator lattice modulo the base onto ${\mathcal N}\mathbb D^+$.

Formula \eqref{eq:framed:5} proved integrality of the leading coordinates of any unit $V$. We show that $\Phi(V)$ itself belongs to $\mathbb D^+$. This extra step is necessary because lower coordinates of a rational combination could have further denominators.

Use induction on the smallest conductor filtration step $j$ containing the class of $V$ rationally. The base is trivial. The group $G^1_{\mathfrak n}=\prod_i\mathrm{SL}_r(A/P_i^{a_i})$ acts through \eqref{eq:components:3}. On the quotient of the integral top invariants by the norms in \eqref{eq:framed:6} this action is trivial. For a nonsquarefree profile the group there is zero. For a squarefree profile the successive shifts by the two-periodic complex in \S\ref{framed} are natural for this action, and the final copy of $\mathbb Z$ per class has trivial action. Therefore for every $g\in G^1_{\mathfrak n}$ the top coordinates of $(g-1)\Phi(V)$ are norms. Subtract norms of lifts in \eqref{eq:resolution:3} at the same step. They come from division forms. The resulting vector belongs to a unit of smaller step, hence is integral by induction. Thus $\Phi(V)\bmod\mathbb D^+$ is $G^1_{\mathfrak n}$-fixed.

This class has finite order prime to $p$ by \S\ref{fullcoeff}. There are no such nonzero $G^1_{\mathfrak n}$-fixed classes in $(\mathbb D^+\otimes\mathbb Q)/\mathbb D^+$. To see this take a common denominator $k$ prime to $p$ and work modulo $k$ in the free filtration of \eqref{eq:resolution:4}. Each nonzero profile has at least one positive entry. At depth one an invariant function modulo constants has constant differences under every elementary matrix. Each such matrix fixes a primitive row, so each difference vanishes, and transitivity makes the function constant. At depth $l>1$ use the kernel from depth $l$ to $l-1$ in the local special linear group. Its $p$-power order is invertible modulo $k$ and it acts transitively on each fiber, as in \S\ref{framed}. Its invariants in the quotient by functions pulled back from the preceding depth vanish by averaging. The other tensor factors are free with the chosen local group acting trivially. This proves vanishing in each graded piece and hence on the whole quotient. The induction proves
\begin{equation}\label{eq:resolution:6}
\Phi(V)\in(\mathbb D^+)^{C_*}.
\end{equation}
For a cyclic group with generator $\sigma$ write $\widehat H^j$ for cohomology of the doubly infinite complex with arrows $1-\sigma$ out of even degrees and ${\mathcal N}$ out of odd degrees. In particular $\widehat H^0$ is invariants modulo norms. We claim
\begin{equation}\label{eq:resolution:7}
\widehat H^0(C_*,\mathbb D^+)
       \simeq \bigoplus_{\substack{2\le j\le t\\j\ {\rm even}}}
              H_j\bigl(\mathbb Z^t,(\mathbb Z/m)[\mathcal C]\bigr)
       \simeq C_m^{\,h_0(2^{t-1}-1)}.
\end{equation}
Here the $i$-th generator of $\mathbb Z^t$ acts by the shift $[P_i]$. We give the computation including the integral extension issue.

Apply the cyclic complex vertically to the resolution $K_\bullet^+$, using total degree equal to vertical degree minus chain degree, with the usual sign on one differential. This computes the cyclic cohomology of $\mathbb D^+$ by exactness of the horizontal resolution. All filtrations needed for this calculation are finite in each total degree because $0\le j\le t$. Equivalently the augmented horizontal rows are exact, and one removes a total cocycle in the augmented complex by successively solving the horizontal equations, starting with the smallest horizontal chain degree and increasing it, at most $t+2$ steps.

The terms with ${\bf j}\ne{\bf0}$ form a subcomplex. They are free permutation modules for the common scalar action and have exact vertical complexes, so their total complex is exact, now by solving from highest to lowest chain degree. In the remaining quotient there is one $\mathbb Z[\mathcal C]$ for each nonempty $S$, in chain degree $|S|$, with trivial scalar action. The horizontal differential removes $i\in S$ by $1-\tau_i$ with its alternating sign, where only translation of the class remains. There is no horizontal degree-zero term. The vertical arrows alternate zero and multiplication by $m$. The total complex consequently splits as a direct sum of two-row complexes, each with the map $m$ between copies of the same free horizontal complex. Each may be replaced by the horizontal complex reduced modulo $m$ in the even vertical row, since multiplication by $m$ is injective. At total degree zero the even positive chain homology groups remain. Removing horizontal degree zero does not affect homology in degrees at least two. This proves the first isomorphism in \eqref{eq:resolution:7}, and in particular no extensions of exponent $m^2$ can arise.

For the second isomorphism one can use the cubical tiling of $\mathbb R^t$. For each coset of $\mathcal C_0$ the horizontal complex with degree zero restored is the cellular chain complex of the quotient by the full lattice
\[
\{a\in\mathbb Z^t:\textstyle\sum a_i[P_i]=0\}.
\]
The vertices are the classes in that coset, the oriented cubes at each vertex are indexed by the subsets $S$, and the two opposite faces give precisely the difference of the indicated translates, up to orientation. The quotient is a real $t$-torus, whose homology with $\mathbb Z/m$ coefficients is free of rank $\binom tj$ in degree $j$, as is seen from the usual product cell structure with one vertex and one edge per circle. Summing over the nonempty even subsets gives \eqref{eq:resolution:7}. For $m=1$ all the groups in \eqref{eq:resolution:7} are zero.

The calculation shows two further functorial facts. The inclusion from the radical of the level induces an isomorphism on \eqref{eq:resolution:7}, since it is the identity on the remaining empty-label complex. For $Y$ replaced by $A\oplus Y$, send a symbol to zero if the first coordinate of its label at any place is nonzero, and otherwise delete the first coordinate at every place. This is a chain map in \eqref{eq:resolution:4}. In each fiber the lifts on the indicated subspace are precisely the lifts for the lower rank. The map again induces the identity on the empty-label complex and therefore is an isomorphism on \eqref{eq:resolution:7}.
\begin{equation}\label{deletion}
  \partial_1:\widehat{\mathbb D}^{+}\longrightarrow\mathbb D^+,\qquad
  [\alpha,(v_1,v')]\longmapsto
  \begin{cases}[\alpha,v']&v_1=0,\\0&v_1\ne0.\end{cases}
\end{equation}
Here the hat denotes the symbols for $A\oplus Y$.
\needspace{4\baselineskip}
\par\smallskip\noindent\emph{Lifting the integral invariants.}
If $\pi T\subseteq T'\subseteq T$ and the codimension of $T'/\pi T$ is $k$, then
\begin{equation}\label{hcount}
 \log_Q|\mathfrak h_Y|_T-\log_Q|\mathfrak h_Y|_{T'}\equiv k\bmod m .
\end{equation}
Indeed the terminal counts in \eqref{count} differ by a factor of $Q^k$. Upon division by $Q-1$ their difference is congruent to $k$, and the other differences are multiples of $m$.
The existence part of \eqref{eq:resolution:2} is the main point. Take
\[
y\in(\mathbb D^+)^{C_*},\qquad
     x\in\mathbb D^{C_*}\text{ lifting }y,\qquad
     x_0=\sum a_{\alpha,{\bf j},v} X(\alpha,{\bf j},v)\in K_0
                   \text{ lifting }x .
\]
Every lift to $\mathbb D$ is invariant, since the differences under scalars would give a homomorphism to the trivial torsion-free module $L_{\bf0}$. The lift $x_0$ to the free symbols is integral and need not be invariant. Put
\begin{equation}\label{eq:angularcounts:1}
U(x_0)=\prod_{\alpha,{\bf j}\ne{\bf0},v}
                      E_{B_\alpha',v}^{\,a_{\alpha,{\bf j},v}} .
\end{equation}
In \eqref{eq:resolution:5} this gives $\Phi(U(x_0))=m y$. We will remove an explicitly computable power of $\mathfrak h_Y$ so that division by $m$ is possible as an invariant weighted unit. It is enough to treat $m>1$.

For a ball $T$ and $z\in\bar T-\{0\}$, define on a symbol $X$ with corresponding coset $\mathfrak b_X\subset K^r$
\begin{equation}\label{eq:angularcounts:2}
D_{T,z}(X)=\sum_{l\in\mathbb Z}
     \left(\#\{u'\in\mathfrak b_X:\pi^l u'\in T,\
                              \pi^l u'\bmod\pi T=z\}-{\bf1}_{l>0}\right)
                           \quad\text{in }\mathbb Z/m .
\end{equation}
This is a finite sum in the indicated ring. Every nonempty fiber is an affine space over $\mathbb F_q$, so its size is one modulo $m$. Fix a representative of the coset and let $\mathcal V$ be the bundle of its difference lattice with stalk lattice $T$ at infinity. Evaluation of $\mathcal V(l\infty)$ onto $\pi^{-l}T/\pi^{1-l}T$ is surjective for large $l$, since $H^1(C,\mathcal V((l-1)\infty))=0$. The representative then lies in $\pi^{-l}T$ at infinity, so subtracting its jet gives a solution also in the translated coset. For sufficiently negative $l$ it is empty since $z\ne0$. The same definition applies to an arbitrary coset of a lattice. It is additive on partitions into cosets of a sublattice, because the number of parts is a power of $q$. Under a homothety $c$ of the coset,
\begin{equation}\label{eq:angularcounts:3}
D_{T,z}(c\mathfrak b)
         =D_{T,\operatorname{sgn}_\pi(c)^{-1}z}(\mathfrak b)
                                                     +v_\infty(c).
\end{equation}
Indeed the summation variable on the right is $l+v_\infty(c)$. Thus a homothety acts both on the residue label and by an additive translation.

For $T'$ between $T$ and $\pi T$, let $\mathscr J=T'/\pi T$. Then
\begin{equation}\label{eq:angularcounts:4}
\log_Q|U(x_0)|_T-\log_Q|U(x_0)|_{T'}
            \equiv\sum_{z\in\bar T-\mathscr J}D_{T,z}(x_0)\pmod m .
\end{equation}
To see this, take the exponential product for a division reciprocal with lattice $Z$ and argument $v$. In its logarithm the nonzero rows of $Z$ occur with sign $+1$ and the rows of $v+Z$ with sign $-1$. In passing from $T$ to $T'$ the logarithmic norm of a row $u$ increases by one precisely when its normalization $\pi^l u\in T-\pi T$ reduces outside $\mathscr J$, and is unchanged otherwise. Subtracting the two logarithms therefore counts the coset with positive sign and the lattice with negative sign. The comparison may be made on finite products by truncating both sets at the same norm, since the paired factors have absolute value one beyond that bound. Each zero-coset count difference is zero modulo $m$, since both nonempty counts are powers of $q$. This also permits the zero labels of $x_0$ in \eqref{eq:angularcounts:4}. The subtractions in \eqref{eq:angularcounts:2} sum to zero because $m$ divides $Q^r-|\mathscr J|$.

For the lift $x_0$ above put
\begin{equation}\label{eq:angularcounts:5}
\delta(x_0)=
               \sum_{\lambda\in\mathbb F_Q^\times}D_{T,\lambda z}(x_0)
                                               \quad\bmod m .
\end{equation}
This element is independent of the ball $T$, the chosen residue direction $z\ne0$, the marking and the underlying projective module $Y$ of this rank. By independence of a marking we mean that the \emph{same abstract labels} are interpreted with that marking. The function can depend on the integral free-symbol representative $x_0$. We need no independence of that representative before passing to the quotient by the base lattice.

Compare any two sets of data $(Y,T,z)$, $(Y',T',z')$ with their markings. Write $V=\operatorname{Map}(\mathbb F_Q^\times,\mathbb Z/m)$ with the scalar action $(a f)(\lambda)=f(a^{-1}\lambda)$ for $a\in C_*$. Make a bounded chain complex $J_j$ with one copy of $V$ at $(\alpha,S)$ for each $|S|=j$. The face removing $i\in S$, with the sign of \eqref{eq:resolution:4}, sends a function $f$ at $\alpha$ to the two entries
\[
f(\lambda_{\beta,i}^{-1}\lambda)
                    \text{ at }\beta,\qquad -f(\lambda)\text{ at }\alpha,
               \qquad \beta=\alpha-i ,
\]
on the face $S-\{i\}$. As before $\lambda_{\beta,i}=\operatorname{sgn}_\pi c_{\beta,i}$. These face operators commute before the alternating signs by \eqref{commsquare}. The linear functional summing over classes and all arguments on $J_0$ annihilates its boundaries.

Use the isomorphic source resolution with face $F_i\tau_i^{-1}-1$ instead of $F_i-\tau_i$, applied on the same lower-depth module. The isomorphism to the original complex in the copy indexed by $S$ is $\prod_{i\in S}\tau_i^{-1}$. Indeed the shifts commute and those with index different from $i$ commute with $F_i$. Chain degree zero is unchanged. On $X=X(\alpha,{\bf j},v)[S]$ take the function
\[
\lambda\longmapsto D_{T,\lambda z}(X)-D_{T',\lambda z'}(X)
\]
in the copy $(\alpha,S)$ of $J_j$, with the corresponding interpretations of the labels. This defines an equivariant chain map from the modified $K_\bullet$ to $J_\bullet$. In fact the refined cosets of $\tau_i^{-1}X$, including the same symbol at depth zero as specified in $F_i$, partition the coset $c_{\beta,i}\mathfrak b_X$. By \eqref{eq:angularcounts:3} the two additive shifts $v_\infty(c_{\beta,i})$ cancel in the difference of the two evaluations. The remaining argument change is exactly $\lambda\mapsto\lambda_{\beta,i}^{-1}\lambda$. This proves the chain-map assertion. Equivariance follows either from the fiber definition or by scaling every vector by the same $a\in\mathbb F_q^\times$.

Use these modified face maps, denoted by $\partial$. Since $x$ is invariant and the source is a resolution, there are chains $x_i$ with
\[
(1-\sigma)x_0=\partial x_1,\qquad
          {\mathcal N}x_1=\partial x_2,\qquad
     (1-\sigma)x_2=\partial x_3,\quad\ldots
\]
ending with zero for the vertical image of the last chain. The alternating vertical maps compose to zero, which gives each lift by exactness. Their images in $J_i$ satisfy the same equations. On every $J_i$ the alternating vertical maps are exact, because the action on $\mathbb F_Q^\times$ is free and on a regular orbit the kernel of the sum is the image of the difference, even over $\mathbb Z/m$. Starting with the last image, write it as the preceding vertical map of a chain. Subtract the boundary of that chain from the next lower image. Its required vertical image is now zero. Continue downward. This gives the image of $x_0$ in $J_0$ as a norm plus a horizontal boundary. Summing over all arguments and classes kills the boundary by its formula, and kills the norm since $m=0$ in $\mathbb Z/m$. This sum is precisely the difference of the two expressions \eqref{eq:angularcounts:5}. The claim follows.

Each nonzero $\mathbb F_Q$-line of $\bar T$ outside $\mathscr J$ contributes $\delta(x_0)$ in \eqref{eq:angularcounts:4}. Their number is $(Q^r-Q^{r-k})/(Q-1)\equiv k\bmod m$ for $k=\operatorname{codim}\mathscr J$. Using \eqref{hcount} we conclude
\begin{equation}\label{eq:angularcounts:6}
Z(x_0)=U(x_0)\mathfrak h_Y^{-\hat\delta(x_0)}
\end{equation}
has all log differences divisible by $m$, and its weight is divisible by $m$ by taking $T'=\pi T$. Here the hat means any integer lift. Divide by a power of a weight-one division reciprocal to obtain weight zero. Its integral van der Put transform is divisible by $m$, so the integral isomorphism of \cite[Thms.~3.11, 4.16]{Gv} gives an analytic root up to a constant. Restoring the divided power and taking a root of the constant gives a homogeneous analytic $m$-th root on each component. For $r\ge3$ this root is invariant by \S\ref{parachar}, so its $\Phi$-coordinate is $y$. This proves surjectivity there.

\par\smallskip\noindent\emph{Passage to rank two.}
For the passage from rank three to two use $\widehat Y=A\oplus Y$ and extend the given marking in the last two coordinates. Let $V$ be an invariant root obtained in rank three. Use the parameter $t=1/e_{\mathfrak nYz'}(z_1)$.
For $B'=B_\alpha'$ put $\Lambda'=B'Y z'$. The rank-three periods are $B' z_1+\Lambda'$. For $0\ne x\in\mathfrak n^{-1}B'$ write
\[
R_x(X)=x I_{x^{-1}\Lambda'|\mathfrak nY z'}(X).
\]
Here $R_x(t^{-1})=e_{\Lambda'}(x z_1)$. Write $u'$ for the lower exponential value. If the first entry of a nonzero label is zero in $\mathfrak n^{-1}B'/B'$, choose the representative zero. The reciprocal is
\[
 (u')^{-1}\prod_{0\ne a\in B'}\bigl(1-u'/R_a(t^{-1})\bigr)^{-1}.
\]
Each factor in the product has constant term one and its error has order at least $\deg_X R_a$, tending to infinity with $\deg a$. On a fixed lower affinoid the exponential product converges uniformly on a sufficiently small cusp tube by \cite[\S9, Thm.~9.13]{G7}, using here the full translation parameter $t$. The first coefficient is therefore the lower reciprocal. For a representative $x\notin B'$ the value $u'$ may be zero and the division value before inversion is
\begin{equation}\label{eq:leading:1}
(R_x(t^{-1})+u')\prod_{0\ne a\in B'}
                 \frac{R_{a-x}(t^{-1})-u'}{R_a(t^{-1})}.
\end{equation}
By the same convergence, only the finitely many $a$ of degree at most $\deg x$ affect the first coefficient in the product, since $R_{a-x}=R_a-R_x$ and their degrees in $X$ are proportional to $q^{2\deg(a-x)}$ and $q^{2\deg a}$. The leading coefficient is independent of $u'$, and is a product modulo scalars of relative isogeny coefficients between ideal twists of $Y$. These are units in \eqref{eq:fullcoeff:1} by \eqref{isog}. The same assertion holds for the first coefficient of $\mathfrak h_{\widehat Y}$. For its $(Q-1)$-th power use the two action coefficients defining $\Delta_{\widehat Y}$, refining the level in the parameter to include their torsion. Returning to $t$ only changes first coefficients by powers of the leading coefficient of a relative ideal isogeny on $Y$, by \eqref{eq:appendboundary:2}--\eqref{eq:appendboundary:3} or directly by composing exponentials. Thus the leading coefficient of $\mathfrak h_{\widehat Y}$ lies in the rational span of the base twists and is in their saturation once it is viewed as a principal-level unit.

Translation invariance under $\mathfrak nY$ gives a Laurent expansion on the punctured cusp tube locally over each lower period domain in the chart of \S\ref{appendboundary}. The displayed products show that the order of $V^m$ is constant and its first coefficient nowhere vanishing. Consequently $V$ itself has an integral constant order and nowhere vanishing first coefficient, with compatible coefficients on overlaps. This argument also applies to $\mathfrak h_{\widehat Y}$ using its $(Q-1)$-th power. Acting by $\operatorname{diag}(1,\gamma)$ with $\gamma\in\Gamma_Y(\mathfrak n)$ preserves the parameter, and scaling $z$ by $c$ scales $t$ by $c^{-1}$. Hence the first coefficient has trivial character and integral weight equal to the original weight minus its order. These assertions place it in the indicated weighted unit group by Lemma~\ref{result:transport:1} after a weight adjustment. Hence \eqref{eq:leading:1} uses the full translation parameter.

We first prove surjectivity in \eqref{eq:resolution:2} at rank two. By the empty-label calculation for \eqref{deletion} the map on invariants modulo norms from rank three to rank two is an isomorphism. Take any desired class, lift its corresponding class in rank three by \eqref{eq:angularcounts:6}, and take the first coefficient in the full cusp chart as above. Formula \eqref{eq:leading:1} and its proof work at every level, since they only use the inclusion $x\in\mathfrak n^{-1}B_\alpha'$. A label with first coordinate zero gives the lower label. All other labels and the base contribution give elements rationally in the span of the lower base lattice. Hence the $\Phi$-coordinate of this first coefficient is exactly the image, under the deletion map \eqref{deletion}, of the rank-three coordinate. In fact this can be checked after multiplication by $m$ in rational coordinates, where it is just \eqref{eq:angularcounts:1}. The first coefficient is an invariant weighted unit as proved at \eqref{eq:leading:1}. We have thus obtained every class modulo norms, and the norms themselves are already the image of the division products. This proves \eqref{eq:resolution:2} and hence \eqref{eq:resolution:1}.
\end{proof}

\needspace{4\baselineskip}
\subsection{Orbit products and constant multipliers}\label{orbitbasis}
Here and in \S\ref{permutation} fix $r=2$, $\mathfrak n\ne A$, $m=q-1$. Use the full group $\mathscr T$ of upper triangular matrices over $R_{\mathfrak n}$ with determinant a common constant, retaining its center. Write $\mathscr T^1=\prod_i \mathscr T_i^1$ for the upper triangular determinant-one subgroup. Put
\begin{equation}\label{eq:orbitbasis:1}
U_I=(A/I)^\times/\mathbb F_q^\times,\qquad U_A=1,\qquad
      b(\mathfrak a)=\sum_{l\mid\mathfrak a}
                                 |U_{(l,\mathfrak a/l)}|,\qquad b(A)=1.
\end{equation}
Thus $h_A b(\mathfrak n)$ is the full geometric number of cusps, and $b_l=|U_{m(l)}|$. Keep $B_\alpha'=m_\alpha^{-1}$ for the twists. A \emph{fixed class} of forms upstairs means fixed modulo constants, with the multiplier still to be imposed. In particular the weight is retained.

At one place and depth $a>0$ use the $\mathscr T_i^1$-orbits on primitive rows over $A/P_i^a$. They have the same description as in \S\ref{appendboundary} with the two entries interchanged and no quotient by constants. Namely, at first-entry valuation $j=0,a$ there is one orbit each. At $0<j<a$ the orbit is labeled by
\[
v_2(v_1/\varpi_i^j)\bmod P_i^{\min(j,a-j)} .
\]
At depth zero take a single orbit. On going from depth $a-1$ to $a$, omit one orbit over each orbit at the preceding depth, equivariantly for the residual determinant $\lambda\in\mathbb F_q^\times$. This is possible. At depth one omit an endpoint. At later depths lift each endpoint to the corresponding endpoint. For an intermediate orbit the residual action on its label is free, so choose a lift of one representative and transport it. Retain the unique depth-zero orbit. Take the products of all retained choices, then the orbits of the simultaneous determinant. Use the same local coordinates to pass from exact-depth rows to the full additive labels before taking the scalar quotient as in \S\ref{resolution}. Equivalently one may use compatible local powers of $\varpi_i$ in place of $\rho$, converting by the unit factors when applying \eqref{eq:fullrank:1}.

Each resulting orbit is a $\mathscr T$-orbit $O$ of rows before quotienting by constant scalars, stable under $C_*=\mathbb F_q^\times$ by scalar matrices. Exclude the all-zero orbit. Choose one row from each common scalar orbit in $O$ and put
\begin{equation}\label{eq:orbitbasis:2}
V_{\alpha,O}=\prod_{v\in O/C_*} E_{B_\alpha',v}.
\end{equation}
Changing the choices affects only the scalar. The weight is $|O|/m$.

\Needspace{10\baselineskip}
\begin{theorem}\label{result:orbitbasis:1}
On one full principal component the group of fixed classes
$(\widetilde{\mathcal U}_{\Gamma_{\rm f}})^{\mathscr T}$ has an integral basis consisting of a basis of \eqref{eq:fullcoeff:1} and all \eqref{eq:orbitbasis:2} for the retained nonzero orbits, for every twist. There are exactly $b(\mathfrak n)-1$ such orbits for each twist. Allowing all nonzero orbits instead gives a generating family. The kernel of the multiplier on this group, taken in the cone convention, is the weighted parabolic group. Its index is exactly
\begin{equation}\label{eq:orbitbasis:3}
m^{t+1}.
\end{equation}
The weight-zero kernel inside the latter group is the full group $\mathcal U_{\Gamma_0}$.
\end{theorem}

\begin{proof}
First consider the resolution \eqref{eq:resolution:4} for $\mathbb D$. In its associated graded at total profile ${\bf j}$, the local two-term complex in a positive coordinate is the pullback of functions from the preceding depth to the current depth. The action of $\mathscr T_i^1$ on these functions factors through its reduction to that depth, which is surjective by triangular lifting. After invariants this is the injection on the corresponding orbit sets. The invariants of the local cokernel are its cokernel integrally. Indeed $H^1(G_0',\mathbb Z[X'])=0$ for a finite permutation set under a finite group $G_0'$. To see this, a cocycle is a coboundary over $\mathbb Q$ by averaging. A rational primitive has constant residues modulo $\mathbb Z$ on each orbit, so subtracting rational orbit constants supplies an integral primitive. Apply this to the functions at the preceding depth. The notation $H^1(G_0',-)$ here denotes ordinary group cohomology.

The local group acts on its own tensor factor and all the other ones are free abelian. Thus taking the product of the local determinant-one invariants gives the tensor product of the orbit complexes, and the invariants of the graded cokernel likewise give the tensor product of the orbit cokernels. This follows one factor at a time, using integral bases in the other factors. For the remaining simultaneous determinant each orbit injection splits equivariantly by the chosen section. Its cokernel has the permutation basis of the retained lifts, since the omitted indicator in a fiber equals the pullback of the corresponding indicator at the preceding depth minus the sum of the other indicators in that fiber. The associated graded complex on taking $\mathscr T$-invariants is therefore exact in positive degrees, with the asserted orbit-sum basis for its degree-zero homology. Indeed the contractible summands coming from the split injections remain contractible after taking the simultaneous determinant invariants. This step works even at primes dividing $m$.

The original chain groups are direct sums by profiles. Taking their invariants commutes with forming these graded chain groups. In degree-zero homology each of the indicated graded invariant classes has a lift given by the same orbit sum in $K_0$. Successive subtraction by filtration now proves that $K_\bullet^{\mathscr T}$ is an integral resolution of $\mathbb D^{\mathscr T}$, and that the lifts form its homology basis. More explicitly the graded basis generates the possible leading terms of fixed classes, the lifts realize every one, and the usual highest-term removal proves exactness at the chain groups. This also proves independence by taking the largest filtration in a relation. Passing to $(\mathbb D^+)^{\mathscr T}$ just deletes the zero labels. Any lift through the zero-label subgroup is fixed because the differences would define a homomorphism from the finite $\mathscr T$ to that trivial free abelian subgroup. At the level of ranks the number of retained orbit products including zero is $b(\mathfrak n)$ per class. One can see this by telescoping the split permutation modules in each coordinate to the primitive orbit module of depth $a_i$, then taking simultaneous determinant invariants. Swapping the two row coordinates identifies the counts with the column counts of \S\ref{appendboundary}.

The identification \eqref{eq:resolution:2} is compatible with this $\mathscr T$-action. Although only determinant-one equivariance was needed there, the rational map \eqref{eq:resolution:5} intertwines any lift from \eqref{eq:components:3}, by the action on the division labels and on the twists. Its integral restriction has the same property. A retained orbit sum is exactly the norm of one representative per common scalar orbit, since the common scalar action is free on nonzero labels. Thus its image is realized by the fixed class of \eqref{eq:orbitbasis:2}, and the base \eqref{eq:fullcoeff:1} is fixed modulo constants by the line calculation of \S\ref{separate}. Independence and generation follow from \eqref{eq:resolution:2}.

For each $g\in \mathscr T$ write $vg=a_v(g)v'$ in the chosen representatives of $O/C_*$, with $a_v(g)\in C_*$. The multiplier of \eqref{eq:orbitbasis:2} is
\begin{equation}\label{eq:orbitbasis:4}
\chi_{\alpha,O}(g)=\prod_{v\in O/C_*} a_v(g)^{-1}.
\end{equation}
This follows from linearity of the exponential over $\mathbb F_q$. In \eqref{eq:fullcoeff:1} use the level-one common lattice $Y$, set $S_0'=\sum q^{2b_\alpha}c_\alpha$, and use the multiplier
\begin{equation}\label{eq:orbitbasis:5}
(\det g)^{\,\sum b_\alpha c_\alpha-S_0'/(ms)} .
\end{equation}
Indeed these are exactly the exponents on dividing \eqref{eq:separate:8} by $M$. All characters thus have values in $C_*$. They kill the $p$-group kernel of the projection to the determinant and all first diagonal residues. On this quotient the full group of characters to $C_*$ is generated by the determinant and the $t$ individual residue norms, by cyclicity and the surjectivity of finite-field norms.

All of them occur. The base contains $\mathfrak h_Y$, giving the inverse determinant. At depth one at $P_i$, zero elsewhere, take the orbit of rows with first coordinate nonzero. On a diagonal element with first entry $z_i$ the product \eqref{eq:orbitbasis:4} is $\operatorname{Nm}_i(z_i)^{-N_i}=\operatorname{Nm}_i(z_i)^{-1}$. Indeed choose first-coordinate representatives for the lines in $k_i$ and take every second coordinate. The product of the first-coordinate scalings is the norm by the determinant calculation of \S\ref{separate}, once per possible second coordinate. It suffices here to use the generating family allowing all orbits. This proves the exact index \eqref{eq:orbitbasis:3}. Taking the kernel and then imposing weight zero proves the last assertions.
\end{proof}

For the basis just constructed form the square matrix $L_{\mathscr T}$ with columns the full-level orders evaluated at one cusp per $\mathscr T$-orbit. The base columns are $N\sum_\alpha c_\alpha B_{[a]-\alpha}/W_Q$ by \eqref{eq:ordermatrix:2}. The other columns are sums of \eqref{eq:fullrank:1} over $O/C_*$. On basis coefficients take the kernel of \eqref{eq:orbitbasis:4}--\eqref{eq:orbitbasis:5} on the determinant and the $t$ residue generators. Take the kernel of the integer weight row as well. If $J_{\mathscr T}$ is a basis of the resulting sublattice, then
\begin{equation}\label{eq:orbitbasis:6}
{\mathcal P_{\Gamma_0}
           =\operatorname{im}\left[
              \operatorname{diag}\bigl(e_l/(mN)\bigr)L_{\mathscr T} J_{\mathscr T}\right].}
\end{equation}
The endpoint products and inverse determinant thus supply the constant-valued characters used in \S\ref{curveinject}. We now determine the full weight image and the residual action on the kernel.

\needspace{4\baselineskip}
\subsection{The principal cusp lattice at a parabolic level}\label{permutation}
In rank two retain $\mathscr A_\varnothing$ for the saturated base and $U_I$ for units modulo common constants. Write $A_\partial$ for the geometric cuspidal subgroup. Let $J$ be the full triangular group at this level and $\mathscr T=J\cap G^\#_{\mathfrak n}$.
\begin{theorem}\label{result:permutation:1}
Let $G_\partial=U_{\mathfrak n_*}$ be the residual action on cusps in \eqref{eq:fullrank:7}. The geometric weight-zero unit lattice $\mathcal U_{\Gamma_0}$ modulo constants, equivalently its principal cusp divisor lattice $\mathcal P_{\Gamma_0}$, has a permutation basis for $G_\partial$. Its underlying permutation set is isomorphic to $\Sigma_{\Gamma_0}$ with one $G_\partial$-fixed cusp removed. In particular for every subgroup $B'\subseteq G_\partial$ one has
\begin{equation}\label{eq:permutation:1}
{\displaystyle
     A_\partial^{B'}
         =\operatorname{im}\left((D^0)^{B'}\longrightarrow A_\partial\right)
         \ \simeq\ (D^0)^{B'}/\mathcal P_{\Gamma_0}^{B'} .}
\end{equation}
\end{theorem}
\begin{proof}
In Theorem~\ref{result:orbitbasis:1} replace the choices of lifts by the following final-depth rule independently at each place. Keep the zero row and all primitive rows at full local depth except the endpoint with first entry zero. Use the $\mathscr T$-orbits of the resulting tuples and all classes. The all-zero choice again means the base \eqref{eq:fullcoeff:1}. We show that the resulting \eqref{eq:orbitbasis:2} and the same base still form a basis.

In $\mathbb D$, a symbol of positive but nonfinal depth at $i$ is the sum of its lifts after applying $\tau_i^{-1}$ first, by \eqref{eq:resolution:3}. This remains true for sums over $\mathscr T$-orbits. The shift is an equivariant bijection between the two sets with their class labels, and each lift reduces to a unique row at the preceding depth. All coefficients of orbit sums so produced are one. Do this until every coordinate has either zero or final depth. The relation at depth zero now expresses the sum over all primitive rows in the $i$-th coordinate, with the other labels prescribed, by a difference of two zero-depth expressions. To make the indexing precise, start at depth zero with a single label outside $i$ and class $\alpha$. In $(F_i-\tau_i)X=0$, the first-depth part becomes the sum over all final primitive $i$-rows by the previous elimination. Its class and other labels have undergone $a_i-1$ inverse shifts. These shifts are bijections on the other labels with class, so every desired combination is obtained. The fact that scalars in the shifts can depend on the intermediate class causes no problem, since at every step that class is the same for all the lifts of the prescribed row. The terms remaining at depth zero have other coordinates changed only by unit scalings, with the associated class shifts.

Take sums of this relation over any orbit of the other coordinates, for the prescribed resulting class. The full primitive sum breaks up as the sum of all $\mathscr T$-orbits above that orbit, each once. Over the endpoint with first entry zero there is exactly one such orbit, since $\mathscr T_i^1$ acts transitively on that endpoint independently of the other places. Eliminate it. The remaining choices at $i$ have either zero depth or an allowed primitive orbit, and all previously allowed conditions at other places are preserved by the scalar changes. This proves spanning by the final-depth choices in $\mathbb D^{\mathscr T}$ because arbitrary orbit sums generate by Theorem~\ref{result:orbitbasis:1}. Their number is $h_A b(\mathfrak n)$, since the zero choice has simply replaced the omitted endpoint with the same trivial residual action. The rank proves that they are a basis. Passing through \eqref{eq:resolution:2} as in Theorem~\ref{result:orbitbasis:1} proves the assertion for weighted fixed classes.

Let $L'$ be the free lattice of these fixed classes. A full triangular change in $J$ permutes the row orbits at the final depths by its determinant on the middle labels, fixes the endpoints and the zero choices, and fixes the base modulo constants. This last assertion follows also by using the order columns of the base, which depend only on $[a]$. This describes an action on $L'$ by the group $G_\partial$. With the row action $v\mapsto vg$, the corresponding action on the order functions is $c\mapsto gc$ by precomposition. For a left action on divisor basis vectors one therefore inverts the row permutations. Either convention gives the same isomorphism type of permutation set, via inversion of the unit labels. The weight-zero kernel with trivial character has exactly the Galois action specified in \S\ref{fullrank} by equivariance of the order map and constancy of the ramification indices on a height. The set of basis vectors of $L'$ is thus, as a $G_\partial$-set, the entire cusp set.

Write $\psi$ for the homomorphism on $L'$ giving the pair (weight, multiplier). It is constant on each $G_\partial$-orbit of the basis. Indeed weights are preserved and conjugation by any triangular change preserves the determinant and both diagonal entries. These determine the characters by \eqref{eq:orbitbasis:4}--\eqref{eq:orbitbasis:5}.

A fixed coordinate summand $L_{\rm fix}'$ of $L'$ already has the entire image of $\psi$. Use all $h_A$ base generators and, at twist zero for each $i$, the one orbit with first entry a unit at full depth $a_i$ and zero at all other places. The character there is the inverse norm of the first diagonal residue. To check it, first take a diagonal whose entries lift from the residue field at $P_i$. Write a unit in the first coordinate as a nonzero leading residue times a principal unit, and take representatives for the residue lines. There are $N_i^{a_i-1}$ principal units and $N_i^{a_i}$ choices of the second coordinate. Thus the exponent of the inverse norm is $N_i^{2a_i-1}\equiv1\bmod m$. The remaining kernel of the diagonal reduction is a $p$-group. The form has weight
\[
N_i^{a_i}\varphi(P_i^{a_i})/m
                          = N_i^{2a_i-1}[f_i]_q .
\]
The inverse determinant occurs on the base, so these products give the entire character image. Consider the weight $a$ of any unit that is itself invariant. Evaluation at the scalar center gives $w\mid a$. In the elliptic case of \eqref{curveweight} the stabilizer constructed in \S\ref{curveinject} on each component forces $q^2-1\mid a$, since the value there is nonzero. Thus $wg_0\mid a$ in all cases. On the fixed summand the invariant base products attain $w\gcd(s,\beta_A)\mathbb Z$ by \S\ref{separate}. The $w$-th powers of the displayed endpoint forms have trivial character. Since $p\nmid s$, their weights together with the base generate
\[
 w\gcd(s,\beta_A,b_1,\ldots,b_t)\mathbb Z=wg_0\mathbb Z
\]
by Lemma~\ref{ranktwoorder} and \eqref{curveweight}. Matching the character first and then this weight difference proves $\psi(L_{\rm fix}')=\psi(L')$.

For each other orbit subtract from every basis element of that orbit the same vector of $L_{\rm fix}'$ with its image under $\psi$. This is an integral equivariant shear. The adjusted summand is now in $\ker\psi$. The kernel on $L_{\rm fix}'$ is trivial as a $G_\partial$-module action and free of rank $\operatorname{rank}L_{\rm fix}'-1$, since the character image is finite and the weight has rank one. Choosing any integral basis for that kernel proves the permutation-basis assertion, deleting one fixed point. This argument also constructs the unit basis without performing a Smith change that mixes the moving orbits.

Finally, given a representative $D$ of a $B'$-fixed class, $bD-D$ is a cocycle of $B'$ in $\mathcal P_{\Gamma_0}$. The integral permutation argument in Theorem~\ref{result:orbitbasis:1} makes it $bD_1-D_1$ for an integral $D_1\in\mathcal P_{\Gamma_0}$. Thus $D-D_1$ is a fixed representative. This proves \eqref{eq:permutation:1} and the identification for $G_\partial$ by \eqref{eq:fullrank:7}. At level one the action is trivial and the statement follows directly.
\end{proof}

Over any intermediate field, summing the permutation basis over its orbits gives the relations among the fixed divisors arising from rational functions over that field. This uses sums of the basis of units just proved, without any division by orbit lengths. In particular the weight-zero units modulo constants over that field and the geometric classes represented by divisors over it are both given by explicit integral matrices.

\needspace{7\baselineskip}
\section{Analytic roots and distribution tests}\label{local}
\needspace{4\baselineskip}
\subsection{Reduction on the period domain}\label{pairlemma}
Work over $F=K_\infty$ with residue field $\mathbb F_Q$ and uniformizer $\pi$, normalized by $|\pi|=Q^{-1}$. The polynomial case has $Q=q$ and $\pi=1/T$.
We first record the elementary analytic continuation argument used with vertex domains. The complement of finitely many disjoint open discs in the projective line over $\mathbb C_\infty$, at least one disc removed, is a connected affinoid when the radii belong to the value group. Put one deleted disc at infinity, so that the domain is given by $|t|\le R$, $|t-b_i|\ge\rho_i$. Rational functions in the corresponding scaled generators are dense in its algebra. For every point $x$ of this domain the Gauss seminorms about $x$ of radii $0\le u\le R$ belong to the domain, since the norm of $t-b_i$ is $\max(|x-b_i|,u)$. Their values on every analytic function vary continuously by uniform approximation. On an idempotent they are consequently constant and at radius $R$ independent of $x$. Reducedness proves the assertion.

The projective line through any two distinct points of $\Omega$ meets the excluded hyperplanes in a compact set, the continuous image of the space of rational row directions. Cover it by finitely many disjoint discs missing the endpoints. The complement lies analytically in $\Omega$. Indeed, the normalized row forms are invertible on it by the affinoid Nullstellensatz, and their inverses are bounded by compactness and continuity of inversion. Thus one of the domains defined by a common positive lower bound on normalized forms contains the whole complement. This proves connectedness and the identity principle on $\Omega$ by restriction to the smooth connected curves so obtained.

A pair of exponent $l$ consists of a line $\mathcal L$ and a nowhere vanishing section of $\mathcal L^l$. In a local frame the section is a unit $f$ up to $l$-th powers.

\Needspace{10\baselineskip}
\begin{lemma}\label{result:pairlemma:1}
A pair of prime exponent $l$ on $\Omega$ for any such $F$ determines an equivariant, additive mass-zero distribution modulo $l$ by its reduction exponents at vertices. For a pair given by a product as in section~\ref{polyproducts} of weight divisible by $l$, restricted to the period slice, this is the reduction of the distribution there. If the distribution vanishes and $l\ne p$, there is an analytic frame whose $l$-th power is the given section.

If it vanishes and $l=p$, the differential $df/f$ vanishes on the standard vertex domain. For a pair pulled back from a smooth algebraic marked space its algebraic logarithmic differential therefore vanishes.
\end{lemma}

\begin{proof}
Use the space of multiplicative seminorms of the analytic period domain. A point $x$ assigns the row norm $N_x(v)=|v z(x)|$ over its complete residue field, up to common scale. It is positive on nonzero rows. Every such ultrametric norm on $F^r$ admits an orthogonal basis, by successively minimizing the distance to the preceding span. The minimum exists by compactness of bounded closed sets in that span. Equivalence with the coordinate norm follows by compactness of the coordinate unit sphere and continuity of a norm. In an adapted basis $b_i$ we have $N(\sum c_i b_i)=\max |c_i|\rho_i$, with $\rho_i=N(b_i)$. The weighted Gauss norm in these coordinates defines a point $\eta_N$ of $\Omega$, independent of adapted basis by the two norm inequalities for a change and its inverse.

For $0\le u\le1$ evaluate a homogeneous polynomial at the coordinates of $x$ plus independent Gauss variables of radii $u\rho_i$ over its complete residue field. Normalize by the appropriate power of a fixed nonzero row. This construction is independent of basis, since an adapted change maps the polydisc to the corresponding polydisc in both directions. It preserves the given row norm, starts at $x$ and ends at $\eta_{N_x}$ by translation invariance of the full Gauss norm. Gauss points are fixed throughout. It is continuous in each adapted basis by the finite coefficient formula.

Locally only finitely many bases are needed. Indeed the norms near a given point are uniformly comparable with the coordinate norm, by compactness of normalized rows and the local upper bound on coordinate values. Scale each adapted basis vector by a power of $\pi$ to have norm in $[1,Q]$. Its coordinates are then bounded in $F$, and sufficiently small perturbations preserve adaptedness, by the strict ultrametric inequality for every linear combination. A finite net suffices and each fixed adaptedness condition is closed. This proves continuity by finite closed gluing.

The space of norms is contractible after normalizing a fixed row to one. For a reference norm $N_0$ use $\max(N,uN_0)$ from $u=0$ to $1$, then $\max(uN,N_0)$ back to $u=0$. Thus $\Omega$ is contractible as a topological analytic space. In particular a torsor locally split in the ordinary analytic topology under a finite constant group splits globally, by homotopy lifting for a covering space. Such a section is analytic because it locally chooses one of the analytic branches.

Fix an adapted basis and write $h_i=\log_Q\rho_i$, considered modulo common translation. Call the norm rational when all differences are rational. Scale rows by powers of $\pi$ so the radii lie in $(Q^{-1},1]$ and select one row of radius one as affine reference. Group the rows of equal radius. For rational radii scale coordinates in each block by a common constant of that norm in $\mathbb C_\infty$. The fiber of the norm map is the affinoid on which all nonzero $\mathbb F_Q$-linear forms in each scaled block have norm one. Indeed different blocks cannot cancel, and within a block this is precisely orthogonality. Its reduction is affine space localized by the product of the corresponding affine linear forms, as in section~\ref{polyproducts}. A frame unit reduces, after scaling, to a constant times powers of these forms. In homogeneous coordinates include the reference hyperplane so that the sum of exponents is zero.

Every line has a frame on this fiber. The scaled affinoid is defined by the indicated localization of the unit polydisc and can be defined over a finite extension of $F$. Over such a discretely valued field use the adic completion of the polynomial model localized at the product. It is a noetherian domain with regular factorial reduction and a nonzerodivisor uniformizer in the Jacobson radical. Regularity follows by lifting parameters from the regular reduction at each maximal ideal. Every divisor on the generic ring extends by closure to a Cartier divisor on this regular model. Every line there is free by lifting a generator modulo the uniformizer and using Nakayama. This proves the assertion over finite extensions. Over $\mathbb C_\infty$, use an idempotent matrix for the projective module on the affinoid. Approximate its entries over a finite extension, then iterate $X\mapsto3X^2-2X^3$ there. The error $X^2-X$ is squared up to a bounded polynomial factor, so sufficiently close approximation gives convergence to an idempotent. Nearby idempotents $e,e'$ are conjugate by the invertible intertwiner $e'e+(1-e')(1-e)$. The rank is one by scalar extension. This proves the frame assertion over $\mathbb C_\infty$.

At a vertex choose such a frame. The omitted hyperplane exponents $m_J(\ell)$ of the section modulo $l$ are independent of the frame, since a change contributes $l$ times integral exponents. They sum to zero. More generally we can speak of the exponents for each block at a rational norm, using homogeneous degree zero. We explain their compatibility, including when $l=p$.

In an apartment use affine coordinates with the reference height zero. An open chamber is given by a strict ordering of the fractional heights with fixed integral differences of floors, so that no two heights agree modulo integers. Its closure is a simplex with integral vertices. In a neighborhood of any Gauss point write the pair in a local frame. The value of its unit can be approximated with strictly smaller relative error by a rational function in the affine variables, because the residue field of the Gauss point, completed for its norm, is the completion of the rational function field. The strict inequality persists on a neighborhood. Multiplying by an $l$-th power of a denominator, we may use a polynomial $P$ for computing slopes modulo $l$ and initial forms up to $l$-th powers. Its log norm at a weighted Gauss point is
\begin{equation}\label{eq:pairlemma:1}
\max_\alpha\big(\log_Q|P_\alpha|+\alpha\cdot h\big).
\end{equation}
At a rational point inside a chamber the scaled initial polynomial is a monomial times an $l$-th power in the rational residue field. Indeed the fiber has only singleton blocks. The section in a fiber frame reduces to a Laurent monomial times a constant, and the frame ratio at the Gauss point contributes an $l$-th power.

The faces of the maximum have rational defining data since $|\mathbb C_\infty^\times|=Q^{\mathbb Q}$. At any tie inside the chamber take a rational point with the same set of maximizing terms, arbitrarily close. The vertices of the convex hull of the initial exponents are congruent modulo $l$. Indeed a polynomial which is a monomial times an $l$-th power in the fraction field has that expression in the Laurent ring by unique factorization, and maximizing a generic linear form on the exponents of a power multiplies its unique extreme exponent by $l$. Thus all adjacent gradients agree modulo $l$ even at an irrational tie. On overlapping neighborhoods the change of frame adds $l$ times the slopes of a unit, locally computable by the same rational approximation. Thus the gradients on the linear pieces of \eqref{eq:pairlemma:1} are locally constant modulo $l$ and hence have one common value modulo $l$ throughout the open chamber. On a face the tangential slopes are restrictions of these gradients, as follows by restricting the continuous piecewise linear maximum to the face. Directions along an edge are taken with unit change in the corresponding integral heights.

For the edge from $J$ to the inverse image $J'$ of a proper nonzero subspace $U_0\subset J/\pi J$, shrink the radii in $U_0$ by a factor $Q^{-u}$ with $0\le u\le1$ in an adapted basis. The negative directed slope modulo $l$ is
\[
h_J(U_0)=\sum_{\ell\subset U_0}m_J(\ell).
\]
At the starting vertex precisely the linear forms in $U_0$ acquire the shrinking factor and the comparison power contributes zero modulo $l$. This computes the slope on the edge by \eqref{eq:pairlemma:1}. It changes sign on reversal. For nested subspaces the two consecutive edge values add to the diagonal one by restriction of a common gradient in a chamber containing the triangle.

For precision, if $P_0:J'/\pi J'\to J/\pi J$ is reduction of inclusion, these rules imply
\begin{equation}\label{eq:pairlemma:2}
m_J(\ell)=\sum_{P_0\ell'=\ell}m_{J'}(\ell')\qquad(\ell\subset U_0).
\end{equation}
To see it, take a line $b$ of $J/J'$ and its inverse image $U_0^+$ in $J/\pi J$. The triangle gives $m_{J'}(\pi b)=h_J(U_0^+)-h_J(U_0)$, also true by reversal and mass zero if $U_0^+$ is the whole space. The difference sums the lines mapping onto $b$. Apply this identity to the reversed pair $\pi J\subset J'$ to get \eqref{eq:pairlemma:2}.

Give the projective ball $[v+\pi^j J]$ for primitive $v$ the mass at the line of $v$ in $D/\pi D$ where $D=\mathfrak o v+\pi^{j-1}J$. This is well-defined and \eqref{eq:pairlemma:2} gives additivity under subdivision. It is independent of $J$. For adjacent $J'$ on the region reducing into $U_0$, subdivide the ball using $J'$ at the same depth. The subballs in this comparison correspond to the lines over the original line in $D'=\mathfrak o v+\pi^{j-1}J'$ with $\pi D\subset D'\subset D$, so \eqref{eq:pairlemma:2} applies. On the complementary region use the reversed comparison and $\pi v$. Any two lattices are joined by these steps by elementary divisors. This constructs the distribution on all compact opens, equivariantly and additively. For a homogeneous product of weight divisible by $l$ the affine slice changes the mass at the reference form by a multiple of $l$. Hence the construction agrees with section~\ref{polyproducts} modulo $l$.

Suppose the distribution vanishes. Every chamber gradient is zero modulo $l$, by approaching an integral vertex of its closure where all initial hyperplane exponents vanish modulo $l$. At any rational norm every exponent in every block is then zero modulo $l$. To detect a given form, choose it as one row of the block basis with a different reference row, and perturb heights into a chamber so that this row is strictly shortest in its block. Any other nonproportional linear form in that block then has a longer term. The gradient component of the chosen row therefore detects exactly its exponent modulo $l$. This argument also covers a singleton block. Rechoosing a reference row is harmless in homogeneous degree zero.

Let $l\ne p$. At a rational Gauss point the normalized initial polynomial for $P$ of \eqref{eq:pairlemma:1} is consequently an $l$-th power in the rational residue field, hence in the polynomial ring by normality. This gives an $l$-th root of the pair coefficient in the complete residue field by Hensel's lemma. The same holds for arbitrary real heights. Choose a nearby rational height with precisely the same maximizing monomials of $P$. Scale the variables and the polynomial there and lift the root of the initial polynomial using the coefficient field $\bar k\subset \mathbb C_\infty$. Undo the scaling, taking a constant root in $\mathbb C_\infty$. The $l$-th power of this lifted polynomial differs from $P$ by strictly less than its Gauss norm also at the original height. Indeed its power has only the common maximizing monomials, with relative coefficient errors strictly less than one on that support, and all other terms of $P$ are strictly smaller at both heights. Hensel again applies. All local rational approximations with relative error less than one preserve this conclusion.

To pass from Gauss points to an arbitrary point $x$, let $L$ be its completed residue field. Choose adapted affine coordinates $z_i$ at $x$, last coordinate one. Extend $L$ to $L'$ by adjoining independent Gauss units $U_i$ for $i<r$ and completing. Consider the line over $L'$ given by
\[
z_i(t)=z_i(1+U_i t)\quad(i<r),\qquad z_r(t)=1 .
\]
For every row its value is $a(1+b t)$ with $a\ne0$ and $|b|\le1$, by orthogonality. As the row direction varies, the possible residues of $b$ form a finite set by compactness and continuity. Delete from $|t|\le1$ the finitely many open residue discs where a unit $b$ could give cancellation. Their centers are units of $L'$. The remaining rational affinoid $D$ contains zero and maps to $\Omega$. At its Gauss point the image is $\eta_{N_x}$, by independence of the $U_i$ and invariance of the weighted Gauss norm under translation inside its radii.

Every line bundle on $D$ is trivial. The affinoid algebra of $D$ is a regular one-dimensional domain and each closed point is principal by its monic minimal polynomial in $t$. Indeed all conjugates satisfy the same absolute-value conditions over a complete field, and division on the closed disc followed by inversion of the omitted factors gives the residue field as the quotient. Thus in a frame the pulled-back pair is a unit. Its Gauss value has an $l$-th root in the completed Gauss field by the previous paragraph. The value group of that field is $|L'^\times|$ and the residue field is $\widetilde L'(t)$. Normalize the unit by an $l$-th power of a constant to norm one. Its reduction is an $l$-th power in $\widetilde L'(t)$ and is a unit at zero. Evaluation at zero and Hensel lifting give an $l$-th root at the center over $L'$. This descends to $L$ because the Gauss extension has unchanged value group and purely transcendental residue extension. After normalization a root of a residue constant must already be a residue constant over $L$, and Hensel applies once more.

The root at $x$ gives a root on a neighborhood. Approximate it in the complete residue field by a rational function regular at $x$, then solve the remaining equation with right side sufficiently close to one by convergent Hensel iteration. This proves local splitting in the ordinary analytic topology. The contraction constructed above gives a global section of the root torsor.

When $l=p$, $\omega=df/f$ is frame independent. Fix all but one affine coordinate at units with independent residues including the reference one. Their $F$-span $V'$ is closed and locally compact, with nonzero norms in $Q^{\mathbb Z}$. The remaining coordinate $t$ runs through $\mathbb C_\infty\setminus V'$. Write the pulled-back form as $A(t)\,dt$.

On each circle $|t-v|=\rho$, $v\in V'$, with $\rho\in|\mathbb C_\infty^\times|$ strictly between consecutive powers of $Q$, the coordinates in the basis using $t-v$ give a rational norm fiber with one singleton block and the fixed block. By the preceding exponent argument, valid before assuming $l\ne p$, the singleton exponent is zero modulo $p$. In the fiber frame the reduced unit on this circle is a constant times that power of the scaled variable. The logarithmic residue of $A$ is therefore zero. Indeed approximate the unit by Laurent polynomials with relative error less than one and factor them over $\mathbb C_\infty$. Each logarithmic residue is the number of zeros minus poles towards the inner disc, hence the reduction exponent in the field. Coefficient extraction and the derivative bound on the circle pass this to the limit. We also obtain
\[
\|A\|_{|t-v|=\rho}\le1/\rho .
\]
For $t_0\notin V'$ put $\delta=\operatorname{dist}(t_0,V')>0$. Choose a large $R>|t_0|$ and small $\rho<\delta$ in these gaps. From the closed disc of radius $R$ remove the finitely many open discs of radius $\rho$ covering the compact part of $V'$ inside, with centers $v_i\in V'$. They are disjoint after duplicates are removed and the center separations exceed $\rho$. Expand $A$ into its disc part and negative Laurent tails at these holes. This follows by partial fractions for rational functions and uniform approximation using the coordinate and the bounded inverses defining the rational domain. On the outer circle the nonnegative coefficients belong to the disc part, and on each inner circle the negative coefficients belong to its own tail. The former part at $t_0$ has norm at most $1/R$. The coefficient of $(t-v_i)^{-j}$ is zero for $j=1$ and has norm at most $\rho^{j-1}$ for $j\ge2$. Thus
\[
|A(t_0)|\le\max(1/R,\rho/\delta^2).
\]
The bound tends to zero. Varying the coordinate proves vanishing on the vertex domain. For a pair from the smooth marked scheme, uniformization is locally étale since the marked stabilizers are trivial. A nonempty analytic polydisc there detects an algebraic differential by the injection of a smooth local ring into its completion. This proves the final assertion and Lemma~\ref{result:pairlemma:1}.
\end{proof}

\begin{cor}\label{residues}
A line on the smooth moduli stack with a trivialization of its $p$-th power determines an invariant distribution of mass zero modulo $p$. Multiplying the trivialization by a unit adds its distribution. If the distribution vanishes, the line is trivial.
\end{cor}
\begin{proof}
Apply Lemma~\ref{result:pairlemma:1} to the pullback of the pair on a smooth fine atlas. Equivariance gives invariance, and multiplication adds the reduction exponents. If the distribution vanishes, in any algebraic frame the coefficient $f$ of the given section satisfies $df/f=0$. A separating transcendence basis over $\mathbb C_\infty$ gives $f\in K'^{\,p}$ in the function field $K'$ of each component of the atlas. The roots are units by normality. Uniqueness makes the resulting frames agree on overlaps and descend to the stack.
\end{proof}

\needspace{4\baselineskip}
\subsection{Degeneration to rank one}\label{compactlocal}
Return to the standard parabolic level, with $m=w$, $s=[r]_Q$, $W_Q=Q^r-1$.
\begin{theorem}\label{result:compactlocal:1}
For $r\ge3$ and every parabolic level, the normal Satake compactification satisfies $\Pic(X_{0,\mathbb C_\infty})_{\tor}=0$.
\end{theorem}

\begin{proof}
Work over $\mathbb C_\infty$ and pull back a compact $\mu_c$-torsor, $p\nmid c$, to a sufficiently deep fine compact component. Represent the fine lattice as $V\oplus L_0$ with $L_0$ a rational line summand, and use coordinates $(z',1)$ with the last axis along $L_0$. We use the following uniform observation. On any fixed compact analytic family of columns $(z',1)$ in $\Omega$, replace $z'$ by $\pi^{-N}z'$. The images for large $N$ lie in a disjoint union of neighborhoods over each of which the torsor is trivial.

Indeed all evaluations $v z'+a$ have absolute value at least a positive constant times $\max(\|v\|,|a|)$ for $v,a$ over $F$, uniformly on the family. It suffices to take the compact set of normalized rows and use continuity of inversion on finitely many affinoid pieces. After rescaling, every period with $v\in V$ nonzero has absolute value at least a fixed positive constant times $Q^N$, since $V$ is discrete. In the product for the normalized exponential, the factors with these periods tend uniformly to one on each bounded disc, and so does their product by the ultrametric inequality. The remaining exponential is that of $L_0$. Coefficient convergence follows by power-series norms on discs and the action coefficients converge by formal inversion with derivative one.

For a fixed nonconstant element of $A$ the positive-weight action coefficients give a finite map from the fine compactification to their projective image with the indicated weights. Indeed the extended generalized module has positive rank everywhere. The coefficients have no common zero, and taking a common divisible power pulls an ample line back to a power of the ample dual Lie line on the source (\cite[Thm.~5.3]{Pink}, \cite[\S10]{BBP}). Properness and finite fibers give finiteness. Thus the limiting rank-one coefficient point has a finite geometric fiber. Each of these $\mathbb C_\infty$-points has an analytic neighborhood trivializing the torsor, by étaleness and the local inverse theorem, or by a local frame and a binomial root near one. Take disjoint neighborhoods. The complement has closed image by properness, using the compact Hausdorff analytification. Uniform convergence now proves the observation.

The class of the pullback to $\Omega$ has a distribution $\mu$ of total mass zero by \eqref{eq:support:1} and \eqref{eq:regular:2}. Every vertex domain adapted to a lattice
\begin{equation}\label{eq:compactlocal:1}
J'\oplus\pi^{-N}\mathfrak o e_r
\end{equation}
in the row space, with $J'$ fixed in the first $r-1$ dimensions, is the rescaling of a fixed vertex domain of the preceding paragraph. It is connected by its integral reduction. For large $N$ the torsor there is trivial, so the integral unit representing $\mu$ is a $c$-th power there. Its vertex exponents are zero modulo $c$. This proves zero mass on each cell in \eqref{eq:compactlocal:1} and works for every rational line summand placed last.

Use the slope chart $[1:x:y]$ with $y$ along the last summand of the complementary block. For any compact open ball in $x$, choose $J'$ so a line cell in the first $r-1$ coordinates is precisely that ball on this chart. Explicitly for $x_0+U$ with $U$ a lattice take the span of $(1,x_0)$ and $(0,\pi^{-1}U)$ and the line of the first vector. Its cell in \eqref{eq:compactlocal:1} is that $x$-ball times $y\in\pi^{1-N}\mathfrak o$. Its mass is zero. For large $N$ the latter ball contains an additive fundamental subgroup of the period lattice in $y$ and is a power-of-$p$ number of its translates by periods. Periodicity comes from the deep principal subgroup. Since $p$ is invertible modulo $c$, the mass on the $x$-ball times a single period domain in $y$ is zero.

Every frequency of the periodic slope chart kills a rational line summand of the complementary period module, which has rank $r-1\ge2$. For a nonzero frequency the image of the corresponding $K$-linear functional on this module is an invertible fractional ideal. The sequence onto this ideal splits, and the kernel has positive rank. Steinitz decomposition gives a projective line summand in the kernel. For the zero functional any line summand works. Removing the fixed principal-level ideal factor from the period module transports this decomposition to the complement of the first summand. Use the corresponding last summand and the preceding vanishing to see that Fourier coefficient is zero. This includes the zero frequency. Fourier inversion and the covering by principal translates give $\mu=0$.

The torsor over the open now comes from a character of the arithmetic uniformizing group. On a proper principal group the character vanishes by \S\ref{parachar}. For the parabolic we must also exclude the characters of \eqref{eq:parachar:1}.

Choose a line summand in the complement of the first coordinate and a block transformation $\gamma$ acting identically on it and preserving the complementary summand. One can take the complementary block to contain the distinguished coordinate and at least one further coordinate. All first residue characters and the determinant are realized independently by such transformations, by \eqref{eq:components:3} in the complementary block. We show the character is trivial on each. Choose a column $(z',1)$ in $\Omega$. Join it to $(\gamma' z',1)$ in a compact connected analytic family with last coordinate one. If the endpoints differ, use the affine line through them, parametrized by $t$ with endpoints $0,1$. The forbidden parameters in the projective parameter line form a compact set, since every rational hyperplane meets that line in at most one point and the parameter is continuous in the projective row. Include infinity among the forbidden points. Remove finitely many disjoint open discs covering this set and missing the endpoints. The complement is a connected rational affinoid as in \S\ref{pairlemma}. The rescaled family remains in $\Omega$ because rescaling is over $F$.

For this comparison use trivializing neighborhoods on the parabolic compactification, pulling them back to the fine compactification in \S\ref{compactlocal}. One may take disjoint neighborhoods of the finitely many distinct images of the limiting fiber. For large $N$ the whole family maps into a single such neighborhood by connectedness. A chosen trivialization on $\Omega$ differs from the local one on this family by a constant root of unity. The rescaled endpoints are related by $\gamma$ and map to the same quotient point. The local trivialization therefore gives equal values there, forcing the character at $\gamma$ to be one. This proves the prime-to-$p$ vanishing on the open for the compact torsor. On the normal compactification a finite étale cover with a rational section on the dense open has a section everywhere by normalization. This proves the prime-to-$p$ assertion on the compactification itself.

\par\smallskip\noindent\emph{Two-period valuations.}
There is a stronger test at $p$ than integrality of the divided cycle at the generic boundary primes. If $\mathcal M^p$ has a nowhere zero section on a proper variety and $\mathcal M$ is trivialized on an open, let $F_0$ be the resulting unit on that open. Put $E_t=\mathbb C_\infty((t))$. Then for every $E_t$-rational point of this open subset we have
\begin{equation}\label{eq:twoperiod:1}
v_t(F_0)\equiv0\pmod p .
\end{equation}
Indeed extend the point over $\mathbb C_\infty[[t]]$ by properness and compare the open frame with an integral frame of the pulled back line. The section in the integral frame is a unit. Properness gives this congruence for every center. In what follows the valuation is the $t$-adic one, trivial on $\mathbb C_\infty$. Heights of nonzero periods are $\mathsf J(x)=-v_t(x)$.

We extend the two-period valuation test of Zhang \cite[Prop.~3.1, (9), Prop.~4.3]{ZhangPic} to general $A$, using ideal isogenies to isolate each class. Take a constant Drinfeld module $\psi$ of rank $s'=r-2>0$ over $\mathbb C_\infty$. For a nonzero $a\in A$ and $\mathsf J(x)>0$,
\[
\mathsf J(\psi_a(x))=|a|^{s'}\mathsf J(x)
\]
by its leading coefficient. Let $\Lambda_0\subset E_t$ be a projective rank-two $A$-module for this action, with every nonzero element of positive height and only finitely many of bounded height. Denote its minimum positive height by $h_1$. The induced rank-$r$ module $\Phi$ satisfies
\begin{equation}\label{eq:twoperiod:2}
v_t(\Delta(\Phi))\equiv-h_1\pmod p .
\end{equation}
For such an additive lattice use the derivative-one product
\[
e_{\Lambda_0}(X)=X\prod_{0\ne u\in\Lambda_0}(1-X/u).
\]
Work as needed in a completed algebraic closure of $E_t$. The product converges uniformly on bounded discs, is additive and $\mathbb F_q$-linear by finite subspace products, and has kernel exactly $\Lambda_0$. The product definition needs only finiteness in bounded discs. This condition persists under finite enlargement and under preimages by nonzero additive polynomials, even if some new nonzero elements have height zero. For a finite enlargement $\Lambda_1$ it satisfies $e_{\Lambda_1}=e_{e_{\Lambda_0}(\Lambda_1)}\circ e_{\Lambda_0}$. This follows by grouping the product by cosets, using $1-e_{\Lambda_0}(X)/e_{\Lambda_0}(v)=e_{\Lambda_0}(v-X)/e_{\Lambda_0}(v)$ for a nonzero coset. For a separable additive polynomial $P$ with derivative $a\ne0$, factoring its finite fibers gives $e_{\Lambda_0}\circ P=a e_{P^{-1}\Lambda_0}$. Use $P=\psi_a$. We obtain
\[
e_{\Lambda_0}\circ\psi_a=\Phi_a\circ e_{\Lambda_0},
 \qquad
 \Phi_a(X)=a\,e_{e_{\Lambda_0}(\psi_a^{-1}\Lambda_0)}(X).
\]
The finite subspace here has size $|a|^{s'}|\Lambda_0/a\Lambda_0|=|a|^r$. Its polynomial is over $E_t$ by separability and Galois invariance, as each preimage lies in a finite separable complete extension. The composition identities and the formal inverse at zero give the Drinfeld module relations. The enlargement identity also realizes a finite lattice enlargement as the derivative-one quotient by the image of its period quotient.

Take $a$ nonconstant and put $n'=|a|^{s'}$. In each nonzero coset of $\Lambda_0/a\Lambda_0$ choose $\lambda$ of minimum height $h'$. Its $n'$ preimages $z$ under $\psi_a$ give exactly the labels of this coset, each of height $h'/n'$. For $u\in\Lambda_0$ with $\mathsf J(u)=h'/n'$ no cancellation can lower $\mathsf J(z-u)$, by minimality of $\lambda$. The exponential product therefore gives the following contribution of that coset to the valuation of the leading coefficient of $\Phi_a$,
\begin{equation}\label{eq:twoperiod:3}
h'\,\#\{u\in\Lambda_0:\mathsf J(u)<h'/n'\}
          - n'\!\!\sum_{\substack{0\ne u\in\Lambda_0\\ \mathsf J(u)<h'/n'}} \mathsf J(u),
\end{equation}
where $\mathsf J(0)=-\infty$. The zero coset gives only constant torsion before exponentiation, hence contributes zero. The second term in \eqref{eq:twoperiod:3} is zero modulo $p$. The count in the first term is one when $h'\le n'h_1$ and a multiple of $p$ otherwise. The cosets of minimum height at most any bound form the image of a finite $\mathbb F_q$-subspace. At height $h_1$ the image is nonzero since $a\Lambda_0$ has least height $n'h_1$. Hence the first nonzero layer has size $-1$ modulo $p$, and every higher layer has size zero modulo $p$. Summing gives $-h_1$. This applies to each of the two nonconstant actions in \S\ref{weights}, and the lower coefficient is raised there to $Q^r$. This proves \eqref{eq:twoperiod:2}.

Set $b_2=p(p+1)$ and take the additive embedding
\[
\lambda_0:A^2\longrightarrow E_t,\qquad
         (x,y)\longmapsto \psi_x(t^{-1})+\psi_y(t^{-b_2}).
\]
The heights of the two nonzero terms cannot tie, since $b_2$ is not a power of $p$. For $a_0\in A$, and each $j\mid\mathfrak n$, use the lattices
\[
\Lambda_j=\{\lambda_0(x,y):a_0 x+y\in j\},\qquad
               \Phi_j=\Phi(\psi,\Lambda_j).
\]
These satisfy the preceding hypotheses by the finiteness of bounded degree sets in $A$. The height is $\max(|x|^{s'},b_2|y|^{s'})$, with zero entries omitted. A height not divisible by $p$ occurs precisely when $y=0$ and $x\in\mathbb F_q^\times$. It is then one and is minimal. Thus \eqref{eq:twoperiod:2} detects $j\mid(a_0)$.

For an integral ideal $D_1\ne0$ write $\Phi^{D_1}$ for the derivative-one quotient by $\Phi[D_1]$. We claim that
\begin{equation}\label{eq:twoperiod:4}
v_t\!\left(\Delta(\Phi_j^{D_1})\right)
       \equiv -{\bf1}_{[D_1]=0}\,{\bf1}_{a_0\in j}\pmod p .
\end{equation}
Let $P$ be the derivative-one isogeny of $\psi$ with kernel $\psi[D_1]$. It has degree $|D_1|^{s'}$ and constant coefficients. Put
\[
\widetilde\Lambda=\{u:\psi_c(u)\in\Lambda_j\ \text{for every }c\in D_1\}.
\]
Then $P\widetilde\Lambda$ is the period lattice over $\psi^{D_1}$ for $\Phi_j^{D_1}$. In fact $\widetilde\Lambda$ lies in $\psi_c^{-1}\Lambda_j$ for any one $0\ne c\in D_1$, and $e_{\Lambda_j}(\widetilde\Lambda)=\Phi_j[D_1]$ by intersecting the kernels of the action polynomials for $c\in D_1$. Both $e_{P\widetilde\Lambda}\circ P$ and the normalized quotient composed with $e_{\Lambda_j}$ equal $e_{\widetilde\Lambda}$. The new periods are in $E_t$, since Galois conjugates of $u$ differ by $\psi[D_1]$. The new module contains $P\Lambda_j$ with finite index and is torsion free since every nonzero period has positive height.

Explicitly, if $P(u)\ne0$, write $\psi_c(u)=\lambda_0(x,y)$ for the chosen $c$. This value cannot be zero, since otherwise every $\psi_b(u)$ for $b\in D_1$ would be torsion in $\Lambda_j$ and $P(u)=0$. Commuting $\psi_b$ with $\psi_c$ gives $bx/c,by/c\in A$ for every $b\in D_1$. Consequently
\[
\mathsf J(P(u))=\max\left(
       |(x/c)D_1|^{s'},\ b_2 |(y/c)D_1|^{s'}\right),
\]
again omitting zeros. The ideals are integral. When $D_1$ is nonprincipal none of the nonzero entries uses the unit ideal, so all heights are divisible by $p$. When $D_1=(c)$, $P=\psi_c/c$ and the period lattice is $c^{-1}\Lambda_j$, with the original heights. This proves \eqref{eq:twoperiod:4}.

\par\smallskip\noindent\emph{Line bundles killed by $p$.}
Suppose $\mathcal M$ has order dividing $p$ on a geometric compact parabolic component over $\mathbb C_\infty$. Its open restriction is trivial by \S\ref{lastlayer}. Up to the $p$-th power of an open unit, the unit $F_0$ of \eqref{eq:twoperiod:1} has the form
\begin{equation}\label{eq:twoperiod:5}
F_0\equiv\prod_{\alpha,j}
                     \Delta_{Z_{\alpha j}}^{\,c_{\alpha j}}
                       \pmod{\mathcal O(Y_\Gamma)^{\times p}},
                   \qquad \sum_{\alpha,j}c_{\alpha j}=0 .
\end{equation}
Indeed the discriminant distributions form the basis in \S\ref{lastlayer}. Lift the coefficients with sum zero by mass, since $p\nmid W_Q$. The quotient unit has zero distribution modulo $p$ and hence a $p$-th root on $\Omega$ by \S\ref{support}. The differential argument of Corollary~\ref{residues} gives an algebraic root on a fine cover. It is invariant by uniqueness and descends to a unit on the coarse open. Constants have roots in $\mathbb C_\infty$.

To evaluate \eqref{eq:twoperiod:5} on these families, use the moduli problem of a Drinfeld module $\chi$ with a cyclic free $A/\mathfrak n$-submodule $J_0$ in its $\mathfrak n$-torsion. Map it to the parabolic problem by taking $\chi/J_0$ and the image of $\chi[\mathfrak n]$. This image is a hyperplane summand, by elementary divisors over each local factor. At unit level take $J_0=0$ and the identity map. In the Lie frames identified by derivative-one quotients, the factor indexed by $(\alpha,j)$ is the discriminant of
\begin{equation}\label{eq:twoperiod:6}
(\chi/J_0[\mathfrak n/j])^{m_\alpha}.
\end{equation}
To verify this, over $\mathbb C_\infty$ the cyclic inclusion of period lattices is $L\subset Y$, with $Y/L$ cyclic as above. The image hyperplane is $\mathfrak n^{-1}L/Y$. The intermediate lattice is $L+jY=Y_j$, and quotient by the ideal torsion gives $m_\alpha^{-1}Y_j$. All the operations in \eqref{eq:twoperiod:6} are algebraic and the product of total weight zero is a unit, independent of the frames. The identity at $\mathbb C_\infty$-points thus holds on the reduced moduli spaces and on field-valued points over $\mathbb C_\infty$. The product in \eqref{eq:twoperiod:6} is given by the same construction over $K$, using the leading action coefficients. Hence \eqref{eq:twoperiod:1} for this product holds on the cyclic problem over all components. Indeed any point can be moved to the component in \eqref{eq:twoperiod:5} by an automorphism of $\mathbb C_\infty$ over $K$, acting coefficientwise on $E_t$, by \S\ref{components} and extension of automorphisms via a transcendence basis. This preserves the valuation. No continuity for the original absolute value of $\mathbb C_\infty$ is needed.

Now take $\chi=\Phi_{\mathfrak n}$ and $J_0=e_{\Lambda_{\mathfrak n}}(\Lambda_A)$. The quotient of lattices is $A/\mathfrak n$ by $(x,y)\mapsto a_0x+y$, and all points of $J_0$ belong to $E_t$. The intermediate quotients are exactly $\Phi_j$. For any desired class $\alpha_0$ choose an integral ideal $D_2$ of class $-\alpha_0$ prime to the level. First replace $\chi$ by $\chi^{D_2}$ and transport $J_0$ by this quotient, which is an isomorphism on level torsion. The intermediate quotients become $\Phi_j^{D_2}$ because the two finite kernels are coprime and derivative-one quotients compose. Successive ideal quotients multiply their ideals, as is seen on the torsion or the analytic lattices. Thus the factors in \eqref{eq:twoperiod:6} are now the discriminants of $\Phi_j^{D_2 m_\alpha}$. Equations \eqref{eq:twoperiod:1} and \eqref{eq:twoperiod:4} imply
\begin{equation}\label{eq:twoperiod:7}
\sum_{j\mid\mathfrak n,\ a_0\in j} c_{\alpha_0 j}
                       \equiv0\pmod p .
\end{equation}
For every divisor $j_0\mid\mathfrak n$ prescribe $((a_0),\mathfrak n)=j_0$ by the Chinese remainder theorem. Inversion on the divisor poset proves $p\mid c_{\alpha j}$ for all indices. This includes the empty level. The divided exponents still have sum zero, so \eqref{eq:twoperiod:5} is a $p$-th power on the open. The corresponding rational section of $\mathcal M$ has $p$-th power the original compact trivializing section. It extends as a nowhere zero section by normality. Thus $\mathcal M$ is trivial.

This excludes $p$-torsion and hence every $p$-power order. Together with the prime-to-$p$ argument this proves Theorem~\ref{result:compactlocal:1}.
\end{proof}

The Picard group is also torsion-free over $\bar K$ and over $H_A$. Indeed a line becoming trivial over $\mathbb C_\infty$ has a one-dimensional space of sections already over the field of definition by proper base change for global sections. A generator trivializes the line by faithful flat descent. This proves the torsion-freeness of the Picard group in Theorem~\ref{thD} for general $A$ at parabolic level.

\needspace{7\baselineskip}
\section{Explicit integral matrices}\label{examples}
\needspace{4\baselineskip}
\subsection{A lift of order forty-nine}
Take $P_1=T^3+T+1$, $P_2=T^3+T^2+1$, $n=P_1P_2$, $q=2$, $r=3$. The marking is the graph of inversion after the residue fields are identified by reciprocal roots. No conjugate of a generator is its inverse, so the effective interior stabilizer is trivial. Let $D_*$ be the degree-one boundary prime specified below. For the Hodge extension take $L_X=[1,0,0]$ in the coordinates of \S\ref{localdegree}, writing the character additively.
Embed $T$ as $\alpha,\alpha^{-1}$ for a root of $P_1$. Then $H=\langle T\bmod n\rangle$ has order seven, $W_q=s=7$, $B=4096$, $\nu_{\rm b}=7\cdot5329$. The class $z=L_X-5329D_*$ restricts to a generator of $\mathcal P_{3,H}=O_H=C_7$. Encode $\sum v_iT^i$ by $\sum v_i2^i$, $v_i\in\{0,1\}$. The primes have codes $11,13$ and the level has code $127$. Representatives of the nonzero residue orbits under multiplication by $T$ are
\[
1,\ 3,\ 5,\ 7,\ 9,\ 11,\ 13,\ 19,\ 21 .
\]
The boundary rows in order are $(1,0),(13,1),(11,1)$ and $(127,a)$ for $a=1,3,5,7,9,19,21$. Delete the last row, $D_*$. Every orbit has size seven, so \eqref{eq:polyboundary:6} imposes no congruence and each unit relation is a column of $\mathsf A=(4096 E_\delta-U_{\delta,a,\mathscr O})$. Deletion identifies the kernel of the degree row with $\mathbb Z^9$. Hence $\mathcal B_H=\mathbb Z^9/\mathsf A\mathbb Z^9$ and $7z$ has coordinates $v=(64,8,8,1,1,1,1,1,1)^t$ by the discriminant relation.

\Needspace{7\baselineskip}
The first row of $\mathsf A$ consists of ones. Rows two and three consist of $-9$ with a single $64$ in columns seven and six respectively. In the last six rows both entries in columns $6$ and $7$ are $-576$. After omitting these columns the six rows are the first six successive cyclic right shifts, starting with shift zero, of
\[
(1707,\ 1452,\ -336,\ 1392,\ -576,\ -768,\ -2304).
\]
These entries follow by summing $4^{\deg D}$ in \eqref{eq:localdegree:4}. If $\mathsf A_i$ replaces column $i$ by $v$, elementary integer elimination gives
\[
\begin{aligned}
 \det \mathsf A&=-19135270730352510681925509\equiv35\pmod{49},\\
 \det \mathsf A_1&\equiv2\pmod7,\qquad
 \gcd(\det \mathsf A,\det \mathsf A_1,\ldots,\det \mathsf A_9)=71067986307 .
 \end{aligned}
\]
In particular $\mathcal B_H[7^\infty]=C_7$ and $v$ is nonzero modulo $7 \mathcal B_H$, since the replacement determinant is a unit at seven. Formula \eqref{least} gives least order $49$. Cramer's rule gives the order of this particular lift $z$ as $7|\det \mathsf A|/71067986307=1884771217997409$. For example $192323593673205\,z$ restricts to the same generator and has order $49$. Thus restriction from $\Cl(X_H)_{\tor}$ to $\mathcal P_{3,H}=O_H$ admits no group-theoretic section.
\needspace{4\baselineskip}
\subsection{Resultants}
Write $k=\mathbb F_2[\alpha]$ with $\alpha^3+\alpha+1=0$, so $\zeta=\alpha$ generates $k^\times$. Take $P_1=T$ and $P_2=T^7+T+1$. The two choices below are both valid and give opposite answers to the geometric question.
\begin{equation}\label{eq:examples:1}
\begin{array}{c|c|c|c|c}
 P_3 & \operatorname{Res}(P_2,P_3)&\mathcal K_{H,2}&
 L_I&E_I/L_I\\\hline
 T^7+\alpha T+1&1&C_7&0&C_7\\
 T^7+\alpha+1&\alpha&C_7&C_7&0
\end{array}
\end{equation}
For irreducibility one may compute $T^{8^7}=T$ modulo each polynomial and $\gcd(T^8-T,P_i)=1$ for $i=2,3$. The exponent 7 is prime, so these two tests suffice. For the first resultant evaluate $(\alpha+1)T$ at the roots of $P_2$. For the second evaluate $T+\alpha$, whose product is $P_2(\alpha)=\alpha$. In both cases $G_H\simeq C_{49}\oplus C_7$ by \eqref{eq:resultants:1}. The projection characters generate the order-seven subgroup of $\Hom(G_H,k^\times)$ factoring through the first summand, so the quotient is $C_7$. This proves \eqref{eq:examples:1} by \eqref{eq:resultants:4}. The level degrees alone do not specify the position of the $C_7$.
For $q=5$, take $\zeta=2$ and $P_1=T$,
\[
P_2=T^4+2,\qquad P_3=T^4+2T^2+2T+1 .
\]
Modulo these quartics $T^{25}$ reduces respectively to $4T$ and $4T^3+2T^2+4T+3$. In both cases $T^{625}$ reduces to $T$ and the difference $T^{25}-T$ is coprime to the quartic. This proves irreducibility. The $156$-th power of $P_3\bmod P_2$ is 2, so $r_{23}=1$. Equations \eqref{eq:resultants:2}--\eqref{eq:resultants:4} give $E_I=C_4$, $L_I=2C_4$ and $E_I/L_I=C_2$. In particular the sequence of Theorem~\ref{thC} need not split, since by Theorem~\ref{thB} its middle group here is cyclic of order four.
\needspace{4\baselineskip}
\subsection{Two computations with quadratic infinity}
For the binary quartic let $\Pi=T^2+T+1$ and $P=T^4+T+1$. Reduction at $T=0,1$ and modulo $\Pi$ proves irreducibility of the quartic. The coordinate ring of $\mathbb P^1_{\mathbb F_2}\setminus V(T^2+T+1)$ is generated by $x=1/\Pi$, $y=T/\Pi$ with $y^2+xy+x^2=x$. The ideal of $T=0$ is nonprincipal: its degree is one in $\mathbb Z/2=\Pic(A)$. With height first and class second the two partial zeta series are
\[
 \frac{1+2u^2}{1-4u^2},\qquad\frac{3u}{1-4u^2},
\]
by subtracting the divisors containing the removed point. Thus $B_0=9$, $B_1=6$ and $M=15$.

\Needspace{9\baselineskip}
The order matrix and a basis of principal columns are
\[
 \begin{pmatrix}
 144&96&9&6\\96&144&6&9\\9&6&144&96\\6&9&96&144
 \end{pmatrix},\qquad
 \begin{pmatrix}
 9&6&46\\6&9&29\\-9&-6&-29\\-6&-9&-46
 \end{pmatrix}.
\]
Indeed the exponent columns before division by $15$ are $\mathbf e_1-\mathbf e_3$, $\mathbf e_2-\mathbf e_4$, $5(\mathbf e_1-\mathbf e_4)$, since the volume condition is $c_1+c_3\equiv0\bmod5$ in the sum-zero lattice. Deleting the last row gives absolute determinant $765$, with gcd of entries one and gcd of two-row minors three. Thus $C_{\rm div}=C_{\rm fix}\simeq C_3\oplus C_{255}$. The local character has order three and the splitting gives $J_0(H_A)_{\tor}\simeq C_3^2\oplus C_{255}$, of order $2295$.

Let $K=\mathbb F_3(T)$, remove $T^2+1$, and take the prime $P$ of $T^2+T+2$. Put
\[
x=\frac1{T^2+1},\qquad y=\frac T{T^2+1}.
\]
Thus $A=\mathbb F_3[x,y]/(x^2+y^2-x)$ and $P=(1+x+y)$. The affine conic is the projective line minus the two conjugate poles of these coordinates. The two quadratics are irreducible. Here $H_A=\mathbb F_9(T)$ since $h_A=d=2$. Each component has four rational cusps, $m=2$, $Q-1=8$, $M=160$. The finite partial series by parity are
\[
Z_0(T')=\frac{1+q(T')^2}{1-q^2(T')^2},
       \qquad Z_1(T')=\frac{(q+1)T'}{1-q^2(T')^2}.
\]
They follow by subtracting effective divisors containing infinity. Hence $B=(28,12)$. With height first, class second, \eqref{eq:split:1} and one basis of the principal relations are
\[
\mathsf B=\begin{pmatrix}
  252&108&28&12\\108&252&12&28\\
  28&12&252&108\\12&28&108&252
 \end{pmatrix},\qquad
 \begin{pmatrix}
 -9&3&1\\ 9&1&-1\\-1&-1&1\\1&-3&-1
 \end{pmatrix}.
\]
The three columns satisfy \eqref{eq:split:2} after applying $M\mathsf B^{-1}$, and deleting the first row gives determinant of absolute value $32$, the index obtained directly from \eqref{eq:split:2}. The gcd of the entries is one and that of the two-row minors is four. In \eqref{eq:split:3} the coefficient vector is $(0,0,-12,-4)$. The identity character of $k_P^\times$ after identification with $\mathbb F_9^\times$, of weight $-1$, thus gives an explicit order-four lift by Theorem~\ref{result:split:3}. On either component
\[
C_{\rm fix}(H_A)\simeq C_4\oplus C_8,\qquad
       J(H_A)_{\rm tors}\simeq C_4^{\,2}\oplus C_8,\qquad \mathcal Q=C_4 .
\]
In the basis of the three remaining generators followed by the split lift $y_i$ of Theorem~\ref{result:split:3}, the generator $\sigma$ of the class group acts by the following row matrix modulo the relations in that example.
\[
\begin{pmatrix}
                  -1&0&0&0\\-1&0&1&0\\-1&1&0&0\\0&-2&2&1
                 \end{pmatrix}
\]
The invariant subgroup satisfies $\ker(\sigma-1)\simeq C_4\oplus C_8$. Its projection surjects onto the quotient, but the part killed by four projects to the subgroup of order two. In particular the abstract direct sum of Theorem~\ref{result:split:3} does not give a Hecke-equivariant section here. At the binary quadratic infinity and quartic level the adjustment by $Z_i^\prime$ of \S\ref{hecke} gives an equivariant section although three divides both orders in the sequence.

\Needspace{34\baselineskip}
\subsection{A nonprincipal level on an elliptic base}
On the elliptic curve $y^2+xy=x^3+x^2+1$ over $\mathbb F_2$ the rational points are the origin $O$ at infinity and $B'=(0,1)$. For $\alpha^2+\alpha+1=0$, remove the closed point of $(1,\alpha)$ and take $P$ to be the closed point of $(\alpha,1)$. The two points above the deleted place are negatives of one another. The horizontal line through the points above $P$ meets the curve also at $B'$, so their sum is $B'$. Thus the class group in degree and elliptic coordinates is $C_2\oplus C_2$, and $[P]=(0,1)$ is nonprincipal.

Order the classes as $00,01,10,11$. In degree $j>0$ there are $2^j-1$ effective divisors in each compatible class before the deletion. Subtract the analogous count in degree $j-2$, with the degree-zero vector $(1,0,0,0)$. The series of \eqref{eq:ordermatrix:1} then give $(B_x)=(57,12,18,18)$. For instance in the two even classes the series are $1+2T^2+12T^4/(1-4T^2)$ and $3T^2+12T^4/(1-4T^2)$, evaluated at $T=2$ and multiplied by $-15$. Write $B$ for convolution by this vector and $U$ for translation by $01$. In order of heights $A,P$ the order matrix is
\[
              \mathsf B=\begin{pmatrix}4B&B\\B&4UB\end{pmatrix}.
\]
Number its columns from one. The volume condition on exponents of sum zero is that the sum at $1,2,7,8$ be divisible by five. Take differences within these four columns against column eight, within the remaining four against column six, and five times the difference of columns eight and six. Dividing by fifteen and deleting row eight gives the relation matrix
\[
\begin{pmatrix}
 14&2&0&4&4&3&2\\
 2&14&0&1&1&-3&-13\\
 4&4&3&14&2&0&-2\\
 1&1&-3&2&14&0&13\\
 -1&-4&0&-14&-14&-12&-52\\
 -4&-1&0&-2&-2&12&8\\
 -14&-14&-12&-1&-4&0&52
\end{pmatrix}.
\]
The successive determinantal divisors are $1,3,9,27,81,45441,178446807$. Hence the cuspidal group is $C_3^4\oplus C_{561}\oplus C_{3927}$ and the full torsion group over $H_A$ has one more factor $C_3$, giving order $535340421$.

\end{document}